\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Game 201/2: Exact Nonexistence and the Unattained Zero-Regret Infimum},pdfauthor={Tohid Atashbar}]{hyperref}
\usepackage{etoolbox}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\DeclareTextCommandDefault{\textsection}{\ensuremath{\mathsection}}

\AtBeginEnvironment{table}{\selectfont}
\makeatletter
\renewcommand\@biblabel[1]{}
\renewenvironment{thebibliography}[1]{\section*{References}%
  \list{}{\usecounter{enumiv}\setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}\setlength{\leftmargin}{1.5em}%
  \setlength{\itemindent}{-1.5em}\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}%
  \sloppy\clubpenalty4000\widowpenalty4000\sfcode`\.=\@m}{\endlist}
\makeatother
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Prm}{\mathrm{Pr}}

\title{Game 201/2: Exact Nonexistence\\ and the Unattained Zero-Regret Infimum\thanks{This paper is Part~3 of a series on undiscounted quitting games. Part~1: \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games}, \href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}. Part~2: \emph{Logarithmic-Period Approximation in Tournament Quitting Games}, \href{https://doi.org/10.5281/zenodo.25039623}{doi:10.5281/zenodo.25039623}. Part~4: \emph{Robust Nonattainment of Nash Equilibrium in a Four-Player Quitting Game}, \href{https://doi.org/10.5281/zenodo.25067942}{doi:10.5281/zenodo.25067942}. Three further parts are in preparation: a note on finite-horizon bounds for the regret, a paper on logarithmic periods and an exact equilibrium boundary in cyclic games, and a paper on approximate equilibria in fifteen four-player games. Each part can be read on its own. The current list of parts, with a link to the repository of each (paper, programs and saved outputs), is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md} (section Quitting games).}}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.3, 14 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\maketitle

\begin{abstract}
\noindent
In an undiscounted quitting game each player chooses at every date whether to continue or to quit, and the game ends as soon as somebody quits. We study one four-player game, given by a table of integer payoffs and labelled 201/2. It has neither the cyclic nor the tournament structure of the games of Solan and of two companion papers, and it is not among the four-player tables for which the absence of exact equilibrium is stated in earlier notes of Gershuni. We prove three results. The game has no exact Nash equilibrium in independent strategies; the proof covers all strategies and assumes neither stationarity nor periodicity. For every integer $N\ge1$ and every $h\in(0,1)$ an explicit periodic profile, with period at most $N+6+1/(10h)$, has regret at most $4h+40\,(2/5)^N$ at every phase, against arbitrary unilateral deviations, so the infimum of the regret over all profiles is zero and is not attained. When the reward of one player for the event that all four quit together is raised by $\kappa\ge0$, an exact equilibrium exists if and only if $\kappa\ge9$; at and above the threshold there is an exact equilibrium in which two players quit at once and the other two quit with probability $1/2$. The existence of approximate equilibria, and of periodic ones, is not the contribution: subject to finite verifications that we describe, it follows from results of Solan and Vieille and of Simon. The existence of approximate equilibria also follows, without any finite verification, from a later theorem of Schiffner; that theorem does not give periodic ones. Several steps of the proofs are finite computations in exact rational or interval arithmetic and are named as such where they are used. The results concern this table and one of its entries; no other game is classified, and no positive lower bound on regret is claimed.
\end{abstract}



\section{Introduction}\label{sec:intro}

In a quitting game each of finitely many players chooses at every date to continue or to quit. The game ends as soon as somebody quits, with rewards that depend on the set of players who quit at that date; if nobody ever quits, the players receive a fixed vector. There is no discounting. Since the only history at which anybody acts is ``everybody has continued so far'', a strategy is a probability law of the date at which the player intends to quit, and an equilibrium is a profile of such laws, chosen independently.

\hyperlink{cite.solan2001}{Solan} (\hyperlink{cite.solan2001}{2001}) showed that a three-player quitting game need not have an exact Nash equilibrium, although it has $\varepsilon$-equilibria for every $\varepsilon>0$ by \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}). Two companion papers treat classes of games in which the players are arranged in a cycle or in a tournament: \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}) gives finitely many inequalities on the payoff table under which there is no exact equilibrium, and \hyperlink{cite.atashbar2026b}{Atashbar} (\hyperlink{cite.atashbar2026b}{2026b}) builds periodic approximate equilibria with a logarithmic period for a subclass. Both use the arrangement of the players throughout. Notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}) state the absence of exact equilibrium for further four-player tables, in which the rewards are, up to corrections, sums over the players who quit (Section~\ref{sec:lit}). This paper is about one game that has neither such an arrangement nor this form, and asks what can be proved about a single table of integers.

\paragraph{The game.} The game has four players, $0$, $1$, $2$ and $3$. Its payoff table is Table~\ref{tab:game} in Section~\ref{sec:game}: for each of the fifteen nonempty sets of players, the rewards of the four players when exactly that set quits. In the units of the table every reward is an integer between $-3$ and $5$, a player who quits alone receives $1$, and everybody receives $0$ if nobody ever quits. The identifier 201/2 is the label of this table in the collection of payoff tables from which it was taken. The table has no symmetry among the players, and the signs of its entries follow no cyclic or tournament pattern; for example, players $0$ and $1$ both gain when they quit together with player $2$.

\paragraph{The results.} Theorem~\ref{thm:exact}: the game has no exact Nash equilibrium in independent strategies. The statement is about all profiles, including profiles that are neither stationary nor periodic and profiles in which the set of players who quit with positive probability changes from date to date without any pattern. Theorem~\ref{thm:approx}: for every integer $N\ge1$ and every $h\in(0,1)$ there is an explicit periodic profile whose regret is at most $4h+40\,(2/5)^N$ at every phase, against arbitrary unilateral deviations, including the deviation of never quitting. Together the two theorems say that the infimum of the regret over all profiles is zero and is not attained (Corollary~\ref{fr:cor}). Theorem~\ref{thm:threshold}: if the reward of player $1$ when all four players quit together is raised by $\kappa\ge0$ and nothing else is changed, the game has an exact equilibrium if and only if $\kappa\ge9$. At and above the threshold there is an exact equilibrium of a simple form: players $0$ and $1$ quit at the opening date and players $2$ and $3$ quit there with probability $1/2$. Below it, the proof of Theorem~\ref{thm:exact} still applies.

\paragraph{The proof of nonexistence.} In an equilibrium nobody quits with probability one, so every date is reached and the equilibrium conditions hold at every date. Of the fifteen sets of players who could be active at a date, six never occur. For the nine others we compare the players' values before and after a date and obtain a list of which dates can follow which. The central fact is that the sum over all dates of the product $p_1(t)\,p_2(t)$ of the quit probabilities of players $1$ and $2$ is infinite (Appendix~\ref{app:f2}). The dates are then cut into finite blocks, and over each block the quantity $-Y_1-Y_2-Y_3$, where $Y_i$ is the value of player $i$, increases by at least a fixed positive multiple of the sum of $p_1p_2$ over the block. Since values are bounded, this is a contradiction. Section~\ref{fr:overview} describes the steps and says where each is proved.

\paragraph{Computer-assisted steps.} The proofs contain finite computations that are too long to carry out by hand: covers of sets of quit probabilities by boxes on which an inequality is verified in interval arithmetic with rational endpoints, inequalities between polynomials on boxes, verified through their coefficients in the Bernstein basis, and the location of one root of a polynomial of degree $13$. Each such step is named where it is used, with what the program checks, and Appendix~\ref{app:code} lists them all. No step uses floating-point arithmetic.

\paragraph{What is not claimed.} The existence of approximate equilibria of this game is not claimed as new. Propositions~2.2 to~2.4 of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) give, for every $\varepsilon>0$, a cyclic subgame-perfect $\varepsilon$-equilibrium or a stationary $\varepsilon$-equilibrium, once a finite condition is verified, and \hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}) proved existence for a class that he calls escape games; game 201/2 satisfies both hypotheses as far as the verifications described in Section~\ref{sec:lit} go. What Theorem~\ref{thm:approx} adds is an explicit periodic profile with a bound on its period and on its regret. Nor is it claimed as new that a four-player quitting game can be without exact equilibrium: see the first companion paper and the notes discussed in Section~\ref{sec:lit}. The results are about one table and about one of its entries, and they do not classify any other game. They concern independent strategies, without correlation and without public signals. No positive lower bound on the regret is proved, and none can hold uniformly, by Theorem~\ref{thm:approx}. Section~\ref{sec:limits} collects the limits.

\section{Related literature}\label{sec:lit}

\hyperlink{cite.ftv1997}{Flesch et~al.} (\hyperlink{cite.ftv1997}{1997}) gave a three-player game whose equilibrium play is cyclic: it has no stationary $\varepsilon$-equilibrium for small $\varepsilon$, and it has an equilibrium in which the players take turns, each quitting with probability $1/2$ at its turn. \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) proved that every three-player absorbing game has an undiscounted equilibrium payoff, so that three-player quitting games have $\varepsilon$-equilibria for every $\varepsilon>0$. \hyperlink{cite.solan2001}{Solan} (\hyperlink{cite.solan2001}{2001}) introduced a family $G_\varepsilon$ of three-player games with a cyclic payoff structure. His Theorem~2.1 implies that $G_\varepsilon$ has no exact equilibrium for $\varepsilon>0$ sufficiently small, and his Theorem~2.2 states that, for $\varepsilon>0$ sufficiently small, the minimal period of a periodic $\delta$-equilibrium of $G_\varepsilon$ tends to infinity as $\delta\to0$. For periodic profiles of that family the public Lean development of \hyperlink{cite.gershuni2026}{Gershuni} (\hyperlink{cite.gershuni2026}{2026a}) contains a theorem stating that, for $0<\varepsilon\le2$, no periodic profile of $G_\varepsilon$, of any period, in which somebody quits with positive probability in each period satisfies the one-date equilibrium conditions at every phase.

For four players, the paper of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) contains, in its Section~3, the proof that a four-player example has an equilibrium of period two; \hyperlink{cite.sv2003}{Solan and Vieille} (\hyperlink{cite.sv2003}{2003}) show that this example has no stationary equilibrium. The same paper of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) proved, in its Theorem~1.2, that a quitting game has a cyclic subgame-perfect $\varepsilon$-equilibrium for every $\varepsilon>0$ when, with payoff $0$ for perpetual continuation, every player receives $1$ from quitting alone (their A.1) and no player receives more than $1$ from any quitting set that contains it (their A.2). Game 201/2 satisfies A.1 and not A.2; for instance, player~$0$ receives $5$ when it quits together with player~$1$. Their proof goes through a weaker condition, (ii) of their Proposition~2.2: for every continuation vector $w\in[-10,10]^4$ (here $10$ is twice the largest absolute reward) with some coordinate at most $1$, the one-date game in which joint continuation pays $w$ has an equilibrium that is joint continuation or in which some player who quits with positive probability receives at most $1$. Game 201/2 satisfies this condition: we prove, by a finite computation in exact rational arithmetic, that for every such $w$ every equilibrium other than joint continuation has such a player (program \texttt{check\_\allowbreak{}sv\_\allowbreak{}condition.py}, Appendix~\ref{app:code}). Propositions~2.2 to~2.4 of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) then give, for every $\varepsilon>0$, a cyclic subgame-perfect $\varepsilon$-equilibrium or a stationary $\varepsilon$-equilibrium of game 201/2; their statements give no bound on the period. \hyperlink{cite.bit2024}{Bose et~al.} (\hyperlink{cite.bit2024}{2024}) derive from the proof of Proposition~2.3 of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}), in their Section~8.2.3, that the cyclic $\varepsilon$-equilibrium obtained there has a cycle of length at most of order $R^k/\varepsilon^{2k}$, for a fixed number $k$ of players and rewards bounded by $R$; this bound is polynomial in $1/\varepsilon$. We have not checked whether their bound applies to game 201/2.

\hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}) proved that a class of quitting games that he calls escape games have approximate equilibria (his Theorem~4). The definition of an escape game asks that every player be normal and that there be a closed set of payoff vectors within distance $1$ of the feasible ones, and a number $\bar\varepsilon>0$, with three properties, numbered (2) to (4) by him. We verified these conditions for game 201/2 as follows. For the set we took the convex hull of the fifteen reward vectors of Table~\ref{tab:game} and the zero vector, in the units of the table. Normality and properties (2) and (4) are then checked by hand. Property (3) follows from this statement: if every player's payoff from joint continuation is larger than $1$, its reward from quitting alone, and at most $5$, then the one-date game in which joint continuation pays this vector has no Nash equilibrium other than joint continuation. We checked the statement with the solver Z3 for nonlinear real arithmetic, separately for each of the $80$ ways in which each player quits with probability zero, with a probability strictly between zero and one, or with probability one, not all with probability zero; the solver reports that none of the $80$ systems has a solution. The solver does not return a certificate that can be checked separately, and we did not re-derive Simon's theorem. Subject to this verification, his Theorem~4 gives an $\varepsilon$-equilibrium of game 201/2 for every $\varepsilon>0$. His theorem does not state that these profiles are periodic and gives no bound on a period or on the regret of a given profile. We use neither his theorem nor this verification in any proof.

\hyperlink{cite.simon2012}{Simon} (\hyperlink{cite.simon2012}{2012}) developed a topological approach in which the existence of approximate equilibria, for the games he considers, is conditional on an open question of topological dynamics. \hyperlink{cite.ss2020}{Solan and Solan} (\hyperlink{cite.ss2020}{2020}) proved that every quitting game has approximate equilibria when the players observe public sunspots; we use no public signal. \hyperlink{cite.akrs2024}{Ashkenazi-Golan et~al.} (\hyperlink{cite.akrs2024}{2024}) relate $\varepsilon$-equilibria for small $\varepsilon$ to absorption paths, under exclusions that they state, and \hyperlink{cite.akrs2026}{Ashkenazi-Golan et~al.} (\hyperlink{cite.akrs2026}{2026}) characterize a set of subgame-perfect payoffs on paths along which one player at a time quits at a positive rate, and describe the existence of approximate equilibria with four or more players as open; a later theorem of \hyperlink{cite.schiffner2026lean}{Schiffner} (\hyperlink{cite.schiffner2026lean}{2026a}, \hyperlink{cite.schiffner2026paper}{2026b}) on finite stochastic games with public states and realized actions gives approximate equilibria in independent strategies in every quitting game; see also \hyperlink{cite.schiffner2026quit}{Schiffner} (\hyperlink{cite.schiffner2026quit}{2026c}), a paper on quitting games. \hyperlink{cite.cowgill2026}{Cowgill} (\hyperlink{cite.cowgill2026}{2026}) treats quitting games whose singleton reward vectors span at most a plane, which includes all three-player games; the four singleton reward vectors of game 201/2 are affinely independent, and linearly independent after normalization, so the game is not of this kind. In all of these works the object is the approximate equilibrium.

\paragraph{The companion papers.} The first companion paper, \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}) (``A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games'', version v1.0, doi 10.5281/zenodo.25037247), gives two sufficient conditions for the absence of exact equilibrium. Its Theorem~1 is for three-player tables with a cyclic structure and covers a ball of radius $9/100$ centred at the member $\varepsilon=1/4$ of Solan's family and every member with $\varepsilon\in(0,1)$. Its Theorem~2 is for $n\ge3$ players arranged in a tournament and gives, for every $n$, a ball of games without exact equilibrium (its Corollary~5); for $n=4$ these are four-player games without exact equilibrium. Its Proposition~1 is an exact recursion for the regret of a given periodic profile against arbitrary deviations. The second companion paper, \hyperlink{cite.atashbar2026b}{Atashbar} (\hyperlink{cite.atashbar2026b}{2026b}) (``Logarithmic-Period Approximation in Tournament Quitting Games'', version v1.0, doi 10.5281/zenodo.25039624), constructs in a subclass of the tournament games periodic profiles with period at most $3(N+1)$ and regret at most $\frac3{10}4^{-N}$ at every phase.

Game 201/2 is outside the scope of both conditions. The first is for three players. The second requires, among other things, that a player who quits together with two or more others receives less than from quitting alone, whereas in game 201/2 players $0$ and $1$ receive more when the set $\{0,1,2\}$ quits. The nonexistence proofs of the first companion paper cap the probabilities with which players quit together and then exclude, by signs, that the set of active players changes in certain ways. For game 201/2 no argument of that length is available to us: nine sets of active players survive the local tests, and they can follow one another in many ways.

\paragraph{Earlier notes on four-player tables.} The public repository of \hyperlink{cite.gershuni2026}{Gershuni} (\hyperlink{cite.gershuni2026}{2026a}) also contains written notes on four-player quitting games which, by the description given there, are not formalized in Lean (\hyperlink{cite.gershuni2026notes}{Gershuni}, \hyperlink{cite.gershuni2026notes}{2026b}). One of them, dated 18 November 2026, takes a table with integer rewards that is built from a $4\times4$ integer matrix $G$: when a set $T$ of players quits, a player $i$ outside $T$ receives $1+\sum_{j\in T}G_{ij}$, a player $i$ in $T$ receives $1-\sum_{j\in T}G_{ij}$, and everybody receives $0$ if nobody ever quits. The note states, with proofs, that this table has no exact equilibrium in independent strategies, with no assumption of stationarity or periodicity, and that the same holds on an open set of tables: those with positive rewards for quitting alone that are within $1/100$ of it, in the rewards measured from each player's reward for quitting alone, and in which $r_i(T)+r_i(T\cup\{i\})>2\,r_i(\{i\})$ for every player $i$ and every nonempty set $T$ of other players. For the table and an open family of tables near it the note states a uniform-equilibrium payoff, obtained from periodic profiles that it constructs, with a period of order $\log(1/\varepsilon)$ for regret $\varepsilon$; it also states that on this family a periodic profile with regret $\varepsilon$ needs of order $\log(1/\varepsilon)$ dates per period at which two or more players quit with positive probability. Four further notes of the same folder, dated 17 and 18 November 2026, state the absence of exact equilibrium for other four-player tables, among them further open sets. In each of these tables there are two players who both receive more than their reward for quitting alone when the other quits alone, or both receive less, so the tables are neither cyclic nor in the tournament class of the first companion paper. The notes are earlier than the present paper and than the two companion papers, so four-player games without exact equilibrium, also outside these two classes, were stated before. We have not verified their proofs. Game 201/2 is not one of these tables. Its rewards are not of the additive form: player $2$ receives $4$ when player $0$ quits alone, $4$ when player $1$ quits alone and $-2$ when both quit. Moreover, every table for which these notes state the absence of exact equilibrium has the following property: for each player $i$ there is a weight $v_i>0$ with
\[
\bigl[r_i(T\cup\{i\})-r_i(\{i\})\bigr]+v_i\,\bigl[r_i(T)-r_i(\{i\})\bigr]\ \ge\ 0\qquad\text{for every nonempty set $T$ of other players.}
\]
Game 201/2 violates this for every player. For instance, player $2$ receives $-2$ when players $0$ and $1$ quit and $-1$ when it quits with them, and both are less than the $1$ that it receives alone.

\paragraph{What this paper adds.} It adds the exact answer for one four-player game that is neither in the classes of the companion papers nor among the tables of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}), by an argument that assumes neither stationarity nor periodicity; the threshold in one payoff entry at which an exact equilibrium appears; and explicit periodic approximate profiles with a bound on their regret at every phase. It does not add the existence of approximate equilibria, for the reason given above, nor the fact that a four-player quitting game can be without exact equilibrium. In the second companion paper and in the notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}) a period of order $\log(1/\varepsilon)$ is obtained for regret $\varepsilon$, for other games; the period of our profiles is of order $1/\varepsilon$, and we do not know whether a shorter period is possible in this game.

\section{The game and the results}\label{sec:game}

\subsection{The payoff table}

The players are $0,1,2,3$, and $J=\{0,1,2,3\}$. At each date $t=1,2,\dots$ every player chooses Continue or Quit. If the set $S$ of players who quit at date $t$ is nonempty, the game ends and player $i$ receives the reward of Table~\ref{tab:game} in the row of $S$. If nobody ever quits, every player receives the entry of the last row. The table gives each reward twice: in the units of the collection from which the game was taken (\emph{raw} rewards), and after subtracting $1$ from every entry (\emph{normalized} rewards). \emph{Game 201/2} is the game defined by this table.

\begin{table}[ht]
\centering
\caption{Game 201/2. Rewards of players $0,1,2,3$ when exactly the set $S$ quits, and payoffs when nobody ever quits. Normalized reward $=$ raw reward $-1$.}\label{tab:game}
\begin{tabular}{l@{\hspace{2em}}rrrr@{\hspace{2.5em}}rrrr}
\toprule
 & \multicolumn{4}{c}{raw} & \multicolumn{4}{c}{normalized}\\
\cmidrule(r{2.5em}){2-5}\cmidrule{6-9}
Quitting set $S$ & $0$ & $1$ & $2$ & $3$ & $r_0$ & $r_1$ & $r_2$ & $r_3$\\
\midrule
$\{0\}$ & $1$ & $-1$ & $4$ & $0$ & $0$ & $-2$ & $3$ & $-1$\\
$\{1\}$ & $0$ & $1$ & $4$ & $-1$ & $-1$ & $0$ & $3$ & $-2$\\
$\{0,1\}$ & $5$ & $-3$ & $-2$ & $1$ & $4$ & $-4$ & $-3$ & $0$\\
$\{2\}$ & $-1$ & $0$ & $1$ & $2$ & $-2$ & $-1$ & $0$ & $1$\\
$\{0,2\}$ & $2$ & $2$ & $-3$ & $1$ & $1$ & $1$ & $-4$ & $0$\\
$\{1,2\}$ & $-1$ & $0$ & $-2$ & $1$ & $-2$ & $-1$ & $-3$ & $0$\\
$\{0,1,2\}$ & $3$ & $4$ & $-1$ & $-1$ & $2$ & $3$ & $-2$ & $-2$\\
$\{3\}$ & $4$ & $4$ & $-2$ & $1$ & $3$ & $3$ & $-3$ & $0$\\
$\{0,3\}$ & $-3$ & $5$ & $0$ & $5$ & $-4$ & $4$ & $-1$ & $4$\\
$\{1,3\}$ & $-1$ & $-1$ & $3$ & $2$ & $-2$ & $-2$ & $2$ & $1$\\
$\{0,1,3\}$ & $5$ & $4$ & $0$ & $-3$ & $4$ & $3$ & $-1$ & $-4$\\
$\{2,3\}$ & $5$ & $3$ & $1$ & $-2$ & $4$ & $2$ & $0$ & $-3$\\
$\{0,2,3\}$ & $5$ & $5$ & $-2$ & $3$ & $4$ & $4$ & $-3$ & $2$\\
$\{1,2,3\}$ & $-2$ & $-3$ & $5$ & $-2$ & $-3$ & $-4$ & $4$ & $-3$\\
$\{0,1,2,3\}$ & $1$ & $-3$ & $-1$ & $3$ & $0$ & $-4$ & $-2$ & $2$\\
\midrule
nobody, ever & $0$ & $0$ & $0$ & $0$ & $-1$ & $-1$ & $-1$ & $-1$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Normalization.} Subtracting the same number from all entries of a player, including its payoff when nobody ever quits, changes no incentive. In the raw table every player receives $1$ from quitting alone, so subtracting $1$ from every entry gives the normalized game, in which quitting alone pays zero: $r_i(\{i\})=0$ for every $i$. From here on $r_i(S)$ is the normalized reward of player $i$ when exactly the set $S$ quits, and all payoffs and values are normalized unless raw units are named. Every normalized reward is an integer with $|r_i(S)|\le4$, and the payoff when nobody ever quits is $-1$ for every player: each player prefers quitting alone to perpetual continuation. A difference of two payoffs of the same player, and in particular a regret, is the same in both units.

\subsection{Strategies, values and regret}

\paragraph{Strategies.}\label{fr:model} A strategy of player $i$ is a probability law of its first intended quit date $\tau_i\in\{1,2,\dots\}\cup\{\infty\}$; the value $\infty$ means that the player never quits. This is without loss of generality, because the only history at which a player acts at date $t$ is that everybody continued before $t$; in particular a strategy that randomizes date by date, with or without memory of the player's own earlier randomizations, induces such a law, and only the law matters. The players randomize independently: a \emph{profile} is a product of such laws, and these are the \emph{independent strategies} of the title of Theorem~\ref{thm:exact}. The game ends at $\tau=\min_j\tau_j$ with quitting set $\{j:\tau_j=\tau\}$ if $\tau<\infty$. The payoff of a player is its expected reward, with $-1$ on the event that nobody ever quits. A profile is an (exact Nash) \emph{equilibrium} if no player can raise its payoff by changing its own law. There is no correlation device and no public signal.

\paragraph{Reached dates and values.} Fix a profile. Date $t$ is \emph{reached} if $\Prm(\tau_j\ge t\text{ for all }j)>0$. At a reached date $t$, $p_i(t)=\Prm(\tau_i=t\mid\tau_i\ge t)$ is the \emph{quit probability} of player $i$, and $Y_i(t)$ is its expected payoff given that date $t$ is reached, its \emph{value} at date $t$. Player $i$ is \emph{active} at date $t$ if $p_i(t)>0$, and the \emph{support} of date $t$ is the set of active players. When $p_i(t)<1$ we write $\omega_i(t)=p_i(t)/(1-p_i(t))$ for the \emph{odds} of player $i$. At a fixed date, Section~\ref{sec:exact} writes the odds of players $0,1,2,3$ as $(a,f,g,h)$, and Section~\ref{sec:threshold} and Appendix~\ref{app:f2} write them as $(a,s,b,c)$. By independence, given that $t$ is reached the dates $\tau_j$ are independent. For a set $S$ of opponents of $i$, let
\[
\Prm_{-i}^t(S)=\prod_{k\in S}p_k(t)\prod_{k\notin S,\ k\ne i}\bigl(1-p_k(t)\bigr)
\]
be the probability that exactly the opponents in $S$ quit at date $t$. The payoff to $i$ from quitting at $t$, and the payoff from continuing at $t$ and then following its own law, are
\begin{equation}\label{eq:QN}
Q_i(t)=\sum_{S\subseteq J\setminus\{i\}}\Prm^t_{-i}(S)\,r_i(S\cup\{i\}),\qquad
N_i(t)=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}\Prm^t_{-i}(S)\,r_i(S)+\Prm^t_{-i}(\emptyset)\,Y_i(t+1),
\end{equation}
where the last term is read as zero when $\Prm^t_{-i}(\emptyset)=0$, and where $N_i(t)$ is defined when $p_i(t)<1$. By definition $Y_i(t)=p_i(t)\,Q_i(t)+\bigl(1-p_i(t)\bigr)N_i(t)$. Since rewards are bounded by $4$ in absolute value, $|Y_i(t)|\le4$. This notation is that of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}), with the date written as an argument. A Nash equilibrium restricts play at reached dates only; nothing is assumed at dates that are not reached, and no subgame perfection is imposed.

\paragraph{Periodic profiles and regret.}\label{fr:regret} A \emph{plan from date $t$} of player $i$ is a probability law on $\{t,t+1,\dots\}\cup\{\infty\}$: the player quits at a date drawn from this law if the game has not ended before, and never if the draw is $\infty$. For a profile and a reached date $t$, the \emph{regret of player $i$ at date $t$} is the supremum, over all plans of $i$ from date $t$, of the payoff of the plan against the opponents' laws given that date $t$ is reached, minus $Y_i(t)$. It is nonnegative, and the supremum may be taken over the plans that quit at one fixed date and the plan that never quits, since the payoff is linear in the plan. The \emph{regret of the profile} is the largest regret of a player at date $1$; a profile is an equilibrium if and only if its regret is zero, and an \emph{$\varepsilon$-equilibrium} if its regret is at most $\varepsilon$. A profile is \emph{periodic with period $\ell\ge1$} if every date is reached and $p_i(t+\ell)=p_i(t)$ for every player $i$ and every date $t$. The \emph{phase} of date $t$ is the residue of $t$ modulo $\ell$, and the regret of a player at a date depends only on the phase. We say that a periodic profile has \emph{regret at most $\varepsilon$ at every phase} if the regret of every player at every date is at most $\varepsilon$. This is the requirement of the companion papers: the profile is an $\varepsilon$-equilibrium of the game that starts at any date, not only of the game that starts at date $1$.

\subsection{The three theorems}

\begin{mainthm}[No exact equilibrium]\label{thm:exact}
Game 201/2 has no exact Nash equilibrium in independent strategies.
\end{mainthm}

The statement quantifies over all profiles in the sense of the paragraph on strategies above: no restriction to stationary, periodic or eventually periodic profiles is made, and profiles in which nobody quits at some dates, or in which the support changes at every date, are included. The proof is in Section~\ref{sec:exact} and Appendix~\ref{app:f2}. It is computer-assisted. The three largest computations are finite and in interval arithmetic with rational endpoints: the exclusion of dates at which only player $0$ is active rests on a cover for which $14{,}995$ boxes are examined (Appendix~\ref{app:f2}); the exclusion of two successions of three supports rests on covers for which $117$ and $20{,}535$ boxes are examined (Section~\ref{sec:exact}, and again in Appendix~\ref{app:f2}); and a bound at the end of a run of consecutive dates with support $\{0,2,3\}$ rests on five covers, one for each length $m=1,\dots,5$ of the run, for which $1$, $75$, $491$, $1{,}223$ and $3{,}843$ boxes are examined, the last one serving for all runs of five or more dates (Section~\ref{sec:exact}). Several further steps of Section~\ref{sec:exact} verify the sign of a polynomial on a box of odds through its coefficients in the Bernstein basis, in rational arithmetic. The $65$ patterns in which some player quits with probability one are excluded by hand in Appendix~\ref{app:f2}; a program that goes through all of them confirms this. Appendix~\ref{app:code} lists all computer-assisted steps.

\begin{mainthm}[Explicit periodic profiles]\label{thm:approx}
There are a real number $d_*$ with $0.0029284<d_*<0.0029285$, which is a root of a polynomial of degree $13$ with integer coefficients, and numbers $z_0,z_2,z_3\in(0,1)$, which are rational functions of $d_*$ and satisfy $\sum_{j\in\{0,2,3\}}z_j/(1-z_j)<1/10$, such that the following holds. Let $N\ge1$ be an integer and let $0<h<1$. For $j\in\{0,2,3\}$ let $m_j$ be the smallest integer $m\ge1$ with $m\,h\,(1-z_j)\ge z_j\,(1-h)$. Then the profile $\sigma_{N,h}$ defined in Section~\ref{sec:positive} is a profile in independent strategies of game 201/2 with these properties.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=2pt]
\item It is periodic with period
\[
\ell=N+3+m_0+m_2+m_3\ \le\ N+6+\frac1{10\,h},
\]
and all its quit probabilities are smaller than one. In each period the supports are, in this order: $\{1,3\}$ at $N$ dates; $\{0,1,3\}$ at one date; $\{0\}$ at $2+m_0$ dates; $\{2\}$ at $m_2$ dates; $\{3\}$ at $m_3$ dates.
\item For every player and at every phase, the regret against arbitrary unilateral deviations, including the plan of never quitting, is at most
\[
4h+40\Bigl(\frac25\Bigr)^{N}.
\]
\end{enumerate}
In particular, for every $\varepsilon>0$ the profile with $h=\min\{1/2,\varepsilon/8\}$ and with the smallest integer $N\ge1$ such that $(2/5)^N\le\varepsilon/80$ has regret at most $\varepsilon$ at every phase.
\end{mainthm}

The quit probabilities of $\sigma_{N,h}$ are given in Section~\ref{sec:positive} by formulas in $d_*$, $h$ and $N$; the profile is explicit up to the number $d_*$, which is determined by a polynomial equation and an interval of length less than $10^{-28}$ that contains exactly one root. The bound on the period in (a) follows from the definition of $m_j$, which gives $m_j\le1+z_j/((1-z_j)h)$. Two steps of the proof are computer-assisted, both in exact rational arithmetic: the signs of a rational function at the two ends of that interval, with the proof that the root in it is unique, and the verification, in interval arithmetic on that interval, of the finitely many strict inequalities that the construction needs, among them $\sum_jz_j/(1-z_j)<1/10$. The regret bound itself is proved by hand in Section~\ref{sec:positive}, which proves a slightly stronger bound (Proposition~\ref{po:main}): the period of $\sigma_{N,h}$ is at most $N+6+1/(11h)$, and its regret at every phase is at most $4h+20(2/5)^N$. The bound is not sharp, and the regret of $\sigma_{N,h}$ is not zero for any $N$ and $h$, by Theorem~\ref{thm:exact}.

\begin{corollary}[The infimum of the regret]\label{fr:cor}
The infimum of the regret over all profiles in independent strategies of game 201/2 is zero, and it is not attained.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:approx}, for every $\varepsilon>0$ there is a profile with regret at most $\varepsilon$ at date $1$, so the infimum is zero. A profile with regret zero would be an equilibrium, and there is none by Theorem~\ref{thm:exact}.
\end{proof}

\begin{mainthm}[The threshold]\label{thm:threshold}
For a real number $\kappa\ge0$ let $G_\kappa$ be the game obtained from game 201/2 by adding $\kappa$ to the reward of player $1$ when all four players quit together, so that $r_1(\{0,1,2,3\})=-4+\kappa$ in normalized units and $-3+\kappa$ in raw units, with all other entries of Table~\ref{tab:game}, including the payoffs when nobody ever quits, unchanged.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=2pt]
\item If $\kappa\ge9$, the following profile is an exact Nash equilibrium of $G_\kappa$ in independent strategies: at date $1$ players $0$ and $1$ quit with probability one, and players $2$ and $3$ quit with probability $1/2$ each.
\item If $0\le\kappa<9$, the game $G_\kappa$ has no exact Nash equilibrium in independent strategies.
\end{enumerate}
Hence, for $\kappa\ge0$, $G_\kappa$ has an exact Nash equilibrium in independent strategies if and only if $\kappa\ge9$.
\end{mainthm}

For $\kappa=0$ part (b) is Theorem~\ref{thm:exact}. Nothing is claimed for $\kappa<0$, that is, for a decrease of this reward, or for changes of other entries. In the profile of (a) the game ends at date $1$ whatever one player does, so the laws of players $2$ and $3$ after date $1$ do not matter. Part (a) is a computation with four numbers, given in the overview below. Part (b) is proved in Section~\ref{sec:threshold} by going through the proof of Theorem~\ref{thm:exact}. One step beyond those of Theorem~\ref{thm:exact} is computer-assisted: three polynomial inequalities on a box of odds, verified at $\kappa=9$, one for Lemma~\ref{th:recv}(i) and two for Lemma~\ref{th:recv}(iv); they hold for $0\le\kappa<9$ as well, because the quantities concerned do not increase with $\kappa$. The dates at which a player quits with probability one are treated by hand (Lemma~\ref{th:nocert}), and a program that goes through all $65$ patterns with $\kappa$ as a symbol confirms this. Part (b) also uses the computer-assisted steps of Theorem~\ref{thm:exact} named above.

\subsection{Overview of the proofs}\label{fr:overview}

\paragraph{Theorem~\ref{thm:exact}, Section~\ref{sec:exact} and Appendix~\ref{app:f2}.} Suppose that a profile is an equilibrium. The proof has six steps.

\emph{Every date is reached.} At a reached date the continuation of each player's law is a best reply to the continuations of the others, since a better plan could be inserted from that date on. If some player quits with probability one at a reached date, the game ends there, and the comparison between quitting and continuing involves no later value for any player who faces such a player. There are $65$ patterns that say, for each player, whether it quits with probability zero, with a probability strictly between zero and one, or with probability one, with at least one player of the last kind. Each of them is contradictory. Appendix~\ref{app:f2} shows this by hand (Lemma~\ref{f2:lem:nocert}), by four implications between the players who quit with probability one and the six cases that they leave; a program that goes through the $65$ patterns confirms it ($61$ are decided by the sign of one difference, four need a short computation). Hence all quit probabilities are smaller than one at every reached date, every date is reached, and the conditions $Y_i(t)\ge Q_i(t)$, with equality if $i$ is active, and $Y_i(t)=N_i(t)$ hold at every date. In addition the sum over all dates of the probability that somebody quits is infinite, so the game ends with probability one from every date on (Appendix~\ref{app:f2}, Lemma~\ref{f2:lem:hazard}).

\emph{Bounds.} Each player can guarantee itself a fixed payoff by quitting with a constant probability, or by never quitting, and this bounds the values from below at every date. Together with upper bounds on the values, this caps the odds with which each player quits. Both are proved in Appendix~\ref{app:f2} (Lemmas~\ref{f2:lem:box} and~\ref{lem:caps}); Section~\ref{sec:exact} adds caps for particular supports (Lemma~\ref{ex:caps2}).

\emph{The supports that occur.} Of the fifteen possible supports of a date at which somebody is active, six never occur: $\{3\}$, $\{2,3\}$, $\{1\}$, $\{2\}$, $\{1,2\}$ and $\{0\}$. No support is excluded by the conditions at one date alone; each exclusion is a statement about what would have to follow. The first five are excluded by hand, in this order. The exclusion of $\{0\}$ is reduced by hand to an inequality on a set of quit probabilities, which is verified on a cover of this set; the program examines $14{,}995$ boxes. This step is in Appendix~\ref{app:f2} (Lemma~\ref{lem:alphabet}, with the cover in Lemma~\ref{f2:al:lem:cover}). Nine supports remain: $\{0,1\}$, $\{0,2\}$, $\{0,1,2\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, $\{0,2,3\}$, $\{1,2,3\}$ and $\{0,1,2,3\}$.

\emph{Which dates can follow which.} For the nine supports, the values before and after a date are compared, and a list of successions that cannot occur is obtained. This step is in Section~\ref{sec:exact}. Two of the exclusions, of two consecutive dates with support $\{0,2,3\}$ followed by a date with support $\{1,3\}$ or with support $\{0,1,3\}$, rest on covers for which $117$ and $20{,}535$ boxes are examined (Lemma~\ref{ex:EEC}), and a bound at the end of a run of dates with support $\{0,2,3\}$ rests on five covers, one for each length $m=1,\dots,5$ of the run, for which $1$, $75$, $491$, $1{,}223$ and $3{,}843$ boxes are examined (Proposition~\ref{ex:propB}). Appendix~\ref{app:f2} proves the successions that it needs again, without using Section~\ref{sec:exact}.

\emph{Players $1$ and $2$ quit together infinitely often, in the sense that}
\[
\sum_{t\ge1}p_1(t)\,p_2(t)=\infty .
\]
\emph{This is the longest step, and it is proved in Appendix~\ref{app:f2}.} If the sum were finite, one could pass to a limit of the profile from later and later dates on, with time measured by the probability that the game has ended, and obtain an equilibrium of the same game in which players $1$ and $2$ are never active at the same date; the appendix shows that the limit exists as a profile and that there is no such equilibrium.

\emph{A bounded quantity that would have to grow.} Let $\Phi(t)=-Y_1(t)-Y_2(t)-Y_3(t)$. From the earliest date at which player $2$ is active on, the dates are cut into consecutive finite blocks, each beginning at a date at which player $2$ is active, and over each block $\Phi$ increases by at least
\[
e^{-176100}\sum_{t\text{ in the block}}p_1(t)\,p_2(t).
\]
Since $|\Phi|\le12$ and the sum over all dates is infinite, this is impossible. The constant is very small; it is the price of carrying a gain that is earned at one date of a block back to the beginning of the block, and it plays no role beyond being positive. This step is in Section~\ref{sec:exact}.

Neither a period nor a stationary limit of the profile enters at any point. The profile is arbitrary, and the argument follows it date by date.

\paragraph{Theorem~\ref{thm:threshold}, Section~\ref{sec:threshold}.} For (a), let players $0$ and $1$ quit with probability one at date $1$ and players $2$ and $3$ with probability $1/2$. Every player faces an opponent who quits with probability one, so the game ends at date $1$ whatever that player does, and its payoff is linear in its own quit probability at date $1$. The payoff from quitting minus the payoff from continuing is, for players $0,1,2,3$,
\[
\frac92,\qquad\frac{\kappa-9}{4},\qquad0,\qquad0 .
\]
For instance, player $1$ receives $\frac14\bigl(-4+3+3-4+\kappa\bigr)=\frac{\kappa-2}{4}$ from quitting and $\frac14\bigl(-2+1+4+4\bigr)=\frac74$ from continuing, the four terms being its rewards when, besides player $0$, neither, only player $2$, only player $3$, or both of players $2$ and $3$ quit. So the profile is an equilibrium if and only if $\kappa\ge9$. For (b), the changed entry enters the conditions at a date in one way only: the payoff of player $1$ from quitting increases by $\kappa$ times the probability that players $0$, $2$ and $3$ all quit. Section~\ref{sec:threshold} follows this term through each step of the proof of Theorem~\ref{thm:exact}. The assumption $\kappa<9$ is used in exactly one place, the exclusion of the pattern of part (a) in the step ``every date is reached''; all other steps hold for $0\le\kappa\le9$.

\paragraph{Theorem~\ref{thm:approx}, Section~\ref{sec:positive}.} The profile is built from a cycle of exact one-date equilibria: at each date of the cycle the quit probabilities form a Nash equilibrium of the one-date game in which joint continuation pays the value at the next date. Such a cycle would be an exact equilibrium, and by Theorem~\ref{thm:exact} it cannot exist as a profile. The cycle of Section~\ref{sec:positive} fails to be a profile in two ways. It contains infinitely many dates with support $\{1,3\}$ whose quit probabilities decrease geometrically backwards in time, so that it has no earliest such date; and on three stretches a single player quits at a rate in continuous time. The profile $\sigma_{N,h}$ keeps the last $N$ of the dates with support $\{1,3\}$ and replaces each stretch by $m_j$ dates at which that player alone quits with probability at most $h$. The first change leaves a mismatch of values of at most $\frac1{15}(2/5)^N$ at one date of each period. In every period, whatever one player does, the others end the game with probability at least $1/300$, so the mismatch costs at most $300\cdot\frac1{15}(2/5)^N=20\,(2/5)^N$, half of the term $40\,(2/5)^N$ of Theorem~\ref{thm:approx}. The second change lets a player who is not meant to quit at a date of a stretch gain by quitting together with the single player who is; the gain is at most the largest reward in a pair, which is $4$, times a quit probability of at most $h$. The number $d_*$ is the value of a parameter at which the cycle closes.

In an exact equilibrium no date has support $\{0\}$, $\{2\}$ or $\{3\}$, by the third step above; when $h$ is small, most dates of a period of the approximate profiles are such dates. The exclusion of these supports is where exact and approximate play differ in this game.

\section{Proof of Theorem 1}\label{sec:exact}

Throughout this section a profile is fixed and is assumed to be an equilibrium; the aim is a contradiction. The notation is that of Section~\ref{sec:game}. Three statements are taken from Appendix~\ref{app:f2} and are restated in Section~\ref{ex:ss:inputs}: bounds on values and on odds (Lemma~\ref{ex:in:caps}), the list of the supports that occur (Lemma~\ref{ex:in:alphabet}), and the divergence of $\sum_tp_1(t)p_2(t)$ (Proposition~\ref{ex:in:f2}). Everything else is proved here. These three are the only results of Appendix~\ref{app:f2} used in this section. The appendix does not depend on the present section: it proves the two lemmas and the proposition without reference to it, and it proves again, in the form in which it needs them, the statements of this section about the order of the supports. Proposition~\ref{ex:in:f2} is used in this section only once, in the proof of Theorem~\ref{thm:exact} at the end of Section~\ref{ex:ss:main}; no other proof of this section uses it, so that there is no circle.

The proof runs as follows. The quantity $\Phi=-Y_1-Y_2-Y_3$ is bounded. The dates are cut into blocks; the classes $\mathcal A$, $\mathcal C$ and $\mathcal R$ of supports are defined in Section~\ref{ex:ss:inputs}. A block begins at a date at which player $2$ is active, passes through dates with supports in $\mathcal A$ and runs of dates with support $\{0,2,3\}$ until it meets a date with support in $\mathcal C$ or $\mathcal R$, and ends with the dates without player $2$ that follow (Lemma~\ref{ex:blocks}). From the beginning of a block to the beginning of the next, $\Phi$ increases at least by $e^{-176100}$ times the sum of $p_1p_2$ over the block (Proposition~\ref{ex:block}). Hence $\sum_tp_1(t)p_2(t)<\infty$, against Proposition~\ref{ex:in:f2}. Sections~\ref{ex:ss:N} to~\ref{ex:ss:run02} contain the statements about one, two or three consecutive dates; Sections~\ref{ex:ss:A} to~\ref{ex:ss:D} treat the four kinds of dates of a block; Section~\ref{ex:ss:main} puts them together, and Section~\ref{ex:ss:comp} lists the steps that rely on a program.

At a fixed date the odds of players $0,1,2,3$ are written $(a,f,g,h)$ in this section; Appendix~\ref{app:f2} writes $(a,s,b,c)$ for the same numbers. The probability that somebody quits at date $t$ is written $\Xi(t)$ here (Appendix~\ref{app:f2} writes $h(t)$, a letter that this section uses for the odds of player $3$).

\subsection{Inputs from Appendix A and the conditions at one date}\label{ex:ss:inputs}

\begin{proposition}[Proposition~\ref{prop:f2} of Appendix~\ref{app:f2}]\label{ex:in:f2}
In every equilibrium,
\[
\sum_{t\ge1}p_1(t)\,p_2(t)=\infty .
\]
\end{proposition}

\begin{lemma}[Lemmas~\ref{f2:lem:nocert}(i),(ii), \ref{f2:lem:box} and~\ref{lem:caps}(i) of Appendix~\ref{app:f2}]\label{ex:in:caps}
In every equilibrium the following hold.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt,topsep=3pt]
\item $p_i(t)<1$ for every player $i$ and every date $t$, and every date is reached. Consequently, at every date $t$ and for every player $i$, $Y_i(t)=N_i(t)$ and $Y_i(t)\ge Q_i(t)$, with $Y_i(t)=Q_i(t)$ if player $i$ is active at date $t$.
\item At every date $t$,
\[
-\tfrac65\le Y_0(t)\le4,\qquad -2\le Y_1(t)\le4,\qquad -\tfrac73\le Y_2(t)\le3,\qquad -\tfrac87\le Y_3(t)\le1 .
\]
\item At every date $t$, $\omega_0(t)\le1$, $\omega_1(t)\le1$, $\omega_2(t)\le\frac43$ and $\omega_3(t)\le\frac43$; equivalently $p_0(t),p_1(t)\le\frac12$ and $p_2(t),p_3(t)\le\frac47$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Lemma~\ref{lem:alphabet}, proved in Appendix~\ref{app:f2}; computer-assisted there]\label{ex:in:alphabet}
In every equilibrium the support of every date is empty or is one of the nine sets
\[
\{0,1\},\ \{0,2\},\ \{0,1,2\},\ \{0,3\},\ \{1,3\},\ \{0,1,3\},\ \{0,2,3\},\ \{1,2,3\},\ \{0,1,2,3\}.
\]
\end{lemma}

We use the following names for classes of supports:
\[
\mathcal A=\bigl\{\{0,1\},\{0,2\},\{0,1,2\}\bigr\},\qquad
\mathcal C=\bigl\{\{1,3\},\{0,1,3\}\bigr\},\qquad
\mathcal R=\bigl\{\{1,2,3\},\{0,1,2,3\}\bigr\},
\]
and $\mathcal N=\bigl\{\{0,1\},\{0,3\},\{1,3\},\{0,1,3\}\bigr\}$, the supports that do not contain player $2$. The ninth support, $\{0,2,3\}$, belongs to none of $\mathcal A,\mathcal C,\mathcal R,\mathcal N$. For a set $S$ of players, an \emph{$S$-date} is a date with support $S$, and an $\mathcal A$-date is a date whose support belongs to $\mathcal A$; similarly for $\mathcal C$, $\mathcal R$ and $\mathcal N$. Players $1$ and $2$ are both active exactly at the $\{0,1,2\}$-dates and at the $\mathcal R$-dates.

\paragraph{Odds and the polynomials of a date.} At a fixed date $t$ we write
\[
(a,f,g,h)=\bigl(\omega_0(t),\omega_1(t),\omega_2(t),\omega_3(t)\bigr),\qquad D=(1+a)(1+f)(1+g)(1+h),\qquad D_i=\frac{D}{1+\omega_i(t)},
\]
and, for a set $S$ of players, $\omega^S=\prod_{k\in S}\omega_k(t)$, with $\omega^{\emptyset}=1$. Since $\Prm^t_{-i}(S)=\omega^S/D_i$, the definitions \eqref{eq:QN} read $Q_i(t)=\alpha_i/D_i$ and $N_i(t)=\bigl(\beta_i+Y_i(t+1)\bigr)/D_i$, where
\[
\alpha_i=\sum_{S\subseteq J\setminus\{i\}}r_i(S\cup\{i\})\,\omega^S,\qquad
\beta_i=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}r_i(S)\,\omega^S,\qquad
\theta_i=\alpha_i-\beta_i ,
\]
and $J=\{0,1,2,3\}$. These are polynomials in the odds of the opponents of $i$ whose coefficients are entries of Table~\ref{tab:game}; Appendix~\ref{app:f2} writes $A_i$, $B_i$ and $H_i$ for them. We write $Y_i=Y_i(t)$ and $Y_i'=Y_i(t+1)$, and call $Y_i'$ the \emph{next value} of player $i$.

\begin{lemma}[The conditions at one date]\label{ex:rows}
At every date and for every player $i$,
\begin{equation}\label{ex:eq:row}
D_iY_i=\beta_i+Y_i',\qquad Y_i\ge\frac{\alpha_i}{D_i},\qquad Y_i'\ge\theta_i,\qquad DY_i=Y_i'+\beta_i+\omega_i\alpha_i ,
\end{equation}
and the two inequalities are equalities if player $i$ is active. If the support of the date is empty, then $Y_i'=Y_i$ for every $i$.
\end{lemma}

\begin{proof}
The relation on the left is $Y_i=N_i$, and the next one is $Y_i\ge Q_i$, with equality for an active player; both are Lemma~\ref{ex:in:caps}(a). Together they give $Y_i'=D_iY_i-\beta_i\ge\alpha_i-\beta_i$. For the last relation, multiply the relation on the left by $1+\omega_i$: $DY_i=Y_i'+\beta_i+\omega_i(\beta_i+Y_i')$. If $i$ is inactive, $\omega_i=0$. If $i$ is active, $\beta_i+Y_i'=\beta_i+\theta_i=\alpha_i$. If nobody is active, $D_i=1$ and $\beta_i=0$.
\end{proof}

By the last statement of the lemma, a date with empty support changes no value, and it imposes no condition beyond $Y_i\ge0$. We therefore say that two dates are \emph{consecutive} if all dates between them have empty support, and ``the next date'' and ``a run of dates'' are understood in this sense. Lemma~\ref{ex:hazard} below shows that there are infinitely many dates with nonempty support.

The polynomials are read off from Table~\ref{tab:game}. Those that we use repeatedly are
\begin{align*}
\theta_0&=5f+3g-7h+4fg+6fh+3fgh, & \alpha_0&=4f+g-4h+2fg+4fh+4gh,\\
\theta_1&=-2a-5h+2ag-ah-6gh-8agh, & \alpha_1&=-4a-g-2h+3ag+3ah-4gh-4agh,\\
\theta_2&=-7a-6f+3h+af-2ah+2fh-afh, & \alpha_2&=-a(4+3h)-f(3-4h)-2af(1+h),\\
\theta_3&=5a+3f-4af-g\,(4-2a+3f-4af), & \alpha_3&=4a(1-f)+f-g\,(3-2a)(1+f),
\end{align*}
together with $\beta_0=-f-2g+3h-2fg-2fh+4gh-3fgh$, $\beta_2=3a+3f-3h-3af-ah+2fh-afh$ and $\beta_3=-a-2f+g-2afg$. At a date with a given support the odds of the inactive players are set to zero. For instance, at a $\{0,2,3\}$-date, where $f=0$,
\begin{equation}\label{ex:eq:E}
Y_0'=3g-7h,\qquad Y_2'=-7a+(3-2a)h,\qquad Y_3'=5a-(4-2a)g .
\end{equation}
We also use the same quantities in terms of the quit probabilities; for instance, at a $\{0,2,3\}$-date with quit probabilities $(P,Q,Z)$ of players $0,2,3$,
\begin{equation}\label{ex:eq:Ecur}
Y_0=Q-(4-7Q)Z,\qquad -Y_2=P(4-Z),\qquad Y_3=4P-(3-P)Q .
\end{equation}
All displayed identities between polynomials in this section were derived from Table~\ref{tab:game} and verified symbolically by a program (Appendix~\ref{app:code}); they can also be checked by hand.

\begin{lemma}\label{ex:hazard}
Let $\Xi(t)=1-\prod_i\bigl(1-p_i(t)\bigr)$ be the probability that somebody quits at date $t$. Then $\sum_t\Xi(t)=\infty$.
\end{lemma}

\begin{proof}
If the sum is finite, then $p_i(t)\to0$ for every $i$, and the probability that nobody ever quits, given that date $t$ is reached, tends to $1$. Hence $Y_0(t)\to-1$, since rewards are bounded. But $Y_0(t)\ge Q_0(t)$, and $Q_0(t)\to r_0(\{0\})=0$. This is a contradiction.
\end{proof}

\begin{lemma}[Further caps]\label{ex:caps2}
At every date:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt,topsep=3pt]
\item if player $2$ is inactive, then $5a+3f-4af\le1$, and therefore $a\le\frac15$ and $f\le\frac13$;
\item if players $1$ and $3$ are both active, then $h\le\frac25$;
\item at a $\{0,2,3\}$-date, $h\le\frac{26}{35}$, and at a $\{0,3\}$-date, $h\le\frac6{35}$;
\item at a $\{0,2\}$-date or a $\{0,1,2\}$-date, $7a+6f-af\le\frac73$; in particular $a\le\frac13$ at a $\{0,2\}$-date;
\item at an $\mathcal R$-date, $a\le\frac{53}{117}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Here $\theta_3=5a+3f-4af=a(5-4f)+3f$, and $\theta_3\le Y_3'\le1$. Since $f\le1$, $\theta_3\ge3f$, so $f\le\frac13$; then $\theta_3\ge a(5-\frac43)$, so $a\le\frac3{11}$, hence $3-4a>0$ and $\theta_3=5a+f(3-4a)\ge5a$. (ii) Player $1$ is active, so $-2\le Y_1'=\theta_1$. The polynomial $-\theta_1=2a(1-g)+h\,(5+a+6g+8ag)$ is increasing in $h$, and at $h=\frac25$ it equals $2+\frac{12}5a+\frac{12}5g+\frac65ag\ge2$. (iii) By \eqref{ex:eq:E} and Lemma~\ref{ex:in:caps}, $-\frac65\le Y_0'=3g-7h\le4-7h$; at a $\{0,3\}$-date $Y_0'=\theta_0=-7h$. (iv) Player $2$ is active and $\theta_2=-(7a+6f-af)$ when $h=0$; use $Y_2'\ge-\frac73$. (v) Player $2$ is active, so $\frac73\ge-\theta_2=f\,(6-a-2h+ah)+7a+2ah-3h\ge7a+2ah-3h$. Hence $a\le(\frac73+3h)/(7+2h)$, which increases in $h$ and equals $\frac{53}{117}$ at $h=\frac25$; and $h\le\frac25$ by (ii).
\end{proof}

\subsection{Dates at which player 2 is inactive}\label{ex:ss:N}

\begin{lemma}[Intervals without player $2$]\label{ex:nint}
Let $t_1<t_2$ be dates such that $p_2(t)=0$ for $t_1\le t<t_2$. Then
\[
\sum_{t_1\le t<t_2}\bigl(\omega_0(t)+2\,\omega_1(t)\bigr)\le Y_3(t_2)-Y_3(t_1)\le1
\qquad\text{and}\qquad
\sum_{t_1\le t<t_2}\bigl(p_0(t)+p_1(t)+p_3(t)\bigr)\le7 .
\]
Moreover $Y_3(t)\ge0$ at every date $t$ with $p_2(t)=0$.
\end{lemma}

\begin{proof}
Let $t_1\le t<t_2$, so that $g=0$. Then $\alpha_3=4a(1-f)+f\ge0$ because $f\le1$, so $Y_3\ge\alpha_3/D_3\ge0$. Since $\beta_3=-a-2f$ and $D_3\ge1$, the relation $D_3Y_3=\beta_3+Y_3'$ gives $Y_3'\ge Y_3+a+2f$. Summing over $t$ and using $Y_3(t_1)\ge0$ and $Y_3(t_2)\le1$ proves the left-hand bound, and with it $\sum(p_0+p_1)\le\sum(a+f)\le1$.

For player $3$ we use player $2$. Write $\Prm(S)$ for the probability that exactly the set $S$ quits at date $t$; as $p_2(t)=0$ this is $\Prm^t_{-2}(S)$. From $Y_2=N_2$,
\[
Y_2'-Y_2=\Xi(t)\,Y_2'-\sum_{S\ne\emptyset}\Prm(S)\,r_2(S).
\]
The rewards $r_2(S)$ for $S=\{0\},\{1\},\{0,1\},\{3\},\{0,3\},\{1,3\},\{0,1,3\}$ are $3,3,-3,-3,-1,2,-1$. Writing $3p_3=3\,\Prm(\{3\})+3\,\Prm(\{0,3\})+3\,\Prm(\{1,3\})+3\,\Prm(\{0,1,3\})$ we get
\begin{align*}
-\sum_{S\ne\emptyset}\Prm(S)\,r_2(S)
&\ge3p_3-3\bigl[\Prm(\{0\})+\Prm(\{0,3\})+\Prm(\{0,1,3\})\bigr]-5\bigl[\Prm(\{1\})+\Prm(\{1,3\})\bigr]\\
&\ge3p_3-3p_0-5p_1 .
\end{align*}
Next, $Y_2'\ge\theta_2=-7a-6f+3h-2ah+f\,\bigl(a+h(2-a)\bigr)\ge-\frac{29}3a-6f$, because $h\le\frac43$. Since $0\le\Xi(t)\le1$, also $\Xi(t)Y_2'\ge-\frac{29}3a-6f$. With $p_0\le a$ and $p_1\le f$,
\[
Y_2'-Y_2\ge3p_3-\tfrac{38}3a-11f\ge3p_3-\tfrac{38}3\,(a+2f).
\]
Summing, $3\sum p_3\le Y_2(t_2)-Y_2(t_1)+\frac{38}3\le3+\frac73+\frac{38}3=18$.
\end{proof}

\begin{corollary}\label{ex:p2io}
Player $2$ is active at infinitely many dates.
\end{corollary}

\begin{proof}
Otherwise $p_2(t)=0$ for all $t\ge t_1$, and Lemma~\ref{ex:nint} gives $\sum_{t\ge t_1}\Xi(t)\le\sum_{t\ge t_1}(p_0+p_1+p_3)\le7$, against Lemma~\ref{ex:hazard}.
\end{proof}

\begin{lemma}[A combination of signs that does not occur]\label{ex:sign}
At no date is $Y_3(t)<0\le Y_2(t)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{ex:rows} it suffices to consider a date with nonempty support. If player $2$ is inactive, $Y_3\ge0$ by Lemma~\ref{ex:nint}. If player $2$ is active, $Y_2=\alpha_2/D_2$, and $\alpha_2=-a(4+3h)-f(3-4h)-2af(1+h)$ is negative: at the supports $\{0,2\}$, $\{0,1,2\}$ and $\{0,2,3\}$ because $a>0$ and $f(3-4h)\ge0$ there, and at the supports of $\mathcal R$ because $f>0$ and $h\le\frac25$ by Lemma~\ref{ex:caps2}(ii).
\end{proof}

\subsection{A cone that is never entered}\label{ex:ss:cone}

Let
\[
K=\Bigl\{(y_0,y_2,y_3)\in\R^3:\ y_3\le-\tfrac45\,y_0\ \text{ and }\ -y_2\le\tfrac67\,y_3\Bigr\}.
\]
The following lemma is the source of all positivity statements below.

\begin{lemma}[Cone lemma]\label{ex:cone}
In every equilibrium, $\bigl(Y_0(t),Y_2(t),Y_3(t)\bigr)\notin K$ at every date $t$.
\end{lemma}

\begin{proof}
We show: if the values at a date with nonempty support lie in $K$, then the support is $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$, and the next values lie in $K$. By Lemma~\ref{ex:rows} the values then lie in $K$ at all later dates, so player $2$ is never active again, which contradicts Corollary~\ref{ex:p2io}. Let the values at the date lie in $K$.

\emph{Supports in $\mathcal A$.} Player $0$ is active and $\alpha_0=4f+g+2fg>0$, so $Y_0>0$. Then $Y_3\le-\frac45Y_0<0$ and $-Y_2\le\frac67Y_3<0$, which Lemma~\ref{ex:sign} excludes.

\emph{Support $\{0,2,3\}$.} By \eqref{ex:eq:Ecur}, $-Y_2=P(4-Z)$ and $Y_3<4P$. The second condition of $K$ gives $P(4-Z)<\frac{24}7P$, that is $Z>\frac47$, against Lemma~\ref{ex:in:caps}(c).

\emph{Supports in $\mathcal R$.} Players $2$ and $3$ are active, so $-Y_2-\frac67Y_3=\epsilon/D$ with
\begin{align*}
\epsilon&=-\alpha_2(1+g)-\tfrac67\alpha_3(1+h)\\
&=\tfrac47a+\tfrac{15}7f+\tfrac{38}7af(1+h)-h\bigl(\tfrac37a+\tfrac{34}7f\bigr)\\
&\quad+g\bigl[\tfrac{18}7(1+h)+\tfrac{16}7a+\tfrac97ah+\tfrac27af(1+h)+\tfrac17f\,(39-10h)\bigr].
\end{align*}
With $h\le\frac25$ (Lemma~\ref{ex:caps2}(ii)) the bracket is positive and $\epsilon\ge\frac25a+\frac15f>0$. So $-Y_2>\frac67Y_3$, and the values are not in $K$.

\emph{Support $\{0,3\}$.} Here $Y_0=-4h/(1+h)$ and $Y_3=4a/(1+a)$, and the condition $Y_3\le-\frac45Y_0$ reads $a\le4h/(5+h)\le\frac45h$. The next values satisfy $Y_0'=-7h$, $Y_3'=5a$ and $-Y_2'\le-\theta_2=7a+2ah-3h$. Hence $Y_3'=5a\le4h\le-\frac45Y_0'$, and, since $h\le\frac6{35}$ by Lemma~\ref{ex:caps2}(iii),
\[
-Y_2'-\tfrac67Y_3'\le\bigl(\tfrac{19}7+2h\bigr)a-3h\le\bigl(\tfrac{19}7+2h\bigr)\tfrac45h-3h<0 .
\]

\emph{Support $\{1,3\}$.} Here $Y_3=f/(1+f)$, and player $0$ is inactive, so $Y_0\ge\alpha_0/D_0=4(f-h+fh)/\bigl((1+f)(1+h)\bigr)$. With $Y_0\le-\frac54Y_3$ this gives $16(f-h+fh)\le-5f(1+h)$, that is $h(16-21f)\ge21f$, hence $h\ge\frac{21}{16}f$. Since $a=0$ we have $D=D_0$, and by \eqref{ex:eq:row}
\[
Y_0'=DY_0-\beta_0\le-\tfrac54f(1+h)+f-3h+2fh=-\tfrac14f-\tfrac34h\,(4-f),\quad Y_3'=3f,\quad -Y_2'\le6f-3h-2fh .
\]
The condition $Y_3'\le-\frac45Y_0'$ follows from $h\ge14f/\bigl(3(4-f)\bigr)$, which holds because $f\le\frac13$ and $\frac{14}{11}<\frac{21}{16}$. The condition $-Y_2'\le\frac67Y_3'$ follows from $6f-3h\le\frac{33}{16}f<\frac{18}7f$.

\emph{Support $\{0,1,3\}$.} By Lemma~\ref{ex:caps2}(i), $a\le\frac15$ and $f\le\frac13$. Players $0$ and $3$ are active, so $Y_0=4(f-h+fh)/\bigl((1+f)(1+h)\bigr)$ and $Y_3=\bigl(4a(1-f)+f\bigr)/\bigl((1+a)(1+f)\bigr)$. After multiplication by $(1+a)(1+f)(1+h)$ the condition $Y_3\le-\frac45Y_0$ reads $\lambda_1\le\mu_1h$ with
\[
\lambda_1=4a+\tfrac{21}5f-\tfrac45af,\qquad\mu_1=\tfrac{16}5-\tfrac45a-\tfrac{21}5f+\tfrac45af>0 .
\]
The next values are $Y_0'=5f-7h+6fh$, $Y_3'=5a+3f-4af$ and $Y_2'\ge\theta_2$. Both
\[
-Y_3'-\tfrac45Y_0'=-5a-7f+4af+\tfrac45h\,(7-6f)
\quad\text{and}\quad
\tfrac67Y_3'+\theta_2=-\tfrac{19}7a-\tfrac{24}7f-\tfrac{17}7af+h\,(3-2a+2f-af)
\]
are increasing in $h$, so it suffices that they are nonnegative at $h=\lambda_1/\mu_1$. Multiplied by $\mu_1$, their values there are
\begin{align*}
&4a^2\bigl(1-\tfrac95f\bigr)+\tfrac{16}5a^2f^2+\tfrac1{25}af\,(393-464f)+\tfrac{32}5a+\tfrac{231}{25}f^2+\tfrac{28}{25}f,\\
&a\bigl[\tfrac{116}{35}-a\bigl(\tfrac{204}{35}+\tfrac{92}{35}f+\tfrac87f^2\bigr)\bigr]+\tfrac{58}{35}af^2+\tfrac{25}7af+\tfrac{114}5f^2+\tfrac{57}{35}f,
\end{align*}
and both are nonnegative for $a\le\frac15$ and $f\le\frac13$.
\end{proof}

\subsection{Which dates can follow which}\label{ex:ss:succ}

Each result of this subsection concerns two or three consecutive dates of an equilibrium; the proofs use the conditions at these dates and Lemmas~\ref{ex:sign} and~\ref{ex:cone}. None of them uses Proposition~\ref{ex:in:f2}.

\begin{lemma}\label{ex:Tpos}
At every $\{0,2,3\}$-date, $Y_2'<0$; that is, $7a>(3-2a)h$.
\end{lemma}

\begin{proof}
Suppose $Y_2'\ge0$. If $Y_3'<0$, the next date contradicts Lemma~\ref{ex:sign}. If $Y_3'\ge0$, then \eqref{ex:eq:E} gives $g\le5a/(4-2a)\le\frac52a$ and $h\ge7a/(3-2a)\ge\frac73a$, so $-Y_0'=7h-3g\ge\frac{53}6a$ and $Y_3'\le5a<\frac45\cdot\frac{53}6a\le-\frac45Y_0'$. Moreover $-Y_2'\le0\le\frac67Y_3'$. So the next values lie in $K$, against Lemma~\ref{ex:cone}.
\end{proof}

\begin{lemma}[Dates that cannot follow a $\{0,2,3\}$-date]\label{ex:succE}
A $\{0,2,3\}$-date is followed neither by a $\{0,1\}$-date nor by a $\{0,3\}$-date.
\end{lemma}

\begin{proof}
Let $(a,g,h)$ be the odds at the $\{0,2,3\}$-date.

\emph{A $\{0,1\}$-date.} Let $(u,s)$ be the quit probabilities of players $0$ and $1$ at the following date. There $Y_0=4s$, $-Y_2\le4u+3s-5us$ and $Y_3\ge4u+s-9us$, the last two because players $2$ and $3$ are inactive; and $u\le\frac16$ by Lemma~\ref{ex:caps2}(i). Hence $-Y_2-Y_3\le(2+4u)s\le\frac83s=\frac23Y_0$. These are the next values of the $\{0,2,3\}$-date, so by \eqref{ex:eq:E}
\[
2a+(4-2a)g-(3-2a)h\le2g-\tfrac{14}3h,\qquad\text{that is}\qquad 2a+(2-2a)g+\bigl(\tfrac53+2a\bigr)h\le0 ,
\]
which is false because $0<a\le1$.

\emph{A $\{0,3\}$-date.} Let $(d,e)$ be the odds of players $0$ and $3$ at the following date, and put $W=4d/(1+d)$ and $E=4e/(1+e)$. At that date $Y_3=W$, $Y_0=-E$, and, player $2$ being inactive, $-Y_2\le d(4+3e)/\bigl((1+d)(1+e)\bigr)=W\bigl(1-\frac1{16}E\bigr)$. By \eqref{ex:eq:E} these values are $W=5a-(4-2a)g$, $E=7h-3g$ and $-Y_2=7a-(3-2a)h$. Eliminating $g=(5a-W)/(4-2a)$ and $h=(E+3g)/7$, the inequality for $-Y_2$ becomes
\[
E\cdot\Gamma(a)\ge\rho(a),\qquad\Gamma(a)=\frac{3-2a}7-\frac W{16},\qquad\rho(a)=7a-W-\frac{(9-6a)(5a-W)}{7(4-2a)} .
\]
Since $g\ge0$ we have $a\ge\frac15W$. The function $(9-6a)/(4-2a)$ is decreasing and at most $\frac94$ on $[0,1]$, so $\rho'(a)\ge7-\frac{45}{28}>0$ on $[\frac15W,1]$, and $\rho(\frac15W)=\frac25W>0$. As $E>0$ and $\Gamma$ is decreasing, we get $\Gamma(a)>0$ and
\[
E\ge\frac{\rho(a)}{\Gamma(a)}\ge\frac{\rho(W/5)}{\Gamma(W/5)}=\frac{\frac25W}{\frac37-\frac{67}{560}W}=\frac{224\,W}{240-67\,W},
\qquad\text{that is}\qquad e\ge\frac{56\,d}{60-63\,d}\ge\tfrac{14}{15}d .
\]
The values after the $\{0,3\}$-date are $-7e$ for player $0$, $5d$ for player $3$ and at least $-7d+(3-2d)e$ for player $2$. Now $5d\le\frac{28}5e$, and $(3-2d)e\ge56d\,(3-2d)/(60-63d)\ge\frac{14}5d$, so the value of player $2$ is at least $-\frac{21}5d\ge-\frac67\cdot5d$. These values lie in $K$, against Lemma~\ref{ex:cone}.
\end{proof}

\begin{lemma}[Dates that cannot follow an $\mathcal A$-date]\label{ex:succA}
An $\mathcal A$-date is never followed by a $\{0,3\}$-date, and a $\{0,1\}$-date is never followed by a $\mathcal C$-date.
\end{lemma}

\begin{proof}
At an $\mathcal A$-date player $0$ is active and $Y_0'=\theta_0=5f+3g+4fg>0$, whereas $Y_0=-4h/(1+h)<0$ at a $\{0,3\}$-date.

Let $(a,f)$ be the odds at a $\{0,1\}$-date; $a\le\frac15$ and $f\le\frac13$ by Lemma~\ref{ex:caps2}(i). Its next values satisfy $Y_0'=5f$, $Y_1'=-2a$ and $Y_3'\ge5a+(3-4a)f$. Suppose that a $\{1,3\}$-date follows, with quit probabilities $(s,z)$ of players $1$ and $3$. Its values are $Y_1=-2z$ and $Y_3=s$, so $z=a$ and $s\ge5a+(3-4a)f$; and $Y_0\ge4(s-z+sz)$, so
\[
5f\ge4(1+a)\bigl(5a+(3-4a)f\bigr)-4a,\qquad\text{that is}\qquad 16a+20a^2+f\,(7-4a-16a^2)\le0,
\]
which is false. Suppose that a $\{0,1,3\}$-date follows, with quit probabilities $(u,s,z)$ of players $0,1,3$; then $u\le\frac16$. Its values are
\[
Y_0=4(s-z+sz)=5f,\qquad -Y_1=4u+2z-9uz=2a,\qquad Y_3=4u+s-9us\ge5a+(3-4a)f .
\]
Substituting $4u=2a-2z+9uz$ gives $Y_3=2a+s-2z+9u(z-s)$. If $z\le s$, then $Y_3\le2a+s-2z\le2a+\frac54f$, because $s=\frac54f+z-sz$. If $z>s$, then $Y_3\le2a+s-2z+\frac32(z-s)<2a$. Both contradict $Y_3\ge5a+\frac{11}5f$.
\end{proof}

\begin{lemma}[Values at a $\mathcal C$-date]\label{ex:recv}
At every $\{1,3\}$-date, $Y_0>-Y_3$. At every $\{0,1,3\}$-date, $Y_0>-\frac{21}{20}Y_3$. At both, $Y_3>0$.
\end{lemma}

\begin{proof}
$Y_3=\alpha_3/D_3>0$ at both supports. \emph{Support $\{1,3\}$.} Suppose $Y_0\le-Y_3=-f/(1+f)$. As in the proof of Lemma~\ref{ex:cone}, $Y_0\ge\alpha_0/D_0$ gives $4(f-h+fh)\le-f(1+h)$, hence $h\ge5f/(4-5f)$, and
\[
Y_0'=DY_0-\beta_0\le-f(1+h)+f-3h+2fh=-h\,(3-f),\qquad Y_3'=3f,\qquad -Y_2'\le6f-3h .
\]
Then $-\frac45Y_0'\ge4f(3-f)/(4-5f)\ge3f=Y_3'$ and $-Y_2'\le6f-\frac{15}4f<\frac67Y_3'$. The next values lie in $K$, against Lemma~\ref{ex:cone}.

\emph{Support $\{0,1,3\}$.} Suppose $Y_0\le-\frac{21}{20}Y_3$. With the expressions for $Y_0$ and $Y_3$ from the proof of Lemma~\ref{ex:cone}, this reads $\lambda_2\le\mu_2h$ with
\[
\lambda_2=\tfrac{21}5a+\tfrac{101}{20}f-\tfrac15af,\qquad\mu_2=4-\tfrac15a-\tfrac{101}{20}f+\tfrac15af>0 .
\]
The two expressions of that proof that are increasing in $h$ take at $h=\lambda_2/\mu_2$, after multiplication by $\mu_2$, the values
\begin{align*}
&a^2\bigl(1-\tfrac95f\bigr)+\tfrac45a^2f^2+\tfrac1{100}af\,(2137-2064f)+\tfrac{88}{25}a+\tfrac{1111}{100}f^2+\tfrac7{25}f,\\
&a\bigl(\tfrac{61}{35}-\tfrac{55}7a\bigr)+af\bigl(\tfrac{333}{140}-\tfrac{27}7a\bigr)+af^2\bigl(\tfrac{429}{70}-\tfrac27a\bigr)+\tfrac{1919}{70}f^2+\tfrac{201}{140}f,
\end{align*}
which are nonnegative for $a\le\frac15$ and $f\le\frac13$. So the next values lie in $K$, against Lemma~\ref{ex:cone}.
\end{proof}

\begin{lemma}[A $\{0,2,3\}$-date followed by a $\mathcal C$-date]\label{ex:EC}
Let a $\{0,2,3\}$-date with odds $(a,g,h)$ be followed by a $\mathcal C$-date. Then $a<\frac12$ and $h<\frac34a$, and
\[
-Y_2'>\tfrac{19}4a>4a\ge-Y_2 .
\]
If the $\mathcal C$-date is a $\{1,3\}$-date, then moreover $h<\frac57a$ and $-Y_2'>\frac{34}7a$.
\end{lemma}

\begin{proof}
Let $(u,s,z)$ be the quit probabilities of players $0,1,3$ at the $\mathcal C$-date, with $u=0$ if its support is $\{1,3\}$. Player $2$ is inactive there, so $-Y_2'\le4u+3s-5us-z(u+7s-8us)\le4u+3s-5us\le\frac{29}{24}$, since $u\le\frac16$, $s\le\frac14$ and the expression increases in $u$ and in $s$. With $h\le\frac{26}{35}$ this gives $7a\le\frac{29}{24}+3h<\frac72$. By Lemma~\ref{ex:recv} and \eqref{ex:eq:E}, $3g-7h>-\frac{21}{20}\bigl(5a-(4-2a)g\bigr)$, that is
\[
7h<\tfrac{21}4a-g\bigl(\tfrac65-\tfrac{21}{10}a\bigr)\le\tfrac{21}4a .
\]
Then $-Y_2'=7a-(3-2a)h>7a-\frac94a$, and $-Y_2=P(4-Z)\le4a$ by \eqref{ex:eq:Ecur}. For a $\{1,3\}$-date the same computation with $Y_0>-Y_3$ gives $7h<5a-g(1-2a)\le5a$.
\end{proof}

\begin{lemma}[computer-assisted]\label{ex:EEC}
Two consecutive $\{0,2,3\}$-dates are never followed by a $\mathcal C$-date.
\end{lemma}

\begin{proof}
Let the second $\{0,2,3\}$-date have odds $(t,tb,tc)$ for players $0,2,3$, and write $x_o=3b-7c$, $U_o=7-(3-2t)c$ and $W_o=5-(4-2t)b$, so that by \eqref{ex:eq:E} its next values are $(Y_0',-Y_2',Y_3')=t\,(x_o,U_o,W_o)$. Its own values are $(Y_0,-Y_2,Y_3)=t\,(x,U,W)$ with
\[
x=\frac{b-4c+4tbc}{(1+tb)(1+tc)},\qquad U=\frac{4+3tc}{(1+t)(1+tc)},\qquad W=\frac{4-(3-2t)b}{(1+t)(1+tb)} .
\]
Let the earlier $\{0,2,3\}$-date have odds $t\,(A,B,H)$. Its next values are the values of the second date; by \eqref{ex:eq:E} the conditions of players $0$ and $3$ give $H=(3B-x)/7$ and $A=(W+4B)/(5+2tB)$, and the condition of player $2$ becomes
\begin{equation}\label{ex:eq:quad}
6tB^2+\bigl(151-2tx+6tW-14tU\bigr)B=35U-(49-2tx)W-15x .
\end{equation}
Player $1$ is inactive at both dates. At the earlier date this gives $Y_1\ge\theta_1$ for the value $Y_1$ of the second date, and at the second date it gives $Y_1'\ge\theta_1$; here $-\theta_1=2a(1-g)+h(5+a+6g+8ag)$ in the odds of the date concerned, and $Y_1=(\beta_1+Y_1')/D_1$ with $\beta_1=-2a-g+3h+ag+4ah+2gh+4agh$.

\emph{Following $\{1,3\}$-date}, with quit probabilities $(s,z)$. Its values are $Y_3=s=tW_o$ and $Y_1=-2z$, and its inactive players give $tx_o\ge4(s-z+sz)$ and $tU_o\le(3-7z)s$. By Lemmas~\ref{ex:recv} and~\ref{ex:EC}, $x_o>-W_o$, $c<\frac57$ and $U_o>\frac{34}7$; with $s\le\frac14$ and $U_o\le3W_o$ it follows that $W_o>\frac{34}{21}$, $t<\frac{21}{136}$ and $b\le\frac{71}{77}$. A program examines $117$ boxes, obtained from the box $[0,\frac{21}{136}]\times[0,\frac{71}{77}]\times[0,\frac57]$ of the points $(t,b,c)$ by repeated bisection; the $59$ boxes that are not subdivided cover that box. On each of them, interval arithmetic with rational endpoints shows that one of the following necessary conditions fails: the bounds just listed; $z\le\frac27$; $tU_o\le(3-7z)s$; $Y_1'\ge\theta_1$ at the second date; or $Y_1\ge\theta_1$ at the earlier date, where the odds $t(A,B,H)$ of the earlier date are bounded by means of \eqref{ex:eq:quad}, $W>0$ and $A,B,H>0$. In these conditions $z$ is replaced by the lower bound that $tx_o\ge4(s-z+sz)$ provides.

\emph{Following $\{0,1,3\}$-date}, with quit probabilities $(u,s,z)$. Its values are $tx_o=4(s-z+sz)$, $tW_o=4u+s-9us$ and $-Y_1=4u+2z-9uz$, and its inactive player gives $tU_o\le(1-z)(4u+3s-5us)+z(3u-4s+3us)$. By Lemmas~\ref{ex:recv} and~\ref{ex:EC}, $x_o>-\frac{21}{20}W_o$, $c<\frac34$ and $U_o>\frac{19}4$. Since $tU_o\le4u+3s\le3tW_o$ (the last step because $8-27s>0$), and $u\le\frac16$, $s\le\frac14$, we get $W_o>\frac{19}{12}$, $t<\frac{17}{57}$, $b\le\frac{205}{204}$ and $s\le tW_o\le5t$. With $d=s/t$ the values of the following date determine $u$ and $z$ from $(t,b,c,d)$. A program examines $20{,}535$ boxes, obtained from the box $[0,\frac{17}{57}]\times[0,\frac{205}{204}]\times[0,\frac34]\times[0,5]$ of the points $(t,b,c,d)$ by repeated bisection; the $10{,}268$ boxes that are not subdivided cover that box. On each of them, interval arithmetic with rational endpoints shows that one of the following necessary conditions fails: the bounds just listed; $0<u\le\frac16$, $0<s\le\frac14$, $0<z\le\frac27$; the inequality for $tU_o$; $Y_1'\ge\theta_1$ at the second date; $W>0$; the existence of a root $B>0$ of \eqref{ex:eq:quad}; or $Y_1\ge\theta_1$ at the earlier date.

In both cases $W>0$ holds because $W\le0$ would give $b\ge4/(3-2t)$ and then $W_o<0$, whereas $tW_o$ is the value of the active player $3$ at the $\mathcal C$-date, which is positive. The boundary $t=0$ of the boxes corresponds to no date; it is included because the programs never divide by $t$.
\end{proof}

\subsection{A run of \texorpdfstring{$\{0,2\}$}{\{0,2\}}-dates after a \texorpdfstring{$\{0,2,3\}$}{\{0,2,3\}}-date}\label{ex:ss:run02}

\begin{proposition}\label{ex:run02}
Let a $\{0,2,3\}$-date be followed by a $\{0,2\}$-date. Then the run of consecutive $\{0,2\}$-dates that begins there is finite, and the date that follows the run has support $\{0,1,2\}$, $\{1,2,3\}$ or $\{0,1,2,3\}$; in particular players $1$ and $2$ are both active at that date.
\end{proposition}

The block argument of Section~\ref{ex:ss:main} does not use Proposition~\ref{ex:run02}; it is stated here because it completes the description of the dates that can follow a $\{0,2,3\}$-date (Lemmas~\ref{ex:succE} and~\ref{ex:EEC}), and Appendix~\ref{app:f2} proves the same statement again for its own purposes. Its proof does not use Proposition~\ref{ex:in:f2}. The proof occupies the rest of the subsection. At a $\{0,2\}$-date with odds $(a,g)$ we write $V=Y_0$, $U=-Y_2$ and $W=Y_3$. The conditions of Lemma~\ref{ex:rows} are
\begin{equation}\label{ex:eq:D}
V=\frac g{1+g},\ \ U=\frac{4a}{1+a},\quad Y_0'=3g,\ \ Y_2'=-7a,\ \ Y_3'=(1+a)(1+g)\,W+a-g,\ \ Y_1'\ge-2a(1-g),
\end{equation}
and $a\le\frac13$ by Lemma~\ref{ex:caps2}(iv), so that $U\le1$.

\paragraph{A bound that passes along the run.} Let $(a_0,g_0,h_0)$ be the odds at the $\{0,2,3\}$-date. By \eqref{ex:eq:E} the values at the $\{0,2\}$-date that follows it are $V=3g_0-7h_0$, $U=(7+2h_0)a_0-3h_0$ and $W=5a_0-(4-2a_0)g_0$, and
\[
W-\tfrac57U+\tfrac65V=\bigl(2a_0-\tfrac25\bigr)g_0-h_0\bigl(\tfrac{10}7a_0+\tfrac{219}{35}\bigr).
\]
From $U\le1$ we get $a_0\le(1+3h_0)/7$, hence $2a_0-\frac25\le\frac67h_0$; with $g_0\le\frac43$ the right-hand side is at most $h_0\bigl(\frac87-\frac{219}{35}\bigr)<0$. Since $V>0$, the date that opens the run satisfies
\begin{equation}\label{ex:eq:gate}
W\le\tfrac57U-\tfrac12V .
\end{equation}
At any $\{0,2\}$-date that satisfies \eqref{ex:eq:gate}, substitution in \eqref{ex:eq:D} gives
\begin{equation}\label{ex:eq:X3}
Y_3'\le\tfrac{27}7a-\tfrac32g+\tfrac{33}{14}ag .
\end{equation}
If the next date is again a $\{0,2\}$-date, its values are $V'=3g$ and $U'=7a$; as $V'\le\frac47$ by \eqref{ex:eq:D} and $\omega_2\le\frac43$, we have $g\le\frac4{21}$, and the right-hand side of \eqref{ex:eq:X3} minus $\frac57U'-\frac12V'$ equals $a\bigl(-\frac87+\frac{33}{14}g\bigr)\le-\frac{34}{49}a<0$. So \eqref{ex:eq:gate} holds at the next date. By induction \eqref{ex:eq:gate} and \eqref{ex:eq:X3} hold at every date of the run.

The run is finite: if a $\{0,2\}$-date with odds $(a,g)$ is followed by one with odds $(a',g')$, then $g'/(1+g')=3g$, so $g'>3g$, and the odds of player $2$ would be unbounded.

\paragraph{The ratio $g/a$.} At the date that opens the run player $3$ is inactive, so $W\ge Q_3=4P-3Q+PQ$, where $(P,Q)$ are the quit probabilities of players $0$ and $2$; since $U=4P$ and $V=Q$ this reads $W\ge U-3V+\frac14UV\ge U-3V$. In the odds of the $\{0,2,3\}$-date,
\[
0\le W-U+3V=-2a_0+(5+2a_0)g_0-(18+2a_0)h_0,\qquad\text{hence}\qquad V=3g_0-7h_0\ge\frac{6a_0}{5+2a_0} .
\]
Also $0<U\le\min(1,7a_0)$. By \eqref{ex:eq:D}, $g=V/(1-V)$ and $a=U/(4-U)$, so
\[
\frac ga=\frac V{1-V}\cdot\frac{4-U}U\ge\frac{6a_0}{5-4a_0}\cdot\frac{4-U}U\ge\frac{18}{31}:
\]
for $a_0\le\frac17$ use $U\le7a_0$, which gives the decreasing function $6(4-7a_0)/\bigl(7(5-4a_0)\bigr)$ of $a_0$; for $a_0\ge\frac17$ use $U\le1$, which gives the increasing function $18a_0/(5-4a_0)$; both equal $\frac{18}{31}$ at $a_0=\frac17$. From one date of the run to the next the ratio is multiplied by $3(4-7a)/\bigl(7(1-3g)\bigr)$, which is at least $1$ when $21(a-g)\le5$, and this holds when $g\ge\frac{18}{31}a$ and $a\le\frac13$. Hence
\begin{equation}\label{ex:eq:ratio}
\frac ga\ge\frac{18}{31}\qquad\text{at every date of the run.}
\end{equation}

\paragraph{The date after the run.} Let $(a,g)$ be the odds at the last date of the run. The next date has nonempty support other than $\{0,2\}$, and its values are $Y_0=3g>0$, $Y_2=-7a$, $Y_1\ge-2a(1-g)$ and $Y_3=Y_3'$, which satisfies \eqref{ex:eq:X3}. We exclude the supports $\{0,3\}$, $\{0,2,3\}$, $\{1,3\}$, $\{0,1\}$ and $\{0,1,3\}$; by Lemma~\ref{ex:in:alphabet} this proves the proposition.

\emph{Support $\{0,3\}$.} There $Y_0<0$.

\emph{Support $\{0,2,3\}$.} We need a bound that holds at every $\{0,2,3\}$-date, with quit probabilities $(P,Q,Z)$ and odds $(k,\cdot,\eta)$ of players $0,2,3$: from $-Y_2'=7k-(3-2k)\eta\le\frac73$ we get $P=k/(1+k)\le(7+9\eta)/(28+15\eta)$, so by \eqref{ex:eq:Ecur}
\[
-Y_2=P(4-Z)\le\frac{(7+9\eta)(4+3\eta)}{(28+15\eta)(1+\eta)}\le\frac{19}{14},
\]
because the middle expression increases in $\eta$ and $\eta\le\frac43$. Now let the date after the run be such a date. Then $7a\le\frac{19}{14}$, and \eqref{ex:eq:Ecur} reads
\[
7a=P(4-Z),\qquad 3g=Q-(4-7Q)Z,\qquad W=4P-(3-P)Q,
\]
where $W=Y_3'\ge\theta_3=5a-4g+2ag$ is the next value of the last date of the run. Since $Q\le\frac47$, $3g\le Q\le\frac47$. Substituting $P=7a/(4-Z)$ and $Q=(3g+4Z)/(1+7Z)$, the function
\[
\Lambda(\zeta)=(4-\zeta)(1+7\zeta)\Bigl[\frac{7a}{4-\zeta}\Bigl(4+\frac{3g+4\zeta}{1+7\zeta}\Bigr)-\frac{3\,(3g+4\zeta)}{1+7\zeta}-W\Bigr]
\]
is a polynomial of degree two in $\zeta$ with leading coefficient $12+7W\ge4$, and $\Lambda(Z)=0$ with $0<Z\le\frac47$. We have
\[
-\tfrac14\Lambda(0)=W-7a-\tfrac{21}4ag+9g\ge-2a+5g-\tfrac{13}4ag ,
\]
and $-\frac7{120}\Lambda(\frac47)\ge\frac{48}{35}-\frac{41}{10}a-\frac{11}5g+\frac{31}{40}ag\ge\frac{463}{2940}>0$ for $a\le\frac{19}{98}$ and $g\le\frac4{21}$. A convex function that is negative at $\frac47$ and vanishes at a point of $(0,\frac47]$ is positive at $0$. Hence $-2a+5g-\frac{13}4ag<0$, that is $g/a<2/(5-\frac{13}4a)\le\frac{784}{1713}<\frac{18}{31}$, against \eqref{ex:eq:ratio}.

\emph{Support $\{1,3\}$,} with quit probabilities $(s,z)$ of players $1$ and $3$. The values are $Y_1=-2z$ and $Y_3=s$, so $z\le a(1-g)\le a$; the inactive players give $-7a\ge(7z-3)s\ge-3s$ and $3g\ge4(s-z+sz)$. Hence $s\ge\frac73a$, so $a\le\frac3{28}$ because $s\le\frac14$, and
\[
3g\ge4s-4z(1-s)\ge4s(1+a)-4a\ge\tfrac{28}3a-4a=\tfrac{16}3a .
\]
With $g/a\ge\frac{16}9$ and $a\le\frac3{14}$, \eqref{ex:eq:X3} gives $Y_3\le a\bigl[\frac{27}7-\frac{16}9\bigl(\frac32-\frac{33}{14}a\bigr)\bigr]\le\frac{307}{147}a<\frac73a\le s=Y_3$, a contradiction.

\emph{Support $\{0,1\}$,} with quit probabilities $(u,s)$ of players $0$ and $1$. The values are $Y_0=4s$ and $Y_1=-4u$, so $s=\frac34g$ and $u\le\frac12a(1-g)$; and $s\le\frac14$ gives $g\le\frac13$. The inactive players give $7a\le4u+3s-5us$ and $Y_3\ge4u+s-9us$. From the former, $7a\le2a+\frac94g$, so $g/a\ge\frac{20}9$. From the latter and $8-22s>0$,
\[
Y_3\ge\tfrac13(4u+3s-5us)+\tfrac13u\,(8-22s)\ge\tfrac73a .
\]
But \eqref{ex:eq:X3} gives $Y_3\le a\bigl[\frac{27}7-\frac32\cdot\frac{20}9+\frac{33}{14}\cdot\frac13\bigr]=\frac{55}{42}a$, a contradiction.

\emph{Support $\{0,1,3\}$,} with quit probabilities $(u,s,z)$ of players $0,1,3$; by Lemma~\ref{ex:caps2}, $u\le\frac16$, $s\le\frac14$ and $z\le\frac27$. Put $m=-Y_1=4u+2z-9uz$ and $q=4u+3s-5us-z\,(u+7s-8us)$, the negative of the payoff of player $2$ from quitting. The conditions are
\[
3g=4(s-z+sz),\qquad m\le2a(1-g),\qquad 7a\le q,\qquad Y_3=4u+s-9us .
\]
Write $\beta=\frac34g$, so that $s=(\beta+z)/(1+z)$. As a function of $\beta$, $q$ is affine with slope $(3-5u-7z+8uz)/(1+z)\le3$, and at $\beta=0$
\[
(1+z)\bigl(q-\tfrac32m\bigr)=u\bigl(-2+\tfrac{11}2z+\tfrac{41}2z^2\bigr)-10z^2\le0 :
\]
if the coefficient of $u$ is positive, the right-hand side is at most $-1+\frac{11}4z+\frac14z^2\le-\frac{19}{98}$, because $u\le\frac12$ and $z\le\frac27$. Therefore
\[
7a\le q\le\tfrac32m+3\beta\le3a(1-g)+\tfrac94g,\qquad\text{hence}\qquad\frac ga\ge\frac{16}{9-12a}\ge\frac{16}9 .
\]
Moreover $3g<4s\le1$. Let $L=4u+3s-5us$; then $L\ge q\ge7a$, because $u+7s-8us\ge0$, and
\[
Y_3-\tfrac27L=\tfrac17\bigl(s+u\,(20-53s)\bigr)>0,
\]
so $Y_3>2a$. But \eqref{ex:eq:X3} with $g/a\ge\frac{16}9$ and $g<\frac13$ gives $Y_3\le a\bigl[\frac{27}7-\frac32\cdot\frac{16}9+\frac{33}{14}\cdot\frac13\bigr]=\frac{83}{42}a<2a$, a contradiction. This completes the proof of Proposition~\ref{ex:run02}. \qed

\subsection{The quantity \texorpdfstring{$\Phi$}{Phi} and the dates with support in \texorpdfstring{$\mathcal A$}{A}}\label{ex:ss:A}

From here on we write, at a date $t$,
\[
T=-Y_2,\qquad W=Y_3,\qquad F=T+\max(-W,0),\qquad\Phi=-Y_1-Y_2-Y_3 ,
\]
and $T'$, $W'$, $F'$, $\Phi'$ for the same quantities at date $t+1$. We call $T$ the \emph{loss} of player $2$. By Lemma~\ref{ex:in:caps}(b), $|\Phi|\le12$. For a set $S$ of players let $\varphi(S)=-r_1(S)-r_2(S)-r_3(S)$, and let
\[
\lambda=\sum_{\emptyset\ne S\subseteq J}\varphi(S)\,\omega^S
=-f+7af+3ag+4fg+afg-7ah-fh+2afh+gh-3agh+3fgh+4afgh .
\]

\begin{lemma}\label{ex:affine}
At every date, $D\,\Phi=\Phi'+\lambda$. Equivalently, with $\Xi=1-1/D$ the probability that somebody quits at the date, $\Phi=(1-\Xi)\,\Phi'+\lambda/D$.
\end{lemma}

\begin{proof}
Sum the last relation of \eqref{ex:eq:row} over $i=1,2,3$. The coefficient of $\omega^S$ in $\beta_i+\omega_i\alpha_i$ is $r_i(S)$, whether or not $i\in S$, so $\sum_{i=1}^3(\beta_i+\omega_i\alpha_i)=-\lambda$.
\end{proof}

An \emph{$\mathcal A$-interval} is a set of dates $t_1\le t<t_2$ all of whose dates with nonempty support are $\mathcal A$-dates, and which contains at least one $\mathcal A$-date. For such an interval we write $q_t=\prod_{t_1\le r<t}\bigl(1-\Xi(r)\bigr)$ for the probability that the game is not over before date $t$, given that date $t_1$ is reached.

\begin{proposition}[Dates with support in $\mathcal A$]\label{ex:propA}
Consider an $\mathcal A$-interval $t_1\le t<t_2$ with $T(t_1)>0$.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt,topsep=3pt]
\item At every $\mathcal A$-date of the interval, $T'\ge\frac74T$, $F'\ge F$ and $Y_0'>0$.
\item $\displaystyle\sum_{t_1\le t<t_2}\bigl(a+f+g\bigr)\le\tfrac23\bigl(T(t_2)-T(t_1)\bigr)+\tfrac12\bigl(Y_0(t_2)-Y_0(t_1)\bigr)\le\tfrac{32}9$, where $(a,f,g)$ are the odds at date $t$.
\item If $t_2$ is a $\{0,2,3\}$-date and $E=T(t_2)$, then $0<Y_0(t_2)\le\frac7{20}E$ and $W(t_2)\ge\frac{26}{105}E$, and the sum in \textup{(b)} is at most $\frac{101}{120}E$.
\item With $E=T(t_2)$,
\[
\Phi(t_1)\le q_{t_2}\,\Phi(t_2)+(1-q_{t_2})\,E-\sum_{t_1\le t<t_2}q_t\,p_1(t)\,p_2(t).
\]
\end{enumerate}
The hypothesis $T(t_1)>0$ holds if the earliest $\mathcal A$-date of the interval has support $\{0,2\}$ or $\{0,1,2\}$.
\end{proposition}

\begin{proof}
Dates with empty support change nothing. Consider an $\mathcal A$-date; $h=0$ there. If player $2$ is active, then
\begin{equation}\label{ex:eq:Tsrc}
T=\frac{4a+3f+2af}{(1+a)(1+f)}>0,\qquad T'=7a+6f-af ,
\end{equation}
with $f=0$ at a $\{0,2\}$-date; this is the last statement of the proposition. At a $\{0,1\}$-date, $T'=DT+\beta_2$ with $\beta_2=3(a+f-af)$, $T\le(4a+3f+2af)/D\le4a+3f$, and $a\le\frac15$, $f\le\frac13$ by Lemma~\ref{ex:caps2}(i). We prove (a) by induction along the interval, so that $T>0$ at each of its dates.

(a) If player $2$ is active, \eqref{ex:eq:Tsrc} gives
\[
4(1+a)(1+f)\bigl(T'-\tfrac74T\bigr)=28a^2+24f^2+3f+34af+20af^2+4a^2f\,(6-f)\ge0 .
\]
At a $\{0,1\}$-date, $\beta_2\ge3a+\frac{12}5f\ge\frac34(4a+3f)\ge\frac34T$, so $T'\ge T+\frac34T$. Next, $Y_0'=\theta_0=5f+3g+4fg>0$ because player $0$ is active. For $F$ we claim
\begin{equation}\label{ex:eq:Tgain}
T'-T\ge a+2f+2afg .
\end{equation}
At a $\{0,1\}$-date, $T'-T\ge\beta_2=3a+3f-3af\ge a+2f$. If player $2$ is active, then $a\le\frac7{18}$ by Lemma~\ref{ex:caps2}(iv), and by \eqref{ex:eq:Tsrc}
\[
(1+a)(1+f)\,(T'-T-a-2f)=2a+f+6a^2+4f^2+7af+5a^2f+3af^2-a^2f^2\ge\tfrac83af\,(1+a)(1+f)
\]
for $a\le\frac7{18}$ and $f\le1$, and $g\le\frac43$. Now player $3$ is inactive and $D_3=D$, so $W'=DW-\beta_3$ with $-\beta_3=a+2f-g+2afg\le a+2f+2afg$. If $W\ge0$, then $F'\ge T'\ge T=F$. If $W<0$, then $-W'=D(-W)+\beta_3\ge-W+\beta_3$, hence $F'\ge T'-W'\ge T'-W+\beta_3\ge T-W=F$ by \eqref{ex:eq:Tgain}.

(b) It suffices that $a+f+g\le\frac23(T'-T)+\frac12(Y_0'-Y_0)$ at every $\mathcal A$-date; the sum then telescopes, and $T(t_2)\le\frac73$, $T(t_1)>0$, $Y_0(t_2)\le4$, and $Y_0(t_1)\ge0$ because $Y_0=\alpha_0/D_0$ with $\alpha_0=4f+g+2fg$ at the earliest $\mathcal A$-date. At a $\{0,1\}$-date, $Y_0=4f/(1+f)\le4f$ and $Y_0'=5f$, so $\frac12(Y_0'-Y_0)\ge\frac12f$, and $\frac23(T'-T)\ge\frac23\beta_2=2a+2f-2af\ge a+\frac12f$. If player $2$ is active, $Y_0\le4f+g+2fg$ and $Y_0'=5f+3g+4fg$, so $\frac12(Y_0'-Y_0)\ge g+\frac12f$; and by \eqref{ex:eq:Tsrc}, $T\le4a+3f$ and $\frac23(T'-T)\ge2a+2f-\frac23af\ge a+\frac12f$.

(c) Let $(a,f,g)$ be the odds at the last $\mathcal A$-date before $t_2$. Then $Y_0(t_2)=\theta_0>0$, $E\le-\theta_2$ and $W(t_2)\ge\theta_3$, and for $h=0$
\[
\theta_3+\tfrac57\theta_2+\tfrac43\theta_0=\tfrac{44}{21}f+\tfrac{23}7(1-a)f+2ag+\tfrac73fg+4afg\ge0 .
\]
Hence $W(t_2)\ge\frac57E-\frac43Y_0(t_2)$. Let $(P,Q,Z)$ be the quit probabilities at the $\{0,2,3\}$-date $t_2$. By \eqref{ex:eq:Ecur}, $Y_0\le Q$, $E=P(4-Z)$ and $W=4P-(3-P)Q\le4P-\frac52Y_0$; and $Z\le\frac{26}{61}$ by Lemma~\ref{ex:caps2}(iii), so $4P\le\frac{122}{109}E$. Combining, $\bigl(\frac52-\frac43\bigr)Y_0\le\bigl(\frac{122}{109}-\frac57\bigr)E$, that is $Y_0\le\frac{1854}{5341}E<\frac7{20}E$, and then $W\ge\bigl(\frac57-\frac43\cdot\frac7{20}\bigr)E=\frac{26}{105}E$. The bound on the sum follows from (b), since $\frac23+\frac12\cdot\frac7{20}=\frac{101}{120}$.

(d) We claim that at every $\mathcal A$-date
\begin{equation}\label{ex:eq:lamA}
\lambda\le(D-1)\,T'-D\,p_1p_2 .
\end{equation}
If player $2$ is active, $\lambda=3ag+7af+4fg+afg-f$, $D\,p_1p_2=(1+a)fg$, and by \eqref{ex:eq:Tsrc}
\begin{align*}
(D-1)T'-\lambda-(1+a)fg&=(6-f)a^2f(1+g)+7a^2(1+g)+5af^2(1+g)\\
&\quad+10afg+6af+4ag+6f^2(1+g)+fg+f\ge0 .
\end{align*}
At a $\{0,1\}$-date, $\lambda=f(7a-1)\le3af$ because $a\le\frac14$, while $D-1\ge f$ and $T'\ge\beta_2\ge3a$; and $p_2=0$. By Lemma~\ref{ex:affine} and \eqref{ex:eq:lamA}, $\Phi\le(1-\Xi)\Phi'+\Xi T'-p_1p_2$ at every date of the interval, and $T'\le E$ by (a). The inequality of (d) follows by induction from $t_2$ backwards.
\end{proof}

\subsection{A run of \texorpdfstring{$\{0,2,3\}$}{\{0,2,3\}}-dates after an \texorpdfstring{$\mathcal A$}{A}-date}\label{ex:ss:B}

\begin{proposition}[computer-assisted]\label{ex:propB}
Consider a run of $m\ge1$ consecutive $\{0,2,3\}$-dates whose earliest date $t_*$ follows an $\mathcal A$-interval as in Proposition~\ref{ex:propA}, and let $T_{\mathrm{out}}$ be the loss of player $2$ after the last date of the run. Then $T_{\mathrm{out}}\ge T(t_*)$.
\end{proposition}

The statement compares the two ends of the run; nothing is claimed about the dates in between.

\begin{proof}
\emph{A date with a high loss.} Consider a $\{0,2,3\}$-date with odds $(k,g,h)$ and loss $E\ge\frac87$. By \eqref{ex:eq:Ecur}, $E\le4P$, so $k\ge E/(4-E)$; and $h\le\frac{26}{35}$. Since $T'=7k-(3-2k)h$ decreases in $h$,
\begin{equation}\label{ex:eq:high}
T'-E\ge\frac{297}{35}\cdot\frac E{4-E}-\frac{78}{35}-E=\frac{E^2+\frac{47}7E-\frac{312}{35}}{4-E}>0,
\end{equation}
because the numerator increases in $E$ and equals $\frac{16}{245}$ at $E=\frac87$. So once the loss at a date of a run of $\{0,2,3\}$-dates is at least $\frac87$, it is at least $\frac87$ and increasing at all later dates of the run and after the run.

\emph{The earliest date of the run.} Let $(a,g,h)$ be the odds at $t_*$ and $E=T(t_*)$; then $E\le4a/(1+a)$. By Proposition~\ref{ex:propA}(c), $Y_0>0$ and $W\ge\frac{26}{105}E$. In the quit probabilities, the second inequality and $Z\le\frac{26}{61}$ give $(3-P)Q\le4P-\frac{26}{105}P(4-Z)\le c_0\,P$ with $c_0=4-\frac{26}{105}\cdot\frac{218}{61}=\frac{19952}{6405}$, that is
\[
\frac ga\le\frac{c_0}{3-(c_0-2)a},
\]
and the right-hand side and its product with $a$ increase in $a$. The inequality $Y_0>0$ reads $g-4h+4gh>0$, that is $h<g/\bigl(4(1-g)\bigr)$ when $g<1$.

If $a\ge\frac12$, then $(3-2a)h\le2\cdot\frac{26}{35}<3a$. If $\frac27\le a\le\frac12$, then $g\le0.64$ and $h/a<1.28/(4\cdot0.36)<1$. In both cases $T'=7a-(3-2a)h>4a\ge\max\bigl(E,\frac87\bigr)$. If $\frac15\le a\le\frac27$, then $g\le0.34$ and $h/a\le\frac{28}{61}$, so $T'\ge a\bigl(7-\frac{28}{61}(3-2a)\bigr)\ge\frac{1771}{1525}>\frac87>\frac89\ge E$. In these three cases the loss after $t_*$ exceeds both $E$ and $\frac87$, and \eqref{ex:eq:high} applies to all later dates of the run.

\emph{The case $a\le\frac15$.} Here $E\le\frac45<\frac87$, and the bounds above give $g/a\le\frac76$ and $h/a\le\frac25$. Write the odds at $t_*$ as $a\,(1,b,c)$ with $(a,b,c)\in[0,\frac15]\times[0,\frac76]\times[0,\frac25]$. By \eqref{ex:eq:high} it suffices to show: for $m\le4$, $T_{\mathrm{out}}\ge E$ unless the loss at some date of the run is at least $\frac87$; and for $m\ge5$, the loss at one of the dates $2,\dots,6$ counted from $t_*$ (the sixth being the date after the fifth date of the run) is at least $\frac87$. This is verified by a program, as follows. All values and odds are divided by $a$. The values after $t_*$ are given by \eqref{ex:eq:E}. Given the scaled values $(x,E_1,W_1)$ of $(Y_0,T,W)$ at a later date of the run, the relations \eqref{ex:eq:Ecur} at that date, with scaled quit probabilities $(p,q,r)$, are
\[
p=\frac{E_1}{4-ar},\qquad q=\frac{4E_1-(4-ar)W_1}{12-3ar-aE_1},\qquad x+4r=(1+7ar)\,q ,
\]
and the last one is a quadratic equation for $r$,
\[
x\,(12-aE_1)-4(E_1-W_1)+\bigl(48-3ax+27aW_1-32aE_1\bigr)\,r-a\,(12+7aW_1)\,r^2=0 .
\]
Both roots are followed whenever they are compatible with $0\le ap\le\frac12$, $0\le aq\le\frac47$ and $0\le ar\le\frac{26}{61}$; the odds are recovered from the probabilities, and \eqref{ex:eq:E} gives the next values. A branch is dropped only if its values violate Lemma~\ref{ex:in:caps}(b) or Lemma~\ref{ex:Tpos}, or if its loss is at least $\frac87$. The condition of the inactive player $1$ is not used. For each $m\in\{1,\dots,5\}$ the box of the points $(a,b,c)$ is covered by boxes obtained by repeated bisection, in interval arithmetic with integer endpoints in units of $2^{-96}$, rounded outward, with enclosures of square roots computed from integer square roots; a box is not subdivided further when the hypotheses at $t_*$ fail on it, or when no branch remains, or when every remaining branch has, for $m\le4$, loss after $m$ dates at least $E$, and for $m=5$, loss after five dates at least $\frac87$. The program examines $1$, $75$, $491$, $1{,}223$ and $3{,}843$ boxes for $m=1,\dots,5$, the subdivided ones included. A second program, written separately with a mesh of $2^{-80}$, treats the cases $m=4$ and $m=5$ and examines $1{,}345$ and $4{,}121$ boxes. The boundary $a=0$ corresponds to no date; it is included because the scaled relations extend to it.
\end{proof}

\subsection{Runs of \texorpdfstring{$\{0,2,3\}$}{\{0,2,3\}}-dates: a norm, a budget and a clock}\label{ex:ss:C}

At a date write $v=(Y_0,Y_2,Y_3)$ and $v'=(Y_0',Y_2',Y_3')$. Let
\[
S=\begin{pmatrix}6873&6222&12365\\6222&6817&11990\\12365&11990&27507\end{pmatrix},\qquad
u(v)=\frac{\sqrt{v^{\mathsf T}Sv}}{151},\qquad
\Psi(v)=-v_0-\tfrac65v_2-\tfrac{13}6v_3 .
\]
The matrix $S$ is positive definite, its leading principal minors being $6873$, $8139957$ and $38471534474$, so $u$ is a norm on $\R^3$. With $\ell=(-1,-\frac65,-\frac{13}6)$ one computes $151^2\,\ell^{\mathsf T}S^{-1}\ell=\frac{37949}{7400}<\frac{25}4$, hence by the Cauchy--Schwarz inequality for the scalar product defined by $S$
\begin{equation}\label{ex:eq:dual}
|\Psi(v)|\le\tfrac52\,u(v)\qquad\text{for all }v\in\R^3 .
\end{equation}

\begin{proposition}[Runs of $\{0,2,3\}$-dates; computer-assisted]\label{ex:propC}
In every equilibrium the following hold.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt,topsep=3pt]
\item At every $\{0,2,3\}$-date, $u(v')\ge u(v)$ and $\lambda\le\frac9{10}(D-1)\,u(v')$.
\item For a run of consecutive $\{0,2,3\}$-dates $t_1\le t<t_2$, with $q$ the probability that the game is not over before $t_2$ given that $t_1$ is reached, we have $\Phi(t_1)\le q\,\Phi(t_2)+(1-q)\,\tfrac9{10}\,u\bigl(v(t_2)\bigr)$.
\item At every $\{0,2,3\}$-date, $\Psi(v')-\Psi(v)\ge\frac1{2700}(a+g+h)$. Consequently the sum of $a+g+h$ over the dates of a run as in \textup{(b)} is at most $2700\,\bigl[\Psi(v(t_2))-\Psi(v(t_1))\bigr]$, which is at most $94{,}320$ and at most $13{,}500\,u\bigl(v(t_2)\bigr)$.
\item If a date $t$ follows a $\{0,2,3\}$-date, then $Y_0(t)<3\,\bigl(5T(t)-7W(t)\bigr)/\bigl(28-2T(t)\bigr)$.
\item Let $t_2$ be the date after a run of $\{0,2,3\}$-dates, and $v=v(t_2)$. If $t_2$ is a $\{0,2\}$-date or a $\{0,1,2\}$-date, then $\frac9{10}u(v)\le\frac35T(t_2)$ when $W(t_2)\ge0$, and $\frac9{10}u(v)\le F(t_2)$ when $W(t_2)<0$. If $t_2$ is an $\mathcal R$-date, then $\frac9{10}u(v)\le\Phi(t_2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) At a $\{0,2,3\}$-date with odds $(a,g,h)$ the three players are active, so $v=(\nu_0,\nu_2,\nu_3)/D$ with $\nu_i=\alpha_i(1+\omega_i)$, and $v'=(\theta_0,\theta_2,\theta_3)$ is given by \eqref{ex:eq:E}; and $\lambda=3ag-7ah+gh-3agh$. The two claims follow from
\[
\Pi_1=D^2\,\theta^{\mathsf T}S\theta-\nu^{\mathsf T}S\nu\ge0
\qquad\text{and}\qquad
\lambda\le0\ \text{ or }\ \Pi_2=\tfrac{81}{100}(D-1)^2\,\theta^{\mathsf T}S\theta-151^2\lambda^2\ge0
\]
on the box $0\le a\le1$, $0\le g\le\frac43$, $0\le h\le\frac{26}{35}$, which contains the odds of every $\{0,2,3\}$-date by Lemmas~\ref{ex:in:caps}(c) and~\ref{ex:caps2}(iii). Both are verified by a program. The polynomials $\Pi_1$ and $\Pi_2$ vanish at the origin to the orders $2$ and $4$. The program therefore uses three charts, according to which of $a,g,h$ is the largest: the largest odds are written $\rho$ and the two others $\rho\xi_1$ and $\rho\xi_2$ with $0\le\xi_1,\xi_2\le1$, and $\Pi_1/\rho^2$, $\Pi_2/\rho^4$ and $\lambda/\rho^2$ are polynomials in $(\rho,\xi_1,\xi_2)$. On a box of these variables a polynomial is nonnegative if all its coefficients in the Bernstein basis of the box are nonnegative; these coefficients are computed in rational arithmetic, and a box is bisected when the test fails. For $\Pi_1$ the program examines $1$, $7$ and $1$ boxes in the three charts, the subdivided ones included. For the second claim it examines $21$, $39$ and $21$ boxes, and on each box that is not subdivided either all Bernstein coefficients of $\Pi_2/\rho^4$ are nonnegative or all those of $-\lambda/\rho^2$ are positive.

(b) By Lemma~\ref{ex:affine} and (a), at each date of the run $\Phi=(1-\Xi)\Phi'+\lambda/D\le(1-\Xi)\Phi'+\Xi\,\frac9{10}u(v')$, and $u(v')\le u(v(t_2))$ because $u$ does not decrease along the run. The claim follows by induction from $t_2$ backwards.

(c) With $P=30\,D\,\bigl(\Psi(v')-\Psi(v)\bigr)$ one finds $P=C_0+Lg+Ag^2$, where
\begin{align*}
C_0&=a(43-73a)+h(-18+133a-a^2)+h^2(102+174a+72a^2),\\
L&=5-17a-203a^2+h(197+283a-131a^2)+h^2(102+174a+72a^2),\\
A&=(1+h)(170+40a-130a^2).
\end{align*}
By Lemma~\ref{ex:Tpos} and Lemma~\ref{ex:in:caps}(b), $0<7a-(3-2a)h\le\frac73$; write $h=7ay/(3-2a)$ with $0\le y<1$. The inequality $P\ge\frac18(a+g+h)$, for all $0\le a\le1$, $0\le g\le\frac43$, $0\le y\le1$ with $h\le\frac43$ and $7a(1-y)\le\frac73$, is verified by a program: in the two charts $(a,g)=(\rho,\rho\xi)$ and $(a,g)=(\rho\xi,\rho)$ the polynomial $(3-2a)^2\bigl(P-\frac18(a+g+h)\bigr)/\rho$ is tested as in (a), with $73$ and $39$ boxes examined, of which $37$ and $20$ are not subdivided; a box is also discarded when one of the stated constraints fails at all its points. Since $D\le2\cdot(\frac73)^2$, we get $\Psi(v')-\Psi(v)\ge(a+g+h)/(240D)\ge(a+g+h)/2700$. The sum over a run telescopes. By Lemma~\ref{ex:in:caps}(b), $-\frac{293}{30}\le\Psi\le\frac{136}{21}$, so the sum is at most $2700\cdot\frac{3411}{210}<94{,}320$; and by \eqref{ex:eq:dual} and (a), $\Psi(v(t_2))-\Psi(v(t_1))\le\frac52\bigl(u(v(t_2))+u(v(t_1))\bigr)\le5\,u(v(t_2))$.

(d) Let $(a,g,h)$ be the odds at the $\{0,2,3\}$-date before $t$, and $v=v(t)$, so that $v_2=-7a+(3-2a)h$, $v_3=5a-(4-2a)g$ and $v_0=3g-7h$ by \eqref{ex:eq:E}; here $-\frac73\le v_2<0$ by Lemma~\ref{ex:Tpos} and $v_3\ge-\frac87$. For $0\le\eta\le h$ put
\[
a(\eta)=\frac{3\eta-v_2}{7+2\eta},\qquad g(\eta)=\frac{5a(\eta)-v_3}{4-2a(\eta)},
\]
so that $a(h)=a$ and $g(h)=g$. Then $0<a'(\eta)=(21+2v_2)/(7+2\eta)^2\le\frac37$, and $0<a(\eta)\le a\le(4+\frac73)/(7+\frac83)=\frac{19}{29}$ since $h\le\frac43$. Further $0<\mathrm dg/\mathrm da=(20-2v_3)/(4-2a)^2\le\frac{156}7\cdot\frac{841}{6084}<\frac{16}5$. Hence $3g(\eta)-7\eta$ is strictly decreasing, because $3\cdot\frac{16}5\cdot\frac37<7$, and $v_0=3g(h)-7h<3g(0)=3\,(5T-7W)/(28-2T)$, where $T=-v_2$ and $W=v_3$.

(e) Let $T=T(t_2)$, $W=W(t_2)$ and $x=Y_0(t_2)$. Let $t_2$ be a $\{0,2\}$-date or a $\{0,1,2\}$-date. Then $x\ge0$, since player $0$ is active and $\alpha_0\ge0$; and $0<T\le\frac73$. With the odds $(a,g,h)$ of the last date of the run, $x=3g-7h\ge0$ gives $h\le\frac37g$ and
\[
W-\tfrac57T=-(4-2a)g+\tfrac57(3-2a)h<0 .
\]
If $W\ge0$, then by (d) $0\le x<15T/(28-2T)\le\frac9{14}T$ and $0\le W<\frac57T$. The quadratic form $v^{\mathsf T}Sv$ is convex, so on the rectangle of these $(x,W)$ it is at most its largest value at the four corners, which is $\frac{1944101}{196}T^2<\bigl(151\cdot\frac{10}9\cdot\frac35\bigr)^2T^2$. If $W<0$, put $w=-W$; then $0\le x<\frac9{14}T+\frac9{10}w$ by (d), because $21/(28-2T)\le\frac9{10}$, and
\[
v^{\mathsf T}Sv=x\,(6873x-12444T-24730w)+6817T^2+23980Tw+27507w^2\le\bigl(\tfrac{1510}9\bigr)^2(T+w)^2,
\]
since the bracket is negative and $(\frac{1510}9)^2>28149$. This is $\frac9{10}u(v)\le T+w=F(t_2)$.

Now let $t_2$ be an $\mathcal R$-date with odds $(a,f,g,h)$, $a=0$ at a $\{1,2,3\}$-date. Players $1,2,3$ are active, so $D\,\Phi=\digamma$ with $\digamma=-\nu_1-\nu_2-\nu_3$ and $\nu_i=\alpha_i(1+\omega_i)$, and $Dv_2=\nu_2$, $Dv_3=\nu_3$. At a $\{0,1,2,3\}$-date $Dv_0=\nu_0$. At a $\{1,2,3\}$-date $\alpha_0/D\le v_0<3(5T-7W)/(28-2T)$ by (d); since $v^{\mathsf T}Sv$ is convex in $v_0$ it suffices to consider the two ends of this interval. On the box $0\le a\le\frac{53}{117}$, $0\le f\le1$, $0\le g\le\frac43$, $0\le h\le\frac25$ of Lemma~\ref{ex:caps2}, the inequalities $\digamma\ge0$ and $151^2\digamma^2\ge\frac{81}{100}D^2\,v^{\mathsf T}Sv$, for the stated values of $v$, are verified by a program, in the charts in which the largest of the odds is $\rho$ and the others are $\rho$ times numbers in $[0,1]$, with the Bernstein test of (a) applied after division by $\rho$, respectively $\rho^2$, and after clearing the denominator $28-2T$. A box is also discarded when at all its points $\theta_2<-\frac73$, or one of the odds exceeds its bound, or $\alpha_0/D_0$ exceeds the bound of (d); the last condition contradicts (d) at both supports, since $Y_0\ge\alpha_0/D_0$. For the support $\{1,2,3\}$ the program examines $5$, $1$ and $1$ boxes in the three charts for each end of the interval; for the support $\{0,1,2,3\}$ it examines $1$, $7$, $1$ and $1$ boxes in the four charts, the subdivided ones included. In every chart $\digamma/\rho$ has nonnegative Bernstein coefficients on the whole box.
\end{proof}

\subsection{Dates of the classes \texorpdfstring{$\mathcal R$}{R} and \texorpdfstring{$\mathcal C$}{C}, and the dates without player 2 that follow them}\label{ex:ss:D}

\begin{proposition}[Dates of class $\mathcal R$; one inequality verified by a program]\label{ex:propD}
At every $\mathcal R$-date, $T>0$ and
\[
\Phi'-\Phi\ge p_1p_2,\qquad \Phi'\ge T+\max(-W,0)=F,\qquad \Phi'\ge\tfrac45\,W' .
\]
\end{proposition}

\begin{proof}
Players $1,2,3$ are active, so $\Phi'=-\theta_1-\theta_2-\theta_3$, that is
\begin{equation}\label{ex:eq:PhiR}
\Phi'=4a+3f+3af+g\,\bigl(4-4a+3f-4af\bigr)+h\,\bigl(2+3a+6g+8ag-(2-a)f\bigr).
\end{equation}
By Lemma~\ref{ex:affine}, $D(\Phi'-\Phi)=(D-1)\Phi'-\lambda$, and $D\,p_1p_2=(1+a)(1+h)fg$. The inequality $(D-1)\Phi'-\lambda-(1+a)(1+h)fg\ge0$ on the box $0\le a\le\frac{53}{117}$, $0\le f\le1$, $0\le g\le\frac43$, $0\le h\le\frac25$ is verified by a program: all coefficients of this polynomial in the Bernstein basis of the box, computed in rational arithmetic, are nonnegative. By Lemmas~\ref{ex:in:caps}(c) and~\ref{ex:caps2} the box contains the odds of every $\mathcal R$-date. This proves the inequality for $\Phi'-\Phi$.

In \eqref{ex:eq:PhiR} the bracket after $g$ equals $4(1-a)+f(3-4a)\ge4(1-a)$, and the bracket after $h$ is at least $2-(2-a)f\ge a\ge0$, because $f\le1$. Hence $\Phi'\ge4a+3f+4(1-a)g$. On the other hand $T=-\alpha_2/D_2$ with $0<-\alpha_2=a(4+3h)+f(3-4h)+2af(1+h)\le(4a+3f)(1+h)(1+a+f)\le(4a+3f)\,D_2$, so $0<T\le4a+3f$; and $W=\alpha_3/D_3\ge-g(3-2a)/(1+a)\ge-4(1-a)g$, because $4a(1-f)+f\ge0$ and $3-2a\le4(1-a^2)$ for $a\le\frac12$. This gives $\Phi'\ge F$. Finally $W'=\theta_3=5a+3f-4af-g\,(4-2a+3f-4af)\le5a+3f$, and $\Phi'\ge4a+3f\ge\frac45(5a+3f)$.
\end{proof}

We turn to the dates without player $2$. At an $\mathcal N$-date Lemma~\ref{ex:affine} reads
\begin{equation}\label{ex:eq:tau}
\Phi'=D\,\Phi+\tau,\qquad\tau=-\lambda=f(1-7a)+h\,\bigl(7a+f(1-2a)\bigr),
\end{equation}
where $\tau=7ah$ at a $\{0,3\}$-date and $\tau=f(1+h)$ at a $\{1,3\}$-date. We call a $\{0,1\}$-date or a $\{0,1,3\}$-date \emph{high} if $a>\frac17$ there. Since $a\le\frac15$ at these dates, $\tau$ can be negative only at a high date. An \emph{$\mathcal N$-interval} is a set of dates $t_1\le t<t_2$ all of whose dates with nonempty support are $\mathcal N$-dates. In quit probabilities $(u,s,z)$ of players $0,1,3$, the conditions of Lemma~\ref{ex:rows} at a $\{0,1,3\}$-date are
\begin{equation}\label{ex:eq:C013}
Y_0=4(s-z+sz),\qquad -Y_1=4u+2z-9uz,\qquad Y_3=4u+s-9us ,
\end{equation}
and the last two hold with $u=0$ at a $\{1,3\}$-date. At every $\mathcal N$-date $u\le\frac16$ and $s\le\frac14$ by Lemma~\ref{ex:caps2}(i), and $Y_3\ge4u+s-9us$, because $Y_3\ge\alpha_3/D_3$.

\begin{lemma}[High dates]\label{ex:high}
In every equilibrium the following hold.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt,topsep=3pt]
\item At a high date: $-\tau\le\frac5{11}a^2\le\frac1{11}a\le\frac1{55}$; $-Y_1\ge4p_0>\frac12$; $\frac{15}{32}<W<\frac34$; and $W'\ge5a>\frac57$.
\item At every $\{0,1,3\}$-date, $W\le\frac{25}{36}<\frac57$. Hence no $\{0,1,3\}$-date follows a high date within an $\mathcal N$-interval.
\item Within an $\mathcal N$-interval, a $\{0,1\}$-date is followed only by $\{0,1\}$-dates, and only the earliest $\{0,1\}$-date of the interval can be high. Hence an $\mathcal N$-interval contains at most two high dates.
\item If a high date is preceded, within an $\mathcal N$-interval, by an $\mathcal N$-date, then that date is not high, and its $\tau$ exceeds $\frac1{55}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $u>\frac18$. From $1\ge W'\ge\theta_3=5a+(3-4a)f$ we get $W'\ge5a$ and $f\le(1-5a)/(3-4a)$; hence
\[
-\tau\le f\,(7a-1)\le\frac{(7a-1)(1-5a)}{3-4a}\le\tfrac5{11}a^2,
\]
because $a^2-(7a-1)(1-5a)=(6a-1)^2$ and $3-4a\ge\frac{11}5$. Player $1$ is active, and $-Y_1$ equals $4u$ at a $\{0,1\}$-date and $4u+(2-9u)z\ge4u$ at a $\{0,1,3\}$-date. Next, $W\ge4u+s\,(1-9u)\ge4u+\frac14(1-9u)=\frac14(7u+1)>\frac{15}{32}$. Finally $D_3W=\beta_3+W'$ with $\beta_3=-a-2f$ and $D_3\ge1+a$, so $1\ge W'\ge(1+a)W+a$ and $W\le(1-a)/(1+a)<\frac34$.

(b) By \eqref{ex:eq:C013}, $W=4u+s\,(1-9u)$, which is at most $\frac49+\frac14$ if $u\le\frac19$ and at most $4u\le\frac23$ otherwise. By Lemma~\ref{ex:nint} and its proof, $W$ does not decrease along an $\mathcal N$-interval, and $W'>\frac57$ at a high date.

(c) By Lemma~\ref{ex:succA}, a $\{0,1\}$-date is followed neither by a $\{0,3\}$-date nor by a $\mathcal C$-date. If two $\{0,1\}$-dates are consecutive, with odds $a$ and $a_1$ of player $0$, then $-2a=Y_1'=-4a_1/(1+a_1)$, so $a_1=a/(2-a)\le\frac19$. By (b) no high $\{0,1,3\}$-date follows a high date, so there is at most one high $\{0,1,3\}$-date.

(d) Let $t$ be the high date, with $\frac{15}{32}<W<\frac34$ and $-Y_1>\frac12$ by (a), and let $t_0$ be the preceding $\mathcal N$-date, with $\tau_0$ its $\tau$. By (c), $t_0$ is not a $\{0,1\}$-date. If $t$ is a $\{0,1\}$-date, then $t_0$ is not a $\{0,3\}$-date, because $Y_0'=-7h<0$ at a $\{0,3\}$-date and $Y_0=4s>0$ at $t$.

If $t_0$ is a $\{1,3\}$-date with odds $(f_0,h_0)$, then $W=\theta_3=3f_0$ and $\tau_0\ge f_0>\frac5{32}$.

If $t_0$ is a $\{0,3\}$-date with odds $(d,e)$, then $t$ is a $\{0,1,3\}$-date and $W=5d$, so $\frac3{32}<d\le\frac5{36}$ by (b); and $\frac12<-Y_1(t)\le-\theta_1=2d+(5+d)e$. Hence $e>(\frac12-\frac5{18})/(5+\frac5{36})=\frac8{185}>\frac1{24}$ and $\tau_0=7de>\frac7{256}>\frac1{55}$.

If $t_0$ is a $\{0,1,3\}$-date with odds $(k,f_0,h_0)$, then $W=5k+(3-4k)f_0$ and $-Y_1(t)=2k+(5+k)h_0>\frac12$. We show $k\le\frac17$. If $t$ is a $\{0,1,3\}$-date this is (b). Let $t$ be a $\{0,1\}$-date and suppose $k>\frac17$. Then $Y_0'=5f_0-(7-6f_0)h_0>0$ at $t_0$, so $h_0<f_0$ because $f_0\le\frac13$; and $W<\frac34$ gives $k<\frac3{20}$ and $f_0<\frac1{28}\cdot\frac5{12}$, whence $2k+(5+k)h_0<\frac3{10}+\frac{103}{20}\cdot\frac5{336}<\frac12$, a contradiction. So $k\le\frac17$, the date $t_0$ is not high, and $h_0>(\frac12-\frac27)/(5+\frac17)=\frac1{24}$. Now $\tau_0\ge f_0(1-7k)+7kh_0$. If $k\ge\frac{24}{385}$, then $7kh_0>\frac1{55}$. If $k<\frac{24}{385}$, then $f_0>\frac13\bigl(\frac{15}{32}-\frac{24}{77}\bigr)>\frac1{20}$ and $1-7k>\frac{217}{385}$, so $\tau_0>\frac1{55}$.
\end{proof}

\begin{lemma}[Intervals without player $2$ do not lower $\Phi$]\label{ex:N}
Consider an $\mathcal N$-interval $t_1\le t<t_2$ with $\Phi(t_1)\ge0$. If the earliest $\mathcal N$-date of the interval is high, assume in addition $\Phi(t_1)\ge\frac1{11}$. Then $\Phi(t_2)\ge\Phi(t_1)$.
\end{lemma}

\begin{proof}
Let $n_1<\dots<n_m$ be the $\mathcal N$-dates of the interval and write $\Phi_j$ for the value of $\Phi$ after $n_j$, with $\Phi_0=\Phi(t_1)$; thus $\Phi(t_2)=\Phi_m$. We show by induction on $j$ that $\Phi_j\ge\Phi_0$ for every $j\in\{0,\dots,m\}$ such that $j=m$ or $n_{j+1}$ is not high. Let $j\ge1$ be such an index. If $n_j$ is not high, then $\Phi_{j-1}\ge\Phi_0\ge0$ by induction, and $\Phi_j=D\Phi_{j-1}+\tau\ge\Phi_{j-1}$ by \eqref{ex:eq:tau}. If $n_j$ is high and $j=1$, then $(D-1)\Phi_0\ge\frac1{11}a\ge-\tau$ by the assumption and Lemma~\ref{ex:high}(a), so $\Phi_1\ge\Phi_0$. If $n_j$ is high and $j\ge2$, then $n_{j-1}$ is not high and has $\tau_0>\frac1{55}$ by Lemma~\ref{ex:high}(d), so $\Phi_{j-2}\ge\Phi_0\ge0$ by induction; with $D^-$ and $D$ the quantities $D$ of the dates $n_{j-1}$ and $n_j$,
\[
\Phi_j=D\,(D^-\Phi_{j-2}+\tau_0)+\tau\ge\Phi_{j-2}+\tau_0+\tau>\Phi_{j-2} .\qedhere
\]
\end{proof}

\begin{lemma}[Dates of class $\mathcal C$]\label{ex:C}
Consider a $\mathcal C$-date $t_c$ with odds $(a,f,h)$, where $a=0$ at a $\{1,3\}$-date.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt,topsep=3pt]
\item $\Phi'=D\,T+af(1-h)+2h(1+f)$. In particular, if $T>0$ then $\Phi'\ge T+2h>0$.
\item If $t_c$ follows a $\{0,2\}$-date or a $\{0,1,2\}$-date, then $T>0$ and $\Phi'\ge\Phi$.
\item If $t_c$ follows a $\{0,2,3\}$-date $t_e$, then $T>T(t_e)>0$, $\Phi'\ge\Phi$ and $\Phi'\ge\Phi(t_e)$.
\item In the situations of \textup{(b)} and \textup{(c)}, if the date that follows $t_c$ is high, then $\Phi'>\frac1{11}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Players $1$ and $3$ are active, player $2$ is not, and $D_2=D$. Hence $\Phi'=-\theta_1-\theta_3+DT+\beta_2$ by \eqref{ex:eq:row}, and $\beta_2-\theta_1-\theta_3=af(1-h)+2h(1+f)$ for $g=0$. This is at least $2h$.

Let $(u,s,z)$ be the quit probabilities at $t_c$ and $r=-Y_1$. By \eqref{ex:eq:C013}, $r=4u+2z-9uz\ge4u$ and $W=4u+s-9us$, and $\Phi=r+T-W$.

(b) Let $(a_0,f_0,g_0)$ be the odds at the preceding date. Then $T=7a_0+6f_0-a_0f_0\ge7a_0>0$ and $r\le-\theta_1=2a_0(1-g_0)\le\frac27T$. If $W\ge\frac27T$, then $\Phi\le T\le\Phi'$ by (a). Otherwise $\Phi>\frac52W>0$, and we use \eqref{ex:eq:tau}. If $\tau\ge0$, then $\Phi'\ge\Phi$. If $\tau<0$, then $t_c$ is high, Lemma~\ref{ex:high}(a) gives $W>\frac{15}{32}$ and $-\tau\le\frac1{11}a$, and $(D-1)\Phi\ge a\cdot\frac52\cdot\frac{15}{32}>-\tau$.

(c) Let $(a_e,g_e,h_e)$ be the odds at $t_e$. By Lemma~\ref{ex:EC}, $T>\frac{19}4a_e>T(t_e)>0$ and $h_e<\frac34a_e$; and $W=5a_e-(4-2a_e)g_e\le5a_e$, so $T>\frac{19}{20}W$. By (a), $\Phi'\ge T+(D-1)T+2z$ with $D-1\ge s$, so
\[
\Phi'-\Phi\ge sT+2z-r+W=s\,(T+1-9u)+9uz .
\]
If $u\le\frac19$ this is nonnegative. If $u>\frac19$, then $W\ge4u+\frac14(1-9u)=\frac14(7u+1)$ and $T+1-9u>\frac{19}{80}(7u+1)+1-9u=\frac1{80}(99-587u)>0$. Next, with $D_e$ and $\lambda_e$ the quantities $D$ and $\lambda$ of the date $t_e$, Lemma~\ref{ex:affine} gives $D_e\,\Phi(t_e)=\Phi+\lambda_e\le\Phi'+\lambda_e$, and
\[
\lambda_e=3a_eg_e-7a_eh_e+g_eh_e-3a_eg_eh_e\le g_e\,(3a_e+h_e)<g_e\cdot\tfrac{19}4a_e<(D_e-1)\,\Phi',
\]
because $\Phi'\ge T$. Hence $\Phi(t_e)<\Phi'$.

(d) At the following date, $-Y_1>\frac12$ by Lemma~\ref{ex:high}(a); this value is $-\theta_1=2a+(5+a)h$ in the odds of $t_c$. If $a\le\frac18$, then $h>\frac14/(5+\frac18)=\frac2{41}$ and $\Phi'\ge2h>\frac1{11}$ by (a). If $a>\frac18$, then $u>\frac19$. In the situation of (b), $T\ge\frac72r\ge14u>\frac{14}9$. In the situation of (c), $T>\frac{19}{20}W\ge\frac{19}{80}(7u+1)>\frac{19}{45}$. In both, $\Phi'\ge T>\frac1{11}$.
\end{proof}

\subsection{Blocks, and the end of the proof}\label{ex:ss:main}

Player $2$ is active exactly at the dates with support $\{0,2\}$, $\{0,1,2\}$, $\{0,2,3\}$ or in $\mathcal R$, and by Corollary~\ref{ex:p2io} there are infinitely many such dates. A \emph{run} of $\{0,2,3\}$-dates is from now on a maximal set of consecutive $\{0,2,3\}$-dates, and an $\mathcal A$-interval is taken maximal as well.

\begin{lemma}[Blocks]\label{ex:blocks}
Let $t_0$ be a date at which player $2$ is active. Then there are dates $\varrho\ge t_0$ and $t_1>\varrho$ with the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt,topsep=3pt]
\item $\varrho$ is a $\mathcal C$-date or an $\mathcal R$-date, and no date $t_0\le t<\varrho$ is one. The dates $t_0\le t<\varrho$ split into finitely many consecutive segments $[b_j,b_{j+1})$, $j=1,\dots,m$, with $b_1=t_0$, $b_{m+1}=\varrho$ and $m\ge0$, which are alternately $\mathcal A$-intervals and runs of $\{0,2,3\}$-dates. The earliest $\mathcal A$-date of each of these $\mathcal A$-intervals has support $\{0,2\}$ or $\{0,1,2\}$.
\item If $\varrho$ is a $\mathcal C$-date, then $m\ge1$, and the date before $\varrho$ is either a $\{0,2\}$-date or a $\{0,1,2\}$-date, or it is a $\{0,2,3\}$-date that forms a run by itself.
\item Let $E_1,E_2,\dots,E_n$ be the losses $T(b_{j+1})$ at the ends of the $\mathcal A$-intervals among the segments, in their order. Then $E_1>0$ and $E_{i+1}\ge\frac74E_i$ for $i<n$, and the loss at the date after every run that follows an $\mathcal A$-interval is at least the loss at the earliest date of the run. In particular $\sum_iE_i\le\frac{49}9$.
\item Player $2$ is inactive at the dates $\varrho<t<t_1$ and active at $t_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $t_0$ is an $\mathcal R$-date, let $\varrho=t_0$ and $m=0$. Otherwise a segment begins at $t_0$: an $\mathcal A$-interval if the support of $t_0$ is $\{0,2\}$ or $\{0,1,2\}$, and a run if it is $\{0,2,3\}$.

An $\mathcal A$-interval whose earliest $\mathcal A$-date has support $\{0,2\}$ or $\{0,1,2\}$ satisfies the hypothesis of Proposition~\ref{ex:propA}. It is finite, by Proposition~\ref{ex:propA}(b) and Lemma~\ref{ex:hazard}, since $\Xi\le a+f+g$ at each of its dates. The date after it is not a $\{0,3\}$-date, by Lemma~\ref{ex:succA}; so it is a $\{0,2,3\}$-date, where a run begins, or a date of $\mathcal C\cup\mathcal R$. In the latter case, if it is a $\mathcal C$-date, the date before it is not a $\{0,1\}$-date, by Lemma~\ref{ex:succA}.

A run of $\{0,2,3\}$-dates is finite, by Proposition~\ref{ex:propC}(c) and Lemma~\ref{ex:hazard}. The date after it is neither a $\{0,1\}$-date nor a $\{0,3\}$-date, by Lemma~\ref{ex:succE}. So it is a $\{0,2\}$-date or a $\{0,1,2\}$-date, where an $\mathcal A$-interval begins; or an $\mathcal R$-date; or a $\mathcal C$-date, and then the run consists of one date, by Lemma~\ref{ex:EEC}.

It remains to see that the alternation ends, and to prove (c). $E_1>0$ by Proposition~\ref{ex:propA}(a). If a run follows the $i$-th $\mathcal A$-interval, then the loss after the run is at least $E_i$ by Proposition~\ref{ex:propB}; if an $\mathcal A$-interval follows that run, the loss grows at least by the factor $\frac74$ at each of its $\mathcal A$-dates by Proposition~\ref{ex:propA}(a), so $E_{i+1}\ge\frac74E_i$. Since all losses are at most $\frac73$ by Lemma~\ref{ex:in:caps}(b), the number of $\mathcal A$-intervals is finite, and $\sum_iE_i\le\frac73\sum_{k\ge0}(\frac47)^k=\frac{49}9$. So a date $\varrho$ of $\mathcal C\cup\mathcal R$ is reached, which proves (a), (b) and (c). Finally let $t_1$ be the earliest date after $\varrho$ at which player $2$ is active.
\end{proof}

\begin{proposition}[The gain of a block]\label{ex:block}
In the situation of Lemma~\ref{ex:blocks},
\[
\Phi(t_1)-\Phi(t_0)\ \ge\ e^{-176100}\sum_{t_0\le t<t_1}p_1(t)\,p_2(t).
\]
\end{proposition}

\begin{proof}
Write $\Phi_{\mathrm{out}}=\Phi(\varrho+1)$ for the value after the date $\varrho$.

\emph{Step 1: the date $\varrho$ and the dates after it.} We claim
\begin{equation}\label{ex:eq:rec}
\Phi(\varrho)\le\Phi_{\mathrm{out}}-p_1(\varrho)\,p_2(\varrho),\qquad 0<T(\varrho)\le F(\varrho)\le\Phi_{\mathrm{out}},\qquad \Phi(t_1)\ge\Phi_{\mathrm{out}} .
\end{equation}
If $\varrho$ is an $\mathcal R$-date, the two leftmost statements are Proposition~\ref{ex:propD}. The dates $\varrho<t<t_1$ form an $\mathcal N$-interval, and Lemma~\ref{ex:N} applies to it: $\Phi_{\mathrm{out}}>0$, and if the earliest $\mathcal N$-date of the interval is high, then $W>\frac{15}{32}$ there by Lemma~\ref{ex:high}(a), so $\Phi_{\mathrm{out}}\ge\frac45\cdot\frac{15}{32}>\frac1{11}$ by Proposition~\ref{ex:propD}. If $\varrho$ is a $\mathcal C$-date, then $p_2(\varrho)=0$, and by Lemma~\ref{ex:blocks}(b) one of the parts (b) and (c) of Lemma~\ref{ex:C} applies: $T(\varrho)>0$ and $\Phi_{\mathrm{out}}\ge\Phi(\varrho)$, and $\Phi_{\mathrm{out}}\ge T(\varrho)$ by part (a) of that lemma; moreover $F(\varrho)=T(\varrho)$, because $W(\varrho)>0$ by Lemma~\ref{ex:recv}. Lemma~\ref{ex:N} applies to the dates $\varrho<t<t_1$ by Lemma~\ref{ex:C}(d).

\emph{Step 2: one inequality for each segment.} For a segment $[b_j,b_{j+1})$ let $q_j$ be the probability that the game is not over before $b_{j+1}$, given that $b_j$ is reached, and let $\pi_j$ be the sum of $p_1(t)p_2(t)$ over the dates of the segment. Put $M_j=T(b_{j+1})$ if the segment is an $\mathcal A$-interval, and $M_j=\frac9{10}u\bigl(v(b_{j+1})\bigr)$ if it is a run. By Propositions~\ref{ex:propA}(d) and~\ref{ex:propC}(b), and because $p_1=0$ at a $\{0,2,3\}$-date,
\begin{equation}\label{ex:eq:seg}
\Phi(b_j)\le q_j\,\Phi(b_{j+1})+(1-q_j)\,M_j-q_j\,\pi_j .
\end{equation}
We claim that $M_j\le\Phi_{\mathrm{out}}$ for every segment, with one exception: a run that is followed by a $\mathcal C$-date. By Lemma~\ref{ex:blocks}(b) such a run is the last segment and consists of one date $t_e$, and Lemma~\ref{ex:C}(c) gives $\Phi(t_e)\le\Phi_{\mathrm{out}}$ directly.

Consider the $i$-th $\mathcal A$-interval, where $M_j=E_i$. By Lemma~\ref{ex:blocks}(c) the numbers $E_i$ increase with $i$, so it suffices to consider the last $\mathcal A$-interval. If it is followed by $\varrho$, then $E_i=T(\varrho)\le\Phi_{\mathrm{out}}$ by \eqref{ex:eq:rec}. If it is followed by a run, the run is followed by $\varrho$, and $E_i\le T(\varrho)\le\Phi_{\mathrm{out}}$ by Lemma~\ref{ex:blocks}(c) and \eqref{ex:eq:rec}.

Consider a run $[b_j,b_{j+1})$ that is followed by an $\mathcal R$-date. Then $b_{j+1}=\varrho$ and $M_j\le\Phi(\varrho)\le\Phi_{\mathrm{out}}$ by Proposition~\ref{ex:propC}(e) and \eqref{ex:eq:rec}.

Consider a run $[b_j,b_{j+1})$ that is followed by an $\mathcal A$-interval $[b_{j+1},b_{j+2})$. By Propositions~\ref{ex:propC}(e) and~\ref{ex:propA}(a),
\begin{equation}\label{ex:eq:MF}
M_j\le F(b_{j+1})\le F(b_{j+2}) .
\end{equation}
If $b_{j+2}=\varrho$, then $F(b_{j+2})\le\Phi_{\mathrm{out}}$ by \eqref{ex:eq:rec}. Otherwise $b_{j+2}$ is a $\{0,2,3\}$-date, at which $W>0$ by Proposition~\ref{ex:propA}(c); so $F(b_{j+2})=T(b_{j+2})$ is one of the numbers $E_i$, and it is at most $\Phi_{\mathrm{out}}$ by the previous paragraph but one.

\emph{Step 3: induction along the block.} We show, for $j=m+1,m,\dots,1$,
\[
\Phi(b_j)\le\Phi_{\mathrm{out}}-q_j\,q_{j+1}\cdots q_m\sum_{b_j\le t\le\varrho}p_1(t)\,p_2(t).
\]
For $j=m+1$ this is \eqref{ex:eq:rec}. For the exceptional segment of Step~2 the sum is zero and the claim is $\Phi(t_e)\le\Phi_{\mathrm{out}}$. In all other cases the step from $j+1$ to $j$ is \eqref{ex:eq:seg} with $M_j\le\Phi_{\mathrm{out}}$. With $j=1$ and the last statement of \eqref{ex:eq:rec}, and since $p_2(t)=0$ for $\varrho<t<t_1$,
\[
\Phi(t_1)-\Phi(t_0)\ \ge\ q_1\cdots q_m\sum_{t_0\le t<t_1}p_1(t)\,p_2(t).
\]

\emph{Step 4: the probability $q_1\cdots q_m$.} At every date $1-\Xi=1/D\ge\exp\bigl(-(a+f+g+h)\bigr)$, so $q_1\cdots q_m\ge e^{-L}$, where $L$ is the sum of all odds over the dates $t_0\le t<\varrho$. We bound the contribution of each segment to $L$.

An $\mathcal A$-interval that is followed by a run contributes at most $\frac{101}{120}E_i$, by Proposition~\ref{ex:propA}(c). An $\mathcal A$-interval that is followed by $\varrho$ is the last segment; it contributes at most $\frac{32}9$ by Proposition~\ref{ex:propA}(b).

Let a run $[b_j,b_{j+1})$ be followed by an $\mathcal A$-interval that is followed by another run. By Proposition~\ref{ex:propC}(c) and by \eqref{ex:eq:MF}, it contributes at most $13{,}500\,u\bigl(v(b_{j+1})\bigr)=15{,}000\,M_j\le15{,}000\,F(b_{j+2})=15{,}000\,E_i$, where $i$ is the index of that $\mathcal A$-interval. Every other run is the last run of the block, and it contributes at most $94{,}320$ by Proposition~\ref{ex:propC}(c).

Each $E_i$ is used at most once for an $\mathcal A$-interval and at most once for a run. Hence, by Lemma~\ref{ex:blocks}(c),
\[
L\le\Bigl(15{,}000+\tfrac{101}{120}\Bigr)\cdot\tfrac{49}9+\tfrac{32}9+94{,}320=\tfrac{190074389}{1080}<176{,}100 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
Suppose that an equilibrium exists. Let $t_0$ be the earliest date at which player $2$ is active, and apply Lemma~\ref{ex:blocks} repeatedly: this gives dates $t_0<t_1<t_2<\cdots$ at which player $2$ is active, and Proposition~\ref{ex:block} applies to each pair $(t_k,t_{k+1})$. Summing,
\[
\sum_{t_0\le t<t_k}p_1(t)\,p_2(t)\le e^{176100}\bigl(\Phi(t_k)-\Phi(t_0)\bigr)\le24\,e^{176100}
\]
for every $k$, because $|\Phi|\le12$. As $p_2(t)=0$ for $t<t_0$, the series $\sum_tp_1(t)p_2(t)$ converges. This contradicts Proposition~\ref{ex:in:f2}. Hence game $201/2$ has no equilibrium.
\end{proof}

\subsection{The computations used in this section}\label{ex:ss:comp}

All other steps of this section are identities between polynomials with rational coefficients, or inequalities derived from them in the text. The following steps rely on a program. In each of them the program examines boxes obtained from one box by repeated bisection; the boxes that it does not subdivide form a finite cover of that box, and on every box of this cover it establishes a sign by exact arithmetic or by interval arithmetic with outward rounding; no floating-point number enters a decision. The numbers below count the boxes examined, the subdivided ones included.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=1pt,topsep=3pt]
\item Lemma~\ref{ex:EEC}: two covers, in three and in four variables, with $117$ and $20{,}535$ boxes examined, in interval arithmetic with rational endpoints. On each box that is not subdivided ($59$ and $10{,}268$ boxes, the final covers) one of the listed necessary conditions fails.
\item Proposition~\ref{ex:propB}: five covers in three variables, one for each length $m=1,\dots,5$ of the run, with $1$, $75$, $491$, $1{,}223$ and $3{,}843$ boxes examined, in interval arithmetic with integer endpoints in units of $2^{-96}$. A second program treats the cases $m=4$ and $m=5$, with $1{,}345$ and $4{,}121$ boxes examined.
\item Proposition~\ref{ex:propC}(a): nonnegativity of two polynomials in the odds of a $\{0,2,3\}$-date, in three charts each, by the test of Bernstein coefficients in rational arithmetic; $1$, $7$, $1$ and $21$, $39$, $21$ boxes examined.
\item Proposition~\ref{ex:propC}(c): nonnegativity of one polynomial in two charts, by the same test; $73$ and $39$ boxes examined, of which $37$ and $20$ are not subdivided.
\item Proposition~\ref{ex:propC}(e): nonnegativity of polynomials in the odds of an $\mathcal R$-date, by the same test; three charts with $5$, $1$, $1$ boxes examined for each of the two ends of the interval of $v_0$ at the support $\{1,2,3\}$, and four charts with $1$, $7$, $1$, $1$ boxes examined at the support $\{0,1,2,3\}$.
\item Proposition~\ref{ex:propD}: nonnegativity of one polynomial in four variables on one box, by the same test without subdivision.
\end{enumerate}
The programs are described in Appendix~\ref{app:code}.

\section{The threshold}\label{sec:threshold}

This section proves Theorem~\ref{thm:threshold}. For a real number $\kappa\ge0$, $G_\kappa$ is the game obtained from game 201/2 by adding $\kappa$ to the reward of player $1$ when all four players quit together: with $J=\{0,1,2,3\}$, the normalized reward $r_1(J)=-4$ of Table~\ref{tab:game} becomes $-4+\kappa$, and nothing else changes; $G_0$ is game 201/2. Part~(a) of the theorem, the equilibrium for $\kappa\ge9$, is Proposition~\ref{th:exist}. Part~(b), that $G_\kappa$ has no equilibrium for $0\le\kappa<9$, is proved by going through the proof of Theorem~\ref{thm:exact} in Section~\ref{sec:exact} and Appendix~\ref{app:f2}. Lemma~\ref{th:enter} says how the changed entry enters the conditions at one date. Sections~\ref{th:ss:dates} and~\ref{th:ss:recv} then prove, for $G_\kappa$, every property of a date with all four players active on which the proof of Theorem~\ref{thm:exact} relies, and Sections~\ref{th:ss:four} and~\ref{th:ss:app} go through the numbered statements of Section~\ref{sec:exact} and of Appendix~\ref{app:f2} and say, for each of them, whether its proof involves the changed entry and which statement of this section replaces it if it does. The assumption $\kappa<9$ is used in one place only, the last case of the proof of Lemma~\ref{th:nocert}; every other step of this section is carried out for $0\le\kappa\le9$, and the statements about equilibria (Lemmas~\ref{th:box} and~\ref{th:alphabet}, and part (c) of Lemma~\ref{th:corridor}) are stated for $\kappa<9$ only because they rest on that lemma.

We use the notation of Appendix~\ref{app:f2}: at a date with all $p_i<1$ the odds are $(a,s,b,c)=(\omega_0,\omega_1,\omega_2,\omega_3)$, $D_i=\prod_{j\ne i}(1+\omega_j)$, $D=\prod_j(1+\omega_j)$, $Y$ is the current value and $X$ the next value, and $A_i$, $B_i$, $H_i=A_i-B_i$ are the polynomials \eqref{f2:eq:A}--\eqref{f2:eq:H} of game 201/2. Section~\ref{sec:exact} writes $(a,f,g,h)$ for the odds, $\alpha_i,\beta_i,\theta_i$ for the same polynomials and $Y'$ for the next value. The hazard of a date is $h=1-\prod_i(1-p_i)$; Section~\ref{sec:exact} writes $\Xi(t)$ for it. The letter $\kappa$ always stands for the parameter of the game. A date is \emph{idle} if nobody is active at it. \emph{Equilibrium} means exact Nash equilibrium in independent strategies.

\subsection{How the changed entry enters}\label{th:ss:enter}

For $G_\kappa$ we write $Q_i^\kappa$, $N_i^\kappa$ for the two payoffs of \eqref{eq:QN}, and $A_i^\kappa$, $B_i^\kappa$, $H_i^\kappa$ for the polynomials. A \emph{stage of $G_\kappa$}, its support and its marks are defined as in Definition~\ref{f2:def:stage}, with $Q_i^\kappa$ and $N_i^\kappa$ in place of $Q_i$ and $N_i$.

\begin{lemma}\label{th:enter}
Let $\kappa\ge0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $N_i^\kappa=N_i$ for every $i$, $Q_i^\kappa=Q_i$ for $i\ne1$, and $Q_1^\kappa=Q_1+\kappa\,p_0p_2p_3$. In odds: $B_i^\kappa=B_i$ for every $i$, $A_i^\kappa=A_i$ and $H_i^\kappa=H_i$ for $i\ne1$, and
\begin{equation}\label{th:eq:H1}
\begin{aligned}
A_1^\kappa&=A_1+\kappa\,abc=-4a-b-2c+3ab+3ac-4bc+(\kappa-4)\,abc,\\
H_1^\kappa&=H_1+\kappa\,abc=2a(b-1)-c\,\bigl(5+a+6b+(8-\kappa)\,ab\bigr).
\end{aligned}
\end{equation}
\item Every stage of $G_\kappa$ with mark $M$ and with $p_1=0$ is a stage of game 201/2 with mark $M\setminus\{1\}$. Every stage of $G_\kappa$ with mark $M$ and with $p_0p_2p_3=0$ is a stage of game 201/2 with mark $M$.
\item If a profile is an equilibrium of $G_\kappa$, and if under this profile the probability that all four players quit at the same date is zero, then the profile is an equilibrium of game 201/2.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The reward $r_1(J)$ is received by player $1$ only if it quits together with players $0$, $2$ and $3$. It does not occur in $N_i$, which collects rewards $r_i(S)$ with $i\notin S$, nor in $Q_i$ for $i\ne1$; in $Q_1$ it has the weight $p_0p_2p_3$, and in $A_1=D_1Q_1$ the weight $abc$. The two displayed polynomials are \eqref{f2:eq:A} and \eqref{f2:eq:H} with this term added. (ii) By (i) the conditions \eqref{f2:eq:rows} for the players other than $1$, and the equation $Y_1=N_1$, are the same in both games, and $Y_1\ge Q_1^\kappa\ge Q_1$. If $p_1=0$, game 201/2 asks no equality of player $1$, and $M\setminus\{1\}$ contains the support. If $p_0p_2p_3=0$, then $Q_1^\kappa=Q_1$, and all conditions are the same in both games. (iii) The payoff of a player $i\ne1$, under the profile and under any plan of $i$, does not involve $r_1(J)$. Under the profile the payoff of player $1$ is the same in both games. For any plan of player $1$, its payoff in game 201/2 is its payoff in $G_\kappa$ minus $\kappa$ times the probability that all four quit at the same date, hence not larger. So no player has a profitable plan in game 201/2.
\end{proof}

By (i) and (ii), a statement about stages of game 201/2 holds for the stages of $G_\kappa$, with the same proof, as soon as the proof does not use the equation $Y_1=Q_1$ (equivalently $X_1=H_1$) of a player $1$ in the mark at a stage with $abc>0$. At such a stage players $0$, $2$, $3$ are active, so its mark is $J$: in an equilibrium it is a date with support $J$, and in a limit of dates it is a stage with mark $J$ in which player $1$ may be a ghost. Besides this equation, the entry can enter a proof in two ways only: through the examination of the dates at which a player quits with probability one (Lemma~\ref{f2:lem:nocert}), and through the bound $|r_i(S)|\le4$, which fails for $r_1(J)$ when $\kappa>8$. These are the three things followed below. Part (iii) of the lemma is not used in what follows; it is recorded for completeness.

\subsection{The equilibrium for \texorpdfstring{$\kappa\ge9$}{kappa >= 9}}\label{th:ss:exist}

\begin{proposition}\label{th:exist}
Let $\kappa\ge0$, and consider a profile in which, at date $1$, players $0$ and $1$ quit with probability one and players $2$ and $3$ quit with probability $\frac12$ each; the behaviour after date $1$ is arbitrary. This profile is an equilibrium of $G_\kappa$ if and only if $\kappa\ge9$.
\end{proposition}

\begin{proof}
Fix a player $i$ and an arbitrary plan of $i$, and let $x$ be the probability with which the plan quits at date $1$. Some opponent of $i$ quits at date $1$ with probability one (player $1$ if $i=0$, player $0$ otherwise), so the game ends at date $1$ whatever $i$ does, the dates after date $1$ and the payoff $-1$ for never quitting play no role, and the payoff of the plan is $x\,q_i+(1-x)\,n_i$, where $q_i$ and $n_i$ are the expected rewards of $i$ at date $1$ when it quits and when it continues. From Table~\ref{tab:game}, with the four equally likely sets of quitters among players $2$ and $3$ in the order $\emptyset,\{2\},\{3\},\{2,3\}$:
\begin{align*}
q_0&=\tfrac14(4+2+4+0)=\tfrac52, & n_0&=\tfrac14(-1-2-2-3)=-2,\\
q_1&=\tfrac14(-4+3+3-4+\kappa)=\tfrac{\kappa-2}4, & n_1&=\tfrac14(-2+1+4+4)=\tfrac74,\\
q_2&=\tfrac12(-2-2)=-2, & n_2&=\tfrac12(-3-1)=-2,\\
q_3&=\tfrac12(-4+2)=-1, & n_3&=\tfrac12(0-2)=-1 .
\end{align*}
For players $2$ and $3$ the average is over the two equally likely cases that the other of them continues or quits, players $0$ and $1$ quitting in both. The differences $q_i-n_i$ are $\frac92$, $\frac{\kappa-9}4$, $0$, $0$. The payoff of a plan is linear in $x$. So for player $0$ the plan of the profile, $x=1$, is optimal; for players $2$ and $3$ every plan is optimal; and for player $1$ the plan $x=1$ is optimal if and only if $\kappa\ge9$.
\end{proof}

\subsection{The dates of an equilibrium of \texorpdfstring{$G_\kappa$}{G kappa}}\label{th:ss:dates}

\begin{lemma}[No probability one]\label{th:nocert}
Let $0\le\kappa<9$. In an equilibrium of $G_\kappa$ no player quits with probability one at a reached date. Hence every date is reached, all $p_i(t)<1$, every date is a stage of $G_\kappa$ whose support is the support of the date, and the continuation from any date is an equilibrium of $G_\kappa$. Moreover $\sum_{t\ge u}h(t)=\infty$ for every date $u$.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{f2:lem:nocert}. Suppose that some player quits with probability one at a reached date, let $t$ be the earliest such date, and let $\Gamma\ne\emptyset$ be the set of players with $p_j(t)=1$ and $\Lambda$ the set of players with $0<p_j(t)<1$; the odds $a,s,b,c$ are used for the players of $\Lambda$ and are $0$ for the players with $p_j(t)=0$. The part of that proof that does not involve the table shows: for every player $i$ with $\Gamma\setminus\{i\}\ne\emptyset$ the conditions \eqref{f2:b:eq:sign} hold, that is $E_i\le0$, $E_i=0$, $E_i\ge0$ according as $p_i(t)=0$, $0<p_i(t)<1$, $p_i(t)=1$, where $E_i$ is obtained from $H_i^\kappa$ by keeping the monomials that contain $\omega_j$ for every $j\in\Gamma\setminus\{i\}$ and deleting these factors. By \eqref{f2:eq:H} and \eqref{th:eq:H1},
\begin{align*}
H_0&=5s+3b-7c+4sb+6sc+3sbc, & H_1^\kappa&=-2a-5c+2ab-ac-6bc+(\kappa-8)\,abc,\\
H_2&=-7a-6s+3c+as-2ac+2sc-asc, & H_3&=5a+3s-4b-4as+2ab-3sb+4asb .
\end{align*}
The implications (1), (3) and (4) of that proof use $H_0$, $H_3$ and $H_2$ and hold as they stand: (1) if $1\in\Gamma$, then $0\in\Gamma$; (3) if $\{0,2\}\subseteq\Gamma$, then $3\in\Gamma$; (4) if $\{0,3\}\subseteq\Gamma$, then $p_2(t)=0$. The implication (2) uses the sign of the coefficient $-8$ of $abc$ in $H_1$. We prove it for $\kappa\le9$:

\emph{\textup{(2)} If $3\in\Gamma$, then $p_1(t)=0$.} Let $3\in\Gamma$ and suppose $p_1(t)>0$. If $0\in\Gamma$, then $b=0$ by (4), and $E_1$, formed from the monomials $-ac$ and $(\kappa-8)abc$, equals $-1$; so $p_1(t)=0$. Hence $0\notin\Gamma$, and by (1) $1\notin\Gamma$; so $1\in\Lambda$, $s>0$ and $E_1=0$. If $2\in\Gamma$, then $\Gamma=\{2,3\}$ and $E_0$, formed from the monomial $3sbc$, equals $3s>0$, which gives $p_0(t)=1$, against $0\notin\Gamma$. So $\Gamma=\{3\}$ and
\[
E_1=-5-a-6b+(\kappa-8)\,ab,\qquad E_2=3-2a+2s-as .
\]
$E_1=0$ requires $a>0$ and $b>0$. Then $2\in\Lambda$, so $E_2=0$, that is $a=(3+2s)/(2+s)<2$; and for $\kappa\le9$ we get $E_1\le-5-a-b\,(6-a)<0$, a contradiction.

As in the proof of Lemma~\ref{f2:lem:nocert}, (1) to (4) leave the six cases $\Gamma=\{2\}$, $\{3\}$, $\{0,3\}$, $\{2,3\}$, $\{0,1\}$ and $\{0\}$, with $s=0$ in the second, third and fourth. The cases $\{2\}$, $\{3\}$, $\{0,3\}$ and $\{2,3\}$ are excluded there by means of $H_0$, $H_2$ and $H_3$ only. The other two use $H_1^\kappa$.

\emph{$\Gamma=\{0\}$.} Here $E_1=2(b-1)-c\,\bigl(1+(8-\kappa)\,b\bigr)$ and $E_3=5+2b+4s(b-1)$. Since $p_3(t)<1$, $E_3\le0$, which forces $s>0$ and $b<1$. So $1\in\Lambda$ and $E_1=0$. But $1+(8-\kappa)\,b\ge1-b>0$ for $\kappa\le9$, so $E_1<0$.

\emph{$\Gamma=\{0,1\}$.} Here $E_1=-2+2b-c+(\kappa-8)\,bc$, $E_2=1-c$ and $E_3=-4+4b$. Since $p_1(t)=1$, $E_1\ge0$, which is false for $b=0$. So $2\in\Lambda$, $E_2=0$ and $c=1$; so $3\in\Lambda$, $E_3=0$ and $b=1$. Then $E_1=\kappa-9<0$, a contradiction.

Only the last case uses $\kappa<9$; for $\kappa\ge9$ it is the profile of Proposition~\ref{th:exist}. The statements on stages and continuations follow as in Lemma~\ref{f2:lem:nocert}(ii),(iii), and the last statement as in Lemma~\ref{f2:lem:hazard}, whose proof uses that the rewards are bounded, that never quitting pays $-1$, and that $Q_i^\kappa\ge Q_i\ge-4h$.
\end{proof}

Counted by the three possibilities for each player, there are $3^4-2^4=65$ patterns at such a date. As a second derivation, a program forms the conditions of all $65$ patterns from the table with $\kappa$ as a symbol. For $60$ patterns the coefficients of some $E_i$, which are affine in $\kappa$, have one weak sign on the whole interval $0\le\kappa\le9$, with one of them nonzero throughout, and this sign contradicts what player $i$ does. The remaining five patterns are treated by hand, here or in the appendix: $\Gamma=\{2,3\}$ with $0\in\Lambda$ and $p_1(t)=0$; $\Gamma=\{0\}$ with $1,2\in\Lambda$, in two patterns according to player $3$; $\Gamma=\{3\}$ with the three other players in $\Lambda$; and $\Gamma=\{0,1\}$ with $2,3\in\Lambda$. On $0\le\kappa<8$ the fourth of them is decided by one sign as well.

\begin{lemma}[Bounds on the values]\label{th:box}
Let $0\le\kappa<9$. In an equilibrium of $G_\kappa$, at every date,
\[
-\tfrac65\le Y_0\le4,\qquad -2\le Y_1\le4,\qquad -\tfrac73\le Y_2\le3,\qquad -\tfrac87\le Y_3\le1 .
\]
\end{lemma}

\begin{proof}
For players $0$, $2$ and $3$ the proof of Lemma~\ref{f2:lem:box} uses the rewards of the player concerned only, and these are unchanged. Player $1$ can never quit; it then receives rewards $r_1(S)$ with $1\notin S$, which are at least $-2$, or $-1$; so $Y_1\ge-2$. The upper bound $Y_1\le4$ needs an argument, because $r_1(J)=\kappa-4$ may exceed $4$; we argue as in \eqref{f2:b:eq:unroll}. Let $\lambda_1(t)=\prod_{j\ne1}(1-p_j(t))$. Since $Y_1(t)=N_1(t)$, and the rewards $r_1(S)$ with $1\notin S$ are at most $4$, we have $Y_1(t)\le4\,(1-\lambda_1(t))+\lambda_1(t)\,Y_1(t+1)$, that is,
\[
Y_1(t)-4\le\Lambda_u\,\bigl(Y_1(u)-4\bigr),\qquad\Lambda_u=\prod_{t\le r<u}\lambda_1(r),\qquad u>t .
\]
All rewards of player $1$ are at most $5$, so $Y_1(u)\le5$. If $\Lambda_u\to0$ as $u\to\infty$, then $Y_1(t)\le4$. Otherwise $\Lambda_u$ decreases to a positive limit, and the probability $\eta_u$ that some opponent of player $1$ quits at a date $r\ge u$, given that date $u$ is reached, tends to $0$. If no opponent ever quits, player $1$ receives $0$ or $-1$. Hence $Y_1(u)\le5\,\eta_u\to0$, and $Y_1(t)-4\le\Lambda_u\,(5\eta_u-4)<0$ for large $u$.
\end{proof}

The next two lemmas are about a single stage. They replace, at stages with mark $J$, the two places of Appendix~\ref{app:f2} where a bound is read off the polynomial of player $1$. Lemma~\ref{lem:caps}(iii) obtains $c\le\frac25$ from the identity $\tfrac25(5+a+6b+8ab)-[2+2a(b-1)]=\frac{12}5a+\frac{12}5b+\frac65ab$; in $G_\kappa$ the last coefficient is $\frac{6-2\kappa}5$, which is negative for $\kappa>3$. Lemma~\ref{f2:b:lem:cur1} obtains the sign of $Q_1$ from its values at the corners of the box $p_0\le\frac12$, $p_2,p_3\le\frac47$; in $G_\kappa$ the value at the corner $(\frac12,\frac47,\frac47)$ is $\frac{8\kappa-64}{49}$, which is positive for $\kappa>8$, so that the bound $p_3\le\frac27$ has to be used.

\begin{lemma}[Caps at a stage with mark $J$]\label{th:caps}
Let $0\le\kappa\le9$, and let $(p,X,Y)$ be a stage of $G_\kappa$ with mark $J$ such that $X_0\le4$, $X_1\ge-2$, $X_2\ge-\frac73$ and $X_3\ge-\frac87$. Then
\[
c\le\tfrac25,\qquad s\le\tfrac{34}{37},\qquad a\le\tfrac{53}{117},\qquad b\le\tfrac{2015}{2002}.
\]
In particular $p_0,p_1\le\frac12$, $p_2\le\frac47$ and $p_3\le\frac27$.
\end{lemma}

\begin{proof}
All four players are in the mark, so $X_0=H_0$, $X_1=H_1^\kappa$, $X_2=H_2$, $X_3=H_3$. We use the following forms of the polynomials, each of which is an identity:
\begin{align*}
H_0&=s\,(5+6c)-7c+3b+4sb+3sbc,\\
H_2&=-a\,\bigl(7-s+c\,(2+s)\bigr)-6s+c\,(3+2s)=-a\,(7+2c)+3c+s\,\bigl(a(1-c)-6+2c\bigr),\\
H_1^\kappa&=-5c-a\,(2+c)+b\,\bigl(2a-6c+(\kappa-8)\,ac\bigr),\\
H_3&=5a-b\,(4-2a)+s\,(3-4a)(1-b).
\end{align*}
\emph{Step 1.} From $H_0\le4$: $s\,(5+6c)\le4+7c$, so $s\le(4+7c)/(5+6c)<\frac76$. \emph{Step 2.} In the former form of $H_2$ the coefficient of $-a$ is at least $7-\frac76+2c$, and $-6s+c\,(3+2s)\le3c+\frac73c$. So $H_2\ge-\frac73$ gives $a\,(\frac{35}6+2c)\le\frac73+\frac{16}3c$, that is, $a\le(14+32c)/(35+12c)$. \emph{Step 3.} Suppose $c\ge\frac25$. Then $(14+32c)(2+c)-6c\,(35+12c)=28-132c-40c^2<0$, so $a\,(2+c)<6c$. For $\kappa\le9$ the coefficient of $b$ in $H_1^\kappa$ is at most $2a-6c+ac=a\,(2+c)-6c<0$, so $H_1^\kappa\le-5c-a\,(2+c)\le-5c\le-2$. With $H_1^\kappa\ge-2$ this forces $c=\frac25$. Hence $c\le\frac25$ in all cases. \emph{Step 4.} The bound of Step~1 is increasing in $c$, so $s\le\frac{34}{37}<1$. By Step~2 and $c\le\frac25$, $a\le\frac{134}{199}<1$. In the latter form of $H_2$ the coefficient of $s$ is then at most $a-6+2c<0$, so $-\frac73\le H_2\le-a\,(7+2c)+3c$ and $a\le(\frac73+3c)/(7+2c)$, which is increasing in $c$ and equals $\frac{53}{117}$ at $c=\frac25$. \emph{Step 5.} Suppose $b>1$. If $c\ge\frac14$, then $a\,(2+c)-6c\le\frac{53}{117}\cdot\frac{12}5-\frac32<0$, so the coefficient of $b$ in $H_1^\kappa$ is negative and $H_1^\kappa<-5c-a\,(2+c)+a\,(2+c)-6c=-11c\le-\frac{11}4$, a contradiction. So $c<\frac14$, and the bound of Step~4 gives $a\le\frac{37}{90}$. Since $a<\frac34$ and $b>1$, the last term of $H_3$ is not positive, so $-\frac87\le H_3\le5a-b\,(4-2a)$ and $b\le(5a+\frac87)/(4-2a)\le\frac{2015}{2002}$, the value at $a=\frac{37}{90}$.
\end{proof}

\begin{lemma}[The sign of $Q_1^\kappa$]\label{th:sign}
Let $0\le\kappa\le9$. At a stage of $G_\kappa$ with $a\le1$, $b\le\frac43$ and $c\le\frac25$ we have $Q_1^\kappa\le0$, and $Q_1^\kappa<0$ unless $a=b=c=0$.
\end{lemma}

\begin{proof}
$A_1^\kappa$ is affine in $a$. At $a=0$ it equals $-b-2c-4bc\le0$, and it vanishes only if $b=c=0$. At $a=1$ it equals $-4+2b+c+(\kappa-8)\,bc\le-4+2b+c+bc$, which is increasing in $b$ and in $c$ and equals $-\frac25$ at $b=\frac43$, $c=\frac25$; so it is negative. Hence $A_1^\kappa\le0$ for $0\le a\le1$, with equality only if $a=b=c=0$, and $Q_1^\kappa=A_1^\kappa/D_1$.
\end{proof}

\begin{lemma}[One date]\label{th:onedate}
Let $0\le\kappa\le9$ and let $(p,X,Y)$ be a stage of $G_\kappa$ with a mark $M$, with $|X_i|\le4$ for all $i$ and with $a\le1$, $b\le\frac43$; if $1\in M$, let also $c\le\frac25$. Then the three statements of Lemma~\ref{f2:lem:onedate} hold, with $Q_i^\kappa$ in place of $Q_i$, except that $|Q_1^\kappa|\le4h$ is replaced by $-4h\le Q_1^\kappa\le5h$ when $1\notin M$. In particular $Y=F+(1-h)X$ with $|F_i|\le4h$ for every $i$.
\end{lemma}

\begin{proof}
For $i\ne1$ nothing changes. For player $1$, $F_1=p_1Q_1^\kappa+(1-p_1)\,C_1$, where $C_1$ is the expected reward of player $1$ when it continues, with $0$ if nobody quits. The rewards in $C_1$ and in $Q_1$ have absolute value at most $4$, and somebody other than player $1$ quits with probability at most $h$, so $|C_1|\le4h$ and $Q_1^\kappa\ge Q_1\ge-4h$; hence $F_1\ge-4h$. If $p_1=0$ then $F_1=C_1$. If $1\in M$, in particular if $p_1>0$, then $Q_1^\kappa\le0$ by Lemma~\ref{th:sign}, so $F_1\le4h$ and $|Q_1^\kappa|\le4h$. In general $Q_1^\kappa\le5h$, since no reward exceeds $5$. The other statements follow as in Lemma~\ref{f2:lem:onedate}.
\end{proof}

\begin{lemma}[A date with support $J$ after a date with support $\{0\}$]\label{th:zero}
Let $0\le\kappa\le9$ and let $(p,X,Y)$ be a stage of $G_\kappa$ with mark $J$, with $a\le1$, $c\le\frac25$, $(s,b,c)\ne(0,0,0)$ and $Y_0=0$. Then $5Y_1+2Y_3<0$.
\end{lemma}

\begin{proof}
$Y_0=A_0/D_0=0$ reads $4c=4s\,(1+c)+b\,(1+4c)+2sb$. Hence $s\le c$ and $b\le4c/(1+4c)\le\frac8{13}$. Now $D\,(5Y_1+2Y_3)=5(1+s)A_1^\kappa+2(1+c)A_3=C_0+a\,C_1$ with
\begin{align*}
C_0&=-b\,(1+s)(11+26c)-c\,(10+8s)+2s,\\
C_1&=-12+19b+23c+(5\kappa-16)\,bc+s\,\bigl(-28+19b+7c+(5\kappa-16)\,bc\bigr).
\end{align*}
Since $s\le c$, $C_0\le-11b-26bc-8c<0$. The coefficient of $s$ in $C_1$ is at most $-28+19b+7c+29bc<0$, so $C_1\le-12+19b+23c+29bc$ and $C_0+C_1\le-12+8b+15c+3bc\le-\frac{22}{65}$. As $0\le a\le1$, $C_0+aC_1\le\max\{C_0,C_0+C_1\}<0$.
\end{proof}

\begin{lemma}[Supports and the sign of the next value of player $1$]\label{th:alphabet}
Let $0\le\kappa<9$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item Lemma~\ref{lem:caps} holds for every stage of $G_\kappa$ whose next value lies in the box of Lemma~\ref{th:box}, in particular for every date of an equilibrium of $G_\kappa$.
\item In an equilibrium of $G_\kappa$, at a date where player $1$ and some other player are active, $Y_1<0$.
\item In an equilibrium of $G_\kappa$ the support of every date is empty or one of the nine sets of Lemma~\ref{lem:alphabet}.
\item In an equilibrium of $G_\kappa$, at every date where player $1$ is active, $X_1<0$.
\end{enumerate}
Consequently every stage of $G_\kappa$ with a mark $M\ni1$ that is a limit of dates with support $M$ of equilibria of $G_\kappa$ has $c\le\frac25$, $Y_1\le0$ and $X_1\le0$.
\end{lemma}

\begin{proof}
(i) Let $M$ be a mark of the stage. If $1\notin M$, or if $abc=0$, the stage is a stage of game 201/2 with mark $M$ by Lemma~\ref{th:enter}(ii), and Lemma~\ref{lem:caps} applies. Otherwise $M=J$ and $p_2>0$, and the bounds of Lemma~\ref{lem:caps}(i),(iii) follow from Lemma~\ref{th:caps}. (ii) By (i) the hypotheses of Lemma~\ref{th:sign} hold, and $Y_1=Q_1^\kappa$.

(iii) Section~\ref{f2:sec:alphabet} excludes the supports $\{3\}$, $\{2,3\}$, $\{1\}$, $\{2\}$, $\{1,2\}$ and $\{0\}$. A date with one of these supports, and every date with a support other than $J$, is a stage of game 201/2 with the same support. A date with support $J$ occurs in that section only as the next non-idle date after a date under examination, and through four properties: the caps of Lemma~\ref{lem:caps}, in particular $c\le\frac25$; the sign $Y_1<0$ (Lemma~\ref{f2:al:lem:signs}(i)); the bound $Y_1\le4$; and, in the case of the support $J$ in the proof of Lemma~\ref{f2:al:lem:exit}, the inequality $5Y_1+2Y_3<0$ for a value with $Y_0=0$. These are (i), (ii), Lemma~\ref{th:box} and Lemma~\ref{th:zero}. In the dates with support $\{0,2,3\}$ that follow a date with support $\{0\}$ (Lemmas~\ref{f2:al:lem:first} to~\ref{f2:al:lem:no0}, with the cover by $14{,}995$ boxes), player $1$ is inactive and enters through the equation $Y_1=N_1$ only, which is the same in both games.

(iv) Let player $1$ be active, so $X_1=H_1^\kappa$. If $a=0$, then $X_1=-c\,(5+6b)\le0$, and $X_1=0$ would mean $c=0$ and a support $\{1\}$ or $\{1,2\}$, which (iii) excludes. Let $a>0$ and suppose $X_1\ge0$. In \eqref{th:eq:H1} the factor of $-c$ is at least $5+a+6b-ab>0$, so $b\ge1$; then this factor is at least $6+5b+(1-a)(b-1)\ge11$, and $c\le2a\,(b-1)/11\le\frac2{33}a$ because $b\le\frac43$. Players $0$ and $2$ are active, so $X_0=H_0\ge3b-7c\ge3-\frac{14}{33}>2$ and
\[
X_2=H_2=-a\,(7+2c-s+cs)-s\,(6-2c)+3c\le-6a+3c<0 .
\]
Consider the next non-idle date; its current value is $X$. Player $0$ is not active there, because $Q_0\le2$ by Lemma~\ref{f2:b:lem:q0}. If player $1$ were not active either, then $Q_2=0$ at that date by \eqref{f2:eq:Q}, against $X_2<0$ and $X_2\ge Q_2$. So player $1$ is active there, by (iii) together with another player, and $X_1<0$ by (ii): a contradiction.

For the last statement: the bounds of Lemma~\ref{lem:caps}, the inequality $Q_1^\kappa\le0$ of Lemma~\ref{th:sign} and the inequality $X_1\le0$ of (iv) hold at the dates and are closed conditions, and $Y_1=Q_1^\kappa$ at the limit stage.
\end{proof}

The proof of (iv) is that of Lemma~\ref{f2:lem:sign1}(ii) with one line changed: the lower bound $11$ for the factor of $-c$, which for game 201/2 is $5+a+6b+8ab$.

\begin{lemma}[The set $K^*$]\label{th:corridor}
Let $0\le\kappa\le9$. Lemma~\ref{lem:corridor}\textup{(a),(b)} holds for the stages of $G_\kappa$, and for $\kappa<9$ Lemma~\ref{lem:corridor}\textup{(c)} holds for the equilibria of $G_\kappa$, with the same set $K^*=O\cup K_0\cup I_2$ and the same bound $T_K$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:corridor} considers stages with their supports, with $a,s\le1$ and $b,c\le\frac{37}{27}$. A stage of $G_\kappa$ whose support is not $J$ is a stage of game 201/2 with the same support. The support $J$ is excluded in three places: twice in Lemma~\ref{f2:k:lem:neg} and once for $X\in I_2$. We redo them; there $X_i=H_i$ for $i\ne1$, $X_1=H_1^\kappa$, and all odds are positive.

\emph{Lemma~\ref{f2:k:lem:neg}(i): $X_1$ or $X_2$ is negative.} We have
\[
H_1^\kappa+H_2=-9a-6s+as+2ab-2c-3ac+2sc-asc-6bc+(\kappa-8)\,abc .
\]
Here $as\le s$, $2ab\le\frac{74}{27}a$, $2sc\le\frac{74}{27}s$ and $(\kappa-8)abc\le bc$, so the sum is at most $-(9-\frac{74}{27})a-(5-\frac{74}{27})s-2c-5bc<0$.

\emph{Lemma~\ref{f2:k:lem:neg}(ii): $X_2+\frac35X_1<0$.} We have
\[
H_2+\tfrac35H_1^\kappa=-7a-6s+as-\tfrac65a\,(1-b)+c\,\Bigl(-\tfrac{13}5a+2s-as-\tfrac{18}5b+\tfrac{3\kappa-24}5\,ab\Bigr),
\]
and with $as\le a$, $\frac65ab\le\frac65\cdot\frac{37}{27}a$, $2sc\le\frac{74}{27}s$ and $\frac{3\kappa-24}5ab\le\frac35b$ this is at most $-(\frac{36}5-\frac{74}{45})a-(6-\frac{74}{27})s-3bc<0$.

\emph{$X\in I_2$.} There $X_2=0$, $-X_1\ge0$ and $X_3\ge-X_1$. From $0=H_2\le-6a-6s+5c$ we get $c\ge\frac65(a+s)$. In \eqref{th:eq:H1}, $2a\,(b-1)\le\frac{20}{27}a$, and the factor of $-c$ is at least $5+a+6b-ab\ge5$. So $-H_1^\kappa\ge5c-\frac{20}{27}a\ge\frac{142}{27}a+6s$. The coefficient $-(4-2a+3s-4as)$ of $b$ in $H_3$ is negative for $a,s\in[0,1]$, so $X_3=H_3<5a+3s<-X_1$: a contradiction.

Part (c) follows from (a) and (b) as in the appendix, since the dates of an equilibrium of $G_\kappa$ are stages of $G_\kappa$ that satisfy the hypotheses, by Lemma~\ref{th:box} and Lemma~\ref{th:alphabet}(i).
\end{proof}

\subsection{A date with all four players active as a receiver}\label{th:ss:recv}

Let $\Phi(y)=-y_1-y_2-y_3$, as in Section~\ref{sec:exact}, and let
\[
u(y_0,y_2,y_3)=\frac1{151}\sqrt{v^{\mathsf T}\Sigma_u\,v},\qquad v=(y_0,y_2,y_3)^{\mathsf T},\qquad
\Sigma_u=\begin{pmatrix}6873&6222&12365\\6222&6817&11990\\12365&11990&27507\end{pmatrix},
\]
the norm that Section~\ref{sec:exact} uses on runs of dates with support $\{0,2,3\}$; the matrix $\Sigma_u$ is positive definite.

\begin{lemma}[Computer-assisted in parts (i) and (iv)]\label{th:recv}
Let $0\le\kappa\le9$, and let $(p,X,Y)$ be a stage of $G_\kappa$ with support $J$ and with $a\le1$, $s\le1$, $b\le\frac43$, $c\le\frac25$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $\Phi(X)-\Phi(Y)\ge p_1+p_1p_2$.
\item If $a\le\frac34$, then $\Phi(X)\ge4a+3s\ge-Y_2$, $X_3\le5a+3s$, and therefore $\Phi(X)\ge\frac45X_3$ and $\Phi(X)\ge-Y_2+\max\{0,-Y_3\}$.
\item $Y_2<0$ and $-Y_2-\frac67Y_3>0$.
\item $\Phi(Y)\ge0$. If moreover $X_2\ge-\frac73$ and $Y_0\,(28+2Y_2)\le-3\,(5Y_2+7Y_3)$, then $\Phi(Y)\ge\frac9{10}\,u(Y_0,Y_2,Y_3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
All four players are active, so $Y_i=A_i/D_i$ and $X_i=H_i$ for $i\ne1$, $Y_1=A_1^\kappa/D_1$ and $X_1=H_1^\kappa$. Write $\Phi^\kappa$ for $\Phi$ evaluated with these values at fixed odds. By \eqref{th:eq:H1},
\begin{equation}\label{th:eq:mono}
\begin{gathered}
\Phi^\kappa(X)=\Phi^0(X)-\kappa\,abc,\qquad \Phi^\kappa(Y)=\Phi^0(Y)-\frac{\kappa\,abc}{D_1},\\
\bigl[\Phi(X)-\Phi(Y)\bigr]^\kappa=\bigl[\Phi(X)-\Phi(Y)\bigr]^0-\kappa\,abc\Bigl(1-\frac1{D_1}\Bigr).
\end{gathered}
\end{equation}
So at fixed odds $\Phi(Y)$ and $\Phi(X)-\Phi(Y)$ are nonincreasing in $\kappa$, while $Y_0$, $Y_2$, $Y_3$, $X_2$ and $u(Y_0,Y_2,Y_3)$ do not depend on $\kappa$. It therefore suffices to prove (i) and (iv) for $\kappa=9$.

(i) At $\kappa=9$ the inequality, multiplied by $D$, says that the polynomial
\[
P=\sum_{i=1}^{3}\bigl[(1+\omega_i)A_i^\kappa-D\,H_i^\kappa\bigr]-s\,(1+a)(1+b)(1+c)-sb\,(1+a)(1+c)
\]
is nonnegative on the box $[0,1]\times[0,1]\times[0,\frac43]\times[0,\frac25]$. The box is the union of four pieces, according to which of $a$, $s$, $\frac34b$, $\frac52c$ is largest; on the piece where it is the one of player $j$, that quantity is written as $r\in[0,1]$ and the three others as $r$ times numbers in $[0,1]$. In these coordinates $P=r^2\tilde P_j$ with a polynomial $\tilde P_j$, and a program verifies in rational arithmetic that all $162$ coefficients of $\tilde P_j$ in the Bernstein basis of $[0,1]^4$ are positive; the smallest are $\frac72$, $\frac52$, $\frac{64}9$ and $\frac8{25}$ for $j=0,1,2,3$. A polynomial with nonnegative Bernstein coefficients is nonnegative on the cube.

(ii) By \eqref{th:eq:H1} and \eqref{f2:eq:H},
\[
\Phi(X)=4a+3s+3as+b\,\bigl(4-4a+s\,(3-4a)+c\,(6+(8-\kappa)\,a)\bigr)+c\,\bigl(2+3a-s\,(2-a)\bigr).
\]
For $\kappa\le9$, $a\le\frac34$ and $s\le1$ both large brackets are nonnegative: $6+(8-\kappa)a\ge6-a>0$, and $2+3a-s\,(2-a)\ge4a$. So $\Phi(X)\ge4a+3s$. Next, $(4a+3s)D_2+A_2$ is a polynomial with nonnegative coefficients, so $-Y_2=-A_2/D_2\le4a+3s$. The coefficient of $b$ in $H_3$ is negative, so $X_3=H_3\le5a+3s\le\frac54(4a+3s)$. Finally, if $Y_3\ge0$ the last claim is $\Phi(X)\ge-Y_2$; if $Y_3<0$, then by (i) and Lemma~\ref{th:sign}, $\Phi(X)\ge\Phi(Y)=-Y_1-Y_2-Y_3\ge-Y_2-Y_3$.

(iii) Neither $Y_2$ nor $Y_3$ involves $\kappa$. By \eqref{f2:eq:A}, $A_2=-4a-2as-3ac-2asc-s\,(3-4c)<0$ because $c\le\frac25$; and the second inequality is the case of the support $J$ in the proof of Lemma~\ref{ex:cone}, which uses the polynomials of players $2$ and $3$ and $c\le\frac25$ only.

(iv) At $\kappa=9$. Let $N_i=(1+\omega_i)A_i^\kappa=D\,Y_i$ and $F=-N_1-N_2-N_3=D\,\Phi(Y)$. In the coordinates of (i), $F=r\tilde F_j$, and all Bernstein coefficients of $\tilde F_j$ on $[0,1]^4$ are nonnegative for each $j$; so $\Phi(Y)\ge0$. Given this, the second claim is equivalent to $G\ge0$, where
\[
G=151^2F^2-\tfrac{81}{100}\,(N_0,N_2,N_3)\,\Sigma_u\,(N_0,N_2,N_3)^{\mathsf T}=r^2\tilde G_j ,
\]
and the two hypotheses say that $g_1=-\frac73-H_2\le0$ and $g_2=N_0\,(28D+2N_2)+3\,(5N_2+7N_3)\,D\le0$. A program covers $[0,1]^4$, for each $j$, by boxes obtained by repeated bisection, such that on each box either all Bernstein coefficients of $\tilde G_j$ are nonnegative, or all those of $g_1$ are positive, or all those of $g_2$ are positive; in the last two cases the box contains no point that satisfies the hypotheses. The covers consist of $1$, $4$, $1$ and $11$ boxes for $j=0,1,2,3$, of which $0$, $1$, $0$ and $3$ are closed by $g_1$ or $g_2$. All arithmetic is rational. For $\kappa<9$, \eqref{th:eq:mono} gives $F^\kappa\ge F^9\ge0$ at the same odds, hence $G^\kappa\ge G^9$, and $g_1$, $g_2$ do not involve $\kappa$.
\end{proof}

The second hypothesis of (iv) holds at every date that follows a date with support $\{0,2,3\}$: if $(a,b,c)$ are the odds at that date, then by \eqref{f2:eq:H} its next value $X$, which is the current value of the date that follows, satisfies
\begin{equation}\label{th:eq:after023}
-3\,(5X_2+7X_3)-X_0\,(28+2X_2)=c\,\bigl(151-68a-(18-12a)\,b+(42-28a)\,c\bigr)\ge0 .
\end{equation}

\subsection{The statements of Section~\ref{sec:exact}, one by one}\label{th:ss:four}

Let $0\le\kappa<9$ and fix an equilibrium of $G_\kappa$. Section~\ref{sec:exact} works with the conditions at single dates. In its notation, with the odds $(a,f,g,h)$, the entry $r_1(J)$ occurs in three of the polynomials $\alpha_i$, $\beta_i$, $\theta_i$ and $\lambda$, and in the others not at all: it is the coefficient $-4$ of $agh$ in $\alpha_1$; it gives the coefficient $-8$ of $agh$ in $\theta_1=\alpha_1-\beta_1$; and it gives the coefficient $4$ of $afgh$ in the polynomial $\lambda$ of Lemma~\ref{ex:affine}. Every other polynomial of that section is formed from these. For $G_\kappa$ these three coefficients are $\kappa-4$, $\kappa-8$ and $4-\kappa$, and we write $\alpha_1^\kappa$, $\theta_1^\kappa$, $\lambda^\kappa$; nothing else changes. The three monomials vanish unless players $0$, $2$ and $3$ are all active. A proof of Section~\ref{sec:exact} can therefore involve the entry in the following ways only:
\begin{itemize}[leftmargin=2em,itemsep=1pt,topsep=3pt]
\item through the conditions $Y_1=\alpha_1/D_1$ and $Y_1'=\theta_1$ of the active player $1$, or through $\lambda$, at a date with support $J$;
\item through the conditions $Y_1\ge\alpha_1/D_1$ and $Y_1'\ge\theta_1$ of the inactive player $1$ at a date with support $\{0,2,3\}$;
\item through the three inputs from Appendix~\ref{app:f2}, one of which contains the bounds on the values.
\end{itemize}
The conditions of the second kind are necessary in $G_\kappa$ as well, because $\alpha_1^\kappa\ge\alpha_1$ and $\theta_1^\kappa\ge\theta_1$ (Lemma~\ref{th:enter}(i)). Every other step of Section~\ref{sec:exact} is a step about stages of game 201/2, again by Lemma~\ref{th:enter}(ii). Section~\ref{sec:exact} has $27$ numbered statements. We go through all of them.

\paragraph{Twenty statements whose proofs do not involve the entry.} For each of the following statements the proof given in Section~\ref{sec:exact} applies to $G_\kappa$ as it stands, once the statements that it cites are available for $G_\kappa$.
\begin{itemize}[leftmargin=2em,itemsep=1pt,topsep=3pt]
\item \emph{Lemma~\ref{ex:rows}.} Its proof uses Lemma~\ref{ex:in:caps}(a) and no property of the table of rewards; for $G_\kappa$ the lemma holds with $\alpha_1^\kappa$ and $\theta_1^\kappa$.
\item \emph{Lemma~\ref{ex:hazard}.} Its proof uses the values of player $0$ and the boundedness of the rewards.
\item \emph{Lemmas~\ref{ex:nint}, \ref{ex:recv}, \ref{ex:high}, \ref{ex:N} and~\ref{ex:C}, and Corollary~\ref{ex:p2io}.} They concern dates without player $2$. At these dates $g=0$, so that $\alpha_1$, $\theta_1$ and $\lambda$ do not contain the entry; this includes the relation \eqref{ex:eq:tau}. In the proof of Lemma~\ref{ex:C} the date before the $\mathcal C$-date is used as well: in part (b) it has $h=0$; in part (c) it has $f=0$, so that the monomial $afgh$ of $\lambda$ vanishes, and no polynomial of player $1$ is evaluated there.
\item \emph{Lemmas~\ref{ex:Tpos}, \ref{ex:succE}, \ref{ex:succA} and~\ref{ex:EC}, and Propositions~\ref{ex:run02}, \ref{ex:propA} and~\ref{ex:propB}.} They concern dates with support $\{0,2,3\}$ or in $\mathcal A$ and the dates next to them. No polynomial of player $1$ is evaluated in their proofs at a date with $agh>0$, and $\lambda$ is evaluated at dates with support in $\mathcal A$ only, where $h=0$. In Proposition~\ref{ex:run02} the support $J$ is one of the three possibilities left by the conclusion, and nothing is used of it; in the proof of Proposition~\ref{ex:propB} the condition of the inactive player $1$ is not used.
\item \emph{Lemma~\ref{ex:EEC}.} Player $1$ is inactive at the two dates with support $\{0,2,3\}$, and the proof uses the necessary conditions $Y_1\ge\theta_1$ and $Y_1'\ge\theta_1$ there, with $-\theta_1=2a(1-g)+h\,(5+a+6g+8ag)$. In $G_\kappa$ the conditions are $Y_1\ge\theta_1^\kappa$ and $Y_1'\ge\theta_1^\kappa$, which are stronger. The relation $Y_1=(\beta_1+Y_1')/D_1$ does not contain the entry, and the date with support in $\mathcal C$ has $g=0$. So the two covers by boxes of that proof serve for $G_\kappa$.
\item \emph{Lemmas~\ref{ex:sign} and~\ref{ex:cone}.} At the dates with support in $\mathcal R$ their proofs use the polynomials $\alpha_2$ and $\alpha_3$ and the bound $h\le\frac25$ of Lemma~\ref{ex:caps2}(ii), for which see (S4). At the dates with support $\{0,2,3\}$ they use the conditions of players $0$, $2$ and $3$, and at all other dates one of $a$, $g$, $h$ is zero.
\item \emph{Lemma~\ref{ex:blocks} and Proposition~\ref{ex:block}.} Their proofs evaluate no polynomial of the table. They combine the statements above and below; of a date with support in $\mathcal R$ they use Propositions~\ref{ex:propC}(e) and~\ref{ex:propD}, and the identity $1-\Xi=1/D$ holds for all odds.
\end{itemize}

\paragraph{Seven statements that involve the entry.}
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3em,itemsep=2pt,topsep=3pt]
\item \emph{Proposition~\ref{ex:in:f2}}, the divergence of $\sum_tp_1(t)p_2(t)$. For $G_\kappa$ it is the subject of Section~\ref{th:ss:app}.
\item \emph{Lemma~\ref{ex:in:caps}.} Part (a) is Lemma~\ref{th:nocert}, with $Q_1^\kappa$ in place of $Q_1$; this is the only statement that needs $\kappa<9$. Part (b) is Lemma~\ref{th:box}; the bound $Y_1\le4$ needs the argument given there, because $r_1(J)$ may exceed $4$. Part (c) is Lemma~\ref{th:alphabet}(i), which at a date with support $J$ rests on Lemma~\ref{th:caps}.
\item \emph{Lemma~\ref{ex:in:alphabet}.} For $G_\kappa$ it is Lemma~\ref{th:alphabet}(iii).
\item \emph{Lemma~\ref{ex:caps2}.} Parts (i), (iii) and (iv) use $\theta_3$, $\theta_0$ and $\theta_2$ and do not involve the entry. Part (ii) says that $h\le\frac25$ if players $1$ and $3$ are both active; its proof uses that $-\theta_1$ is increasing in $h$ and at least $2$ at $h=\frac25$. At a support other than $J$ nothing changes, since $a=0$ or $g=0$ there. At $J$ the bound is Lemma~\ref{th:caps}; given $a\le1$ one also has directly that $-\theta_1^\kappa$ is increasing in $h$, its derivative being $5+a+6g+(8-\kappa)\,ag\ge5$, and that at $h=\frac25$ it equals $2+\frac{12}5(a+g-ag)+\frac{2\,(9-\kappa)}5ag\ge2$. Part (v) says that $a\le\frac{53}{117}$ at every $\mathcal R$-date, the dates with support $J$ included. Its proof uses the polynomial $\theta_2$, which does not contain the entry, and part (ii); so it holds for $G_\kappa$ with the same proof, and at a date with support $J$ it is also the third bound of Lemma~\ref{th:caps}.
\item \emph{Lemma~\ref{ex:affine}}, the identity $D\,\Phi=\Phi'+\lambda$. Its proof uses no property of the table, so for $G_\kappa$ the identity holds with $\lambda^\kappa=\lambda-\kappa\,afgh$. Hence $\lambda^\kappa=\lambda$ at every date whose support is not $J$. Section~\ref{sec:exact} uses the identity at a date with support $J$ in one place only, the proof of Proposition~\ref{ex:propD}; see (S7).
\item \emph{Proposition~\ref{ex:propC}.} Parts (a) to (d) concern dates with support $\{0,2,3\}$. There $f=0$, so that the monomial $afgh$ of $\lambda$ vanishes, and the proofs use no polynomial of player $1$. In part (e) the date $t_2$ after the run enters through its values $Y_0$, $Y_2$, $Y_3$ if its support is $\{0,2\}$ or $\{0,1,2\}$, and with $a=0$ if its support is $\{1,2,3\}$; nothing changes in these cases. If the support of $t_2$ is $J$, part (e) states that $\Phi\ge\frac9{10}u(Y_0,Y_2,Y_3)$ at $t_2$, and its proof by a program uses $\alpha_1$. For $G_\kappa$ this statement is Lemma~\ref{th:recv}(iv): the hypothesis $X_2\ge-\frac73$ is Lemma~\ref{th:box}, the hypothesis on $Y_0$ is part (d), that is \eqref{th:eq:after023}, and the bounds on the odds are Lemma~\ref{th:alphabet}(i).
\item \emph{Proposition~\ref{ex:propD}.} At a date with support $\{1,2,3\}$ nothing changes, because $a=0$. At a date with support $J$ the proposition makes four statements, and the proof of the one on $\Phi'-\Phi$ uses $\lambda$ and $\theta_1$ through a program. For $G_\kappa$: $T>0$ is Lemma~\ref{th:recv}(iii); $\Phi'-\Phi\ge p_1p_2$ follows from Lemma~\ref{th:recv}(i), which gives $p_1+p_1p_2$; and $\Phi'\ge F$ and $\Phi'\ge\frac45W'$ are Lemma~\ref{th:recv}(ii), whose hypothesis $a\le\frac34$ holds because $a\le\frac{53}{117}$ by Lemma~\ref{th:caps}. In the letters of Section~\ref{sec:exact}, the display \eqref{ex:eq:PhiR} holds for $G_\kappa$ with $(8-\kappa)\,ag$ in place of $8ag$, and the bracket after $h$ is then equal to $(2-a)(1-f)+4a+g\,(6+(8-\kappa)\,a)$, which is at least $4a$ for $\kappa\le9$.
\end{enumerate}

The proof of Theorem~\ref{thm:exact} at the end of Section~\ref{ex:ss:main} uses, besides Proposition~\ref{ex:block} and Proposition~\ref{ex:in:f2}, only the bound $|\Phi|\le12$, which holds for $G_\kappa$ by Lemma~\ref{th:box}. So all statements of Section~\ref{sec:exact} other than Proposition~\ref{ex:in:f2} hold for $G_\kappa$, with the same constants; in particular the constant $e^{-176100}$ of Proposition~\ref{ex:block} is unchanged.

\subsection{The statements of Appendix~\ref{app:f2}, section by section}\label{th:ss:app}

Appendix~\ref{app:f2} proves Proposition~\ref{f2:prop:uniform}, and with it Proposition~\ref{prop:f2}, by contradiction: from intervals of dates of equilibria on which the sum of $p_1p_2$ tends to zero while the hazard adds up to more and more, it builds an equilibrium in which players $1$ and $2$ are never active at the same date (Theorem~\ref{f2:thm:transfer}), and it shows that there is none (Proposition~\ref{f2:prop:noavoid}). Let $0\le\kappa<9$, and run the construction for intervals of dates of equilibria of $G_\kappa$. In the notation of the appendix the entry $r_1(J)$ is the coefficient of $abc$ in $A_1$, it contributes to the coefficient of $abc$ in $H_1$ and to that of $p_0p_2p_3$ in $Q_1$, and it is one of the rewards that are bounded by $4$ in absolute value. We go through the sections of the appendix and name every statement whose proof uses the equation of a player $1$ of the mark at a stage with $abc>0$, the bound $4$ for $r_1(J)$, or the examination of the dates with a player who quits with probability one. All other statements are named with the reason why they do not.

\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=3em,itemsep=2pt,topsep=3pt]
\item \emph{The conditions at one date and the bounds} (Sections~\ref{f2:sec:setup} and~\ref{f2:sec:found}). Definition~\ref{f2:def:stage} is replaced by the definition of a stage of $G_\kappa$ in Section~\ref{th:ss:enter}. Lemma~\ref{f2:lem:onedate} uses the bound $4$ for all rewards; for $G_\kappa$ it is Lemma~\ref{th:onedate}, whose hypotheses hold at the dates of an equilibrium and, being closed, at the limits of dates. The appendix uses Lemma~\ref{f2:lem:onedate} through $Y=F+(1-h)X$, $|X_i-Y_i|\le8h$, $Y_i\ge-4h$, and $|Y_i|\le4h$ for the players of a mark; Lemma~\ref{th:onedate} gives all of these. Lemma~\ref{f2:b:lem:plans} uses no property of the table. Lemma~\ref{f2:lem:nocert} is Lemma~\ref{th:nocert}, Lemma~\ref{f2:lem:box} is Lemma~\ref{th:box}, and Lemma~\ref{f2:lem:hazard}, whose proof also uses the bound $4$, is the last statement of Lemma~\ref{th:nocert}. Lemma~\ref{lem:caps}, with Remark~\ref{f2:b:rem:used} on its proof, reads the bound $c\le\frac25$ off the equation $X_1=H_1$; for $G_\kappa$ it is Lemma~\ref{th:alphabet}(i), which rests on Lemma~\ref{th:caps}. Lemma~\ref{f2:b:lem:cur1} is replaced by Lemma~\ref{th:sign}, which needs $p_3\le\frac27$; this holds wherever the appendix applies Lemma~\ref{f2:b:lem:cur1}, namely to a player $1$ of a mark. Lemma~\ref{f2:b:lem:q0} concerns player $0$.
\item \emph{The supports} (Section~\ref{f2:sec:alphabet}). Lemma~\ref{lem:alphabet} is Lemma~\ref{th:alphabet}(iii), and its proof there says how each statement of the section is used. In short: the dates examined in Lemmas~\ref{f2:al:lem:no3} to~\ref{f2:al:lem:no0}, in Corollaries~\ref{f2:al:cor:ledger} and~\ref{f2:al:cor:stay} and in Definition~\ref{f2:al:def:chain} have the supports $\{3\}$, $\{2,3\}$, $\{1\}$, $\{2\}$, $\{1,2\}$, $\{0\}$, $\{0,2\}$ and $\{0,2,3\}$; they are stages of game 201/2 with the same support, and at the support $\{0,2,3\}$ player $1$ enters through $Y_1=N_1$ only, also in the cover by boxes of Lemma~\ref{f2:al:lem:cover}. A date with support $J$ occurs as the next non-idle date. It is excluded there by the sign $Y_1<0$ of Lemma~\ref{f2:al:lem:signs}(i), which for $G_\kappa$ is Lemma~\ref{th:alphabet}(ii), except in the proof of Lemma~\ref{f2:al:lem:exit}, where its equations are used; that case is Lemma~\ref{th:zero}. Parts (ii) to (iv) of Lemma~\ref{f2:al:lem:signs} use the polynomials of players $0$, $2$, $3$ and the caps, and the proof of Lemma~\ref{f2:al:lem:no0} uses the bound $X_1\le4$ of Lemma~\ref{th:box}.
\item \emph{The set $K^*$} (Section~\ref{f2:sec:corridor}). Lemma~\ref{lem:corridor} is Lemma~\ref{th:corridor}. A stage with support $J$ occurs in the proofs of Lemma~\ref{f2:k:lem:neg}(i),(ii) and of Lemma~\ref{f2:k:lem:pred}(iii), through the polynomial $H_1$ with $abc>0$; the proof of Lemma~\ref{th:corridor} redoes these three places. Definition~\ref{f2:def:Kstar}, Remarks~\ref{f2:k:rem:interior} and~\ref{f2:k:rem:example} and Lemmas~\ref{f2:k:lem:joint}, \ref{f2:k:lem:drift}, \ref{f2:k:lem:orth} and~\ref{f2:k:lem:interval} concern sets of values and stages whose support is not $J$; such a stage of $G_\kappa$ is a stage of game 201/2 with the same support.
\item \emph{Blocks and the clock limit} (Sections~\ref{f2:sec:blocks} and~\ref{f2:sec:clock}). Definition~\ref{f2:def:block} and Lemma~\ref{f2:lem:trim} use Lemma~\ref{lem:corridor}, the bound $1-h\ge\varrho$ and Lemma~\ref{f2:lem:hazard}, all available by (A1) and (A3). Lemma~\ref{f2:c:lem:clock}(iii) uses the bound $4$ for the rewards: by Lemma~\ref{th:onedate}, $|F_i|\le4h$ at every date of an equilibrium of $G_\kappa$, and $|Y_i|\le4$ by Lemma~\ref{th:box}; so the functions $W$ of Definition~\ref{f2:def:clock} are $4$-Lipschitz as before. Proposition~\ref{f2:prop:limit} then holds with the same proof: its limit cells carry stages of $G_\kappa$ with their marks, and the lemmas quoted in~\ref{f2:c:L2} are Lemmas~\ref{th:box}, \ref{th:alphabet}(i) and~\ref{th:onedate}. In~\ref{f2:c:L4} the rewards are those of $G_\kappa$. The proof of Proposition~\ref{f2:prop:dust} uses~\ref{f2:c:L4} at a point where $\alpha_S=0$ for every set $S$ with at least two players, so that only the rewards $r_i(\{j\})$ occur in it. On a limit cell $\alpha_J=q_J(p_k)/h(p_k)=0$, because $p_1p_2=0$ there by~\ref{f2:c:L5}. So $r_1(J)$ does not occur in the derivative of $W$ at almost every point of $(0,1)$. Lemmas~\ref{f2:lem:outside}, \ref{f2:lem:pin} and~\ref{f2:lem:lift} take their constants from Lemma~\ref{f2:lem:onedate}, hence from Lemma~\ref{th:onedate}. Remarks~\ref{f2:c:rem:notprofile}, \ref{f2:c:rem:late} and~\ref{f2:c:rem:collar} contain no computation.
\item \emph{Player $1$ in the limit} (Section~\ref{f2:sec:proj}). Lemma~\ref{f2:lem:sign1} uses $Y_1=Q_1$ and $X_1=H_1$ at dates at which players $0$ and $2$ may be active together with player $3$; for $G_\kappa$ its two parts are Lemma~\ref{th:alphabet}(ii) and~(iv). For a limit cell whose mark contains player $1$ the appendix uses three facts: $c\le\frac25$, from Lemma~\ref{lem:caps}(iii) through~\ref{f2:c:L2}; $Y_1\le0$, with strict inequality if another player has positive probability, from Lemma~\ref{f2:b:lem:cur1}; and $X_1\le0$, from Lemma~\ref{f2:lem:sign1}. For $G_\kappa$ the three facts are the last statement of Lemma~\ref{th:alphabet}, and the strict inequality is Lemma~\ref{th:sign}. Lemma~\ref{f2:lem:closed} uses $Q_2$, $Q_3$, $H_2$, $H_3$ and the caps. Corollary~\ref{f2:cor:reduce} uses~\ref{f2:c:L5}, Lemma~\ref{f2:lem:closed} and the equations of players $2$ and $3$. Its reduced mark $m'_k$ is contained in the mark and contains the support, and either $1\notin m'_k$, or $2\notin m'_k$ and then $p_2=0$; so by Lemma~\ref{th:enter}(ii) the stage of every limit cell is a stage of game 201/2 with mark $m'_k$. Lemma~\ref{f2:lem:mono} uses no reward.
\item \emph{Accumulation of limit cells} (Sections~\ref{f2:sec:walls} and~\ref{f2:sec:zero}). In a limit cell $sb=0$. The equation of a player $1$ of the mark is used in these two sections at cells with $abc=0$ only: for the marks $\{0,1\}$, $\{1,3\}$, $\{0,1,3\}$, $\{0,1,2\}$ and $\{1,2,3\}$ one of the players $0$, $2$, $3$ is outside the mark, and for the mark $J$ it is used in the proof of Lemma~\ref{f2:w:lem:endzero1} when $s>0$, so that $b=0$. A cell with mark $J$ and $s=0$ is treated in that proof by Lemma~\ref{f2:w:lem:elim}, which uses $H_0$, $H_2$, $H_3$. Besides this, Section~\ref{f2:sec:walls} uses of a player $1$ of the mark the inequality $X_1\le0$ of (A5), in Lemma~\ref{f2:w:lem:endpos1}. Lemma~\ref{f2:lem:strict} concerns a stage with $p_1p_2=0$ and uses it through its support; such a stage of $G_\kappa$ is a stage of game 201/2 with the same support, by Lemma~\ref{th:enter}(ii). Definition~\ref{f2:def:acc} and Lemma~\ref{f2:lem:acc} use the facts of (A4). Lemmas~\ref{f2:w:lem:late} and~\ref{f2:w:lem:succ} concern limit cells with the marks $\{0,1\}$, $\{1,3\}$ and $\{0,3\}$ and their dates of origin. In the proof of Proposition~\ref{f2:prop:nonzero} the limit cells of a window have their marks contained in the set $Z(x)$ of the zero coordinates of a nonzero value $V(x)$, which is not $J$, and a limit cell that ends at $x$ is treated by Lemmas~\ref{f2:w:lem:endpos1} and~\ref{f2:w:lem:endzero1}; the derivative $W'=-F(p_k)/h(p_k)$ on a limit cell does not contain $r_1(J)$, because $q_J(p_k)=0$. Section~\ref{f2:sec:zero}, from Lemma~\ref{f2:lem:noabut} to Corollary~\ref{f2:z:cor:zero}, works with the reduced marks alone (Definition~\ref{f2:z:def:small}), that is, with stages of game 201/2 by (A5), and with the facts of (A4). The bound $|r_i(S)|\le4$ in the proof of Lemma~\ref{f2:z:lem:scale} is applied to the sets $S$ that have positive weight in a limit cell, and $J$ is not one of them. So both sections apply as they stand.
\item \emph{The equilibrium read off the limit} (Section~\ref{f2:sec:real}). Theorem~\ref{f2:thm:noacc} and Lemma~\ref{f2:r:lem:chain} use Sections~\ref{f2:sec:clock} to~\ref{f2:sec:zero} and no reward. Lemma~\ref{f2:r:lem:stages} is a statement about game 201/2 and is used as it stands. Indeed the stage of a limit cell is a stage of $G_\kappa$ with $p_1p_2=0$; it satisfies $Y_1\ge Q_1^\kappa\ge Q_1$, and if $p_1>0$ then $p_2=0$ and $Y_1=Q_1^\kappa=Q_1$; so it is a stage of game 201/2 in the sense of Definition~\ref{f2:def:stage}. Its values lie in the box of Lemma~\ref{th:box}. Hence the proof of Proposition~\ref{f2:prop:real} shows that the profile of a chain of limit cells is an equilibrium of game 201/2, and Theorem~\ref{f2:thm:transfer} holds in this form: if its hypothesis is satisfied by equilibria of $G_\kappa$, then there is an equilibrium of game 201/2 with $p_1(t)\,p_2(t)=0$ at every date. Remark~\ref{f2:r:rem:after} is not needed.
\item \emph{No equilibrium avoids the pair} (Sections~\ref{f2:sec:avoid} to~\ref{f2:sec:noavoid}). All statements of these sections, from Definition~\ref{f2:def:avoiding} to Lemma~\ref{f2:p:lem:tiling}, are statements about equilibria of game 201/2. They are used through Proposition~\ref{f2:prop:noavoid} alone, which is applied to the equilibrium of game 201/2 obtained in (A7); nothing in them has to be proved for $G_\kappa$. The proofs of Section~\ref{f2:sec:end} then apply: that of Proposition~\ref{f2:prop:uniform} uses Theorem~\ref{f2:thm:transfer} in the form of (A7) and Proposition~\ref{f2:prop:noavoid}, and that of Proposition~\ref{prop:f2} uses Proposition~\ref{f2:prop:uniform}, Lemma~\ref{f2:lem:hazard} and the bound $1-h\ge\varrho$. Remark~\ref{f2:r:rem:quant} is not needed.
\end{enumerate}

Hence Propositions~\ref{f2:prop:uniform} and~\ref{prop:f2} hold for $G_\kappa$, for each fixed $\kappa\in[0,9)$. The constants $C$ and $d$ of Proposition~\ref{f2:prop:uniform} may depend on $\kappa$; nothing uniform in $\kappa$ is needed, since the argument is applied to one game at a time.

\subsection{Proof of Theorem~\ref{thm:threshold}}\label{th:ss:proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Part (a) is Proposition~\ref{th:exist}. For part (b), let $0\le\kappa<9$ and suppose that $G_\kappa$ has an equilibrium. By Section~\ref{th:ss:app}, $\sum_tp_1(t)p_2(t)=\infty$. By Section~\ref{th:ss:four}, the statements of Section~\ref{sec:exact} hold for $G_\kappa$ with the same constants, and its final argument applies: over each of its blocks of dates $\Phi$ increases by at least $e^{-176100}$ times the sum of $p_1p_2$ over the block, while $|\Phi|\le12$. This is a contradiction.
\end{proof}

\begin{remark}[Where $9$ comes from, and what is computer-assisted]\label{th:rem}
The number $9$ enters through the case $\Gamma=\{0,1\}$ of Lemma~\ref{th:nocert} and nowhere else: for $\kappa\ge9$ the equilibrium is a single date with two players who quit with probability one, and for $\kappa<9$ no date of an equilibrium has such a player. All other statements of Sections~\ref{th:ss:dates} to~\ref{th:ss:app} are proved for $0\le\kappa\le9$; they are statements about dates with all $p_i<1$ and do not exclude the equilibrium of $G_9$, which has no such date. The computer-assisted steps of this section are the three polynomial inequalities of Lemma~\ref{th:recv} at $\kappa=9$, one in (i) and two in (iv). The polynomial identities displayed in this section, the corner values and the enumeration of the $65$ patterns were also verified by a program in exact arithmetic (Appendix~\ref{app:code}), but they can be checked by hand. Part (b) depends in addition on every computer-assisted step of the proof of Theorem~\ref{thm:exact}. Nothing is proved here for $\kappa<0$: lowering the entry weakens the condition on player $1$ at the dates with support $\{0,2,3\}$, and Lemma~\ref{th:enter}(ii) is no longer available.
\end{remark}

\section{The approximate profiles}\label{sec:positive}

This section defines the profiles $\sigma_{N,h}$ of Theorem~\ref{thm:approx} and proves the bound on their regret. That game 201/2 has $\varepsilon$-equilibria for every $\varepsilon>0$, and periodic ones, is not claimed as new: it follows from Propositions~2.2 to~2.4 of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) and from Theorem~4 of \hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}), once the finite conditions described in Section~\ref{sec:lit} are verified. What is proved here is that one explicit family of periodic profiles has regret at most $4h+40(2/5)^N$ at every phase, with the period stated in Theorem~\ref{thm:approx}. The result is Proposition~\ref{po:main}; it is slightly more general than the theorem, because it also covers rational values of the parameter, and slightly sharper.

The profiles are obtained from a cycle of values in $\R^4$. Read backwards in time, the cycle starts at a vector $Z$, passes two dates at which only player $0$ is active, one date with support $\{0,1,3\}$ and then infinitely many dates with support $\{1,3\}$ whose quit probabilities decrease geometrically and whose values converge to a vector $B$; from $Z$, forwards in time, three stretches on which a single player quits lead back to $B$. With infinitely many dates and no earliest one, the cycle is not a profile. The profile $\sigma_{N,h}$ keeps $N$ of the dates with support $\{1,3\}$ and divides each stretch into dates at which one player quits with probability at most $h$.

Supports and quitting sets are written as sets of players. Vectors in $\R^4$ are indexed by the players $0,1,2,3$, and for $V\in\R^4$ we write $\|V\|=\max_i|V_i|$. The symbols $d$, $q$, $t$, $w$, $v$, $y$ and the capital letters $A,B,C,T,X,Z$ are those of the construction and are used in this section only; $Y$, $Q$, $N$ and $\omega$ keep the meaning of Section~\ref{sec:game}.

\subsection{One-date equilibria}\label{po:onedate}

Let $p=(p_0,p_1,p_2,p_3)\in[0,1)^4$ be the quit probabilities of one date, and let $\Prm_{-i}(S)$ be the probability that exactly the opponents in $S$ quit, as in Section~\ref{sec:game}. For a player $i$ put
\[
Q_i(p)=\sum_{S\subseteq J\setminus\{i\}}\Prm_{-i}(S)\,r_i(S\cup\{i\}),\qquad
\mu_i(p)=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}\Prm_{-i}(S)\,r_i(S),\qquad
\lambda_i(p)=\prod_{j\ne i}(1-p_j).
\]
These are the payoff to $i$ from quitting at the date, the expected reward that $i$ collects at the date from its opponents' quitting when it continues, and the probability that all opponents continue; the notation is that of Section~7 of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}). Let also $s(p)=\prod_j(1-p_j)$ be the probability that nobody quits. Since $|r_i(S)|\le4$,
\begin{equation}\label{po:eq:bd}
|\mu_i(p)|\le4\bigl(1-\lambda_i(p)\bigr),\qquad |Q_i(p)|\le4 .
\end{equation}

\begin{definition}\label{po:def}
Let $X\in\R^4$. The pair $(p,X)$ is a \emph{one-date equilibrium with continuation $X$} if, for every player $i$,
\[
Q_i(p)\le\mu_i(p)+\lambda_i(p)X_i ,\qquad\text{with equality if }p_i>0 .
\]
Its \emph{value} is the vector $Y$ with $Y_i=\mu_i(p)+\lambda_i(p)X_i$.
\end{definition}

So $p$ is a Nash equilibrium of the game that lasts one date and pays $X$ if nobody quits, and $Y$ is its payoff: $Y_i=p_iQ_i(p)+(1-p_i)\bigl(\mu_i(p)+\lambda_i(p)X_i\bigr)$ because the two terms are equal when $p_i>0$. In particular
\begin{equation}\label{po:eq:conv}
Y=\sum_{S\ne\emptyset}\Prm(S)\,r(S)+s(p)\,X ,
\end{equation}
where $\Prm(S)$ is the probability that exactly the set $S$ quits and $r(S)=(r_i(S))_i$: the value is a convex combination of reward vectors and of $X$. With the odds $\omega_j=p_j/(1-p_j)$ and $\omega^S=\prod_{j\in S}\omega_j$, define the polynomials
\[
H_i(\omega)=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}\omega^S\,\bigl[r_i(S\cup\{i\})-r_i(S)\bigr].
\]
Dividing by $\lambda_i(p)$ and using $r_i(\{i\})=0$ gives $Q_i(p)-\mu_i(p)-\lambda_i(p)X_i=\lambda_i(p)\bigl(H_i(\omega)-X_i\bigr)$. Hence
\begin{equation}\label{po:eq:H}
(p,X)\text{ is a one-date equilibrium}\iff X_i\ge H_i(\omega)\text{ for all }i,\text{ with equality if }p_i>0 .
\end{equation}
This is the form of the one-date conditions used in Section~\ref{sec:exact}. From Table~\ref{tab:game}, on the three supports that occur in this section the polynomials are as follows, where odds of inactive players are zero and are omitted.
\begin{align}
&\text{support }\{0\}: && H_0=0,\quad H_1=-2\omega_0,\quad H_2=-7\omega_0,\quad H_3=5\omega_0;\label{po:eq:H0}\\
&\text{support }\{1,3\}: && H_1=-5\omega_3,\quad H_3=3\omega_1,\notag\\
& && H_0=5\omega_1-7\omega_3+6\omega_1\omega_3,\quad H_2=-6\omega_1+3\omega_3+2\omega_1\omega_3;\label{po:eq:H13}\\
&\text{support }\{0,1,3\}: && H_0=5\omega_1-7\omega_3+6\omega_1\omega_3,\quad H_1=-2\omega_0-5\omega_3-\omega_0\omega_3,\notag\\
& && H_3=5\omega_0+3\omega_1-4\omega_0\omega_1,\notag\\
& && H_2=-7\omega_0-6\omega_1+3\omega_3+\omega_0\omega_1-2\omega_0\omega_3+2\omega_1\omega_3-\omega_0\omega_1\omega_3 .\label{po:eq:H013}
\end{align}
For example, in \eqref{po:eq:H13} the coefficient of $\omega_1$ in $H_3$ is $r_3(\{1,3\})-r_3(\{1\})=1-(-2)=3$.

\subsection{The parameter}\label{po:param}

Let
\[
d_-=\frac{17701336629949856211112703}{6044629098073145873530880000},\qquad
d_+=\frac{35402673259899712422225407}{12089258196146291747061760000},
\]
and $I=[d_-,d_+]$. Both numbers equal $0.0029284404953138537257194\ldots$, and $d_+-d_-<10^{-28}$. For $d\in I$ define, in this order,
\begin{align}
&E=30-30d-12d^2,\qquad q=\frac{83d-11d^2}{E},\qquad y=\frac{3q}{1-q},\notag\\
&\alpha_0=\frac{4d(15d+2)}{E},\qquad \alpha_1=\frac{7d}{5+6d},\qquad \alpha_3=d,\label{po:eq:par1}\\
&c_0=\frac{4\alpha_1-4\alpha_3+4\alpha_1\alpha_3}{(1+\alpha_1)(1+\alpha_3)},\quad
t=\frac{4\alpha_0+2\alpha_3-3\alpha_0\alpha_3}{(1+\alpha_0)(1+\alpha_3)},\quad
w=\frac{4\alpha_0+\alpha_1-4\alpha_0\alpha_1}{(1+\alpha_0)(1+\alpha_1)},\notag\\
&F_0=c_0+t-\frac w2-\frac{tw}{26},\qquad \Sigma=\frac{6}{(3+t)(2+w)},\qquad A=\Sigma F_0,\qquad
v=\frac{3y-3A+4Ay}{1-3A},\label{po:eq:par2}\\
&x_2=3q+(1-q)v,\notag\\
&c_2=\frac{x_2+3\alpha_0+3\alpha_1-3\alpha_3-3\alpha_0\alpha_1-\alpha_0\alpha_3+2\alpha_1\alpha_3-\alpha_0\alpha_1\alpha_3}{(1+\alpha_0)(1+\alpha_1)(1+\alpha_3)},\notag\\
&F_2=c_2-t+\frac{3w}2+\frac{3tw}{26},\qquad B_2=\Sigma F_2,\qquad
\rho(d)=B_2-\frac{3(v+y)}{3-3v-4y},\label{po:eq:par3}\\
&z_0=\frac v3,\qquad z_2=\frac{v+3y}{3-v},\qquad z_3=\frac{v+y}{3-2v-3y}.\label{po:eq:par4}
\end{align}
All of these are rational functions of $d$ with rational coefficients. The numbers $\alpha_0,\alpha_1,\alpha_3$ will be the odds of players $0,1,3$ at the date with support $\{0,1,3\}$, and $z_0,z_2,z_3$ the total probabilities with which players $0$, $2$, $3$ quit on their stretches. The function $\rho$ measures the failure of the cycle to close.

\begin{lemma}[Computer-assisted]\label{po:num}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=2pt]
\item For every $d\in I$ all denominators in \eqref{po:eq:par1}--\eqref{po:eq:par4} are positive, and
\begin{gather*}
0<q<\tfrac1{100},\qquad 0<\alpha_0,\alpha_1,\alpha_3<\tfrac1{100},\qquad 0<t<\tfrac1{100},\qquad 0<w<\tfrac1{100},\\
F_0>0,\qquad F_2>0,\qquad 0<A<\tfrac13,\qquad A-\tfrac{7w}{6}-\tfrac{47tw}{130}>0,\qquad B_2-\tfrac{97tw}{390}>0,\\
x_2-H_2(\alpha)>0,\qquad v>0,\qquad 3y-v>0,\qquad 3-3v-4y>0,\\
0<z_j<\tfrac1{20}\ \ (j=0,2,3),\qquad \sum_{j\in\{0,2,3\}}\frac{z_j}{1-z_j}<\frac1{11},
\end{gather*}
where $H_2(\alpha)$ is the last polynomial of \eqref{po:eq:H013} at $\omega=(\alpha_0,\alpha_1,0,\alpha_3)$. Moreover the four vectors $(0,0,v,y)$, $(0,-2q,x_2,2q)$, $(c_0,-t,c_2,w)$ and $(A,0,B_2,0)$ lie in $[-\frac1{10},\frac1{10}]^4$.
\item For every $d\in I$ and every player $i$, with $p_j=\alpha_j/(1+\alpha_j)$ for $j\in\{0,1,3\}$ and $p_2=0$,
\[
1-\prod_{j\ne i}(1-p_j)>\frac1{300}.
\]
\item $\rho(d_-)>0>\rho(d_+)$, and $|\rho(d)|<10^{-24}$ for every $d\in I$.
\item As rational functions, $\rho(d)=-3\,d\,P(d)/\bigl(13\,\Pi(d)\bigr)$, where $\Pi$ is a polynomial with integer coefficients of degree $14$ without zero in $[0,\frac1{100}]$ and
\begin{align*}
P(d)={}&65237785819200\,d^{13}-274677433043760\,d^{12}+323916628220784\,d^{11}\\
&-511740274303848\,d^{10}-361592360374326\,d^{9}-600457399980617\,d^{8}\\
&-569119270540676\,d^{7}-1171772890874094\,d^{6}-570601461531440\,d^{5}\\
&-524405124722100\,d^{4}-257028671815500\,d^{3}-116314820066250\,d^{2}\\
&-16967425556250\,d+50692078125 .
\end{align*}
The polynomial $P$ is irreducible over the rationals and has exactly one zero in $(0,\frac1{100})$; this zero lies in the interior of $I$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are finite computations with rational numbers, and they are the computer-assisted part of this section. For (a), (b) and the second half of (c) the expressions are evaluated in interval arithmetic with rational endpoints on the single interval $I$; since $I$ is very short, the resulting enclosures are short, and each inequality holds for the whole enclosure. For instance the enclosures give $t=0.00901786\ldots$, $w=0.00723865\ldots$, $A-\frac{7w}6-\frac{47tw}{130}=0.00150446\ldots$, $B_2-\frac{97tw}{390}=0.0767525\ldots$, $x_2-H_2(\alpha)=0.0914451\ldots$, $\sum_jz_j/(1-z_j)=0.0835000\ldots$, the four numbers in (b) are $0.0069768$, $0.0037173$, $0.0077710$ and $0.0048654$ to seven places, and $\rho(I)\subset(-8\cdot10^{-27},8\cdot10^{-27})$. The former half of (c) is an evaluation at two rational points: $\rho(d_-)=1.5798\ldots\cdot10^{-28}$ and $\rho(d_+)=-9.4606\ldots\cdot10^{-29}$. For (d), the quotient is put on a common denominator and the numerator is factored; the zeros of $P$ and of $\Pi$ in an interval with rational endpoints are counted by Sturm's theorem. Appendix~\ref{app:code} lists the programs.
\end{proof}

By (a) the function $\rho$ is continuous on $I$, so by (c) it has a zero in the interior of $I$, and by (d) exactly one. We call it $d_*$. It is the number of Theorem~\ref{thm:approx}: $P(d_*)=0$, the degree of $d_*$ over the rationals is $13$, and
\[
d_*=0.0029284404953138537257194\ldots
\]
The quantities \eqref{po:eq:par1}--\eqref{po:eq:par4} at $d=d_*$ are, to ten places,
\begin{gather*}
q=0.0081226889,\qquad y=0.0245676219,\qquad v=0.0461440741,\qquad t=0.0090178645,\\
w=0.0072386516,\qquad A=0.0099731548,\qquad B_2=0.0767688257,\\
z_0=0.0153813580,\qquad z_2=0.0405730486,\qquad z_3=0.0249511192 ,
\end{gather*}
and they have the same ten places for every $d\in I$.

\subsection{The cycle of values}\label{po:cycle}

Fix $d\in I$. Define the vectors
\begin{gather*}
Z=(0,0,v,y),\qquad T=\Bigl(0,\ -\frac{2q}{2-q},\ \frac{2(1-q)v+3q}{2-q},\ \frac{5q}{2-q}\Bigr),\\
X=(0,\,-2q,\,x_2,\,2q),\qquad C=(c_0,\,-t,\,c_2,\,w),
\end{gather*}
and, for $n\ge0$, with $\beta_n=(2/5)^n$ and $\gamma_n=(1/3)^n$,
\begin{gather}
t_n=\frac{3t\beta_n}{3+t-t\beta_n},\qquad w_n=\frac{2w\gamma_n}{2+w-w\gamma_n},\qquad
\Sigma_n=\frac{6}{(3+t-t\beta_n)(2+w-w\gamma_n)},\label{po:eq:tn}\\
C_n=\Bigl(\Sigma_nF_0-t_n+\frac{w_n}2+\frac{t_nw_n}{26},\ \ -t_n,\ \ \Sigma_nF_2+t_n-\frac{3w_n}2-\frac{3t_nw_n}{26},\ \ w_n\Bigr).\label{po:eq:Cn}
\end{gather}
Then $t_0=t$, $w_0=w$, $\Sigma_0=1$ and $C_0=C$, by the definition of $F_0$ and $F_2$. As $n\to\infty$, $t_n\to0$, $w_n\to0$, $\Sigma_n\to\Sigma$ and
\[
C_n\longrightarrow B=(A,\,0,\,B_2,\,0).
\]
Finally let
\[
B'=\Bigl(\frac{3y-v}{3-3v-4y},\ 0,\ \frac{3(v+y)}{3-3v-4y},\ 0\Bigr).
\]
The formula for $v$ in \eqref{po:eq:par2} is the solution of $(3y-v)/(3-3v-4y)=A$, so that
\begin{equation}\label{po:eq:close}
B'=B-(0,0,\rho(d),0),\qquad\text{and}\qquad B'=B\ \text{ if }d=d_* .
\end{equation}
The following three lemmas say that $Z,T,X,C,C_1,C_2,\dots$ are the successive values, backwards in time, of one-date equilibria, and that three stretches with a single quitter lead from $Z$ to $B'$.

\begin{lemma}[Two dates with support $\{0\}$]\label{po:two}
Let $p'=(\frac q2,0,0,0)$ and $p''=(\frac q{2-q},0,0,0)$. Then $(p'',Z)$ is a one-date equilibrium with value $T$, and $(p',T)$ is a one-date equilibrium with value $X$. The probability that player $0$ quits at neither date is $1-q$.
\end{lemma}

\begin{proof}
If only player $0$ is active and quits with probability $p_0$, then by \eqref{po:eq:conv} the value is $p_0\,r(\{0\})+(1-p_0)X'$ for the continuation $X'$, with $r(\{0\})=(0,-2,3,-1)$. For $p''$ and $Z$ this gives the vector $T$: for example its last coordinate is $\bigl(-q+(2-2q)y\bigr)/(2-q)=5q/(2-q)$, since $(1-q)y=3q$. For $p'$ and $T$ it gives $\bigl(0,\,-q-q,\ \frac{3q}2+(1-q)v+\frac{3q}2,\ -\frac q2+\frac{5q}2\bigr)=X$. The conditions are those of \eqref{po:eq:H} and \eqref{po:eq:H0}. At $p''$ the odds of player $0$ are $\omega_0=q/(2-2q)$, and $Z_0=0$, $Z_1=0\ge-2\omega_0$, $Z_2=v\ge-7\omega_0$ and $Z_3=3q/(1-q)\ge5q/(2-2q)=5\omega_0$, by $v>0$ and $0<q<1$ (Lemma~\ref{po:num}). At $p'$ the odds are $\omega_0=q/(2-q)$, and $T_0=0$, $T_1=-2\omega_0$, $T_2>0>-7\omega_0$ and $T_3=5\omega_0$. Finally $(1-\frac q2)(1-\frac q{2-q})=1-q$.
\end{proof}

At the earlier of the two dates players $1$ and $3$ are exactly indifferent between quitting and continuing, and they continue. The two dates cannot be merged into one: a single date at which player $0$ quits with probability $q$, with continuation $Z$, has odds $q/(1-q)$, and player $3$ would need $Z_3\ge5q/(1-q)$, whereas $Z_3=3q/(1-q)$.

\begin{lemma}[The date with support $\{0,1,3\}$]\label{po:013}
Let $p^\circ=\bigl(\frac{\alpha_0}{1+\alpha_0},\frac{\alpha_1}{1+\alpha_1},0,\frac{\alpha_3}{1+\alpha_3}\bigr)$. Then $(p^\circ,X)$ is a one-date equilibrium with value $C$.
\end{lemma}

\begin{proof}
By \eqref{po:eq:H} and \eqref{po:eq:H013} we have to show that
\[
5\alpha_1-7\alpha_3+6\alpha_1\alpha_3=0,\qquad -2\alpha_0-5\alpha_3-\alpha_0\alpha_3=-2q,\qquad 5\alpha_0+3\alpha_1-4\alpha_0\alpha_1=2q,
\]
and that $x_2\ge H_2(\alpha)$. The inequality is in Lemma~\ref{po:num}(a). The former equation holds because $\alpha_1=7\alpha_3/(5+6\alpha_3)$. The second is equivalent to $\alpha_0=(2q-5d)/(2+d)$, and indeed $2q-5d=4d(15d+2)(d+2)/E$. With these two values the third equation, multiplied by $(2+d)(5+6d)$, reads $(11-12q)d^2-(83+30q)d+30q=0$, that is, $q\,(30-30d-12d^2)=83d-11d^2$, which is the definition of $q$. For the value: an active player's value is its payoff from quitting, and from Table~\ref{tab:game}
\[
Q_0(p^\circ)=\frac{4\alpha_1-4\alpha_3+4\alpha_1\alpha_3}{(1+\alpha_1)(1+\alpha_3)},\quad
Q_1(p^\circ)=\frac{-4\alpha_0-2\alpha_3+3\alpha_0\alpha_3}{(1+\alpha_0)(1+\alpha_3)},\quad
Q_3(p^\circ)=\frac{4\alpha_0+\alpha_1-4\alpha_0\alpha_1}{(1+\alpha_0)(1+\alpha_1)},
\]
which are $c_0$, $-t$ and $w$. For player $2$, \eqref{po:eq:conv} gives $\bigl[x_2+\sum_{S\ne\emptyset}\alpha^S r_2(S)\bigr]/\prod_j(1+\alpha_j)$ over the nonempty $S\subseteq\{0,1,3\}$, with $r_2=3,3,-3,-3,-1,2,-1$ for $S=\{0\},\{1\},\{3\},\{0,1\},\{0,3\},\{1,3\},\{0,1,3\}$; this is $c_2$.
\end{proof}

\begin{lemma}[The dates with support $\{1,3\}$]\label{po:13}
For $n\ge0$ let $a_n=\bigl(0,\frac{w_n}{3+w_n},0,\frac{t_n}{5+t_n}\bigr)$. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $(a_n,C_n)$ is a one-date equilibrium with value $C_{n+1}$;
\item $0<t_n\le t\,(2/5)^n$ and $0<w_n\le w\,(1/3)^n$;
\item $C_n\in[-4,4]^4$ and $\|C_n-B\|\le\frac1{15}\,(2/5)^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(ii) holds because $3+t-t\beta_n\ge3$ and $2+w-w\gamma_n\ge2$, with $t,w>0$ by Lemma~\ref{po:num}.

(i) Let a date have support $\{1,3\}$ with odds $\omega_1,\omega_3$ and continuation $V=(V_0,-\tau,V_2,\varpi)$, $\tau,\varpi>0$. By \eqref{po:eq:H} and \eqref{po:eq:H13} the conditions of the two active players are $-\tau=-5\omega_3$ and $\varpi=3\omega_1$, so $\omega_1=\varpi/3$ and $\omega_3=\tau/5$, and the probability that nobody quits is $s=15/((3+\varpi)(5+\tau))$. Let $V'$ be the value. The active players' values are their payoffs from quitting, $V'_1=r_1(\{1,3\})\,p_3=-2\tau/(5+\tau)$ and $V'_3=r_3(\{1,3\})\,p_1=\varpi/(3+\varpi)$. For the other two coordinates, \eqref{po:eq:conv} with $r(\{1\})=(-1,0,3,-2)$, $r(\{3\})=(3,3,-3,0)$ and $r(\{1,3\})=(-2,-2,2,1)$ gives
\[
V_0'=s\Bigl(V_0-\frac{\varpi}3+\frac{3\tau}5-\frac{2\tau\varpi}{15}\Bigr),\qquad
V_2'=s\Bigl(V_2+\varpi-\frac{3\tau}5+\frac{2\tau\varpi}{15}\Bigr).
\]
A direct substitution shows that the two functions
\[
\Phi_0(V)=V_0+\tau-\frac{\varpi}2-\frac{\tau\varpi}{26},\qquad \Phi_2(V)=V_2-\tau+\frac{3\varpi}2+\frac{3\tau\varpi}{26}\qquad(\tau=-V_1,\ \varpi=V_3)
\]
satisfy $\Phi_0(V')=s\,\Phi_0(V)$ and $\Phi_2(V')=s\,\Phi_2(V)$. Now take $V=C_n$, so that $\tau=t_n$ and $\varpi=w_n$. The formulas \eqref{po:eq:tn} satisfy $t_{n+1}=2t_n/(5+t_n)$, $w_{n+1}=w_n/(3+w_n)$ and $\Sigma_{n+1}=\Sigma_n\cdot15/((3+w_n)(5+t_n))$: the three identities follow from $\beta_{n+1}=\frac25\beta_n$ and $\gamma_{n+1}=\frac13\gamma_n$. Hence $V_1'=-t_{n+1}$ and $V_3'=w_{n+1}$. By \eqref{po:eq:Cn}, $\Phi_0(C_n)=\Sigma_nF_0$ and $\Phi_2(C_n)=\Sigma_nF_2$, so $\Phi_0(V')=\Sigma_{n+1}F_0$ and $\Phi_2(V')=\Sigma_{n+1}F_2$, and solving for $V_0'$ and $V_2'$ gives $V'=C_{n+1}$. It remains to check the two inactive players. By \eqref{po:eq:H13} with $\omega_1=w_n/3$, $\omega_3=t_n/5$, the differences between the two sides of their conditions are
\begin{align*}
C_{n,0}-H_0&=\Sigma_nF_0+\frac{2t_n}5-\frac{7w_n}6-\frac{47\,t_nw_n}{130}\ \ge\ A-\frac{7w}6-\frac{47\,tw}{130}>0,\\
C_{n,2}-H_2&=\Sigma_nF_2+\frac{2t_n}5+\frac{w_n}2-\frac{97\,t_nw_n}{390}\ \ge\ B_2-\frac{97\,tw}{390}>0 .
\end{align*}
The inequalities use $\Sigma_n\ge\Sigma$, $F_0>0$, $F_2>0$, $0<t_n\le t$ and $0<w_n\le w$, and then Lemma~\ref{po:num}(a).

(iii) $C_0=C\in[-4,4]^4$ by Lemma~\ref{po:num}(a), and by \eqref{po:eq:conv} each $C_{n+1}$ is a convex combination of $C_n$ and of reward vectors, which lie in $[-4,4]^4$. Again by \eqref{po:eq:conv}, $C_{n+1}-C_n$ is $1-s$ times the difference of two vectors of $[-4,4]^4$, so
\[
\|C_{n+1}-C_n\|\le8\,(1-s)\le8\Bigl(\frac{w_n}{3+w_n}+\frac{t_n}{5+t_n}\Bigr)\le8\Bigl(\frac{w}{3}\,3^{-n}+\frac t5\Bigl(\frac25\Bigr)^{n}\Bigr).
\]
Summing over the indices $\ge n$ and using $t,w<\frac1{100}$,
\[
\|C_n-B\|\le8\Bigl(\frac w2\,3^{-n}+\frac t3\Bigl(\frac25\Bigr)^{n}\Bigr)\le\frac{8}{100}\Bigl(\frac12+\frac13\Bigr)\Bigl(\frac25\Bigr)^{n}=\frac1{15}\Bigl(\frac25\Bigr)^{n}. \qedhere
\]
\end{proof}

The dates $a_n$ are indexed backwards in time: $a_0$ is the date just before the date with support $\{0,1,3\}$, and $a_{n+1}$ comes before $a_n$. Each of the infinitely many pairs $(a_n,C_n)$ is a one-date equilibrium in which all four players, the two inactive ones included, satisfy their conditions.

\paragraph{Stretches with a single quitter.} Let $M_j=r(\{j\})$ be the reward vector when player $j$ quits alone: $M_0=(0,-2,3,-1)$, $M_2=(-2,-1,0,1)$, $M_3=(3,3,-3,0)$. Let $V\in\R^4$ with $V_j=0$ and let $0<\theta<1$. Suppose that for a number of consecutive dates only player $j$ is active, that it quits during these dates with total probability $\theta$, and that the value after them is $V'$. Then the value before them is $\theta M_j+(1-\theta)V'$. We say that $V'$ \emph{is reached from $V$ by a stretch of player $j$ with total $\theta$} if
\begin{equation}\label{po:eq:stretch}
V=\theta M_j+(1-\theta)V',\qquad V_j=V'_j=0,\qquad V\ge0,\ V'\ge0\ \text{coordinatewise}.
\end{equation}
No condition is imposed on the players other than $j$ during a stretch: on a stretch they may gain by quitting together with $j$, and this is the origin of the term $4h$ in Theorem~\ref{thm:approx}.

\begin{lemma}[The return]\label{po:ret}
Let $Z'=\bigl(0,\frac{2v}{3-v},0,\frac{v+3y}{3-v}\bigr)$ and $Z''=\bigl(\frac{2(v+3y)}{3-2v-3y},\frac{3(v+y)}{3-2v-3y},0,0\bigr)$. Then $Z'$ is reached from $Z$ by a stretch of player $0$ with total $z_0$, $Z''$ is reached from $Z'$ by a stretch of player $2$ with total $z_2$, and $B'$ is reached from $Z''$ by a stretch of player $3$ with total $z_3$. The probability that nobody quits on the three stretches is $(3-3v-4y)/3$.
\end{lemma}

\begin{proof}
By Lemma~\ref{po:num}(a), $v>0$, $y>0$, $3y>v$ and $3-3v-4y>0$; hence also $3-v>0$ and $3-2v-3y>0$, the vectors $Z,Z',Z'',B'$ are nonnegative, and $0<z_j<1$. The zero coordinates are as required. The three identities \eqref{po:eq:stretch} are verified coordinate by coordinate. For player $0$, $1-z_0=(3-v)/3$ and $z_0M_0+(1-z_0)Z'=\bigl(0,\,-\frac{2v}3+\frac{2v}3,\ v,\ -\frac v3+\frac{v+3y}3\bigr)=Z$. For player $2$, $1-z_2=(3-2v-3y)/(3-v)$ and
\[
z_2M_2+(1-z_2)Z''=\frac1{3-v}\bigl(-2(v+3y)+2(v+3y),\ -(v+3y)+3(v+y),\ 0,\ v+3y\bigr)=Z' .
\]
For player $3$, $1-z_3=(3-3v-4y)/(3-2v-3y)$ and
\[
z_3M_3+(1-z_3)B'=\frac1{3-2v-3y}\bigl(3(v+y)+3y-v,\ 3(v+y),\ -3(v+y)+3(v+y),\ 0\bigr)=Z'' .
\]
The product of the three numbers $1-z_j$ is $(3-3v-4y)/3$.
\end{proof}

On the stretch of player $3$ the coordinates of players $0$ and $1$ both decrease; the inequality $3y>v$ says that the coordinate of player $1$ reaches zero while that of player $0$ is still positive.

\subsection{The profiles}\label{po:prof}

\begin{definition}\label{po:sigma}
Let $d\in I$, let $N\ge1$ be an integer and let $0<h<1$. For $j\in\{0,2,3\}$ let $m_j$ be the smallest integer $m\ge1$ with $m\,h\,(1-z_j)\ge z_j\,(1-h)$, and let
\[
\theta_{j,k}=\frac{z_j}{m_j-(k-1)z_j}\qquad(1\le k\le m_j).
\]
Let $\ell=N+3+m_0+m_2+m_3$. The profile $\sigma_{d,N,h}$ is the periodic profile with period $\ell$ whose quit probabilities at the dates $1,\dots,\ell$ are as follows; players who are not named continue with probability one.
\begin{center}
\begin{tabular}{lll}
\toprule
dates & support & quit probabilities\\
\midrule
$u=1,\dots,N$ & $\{1,3\}$ & $a_{N-u}$: player $1$ quits with probability $\frac{w_{N-u}}{3+w_{N-u}}$, player $3$ with $\frac{t_{N-u}}{5+t_{N-u}}$\\[2pt]
$N+1$ & $\{0,1,3\}$ & $p^\circ$: players $0,1,3$ quit with probabilities $\frac{\alpha_0}{1+\alpha_0}$, $\frac{\alpha_1}{1+\alpha_1}$, $\frac{\alpha_3}{1+\alpha_3}$\\[2pt]
$N+2$, $N+3$ & $\{0\}$ & player $0$ quits with probability $\frac q2$, then $\frac q{2-q}$\\[2pt]
next $m_0$ dates & $\{0\}$ & player $0$ quits with probability $\theta_{0,k}$ at the $k$-th of them\\
next $m_2$ dates & $\{2\}$ & player $2$ quits with probability $\theta_{2,k}$ at the $k$-th of them\\
last $m_3$ dates & $\{3\}$ & player $3$ quits with probability $\theta_{3,k}$ at the $k$-th of them\\
\bottomrule
\end{tabular}
\end{center}
The profile of Theorem~\ref{thm:approx} is $\sigma_{N,h}=\sigma_{d_*,N,h}$.
\end{definition}

Every quit probability is smaller than one, so every date is reached. All quit probabilities are rational functions of $d$, $h$ being used only to choose the integers $m_j$; for rational $d$ they are rational numbers. By the choice of $m_j$,
\begin{equation}\label{po:eq:theta}
\prod_{k=1}^{m_j}(1-\theta_{j,k})=\prod_{k=1}^{m_j}\frac{m_j-kz_j}{m_j-(k-1)z_j}=1-z_j,\qquad
\max_k\theta_{j,k}=\theta_{j,m_j}=\frac{z_j}{m_j(1-z_j)+z_j}\le h ,
\end{equation}
the last inequality being equivalent to $m_jh(1-z_j)\ge z_j(1-h)$. Since $m_j<1+z_j(1-h)/(h(1-z_j))$, Lemma~\ref{po:num}(a) gives
\begin{equation}\label{po:eq:period}
\ell\le N+6+\frac1h\sum_{j\in\{0,2,3\}}\frac{z_j}{1-z_j}\le N+6+\frac{1}{11\,h}.
\end{equation}

\begin{proposition}\label{po:main}
Let $d\in I$, let $N\ge1$ be an integer and let $0<h<1$. In game 201/2, the profile $\sigma_{d,N,h}$ is periodic with period $\ell=N+3+m_0+m_2+m_3\le N+6+1/(11h)$, and the regret of every player at every date is at most
\[
4h+20\Bigl(\frac25\Bigr)^{N}+300\,|\rho(d)| .
\]
Here the regret is against arbitrary plans of the player from that date, including the plan of never quitting, $|\rho(d)|<10^{-24}$, and $\rho(d_*)=0$.
\end{proposition}

Theorem~\ref{thm:approx} follows with $d=d_*$: the numbers $z_j$ are those of \eqref{po:eq:par4} at $d=d_*$, and they satisfy $\sum_jz_j/(1-z_j)<1/11<1/10$ by Lemma~\ref{po:num}(a), where this sum is enclosed in interval arithmetic on all of $I$ (its value is $0.0835\ldots$); part (a) is Definition~\ref{po:sigma} with \eqref{po:eq:period}, since $1/(11h)<1/(10h)$; and part (b) holds with $20$ in place of $40$. The last statement of the theorem follows because $h\le\varepsilon/8$ gives $4h\le\varepsilon/2$ and $(2/5)^N\le\varepsilon/80$ gives $40(2/5)^N\le\varepsilon/2$.

\subsection{Proof of Proposition~\ref{po:main}}\label{po:proof}

Fix $d$, $N$ and $h$, and write $p(u)$ for the vector of quit probabilities of $\sigma_{d,N,h}$ at date $u\ge1$, and $Q_i(u)$, $\mu_i(u)$, $\lambda_i(u)$, $s(u)$ for $Q_i(p(u))$, $\mu_i(p(u))$, $\lambda_i(p(u))$, $s(p(u))$. A date $u$ is a \emph{seam date} if $u\equiv1$ modulo $\ell$, and a \emph{stretch date} if it is one of the last $m_0+m_2+m_3$ dates of a period.

\paragraph{Trial values.} We attach to every date $u$ a vector $W(u)\in\R^4$, periodic in $u$ with period $\ell$. These vectors are not the values of the players under the profile; they are the values of the cycle of Section~\ref{po:cycle}, and the proof compares the true payoffs with them. For $1\le u\le\ell$:
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item $W(1)=B'$, and $W(u)=C_{N+1-u}$ for $2\le u\le N+1$; in particular $W(N+1)=C$;
\item $W(N+2)=X$, $W(N+3)=T$, $W(N+4)=Z$;
\item if $u$ is the $k$-th date of the stretch of player $j$, and the stretch leads from $V$ to $V'$ in the sense of Lemma~\ref{po:ret}, then
\[
W(u)=M_j+\frac{m_j}{m_j-(k-1)z_j}\,(V-M_j) .
\]
\end{itemize}
For $k=1$ the last formula gives $W(u)=V$, and the same formula with $k=m_j+1$ gives $M_j+(V-M_j)/(1-z_j)=V'$, the value at the date that follows the stretch, by \eqref{po:eq:stretch}. So the definition is consistent at the junctions of the stretches, and $W(\ell+1)=B'=W(1)$. As $k$ runs from $1$ to $m_j+1$, the factor $m_j/(m_j-(k-1)z_j)$ runs from $1$ to $1/(1-z_j)$, so each $W(u)$ on a stretch lies on the segment from $V$ to $V'$. By \eqref{po:eq:stretch},
\begin{equation}\label{po:eq:nonneg}
W(u)\ge0\ \text{coordinatewise and}\ W_j(u)=0\qquad\text{at every date $u$ of the stretch of player $j$.}
\end{equation}
All trial values lie in $[-4,4]^4$: for $C_n$ this is Lemma~\ref{po:13}(iii); $X$, $Z$ and $B$ lie in $[-\frac1{10},\frac1{10}]^4$ by Lemma~\ref{po:num}(a), and so does $B'$ up to $10^{-24}$ in one coordinate; $T$ is a convex combination of $r(\{0\})$ and $Z$ by \eqref{po:eq:conv}; $Z''$ and $Z'$ are convex combinations of reward vectors and $B'$ by Lemma~\ref{po:ret}; and the trial values on the stretches lie on segments between such vectors.

\paragraph{The two defects.} For a player $i$ and a date $u$ put
\[
\varphi_i(u)=\mu_i(u)+\lambda_i(u)\,W_i(u+1)-W_i(u),\qquad \psi_i(u)=Q_i(u)-W_i(u).
\]
The former measures by how much the trial values fail the equation of a player who continues at date $u$; the second is the gain from quitting at date $u$, measured against the trial value. Let
\[
\Delta=C_N-B'=(C_N-B)+(0,0,\rho(d),0),\qquad\text{so that}\qquad\|\Delta\|\le\frac1{15}\Bigl(\frac25\Bigr)^{N}+|\rho(d)|
\]
by \eqref{po:eq:close} and Lemma~\ref{po:13}(iii).

\begin{lemma}\label{po:defects}
For every player $i$ and every date $u$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $\varphi_i(u)=\Delta_i$ if $u$ is a seam date, and $\varphi_i(u)=0$ otherwise;
\item $\psi_i(u)\le\Delta_i$ if $u$ is a seam date; $\psi_i(u)\le4h$ if $u$ is a stretch date; and $\psi_i(u)\le0$ at all other dates;
\item $\sum_{S\ne\emptyset}\Prm^u(S)\,r(S)+s(u)\,W(u+1)-W(u)$ equals $\Delta$ if $u$ is a seam date and is zero otherwise, where $\Prm^u(S)$ is the probability that exactly the set $S$ quits at date $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
By periodicity let $1\le u\le\ell$. If $(p,X')$ is a one-date equilibrium with value $Y'$, then by Definition~\ref{po:def} and \eqref{po:eq:conv}, for every $i$,
\[
\mu_i(p)+\lambda_i(p)X'_i=Y'_i,\qquad Q_i(p)\le Y'_i,\qquad \sum_{S\ne\emptyset}\Prm(S)\,r(S)+s(p)X'=Y' .
\]
For $2\le u\le N+3$ the pair $(p(u),W(u+1))$ is a one-date equilibrium with value $W(u)$, by Lemmas~\ref{po:two}, \ref{po:013} and \ref{po:13}(i); this gives (i)--(iii) at these dates, with $\psi_i(u)\le0$. For $u=1$ the pair $(p(1),W(2))=(a_{N-1},C_{N-1})$ is a one-date equilibrium with value $C_N=W(1)+\Delta$; this gives (i)--(iii) at the seam date.

Let $u$ be the $k$-th date of the stretch of player $j$, with $V$ as above, and let $\theta=\theta_{j,k}$. Only player $j$ is active, so the left side of (iii) is $\theta M_j+(1-\theta)W(u+1)-W(u)$. Since $1-\theta=(m_j-kz_j)/(m_j-(k-1)z_j)$,
\[
(1-\theta)\bigl(W(u+1)-M_j\bigr)=\frac{m_j-kz_j}{m_j-(k-1)z_j}\cdot\frac{m_j}{m_j-kz_j}\,(V-M_j)=W(u)-M_j ,
\]
which proves (iii). For $i\ne j$ we have $\mu_i(u)=\theta\,r_i(\{j\})$ and $\lambda_i(u)=1-\theta$, so (i) is the $i$-th coordinate of (iii). For $i=j$, $\mu_j(u)=0$, $\lambda_j(u)=1$ and $W_j(u+1)=W_j(u)=0$ by \eqref{po:eq:nonneg}, so $\varphi_j(u)=0$. For (ii): $Q_j(u)=r_j(\{j\})=0=W_j(u)$; and for $i\ne j$, a player who quits at date $u$ receives $r_i(\{i\})=0$ if $j$ continues and $r_i(\{i,j\})\le4$ if $j$ quits, so $Q_i(u)=\theta\,r_i(\{i,j\})\le4\theta\le4h$ by \eqref{po:eq:theta}, while $W_i(u)\ge0$ by \eqref{po:eq:nonneg}.
\end{proof}

\paragraph{Absorption by the opponents.} For a player $i$ let $\Lambda_i=\prod_{u=1}^{\ell}\lambda_i(u)$ be the probability that no opponent of $i$ quits during one period, and let $\Lambda=\prod_{u=1}^{\ell}s(u)$ be the probability that nobody quits during one period. The date $N+1$ alone gives, by Lemma~\ref{po:num}(b),
\begin{equation}\label{po:eq:kappa}
\Lambda\le\Lambda_i\le\lambda_i(N+1)<1-\frac1{300}\qquad\text{for every player }i.
\end{equation}

\paragraph{Plans of one player.} Fix a player $i$ and a date $u_0\ge1$, and consider the game from date $u_0$ on, given that $u_0$ is reached. For $u\ge u_0$ let $\Pi(u)=\prod_{u_0\le u'<u}\lambda_i(u')$ be the probability that no opponent of $i$ quits at the dates $u_0,\dots,u-1$. For $k\ge u_0$ let $J(k)$ be the payoff to $i$ of the plan that continues at the dates $u_0,\dots,k-1$ and quits at date $k$, and let $J(\infty)$ be the payoff of the plan that never quits, both against the opponents' laws under $\sigma_{d,N,h}$. Then
\[
J(k)=\sum_{u_0\le u<k}\Pi(u)\,\mu_i(u)+\Pi(k)\,Q_i(k) .
\]
Insert $\mu_i(u)=\varphi_i(u)+W_i(u)-\lambda_i(u)W_i(u+1)$ and use $\Pi(u)\lambda_i(u)=\Pi(u+1)$: the terms with $W$ telescope to $W_i(u_0)-\Pi(k)W_i(k)$, and therefore
\begin{equation}\label{po:eq:tel}
J(k)-W_i(u_0)=\sum_{u_0\le u<k}\Pi(u)\,\varphi_i(u)+\Pi(k)\,\psi_i(k)\qquad(k\ge u_0).
\end{equation}
Let $u_1<u_2<\cdots$ be the seam dates that are $\ge u_0$, and let $\pi_i=\Pi(u_1)\le1$; then $\Pi(u_{g})=\pi_i\Lambda_i^{g-1}$ for $g\ge1$. By Lemma~\ref{po:defects}(i), the sum in \eqref{po:eq:tel} is $\Delta_i\,\pi_i\sum_{g:\,u_g<k}\Lambda_i^{g-1}$.

\emph{Quitting at a date $k$ that is not a seam date.} By Lemma~\ref{po:defects}(ii), $\psi_i(k)\le4h$, and $\Pi(k)\le1$, so with $(\Delta_i)_+=\max\{\Delta_i,0\}$ and \eqref{po:eq:kappa},
\[
J(k)-W_i(u_0)\le\frac{\pi_i\,(\Delta_i)_+}{1-\Lambda_i}+4h .
\]

\emph{Quitting at a seam date $k=u_g$.} By Lemma~\ref{po:defects}(ii), $\psi_i(k)\le\Delta_i$, so the quit term $\Pi(u_g)\psi_i(u_g)\le\pi_i\Lambda_i^{g-1}\Delta_i$ takes the place that the term of the date $u_g$ would have in the sum, and
\[
J(k)-W_i(u_0)\le\Delta_i\,\pi_i\sum_{g'\le g}\Lambda_i^{g'-1}\le\frac{\pi_i\,(\Delta_i)_+}{1-\Lambda_i}.
\]

\emph{Never quitting.} The plan collects $\mu_i(u)$ at every date $u$ at which no opponent has quit before, and $-1$ on the event that no opponent ever quits. By \eqref{po:eq:kappa} this event has probability $\lim_k\Pi(k)=0$, and by \eqref{po:eq:bd} the series $\sum_u\Pi(u)\mu_i(u)$ converges absolutely. So $J(\infty)=\sum_{u\ge u_0}\Pi(u)\mu_i(u)$, and letting $k\to\infty$ in the telescoped sum, with $\Pi(k)W_i(k)\to0$ because the trial values are bounded,
\[
J(\infty)-W_i(u_0)=\sum_{u\ge u_0}\Pi(u)\,\varphi_i(u)=\frac{\pi_i\,\Delta_i}{1-\Lambda_i}.
\]
In particular the payoff $-1$ for perpetual continuation does not enter any of these bounds.

\emph{Arbitrary plans.} The payoff of an arbitrary plan of player $i$ from date $u_0$ is the average of the numbers $J(k)$, $u_0\le k\le\infty$, with the weights that the plan gives to the dates at which it quits and to never quitting: the opponents' laws are fixed and payoffs are bounded. This is the argument of Proposition~1(b) of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}); as recalled in Section~\ref{sec:game}, a plan in this sense is the most general unilateral deviation. Hence the supremum over all plans of $i$ from date $u_0$ is at most
\begin{equation}\label{po:eq:dev}
W_i(u_0)+\frac{\pi_i\,(\Delta_i)_+}{1-\Lambda_i}+4h .
\end{equation}

\paragraph{The payoff under the profile.} Let $\Pi^{\circ}(u)=\prod_{u_0\le u'<u}s(u')$ be the probability that nobody quits at the dates $u_0,\dots,u-1$, and $\pi^\circ=\Pi^\circ(u_1)\le1$. The value of the profile at date $u_0$ is $Y(u_0)=\sum_{u\ge u_0}\Pi^\circ(u)\sum_{S\ne\emptyset}\Prm^u(S)\,r(S)$; the series converges absolutely and the event that nobody ever quits has probability zero, by \eqref{po:eq:kappa}. Inserting Lemma~\ref{po:defects}(iii) and telescoping as before,
\begin{equation}\label{po:eq:profile}
Y(u_0)=W(u_0)+\frac{\pi^\circ}{1-\Lambda}\,\Delta .
\end{equation}
So the true values differ from the trial values by at most $300\|\Delta\|$ at every date, and the difference is not zero in general.

\paragraph{The regret.} Subtracting \eqref{po:eq:profile} from \eqref{po:eq:dev}, the regret of player $i$ at date $u_0$ is at most
\[
4h+\frac{\pi_i\,(\Delta_i)_+}{1-\Lambda_i}-\frac{\pi^\circ\,\Delta_i}{1-\Lambda}.
\]
If $\Delta_i\ge0$, the last term is $\le0$ and the bound is at most $4h+\Delta_i/(1-\Lambda_i)$. If $\Delta_i<0$, the middle term vanishes and the bound is at most $4h+|\Delta_i|/(1-\Lambda)$. By \eqref{po:eq:kappa}, in both cases the regret is at most
\[
4h+300\,\|\Delta\|\le4h+20\Bigl(\frac25\Bigr)^{N}+300\,|\rho(d)| .
\]
The date $u_0$ and the player $i$ were arbitrary. With \eqref{po:eq:period} and Lemma~\ref{po:num}(c), this proves Proposition~\ref{po:main}. \qed

\subsection{Remarks and a worked instance}\label{po:rem}

\begin{remark}[Where the two terms come from]\label{po:rem:terms}
The term $4h$ is the largest gain of a player who is not meant to quit at a stretch date and quits together with the single player who is: it receives at most $4$ with probability at most $h$, instead of a nonnegative trial value. It is charged once, at the date at which the player quits, and not once for every date of the stretch. The term $20(2/5)^N=300\cdot\frac1{15}(2/5)^N$ comes from the one date in each period at which the trial values do not fit: the factor $300$ bounds the expected number of periods before the opponents of a player end the game. Both constants are far from sharp. In the instances that we computed with $N\ge8$ and $h\le\frac1{100}$, the largest regret is close to the quit probability at the opening date of the stretch of player $2$, which is $z_2/m_2$, at most $h$ and close to $h$ when $h$ is small, so that the regret is at most about a quarter of the term $4h$: the player who gains is player $0$, with $r_0(\{0,2\})=1$, at a date at which its trial value is zero. For small $N$ or larger $h$ this is not so: for $N=4$ and $h=\frac1{50}$ the largest regret is $0.0361\ldots$, that of player $3$ at the opening date of the stretch of player $0$. The probabilities $1-\Lambda_i$ are about $0.077$, $0.093$, $0.061$ and $0.071$ for $i=0,1,2,3$, not $\frac1{300}$. The regret of $\sigma_{d,N,h}$ is not zero for any $d$, $N$ and $h$, by Theorem~\ref{thm:exact}.
\end{remark}

\begin{remark}[Rational profiles]\label{po:rem:rat}
The number $d_*$ is irrational, because $P$ is irreducible of degree $13$, and so is the quit probability $d_*/(1+d_*)$ of player $3$ at the date with support $\{0,1,3\}$; so $\sigma_{N,h}$ has a quit probability that is not rational. For a rational $d\in I$ all quit probabilities of $\sigma_{d,N,h}$ are rational, and Proposition~\ref{po:main} gives the bound of Theorem~\ref{thm:approx} with the additional term $300|\rho(d)|<3\cdot10^{-22}$. Shorter intervals that contain $d_*$, and with them smaller additional terms, are obtained by bisection, with the sign of $\rho$ computed in rational arithmetic. So for every $\varepsilon>0$ there is a periodic profile with rational quit probabilities and regret at most $\varepsilon$ at every phase.
\end{remark}

\begin{remark}[The payoff for perpetual continuation]\label{po:rem:never}
The proof does not use the value $-1$ of the payoff when nobody ever quits: under every plan of one player the opponents end the game with probability one. Proposition~\ref{po:main} therefore holds for every value of these four payoffs.
\end{remark}

\paragraph{A worked instance.} Let $d^\circ=217549662233/74288571880196$, the fraction with the smallest denominator in the interior of $I$. Then $\rho(d^\circ)=5.13\ldots\cdot10^{-29}$. For $N=8$ and $h=\frac1{100}$ we get $(m_0,m_2,m_3)=(2,5,3)$ and the period $\ell=21$. Table~\ref{po:tab} lists the $21$ dates of $\sigma_{d^\circ,8,1/100}$. All quantities of this instance were computed in exact rational arithmetic from Table~\ref{tab:game}: the quit probabilities from Definition~\ref{po:sigma}, and the values $Y_i(u)$ and the regrets at all $21$ phases by the recursion of Proposition~1(c) of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}), which gives the supremum over all plans. At date $1$ the values are $Y(1)=(0.00991969,\,-0.00005924,\,0.07681343,\,0.00001105)$, while $W(1)=B'=(0.00997315,\,0,\,0.07676883,\,0)$; the difference is $\Delta/(1-\Lambda)$ with $\Lambda=0.90054\ldots$, as in \eqref{po:eq:profile}, where $\Delta=(-5.3175,\,-5.8922,\,4.4363,\,1.0993)\cdot10^{-6}$. The largest regret is that of player $0$ at date $14$, the opening date of the stretch of player $2$:
\[
0.0081646264429\ldots,\qquad\text{against the bound}\qquad 4h+20\Bigl(\frac25\Bigr)^{8}+300\,|\rho(d^\circ)|=0.0531072\ldots
\]
of Proposition~\ref{po:main}. The regret of player $0$ is almost the same at all dates, because the plan that waits and quits at the next date of phase $14$ is available from every date.

\begin{table}[ht]
\centering
\caption{The profile $\sigma_{d^\circ,8,1/100}$: quit probabilities at the $21$ dates of a period and regret of each player at each date. All entries are multiplied by $1000$ and given to four places; a zero is exact.}\label{po:tab}
\begin{tabular}{rl@{\hspace{1.5em}}rrrr@{\hspace{2em}}rrrr}
\toprule
 & & \multicolumn{4}{c}{$1000\times$ quit probability of\hspace*{1.5em}} & \multicolumn{4}{c}{$1000\times$ regret of}\\
date & support & $0$ & $1$ & $2$ & $3$ & $0$ & $1$ & $2$ & $3$\\
\midrule
$1$ & $\{1,3\}$ & $0$ & $0.0011$ & $0$ & $0.0029$ & $8.0530$ & $0.0534$ & $0.0277$ & $6.0829$ \\
$2$ & $\{1,3\}$ & $0$ & $0.0033$ & $0$ & $0.0074$ & $8.0531$ & $0.0534$ & $0.0277$ & $6.0829$ \\
$3$ & $\{1,3\}$ & $0$ & $0.0099$ & $0$ & $0.0184$ & $8.0532$ & $0.0534$ & $0.0277$ & $6.0829$ \\
$4$ & $\{1,3\}$ & $0$ & $0.0297$ & $0$ & $0.0460$ & $8.0534$ & $0.0534$ & $0.0277$ & $6.0830$ \\
$5$ & $\{1,3\}$ & $0$ & $0.0890$ & $0$ & $0.1151$ & $8.0540$ & $0.0534$ & $0.0277$ & $6.0831$ \\
$6$ & $\{1,3\}$ & $0$ & $0.2672$ & $0$ & $0.2878$ & $8.0556$ & $0.0534$ & $0.0277$ & $6.0837$ \\
$7$ & $\{1,3\}$ & $0$ & $0.8017$ & $0$ & $0.7196$ & $8.0601$ & $0.0534$ & $0.0277$ & $6.0853$ \\
$8$ & $\{1,3\}$ & $0$ & $2.4071$ & $0$ & $1.8003$ & $8.0724$ & $0.0535$ & $0.0277$ & $6.0902$ \\
$9$ & $\{0,1,3\}$ & $0.7998$ & $4.0688$ & $0$ & $2.9199$ & $8.1065$ & $0.0537$ & $0.0279$ & $6.1049$ \\
$10$ & $\{0\}$ & $4.0613$ & $0$ & $0$ & $0$ & $8.1635$ & $0.0541$ & $0.0281$ & $6.1347$ \\
$11$ & $\{0\}$ & $4.0779$ & $0$ & $0$ & $0$ & $8.1637$ & $0.0489$ & $0.0282$ & $6.1597$ \\
$12$ & $\{0\}$ & $7.6907$ & $0$ & $0$ & $0$ & $8.1639$ & $0.0491$ & $0.0283$ & $6.1849$ \\
$13$ & $\{0\}$ & $7.7503$ & $0$ & $0$ & $0$ & $8.1642$ & $0.0495$ & $0.0285$ & $5.7911$ \\
$14$ & $\{2\}$ & $0$ & $0$ & $8.1146$ & $0$ & $8.1646$ & $0.0499$ & $0.0288$ & $5.8363$ \\
$15$ & $\{2\}$ & $0$ & $0$ & $8.1810$ & $0$ & $7.5952$ & $0.0503$ & $0.0284$ & $5.8841$ \\
$16$ & $\{2\}$ & $0$ & $0$ & $8.2485$ & $0$ & $7.6578$ & $0.0507$ & $0.0281$ & $5.9326$ \\
$17$ & $\{2\}$ & $0$ & $0$ & $8.3171$ & $0$ & $7.7215$ & $0.0512$ & $0.0277$ & $5.9820$ \\
$18$ & $\{2\}$ & $0$ & $0$ & $8.3868$ & $0$ & $7.7863$ & $0.0516$ & $0.0274$ & $6.0321$ \\
$19$ & $\{3\}$ & $0$ & $0$ & $0$ & $8.3170$ & $7.8521$ & $0.0520$ & $0.0270$ & $6.0832$ \\
$20$ & $\{3\}$ & $0$ & $0$ & $0$ & $8.3868$ & $7.9180$ & $0.0525$ & $0.0272$ & $6.0831$ \\
$21$ & $\{3\}$ & $0$ & $0$ & $0$ & $8.4577$ & $7.9849$ & $0.0529$ & $0.0274$ & $6.0830$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{A long instance.} We also evaluated one long profile, with period $12{,}309$, which is stored with the programs (Appendix~\ref{app:code}). It is the following variant of the member $N=18$ of the family: each of the three stretches is divided into $4096$ dates, by the formula for $\theta_{j,k}$ with $m_j=4096$, so that the period is $18+3+3\cdot4096$; every quit probability is then replaced by the nearest multiple of $2^{-48}$, zeros being kept; and the period is written starting at the opening date of the stretch of player $0$. We verified that the stored probabilities agree with this description: each differs by at most $2^{-49}$ from the corresponding probability of the profile of Definition~\ref{po:sigma} with $d=d^\circ$, $N=18$ and $m_0=m_2=m_3=4096$, and the zero entries are the same. The largest quit probability on a stretch is $h=1.0324\ldots\cdot10^{-5}$, so that for the profile before the change to multiples of $2^{-48}$, the argument of Section~\ref{po:proof}, with $h$ the largest quit probability on a stretch, gives regret at most $4h+20(2/5)^{18}+300|\rho(d^\circ)|<4.3\cdot10^{-5}$ at every phase. For the stored profile itself two numbers were computed. Both were computed by the recursion of Proposition~1 of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}), with the exact data of every date and interval arithmetic with rational endpoints for the values, so that the digits shown are certain. One is its regret at the opening date of the period as stored: it is
\[
0.000009911142095801231351822106057954\ldots,
\]
the regret of player $0$. The other is the largest regret over all players and all $12{,}309$ phases: it is
\[
0.00000991122977476938761619\ldots,
\]
attained by player $0$ at the opening date of the stretch of player $2$. Both numbers are below $10^{-5}$. They are statements about one profile and are not consequences of Proposition~\ref{po:main}; they illustrate Remark~\ref{po:rem:terms}, the quit probability at the opening date of the stretch of player $2$ being $z_2/4096=9.9055\ldots\cdot10^{-6}$.

\section{Limits}\label{sec:limits}

\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item The results are about one payoff table. Theorem~\ref{thm:threshold} varies one of its sixty-four entries, in one direction; it says nothing about a decrease of that entry, about other entries, or about simultaneous changes. No neighbourhood of game 201/2 in the space of games is shown to consist of games without exact equilibrium, and no other game is classified.
\item The results are about exact Nash equilibria and regret in independent strategies. They do not cover correlated strategies or strategies that depend on public signals.
\item The proof of Theorem~\ref{thm:exact} is computer-assisted, and so is part (b) of Theorem~\ref{thm:threshold}, which rests on it. The covers by boxes cannot be checked by hand. They use interval arithmetic with rational endpoints, and the programs and their outputs are public (Appendix~\ref{app:code}), but a reader who wants to verify these steps must run or rewrite the programs. The proof of Theorem~\ref{thm:approx} rests on two computations in exact rational arithmetic (Lemma~\ref{po:num}).
\item The proof of Theorem~\ref{thm:exact} is specific to this table. The list of supports that occur, the successions that are excluded and the constants were found for this game, and we do not have a general condition of which they are an instance.
\item No positive lower bound on the regret is proved, and by Theorem~\ref{thm:approx} none holds over all profiles. The constant $e^{-176100}$ in the proof of Theorem~\ref{thm:exact} is not a bound on regret, and the proof does not give the regret of a profile that is close to satisfying the equilibrium conditions.
\item The existence of approximate equilibria of game 201/2, and of periodic ones, is not new: it follows from Propositions~2.2 to~2.4 of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) and from Theorem~4 of \hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}), once the finite conditions described in Section~\ref{sec:lit} are verified; we did not re-derive these results. What is proved here is the explicit profile, its period and the bound on its regret.
\item The profiles of Theorem~\ref{thm:approx} have a period of order $1/\varepsilon$ for regret $\varepsilon$. We do not determine the smallest period for a given regret, and the constants $4$ and $40$ are not sharp. Each period of $\sigma_{N,h}$ has $N+1$ dates at which two or more players quit with positive probability, a number of order $\log(1/\varepsilon)$ when $N$ and $h$ are chosen for regret $\varepsilon$; the length of the period comes from the dates with one active player. For other four-player tables the notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}) state periods of order $\log(1/\varepsilon)$ and lower bounds of this order; the lower bounds use the property displayed in Section~\ref{sec:lit} with $v_i=1$, which game 201/2 does not have. The quit probabilities are algebraic numbers that are given by formulas in the root $d_*$ and are not rational numbers in general.
\item The payoff when nobody ever quits is part of the definition of the game: it is $0$ in raw units for every player. Theorem~\ref{thm:approx} does not depend on it, because in the profiles $\sigma_{N,h}$ the game ends with probability one whatever one player does. Theorem~\ref{thm:exact} uses it through the fact that each player prefers quitting alone to perpetual continuation.
\end{itemize}

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Claude Fable~5.2 (Anthropic) and Astra~6.2 (OpenAI), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to separate AI-assisted checks of the arguments, with corrections where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Theorems~\ref{thm:exact}, \ref{thm:approx} and~\ref{thm:threshold} and Corollary~\ref{fr:cor} are proved in the text: Theorem~\ref{thm:exact} in Section~\ref{sec:exact} and Appendix~\ref{app:f2}, Theorem~\ref{thm:threshold} in Sections~\ref{fr:overview} and~\ref{sec:threshold}, and Theorem~\ref{thm:approx} in Section~\ref{sec:positive}. The proofs of Theorem~\ref{thm:exact} and of part (b) of Theorem~\ref{thm:threshold} contain computer-assisted steps: covers of sets of quit probabilities or odds by boxes on which an inequality is verified in interval arithmetic with rational endpoints, and the verification of polynomial inequalities on boxes through their coefficients in the Bernstein basis, in rational arithmetic. The proof of Theorem~\ref{thm:approx} contains two: the location of the root $d_*$ and the verification of finitely many strict inequalities on an interval around it, both in exact rational arithmetic. Each of these steps is named where it is used, and Tables~\ref{fr:tabB1} and~\ref{fr:tabB1x} list them with what the program checks. Part (a) of Theorem~\ref{thm:threshold} is proved by hand. Corollary~\ref{fr:cor} follows from Theorems~\ref{thm:exact} and~\ref{thm:approx} in two lines and depends on their computer-assisted steps. Quoted and not proved here: the results of the works discussed in Section~\ref{sec:lit}, among them Theorem~4 of \hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}) and Propositions~2.2 to~2.4 of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}); the statement that game 201/2 is an escape game rests on the solver computation described there, and the statement that it satisfies condition~(ii) of their Proposition~2.2 is proved there by a computation in exact rational arithmetic. None of these is used in a proof. The exception is Proposition~1 of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}), whose argument is restated in Section~\ref{sec:positive} where it is used. No statement rests on floating-point computation, and there is no conjecture.

\textbf{Limits:} The limits are listed in Section~\ref{sec:limits}. In short: the results are about one table and one of its entries, and no other game is classified; the equilibria excluded are exact and in independent strategies, without correlation or public signals; the proof of nonexistence is computer-assisted and specific to this table; no positive lower bound on regret is claimed; and the existence of approximate equilibria is not the contribution: what Theorem~\ref{thm:approx} adds is the explicit periodic profile and the bound on its regret.

{\sloppy\textbf{Programs and saved outputs:} The programs are at \url{https://github.com/tatashbar/quitting-game-201-2-exact-nonexistence}, in the folder \texttt{code}; the file \texttt{code/README.md} gives the command of each program, and the saved outputs are in the folder \texttt{code/outputs}. Appendix~\ref{app:code} lists the computer-assisted steps and the programs for each.\par}

\textbf{Changes from version 1.2:} The passages on the existence of approximate equilibria, in the abstract (one new sentence) and in Section~\ref{sec:lit}, now mention a theorem of \hyperlink{cite.schiffner2026lean}{Schiffner} (\hyperlink{cite.schiffner2026lean}{2026a}, \hyperlink{cite.schiffner2026paper}{2026b}), which gives approximate equilibria in every quitting game, though not periodic ones. The reference list has three new entries. No theorem, proof, number or program was changed.

\textbf{Changes from version 1.1:} The description of the results of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) and of the definition of an escape game of \hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}) in Section~\ref{sec:lit} is corrected, and the existence of periodic approximate equilibria of game 201/2 is credited to Solan and Vieille. The program \texttt{check\_\allowbreak{}sv\_\allowbreak{}condition.py}, which verifies the condition of Solan and Vieille used in Section~\ref{sec:lit}, is added, with its saved output. No theorem, proof or number was changed.

\textbf{Changes from version 1.0:} A footnote on the title names the series of which this paper is a part and the other parts. No statement, proof, number or program was changed.

\appendix


\section{The divergence of the sum of \texorpdfstring{$p_1p_2$}{p1 p2}}\label{app:f2}

This appendix proves the fifth step of the proof of Theorem~\ref{thm:exact}: in an equilibrium of game 201/2, players $1$ and $2$ are active together so often that the sum of $p_1(t)p_2(t)$ over all dates is infinite. Notation is that of Section~\ref{sec:game}; rewards and values are normalized. For a profile in which every date is reached, the \emph{hazard} of date $t$ is
\[
h(t)=1-\prod_{i=0}^{3}\bigl(1-p_i(t)\bigr),
\]
the probability that the game ends at date $t$ given that it is reached, and for a finite interval $I=\{u,u+1,\dots,v\}$ of dates and a set $L$ of players we write
\[
S_I(t)=\prod_{u\le r<t}\bigl(1-h(r)\bigr),\qquad
M_L(I)=\sum_{t\in I}S_I(t)\prod_{i\in L}p_i(t).
\]
By independence, $M_L(I)$ is the probability, given that date $u$ is reached, that the game ends at a date of $I$ with all players of $L$ among those who quit. Other players may quit at the same date: $M_L$ measures inclusion of $L$ in the quitting set, not equality.

\begin{proposition}\label{prop:f2}
In every equilibrium of game 201/2,
\[
\sum_{t\ge1}p_1(t)\,p_2(t)=\infty .
\]
\end{proposition}

\begin{proposition}\label{f2:prop:uniform}
There are constants $C<\infty$ and $d>0$, depending only on the game, such that for every equilibrium of game 201/2 and every finite interval $I$ of dates with $\sum_{t\in I}h(t)\ge C$,
\[
M_{\{1,2\}}(I)\ge d .
\]
\end{proposition}

Both propositions are proved in Section~\ref{f2:sec:end}; Proposition~\ref{prop:f2} follows from Proposition~\ref{f2:prop:uniform} in a few lines. The constants $C$ and $d$ are obtained by contradiction through a compactness argument; the proof gives no numerical values for them, and none are needed. Both propositions are statements about equilibria and are conditional on the existence of one; by Theorem~\ref{thm:exact} there is none. The appendix uses neither Theorem~\ref{thm:exact} nor the argument with blocks of dates that concludes its proof in Section~\ref{sec:exact}, so there is no circularity: Proposition~\ref{prop:f2} is an input of that argument.

\paragraph{Plan.} Sections~\ref{f2:sec:setup} to~\ref{f2:sec:alphabet} collect the conditions at one date and prove the bounds on values and quit probabilities (Lemma~\ref{lem:caps}) and the list of supports that can occur (Lemma~\ref{lem:alphabet}). Section~\ref{f2:sec:corridor} studies a compact set $K^*$ of value vectors that an equilibrium can visit only during an initial stretch of bounded total quit probability (Lemma~\ref{lem:corridor}). Suppose now that Proposition~\ref{f2:prop:uniform} fails. Section~\ref{f2:sec:blocks} extracts intervals of dates of equilibria, with values outside $K^*$, whose total hazard tends to infinity while $M_{\{1,2\}}$ tends to zero. Section~\ref{f2:sec:clock} measures time on each interval by the probability that the game has ended and passes to a limit; the limit is a family of intervals of $[0,1]$, the \emph{limit cells}, each carrying the conditions of one date, and the complement of the cells has measure zero. A limit of this kind need not be a profile, because the cells could accumulate inside $(0,1)$. Sections~\ref{f2:sec:proj}, \ref{f2:sec:walls} and~\ref{f2:sec:zero} show that they do not. Section~\ref{f2:sec:real} then reads an equilibrium off the limit, in which players $1$ and $2$ are never active at the same date. Sections~\ref{f2:sec:avoid} to~\ref{f2:sec:noavoid} show that no such equilibrium exists: Sections~\ref{f2:sec:avoid} and~\ref{f2:sec:runs} restrict the order in which the supports can follow one another in it, Section~\ref{f2:sec:floors} shows that players $0$, $2$ and $3$ would be active together infinitely often, and Section~\ref{f2:sec:noavoid} derives a contradiction from a bounded quantity that would have to grow without bound. Section~\ref{f2:sec:end} concludes, and Section~\ref{f2:sec:computer} lists the two finite computations on which the proof depends.

\subsection{The conditions at one date}\label{f2:sec:setup}

\paragraph{Odds and the polynomials of the table.} At a date with all $p_i<1$ we write
\[
(a,s,b,c)=(\omega_0,\omega_1,\omega_2,\omega_3)
\]
for the odds $\omega_i=p_i/(1-p_i)$ of players $0,1,2,3$, and $D_i=\prod_{j\ne i}(1+\omega_j)$. We write $Y=Y(t)$ for the value at the date and $X=Y(t+1)$ for the value at the next date, and call them the \emph{current value} and the \emph{next value}. Section~\ref{sec:exact} writes $(a,f,g,h)$ for the odds, $\alpha_i$, $\beta_i$, $\theta_i$ for the polynomials $A_i$, $B_i$, $H_i$ below and $Y'$ for the next value; nothing of that section is used here. Multiplying the two payoffs of~\eqref{eq:QN} by $D_i$ gives
\begin{equation}\label{f2:eq:odds}
D_i\,Q_i=A_i,\qquad D_i\,N_i=B_i+X_i,
\end{equation}
where $A_i=\sum_{S\subseteq J\setminus\{i\}}r_i(S\cup\{i\})\prod_{j\in S}\omega_j$ and $B_i=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}r_i(S)\prod_{j\in S}\omega_j$. From Table~\ref{tab:game},
\begin{equation}\label{f2:eq:A}
\begin{aligned}
A_0&=4s+b-4c+2sb+4sc+4bc, & A_1&=-4a-b-2c+3ab+3ac-4bc-4abc,\\
A_2&=-4a-3s-2as-3ac+4sc-2asc, & A_3&=4a+s-3b-4as+2ab-3sb+2asb,
\end{aligned}
\end{equation}
\begin{equation}\label{f2:eq:B}
\begin{aligned}
B_0&=-s-2b+3c-2sb-2sc+4bc-3sbc, & B_1&=-2a-b+3c+ab+4ac+2bc+4abc,\\
B_2&=3a+3s-3c-3as-ac+2sc-asc, & B_3&=-a-2s+b-2asb,
\end{aligned}
\end{equation}
and the differences $H_i=A_i-B_i$ are
\begin{equation}\label{f2:eq:H}
\begin{aligned}
H_0&=5s+3b-7c+4sb+6sc+3sbc,\\
H_1&=-2a-5c+2ab-ac-6bc-8abc=2a(b-1)-c\,(5+a+6b+8ab),\\
H_2&=-7a-6s+3c+as-2ac+2sc-asc=-7a-6s+as+c\,(3-2a+2s-as),\\
H_3&=5a+3s-4b-4as+2ab-3sb+4asb=(5-4s)\,a+3s-b\,(4-2a+3s-4as).
\end{aligned}
\end{equation}
In terms of the quit probabilities, the payoffs from quitting are
\begin{equation}\label{f2:eq:Q}
\begin{aligned}
Q_0&=4p_1+p_2-4p_3-3p_1p_2+4p_1p_3+7p_2p_3-9p_1p_2p_3,\\
Q_1&=-4p_0-p_2-2p_3+8p_0p_2+9p_0p_3-p_2p_3-13p_0p_2p_3,\\
Q_2&=-4p_0-3p_1+5p_0p_1+p_0p_3+7p_1p_3-8p_0p_1p_3,\\
Q_3&=4p_0+p_1-3p_2-9p_0p_1+p_0p_2-p_1p_2+9p_0p_1p_2 .
\end{aligned}
\end{equation}

\begin{definition}\label{f2:def:stage}
A \emph{stage} is a triple $(p,X,Y)$ with $p\in[0,1)^4$ and $X,Y\in\R^4$ such that, with $Q_i$ and $N_i$ computed from $p$ and $X$ by~\eqref{eq:QN},
\begin{equation}\label{f2:eq:rows}
Y_i=N_i\quad\text{and}\quad Y_i\ge Q_i\quad\text{for every player }i,\qquad Y_i=Q_i\ \text{ if }p_i>0 .
\end{equation}
The \emph{support} of the stage is $\{i:p_i>0\}$; the stage is \emph{idle} if its support is empty. A \emph{mark} of the stage is a set $M$ of players that contains the support and such that $Y_i=Q_i$ for every $i\in M$. A player of $M$ with $p_i=0$ is called a \emph{ghost}.
\end{definition}

By~\eqref{f2:eq:odds}, the conditions~\eqref{f2:eq:rows} are equivalent to
\begin{equation}\label{f2:eq:thresholds}
D_iY_i=B_i+X_i\quad\text{and}\quad X_i\ge H_i\quad\text{for every }i,\qquad X_i=H_i\ \text{ for }i\in M,
\end{equation}
where $M$ is the support or any mark. An idle stage has $Y=X$. In an equilibrium every date is reached and every $p_i(t)<1$ (Lemma~\ref{f2:lem:nocert}), and $\bigl(p(t),Y(t+1),Y(t)\bigr)$ is a stage whose support is the support of date $t$: a player who is active at $t$ is indifferent between quitting and continuing, and a player who is not active weakly prefers to continue. Stages are also what remains of dates after passage to a limit: the set of stages with a given mark $M$ is closed in $[0,1)^4\times\R^4\times\R^4$, and a limit of dates with support $M$ at which some probabilities tend to zero is a stage with mark $M$ and ghosts.

For a stage let $h=1-\prod_i(1-p_i)$ be its hazard, $\lambda=\sum_ip_i$ its \emph{activity}, and
\[
F=\sum_{\emptyset\ne S\subseteq J}\Bigl(\prod_{j\in S}p_j\prod_{j\notin S}(1-p_j)\Bigr)\,r(S)\ \in\R^4
\]
the expected reward vector collected at the stage, with zero on the event that nobody quits. Since $\max_ip_i\le h\le\sum_ip_i$, we have $h\le\lambda\le4h$; also $p_i\le\omega_i$.

\begin{lemma}\label{f2:lem:onedate}
For every stage $(p,X,Y)$ with $|X_i|\le4$ for all $i$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $Y=F+(1-h)X$, and $|F_i|\le4h$, $|Y_i|\le4$, $|X_i-Y_i|\le8h$ for every $i$;
\item $|Q_i|\le4h$ and hence $Y_i\ge-4h$ for every $i$;
\item $|Y_i|\le4h$ for every player $i$ of a mark, in particular for every active player.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $Y_i=N_i$ and also $Y_i=Q_i$ when $p_i>0$, we have $Y_i=p_iQ_i+(1-p_i)N_i$, which is $F_i+(1-h)X_i$ by the definition of $Q_i$ and $N_i$. The rewards have absolute value at most $4$ and the probability that somebody quits is $h$, so $|F_i|\le4h$; then $|Y_i|\le4h+4(1-h)$ and $|X_i-Y_i|=|hX_i-F_i|\le8h$. (ii) In~\eqref{eq:QN} the term of $Q_i$ for $S=\emptyset$ is $r_i(\{i\})=0$, and the other terms have total probability $1-\prod_{j\ne i}(1-p_j)\le h$. (iii) follows from (ii) and $Y_i=Q_i$.
\end{proof}

For the supports with two or three players that occur below, the values of the active players are read off~\eqref{f2:eq:Q} by putting the probabilities of the inactive players equal to zero; for instance $Y_0=4p_1$ and $Y_1=-4p_0$ at a stage with support or mark $\{0,1\}$. The next values of the players of a mark are read off~\eqref{f2:eq:H} in the same way; for instance $X_0=5s$ and $X_1=-2a$ for the mark $\{0,1\}$.

\subsection{Bounds on values and on quit probabilities}\label{f2:sec:found}

This section derives the conditions at one date from the definition of an equilibrium, and proves the bounds on values and on quit probabilities that hold at every date of an equilibrium. It does not use the list of supports of Lemma~\ref{lem:alphabet}.

\paragraph{Plans from a reached date.} Fix a profile. For a player $j$ and a date $t$ with $\Prm(\tau_j\ge t)>0$ let $\nu_j^t$ be the law of $\tau_j$ given $\tau_j\ge t$; it is a plan from date $t$ in the sense of Section~\ref{sec:game}. For a reached date $t$ and a plan $\nu$ of player $i$ from date $t$, let $G_i^t(\nu)$ be the expected payoff of player $i$ when its quit date is drawn from $\nu$ and the quit dates of the other players are drawn independently from the laws $\nu_j^t$, $j\ne i$. The map $\nu\mapsto G_i^t(\nu)$ is affine.

\begin{lemma}\label{f2:b:lem:plans}
Fix a profile, a reached date $t$ and a player $i$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Given that date $t$ is reached, the dates $\tau_j$ are independent and $\tau_j$ has the law $\nu_j^t$. Hence $Y_i(t)=G_i^t(\nu_i^t)$; the plan that quits at date $t$ has payoff $Q_i(t)$; and if $p_i(t)<1$, then $N_i(t)=G_i^t(\nu_i^{t+1})$.
\item If the profile is an equilibrium, then $G_i^t(\nu)\le Y_i(t)$ for every plan $\nu$ of player $i$ from date $t$.
\item If the profile is an equilibrium, then $Q_i(t)\le Y_i(t)$. If moreover $p_i(t)<1$, then $Y_i(t)=N_i(t)$, and $Y_i(t)=Q_i(t)$ when $p_i(t)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The event that date $t$ is reached is the product event $\{\tau_j\ge t\text{ for all }j\}$, and it has positive probability. Conditioning a product measure on a product event of positive probability gives the product of the conditional laws. The three identities are the definitions of $Y_i(t)$, $Q_i(t)$ and $N_i(t)$: for the last one, under the plan $\nu_i^{t+1}$ player $i$ continues at date $t$ and receives $r_i(W)$ if the nonempty set $W$ of opponents quits at $t$; if $\Prm_{-i}^t(\emptyset)>0$, date $t+1$ is reached because $p_i(t)<1$, and the payoff given that nobody quits at $t$ is $Y_i(t+1)$ by the first identity at date $t+1$.

(b) Let $\mu_i$ be the law of $\tau_i$ and $m=\Prm(\tau_i\ge t)>0$, so that $\mu_i=\mu_i'+m\,\nu_i^t$, where $\mu_i'$ is the restriction of $\mu_i$ to the dates before $t$. For a plan $\nu$ from date $t$, the law $\mu_i'+m\,\nu$ is a strategy of player $i$. Let $\pi=\Prm(\tau_j\ge t\text{ for all }j\ne i)$; since $t$ is reached, $\pi>0$. When the date of player $i$ is drawn from a plan from date $t$, then on the event that some opponent has $\tau_j<t$ the game ends before date $t$ with a reward that does not depend on the plan, and on the complementary event, of probability $\pi$, the expected payoff is $G_i^t(\nu)$, respectively $G_i^t(\nu_i^t)$, by (a). The payoff being affine in the law of $\tau_i$, the strategy $\mu_i'+m\,\nu$ changes the payoff of player $i$ by $m\,\pi\,\bigl(G_i^t(\nu)-G_i^t(\nu_i^t)\bigr)$. In an equilibrium this is not positive.

(c) The first inequality is (b) for the plan that quits at $t$. If $p_i(t)<1$, then $\nu_i^t$ gives weight $p_i(t)$ to the date $t$ and is equal to $\nu_i^{t+1}$ on the remaining weight $1-p_i(t)$, so $Y_i(t)=p_i(t)\,Q_i(t)+(1-p_i(t))\,N_i(t)$ by (a), and $N_i(t)\le Y_i(t)$ by (b). If $p_i(t)=0$ this reads $Y_i(t)=N_i(t)$. If $0<p_i(t)<1$, then $Y_i(t)$ is an average with positive weights of two numbers that do not exceed it, and so $Q_i(t)=N_i(t)=Y_i(t)$.
\end{proof}

\begin{lemma}\label{f2:lem:nocert}
In an equilibrium of game 201/2:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item no player quits with probability one at a reached date; hence every date is reached and $p_i(t)<1$ for every player $i$ and every date $t$;
\item for every date $t$, the triple $\bigl(p(t),Y(t+1),Y(t)\bigr)$ is a stage, and its support is the support of date $t$;
\item for every date $t$, the profile in which the quit date of player $j$ has the law of $\tau_j-(t-1)$ given $\tau_j\ge t$ is an equilibrium of game 201/2. Its quit probabilities and its values at date $k$ are $p(t+k-1)$ and $Y(t+k-1)$. We call it the \emph{continuation} of the equilibrium from date $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Date $1$ is reached, and if date $u$ is reached and $p_j(u)<1$ for all $j$, then date $u+1$ is reached, because $\Prm(\tau_j\ge u+1\text{ for all }j)=\Prm(\tau_j\ge u\text{ for all }j)\prod_j(1-p_j(u))$. So it suffices to show that no player quits with probability one at a reached date. Suppose the contrary and let $t$ be the earliest reached date at which some player does. Let
\[
\Gamma=\{j:p_j(t)=1\}\ne\emptyset,\qquad \Lambda=\{j:0<p_j(t)<1\},
\]
let $\omega_j=p_j(t)/(1-p_j(t))>0$ for $j\in\Lambda$, and put $\omega_j=0$ for the players with $p_j(t)=0$. As before $(a,s,b,c)=(\omega_0,\omega_1,\omega_2,\omega_3)$; a letter is used only for a player outside $\Gamma$.

Let $i$ be a player such that $\Gamma\setminus\{i\}\ne\emptyset$. Some opponent of $i$ quits at date $t$ with probability one. Hence $\Prm_{-i}^t(\emptyset)=0$, the game ends at date $t$ whatever player $i$ does, and every plan of $i$ from date $t$ that does not quit at $t$ has the same payoff
\[
C_i=\sum_{\emptyset\ne W\subseteq J\setminus\{i\}}\Prm_{-i}^t(W)\,r_i(W),
\]
while the plan that quits at $t$ has payoff $Q_i(t)$. No value of a later date enters these two numbers. By Lemma~\ref{f2:b:lem:plans}: if $p_i(t)=0$, then $Y_i(t)=C_i$ and so $Q_i(t)\le C_i$; if $0<p_i(t)<1$, then $Y_i(t)=p_i(t)Q_i(t)+(1-p_i(t))C_i$ is an average of two numbers that do not exceed it, and so $Q_i(t)=C_i$; if $p_i(t)=1$, then $Y_i(t)=Q_i(t)\ge C_i$. Now $\Prm_{-i}^t(W)\ne0$ only if $W=(\Gamma\setminus\{i\})\cup T$ with $T\subseteq\Lambda\setminus\{i\}$, and then $\Prm_{-i}^t(W)=\prod_{j\in\Lambda\setminus\{i\}}(1-p_j(t))\prod_{j\in T}\omega_j$. Therefore
\[
Q_i(t)-C_i=\prod_{j\in\Lambda\setminus\{i\}}\bigl(1-p_j(t)\bigr)\cdot E_i,\qquad
E_i=\sum_{T\subseteq\Lambda\setminus\{i\}}\Bigl[r_i\bigl((\Gamma\setminus\{i\})\cup T\cup\{i\}\bigr)-r_i\bigl((\Gamma\setminus\{i\})\cup T\bigr)\Bigr]\prod_{j\in T}\omega_j ,
\]
and for every player $i$ with $\Gamma\setminus\{i\}\ne\emptyset$,
\begin{equation}\label{f2:b:eq:sign}
E_i\le0\ \text{ if }p_i(t)=0,\qquad E_i=0\ \text{ if }0<p_i(t)<1,\qquad E_i\ge0\ \text{ if }p_i(t)=1 .
\end{equation}
If $\Gamma$ has a single member, that player gets no condition. By~\eqref{f2:eq:A} and~\eqref{f2:eq:B}, the number $r_i(W\cup\{i\})-r_i(W)$ is the coefficient of $\prod_{j\in W}\omega_j$ in $H_i$. So $E_i$ is read off~\eqref{f2:eq:H} as follows: keep the monomials of $H_i$ that contain $\omega_j$ for every $j\in\Gamma\setminus\{i\}$, delete these factors, and put $\omega_j=0$ for the players $j$ with $p_j(t)=0$. The monomial $\prod_{j\in\Gamma\setminus\{i\}}\omega_j$ itself gives the constant term of $E_i$. In particular, if all monomials of $H_i$ that contain $\prod_{j\in\Gamma\setminus\{i\}}\omega_j$ have positive coefficients and this monomial is one of them, then $E_i>0$; and likewise with negative coefficients.

We first prove four implications.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item If $1\in\Gamma$, then $0\in\Gamma$. The monomials of $H_0$ that contain $s$ are $5s$, $4sb$, $6sc$, $3sbc$; their coefficients are positive, so $E_0>0$, and $p_0(t)=1$ by~\eqref{f2:b:eq:sign}.
\item If $3\in\Gamma$, then $p_1(t)=0$. The monomials of $H_1$ that contain $c$ are $-5c$, $-ac$, $-6bc$, $-8abc$; so $E_1<0$.
\item If $\{0,2\}\subseteq\Gamma$, then $3\in\Gamma$. The monomials of $H_3$ that contain $ab$ are $2ab$ and $4asb$; so $E_3>0$.
\item If $\{0,3\}\subseteq\Gamma$, then $p_2(t)=0$. The monomials of $H_2$ that contain $ac$ are $-2ac$ and $-asc$; so $E_2<0$.
\end{enumerate}
In each of (1) to (4) the monomial $\prod_{j\in\Gamma\setminus\{i\}}\omega_j$ occurs in the list for every possible $\Gamma$, with the sign stated.
If $1\in\Gamma$, then $0\in\Gamma$ by (1), $3\notin\Gamma$ by (2) and $2\notin\Gamma$ by (3), so $\Gamma=\{0,1\}$. If $1\notin\Gamma$ and $3\in\Gamma$, then $\Gamma$ is $\{3\}$, $\{0,3\}$ or $\{2,3\}$ by (4), and $s=0$ by (2). If $1\notin\Gamma$ and $3\notin\Gamma$, then $\Gamma$ is $\{0\}$ or $\{2\}$ by (3). Six cases remain.

\emph{$\Gamma=\{2\}$.} The monomials of $H_0$ that contain $b$ are $3b$, $4sb$, $3sbc$, so $E_0=3+4s+3sc>0$, although $p_0(t)<1$.

\emph{$\Gamma=\{3\}$ or $\Gamma=\{0,3\}$.} Here $s=0$. The monomials of $H_0$ that contain $c$ give $E_0=-7+6s+3sb=-7<0$, so $p_0(t)=0$; thus $\Gamma=\{3\}$ and $a=0$. The monomials of $H_2$ that contain $c$ give $E_2=3-2a+2s-as=3>0$, so $p_2(t)=1$, which contradicts $2\notin\Gamma$.

\emph{$\Gamma=\{2,3\}$.} Here $s=0$, and players $2$ and $3$ both quit with probability one. The monomials of $H_2$ that contain $c$ give $E_2=3-2a+2s-as=3-2a\ge0$, and those of $H_3$ that contain $b$ give $E_3=-4+2a-3s+4as=-4+2a\ge0$. These two inequalities require $a\le3/2$ and $a\ge2$.

\emph{$\Gamma=\{0,1\}$.} The monomials of $H_1$ that contain $a$, and those of $H_2$ and of $H_3$ that contain $as$, give
\[
E_1=-2+2b-c-8bc,\qquad E_2=1-c,\qquad E_3=-4+4b .
\]
Since $p_1(t)=1$, $E_1\ge0$, which forces $b\ge1$. So player $2$ is in $\Lambda$, $E_2=0$ and $c=1$. So player $3$ is in $\Lambda$, $E_3=0$ and $b=1$. But then $E_1=-9$.

\emph{$\Gamma=\{0\}$.} The monomials that contain $a$ give
\[
E_1=2(b-1)-c\,(1+8b),\qquad E_3=5-4s+2b+4sb=5+2b+4s(b-1).
\]
Since $p_3(t)<1$, $E_3\le0$; this forces $s>0$. So player $1$ is in $\Lambda$ and $E_1=0$, that is $2(b-1)=c(1+8b)\ge0$ and $b\ge1$. But then $E_3\ge5+2b>0$.

Every case is contradictory, which proves (i). (Counted by the three possibilities $p_j(t)=0$, $0<p_j(t)<1$, $p_j(t)=1$ for each player, with at least one player of the third kind, there are $3^4-2^4=65$ patterns; the implications (1) to (4) and the six cases cover all of them.)

(ii) By (i), every date $t$ is reached and $p(t)\in[0,1)^4$. By Lemma~\ref{f2:b:lem:plans}(c), $Y_i(t)=N_i(t)\ge Q_i(t)$ for every $i$, with $Y_i(t)=Q_i(t)$ if $p_i(t)>0$, where $N_i(t)$ is computed from $p(t)$ and $Y(t+1)$ by~\eqref{eq:QN}. These are the conditions~\eqref{f2:eq:rows}.

(iii) By Lemma~\ref{f2:b:lem:plans}(a), given that date $t$ is reached the quit dates are independent with the laws $\nu_j^t$, and by Lemma~\ref{f2:b:lem:plans}(b) the plan $\nu_i^t$ maximizes $G_i^t$ over all plans of player $i$ from date $t$, for every $i$. After the dates $t,t+1,\dots$ are renumbered $1,2,\dots$, this says that the laws $\nu_j^t$ form an equilibrium of game 201/2. Conditioning on $\tau_j\ge t$ and then on $\tau_j\ge t+k-1$ is conditioning on $\tau_j\ge t+k-1$, so the quit probabilities and the values of this profile at its date $k$ are those of the given equilibrium at date $t+k-1$.
\end{proof}

From here on, the dates of an equilibrium are all reached, Lemma~\ref{f2:lem:onedate} applies to every date (values are bounded by $4$ in absolute value), and a statement proved for all dates of all equilibria applies to the continuation from any date.

\begin{lemma}\label{f2:lem:box}
In an equilibrium, at every date $t$,
\[
\Bigl(-\tfrac65,\,-2,\,-\tfrac73,\,-\tfrac87\Bigr)\le Y(t)\le(4,\,4,\,3,\,1)\qquad\text{coordinatewise.}
\]
\end{lemma}

\begin{proof}
\emph{Lower bounds.} Fix a date $t$, a player $i$ and a number $q\in(0,1]$, and let player $i$ use the plan from date $t$ that quits at each date with probability $q$ as long as the game goes on: it quits at date $t+k$ with probability $q(1-q)^k$. Given that $t$ is reached, let $\sigma=\min_{j\ne i}\tau_j$ and, if $\sigma<\infty$, let $W$ be the set of opponents $j$ with $\tau_j=\sigma$. Given $\sigma<\infty$ and $W$, player $i$ quits before $\sigma$ with probability $1-(1-q)^{\sigma-t}$ and then receives $r_i(\{i\})=0$; it quits at $\sigma$ with probability $(1-q)^{\sigma-t}q$ and receives $r_i(W\cup\{i\})$; otherwise it receives $r_i(W)$. Its conditional expected payoff is therefore
\[
(1-q)^{\sigma-t}\,g_i^q(W),\qquad g_i^q(W)=q\,r_i(W\cup\{i\})+(1-q)\,r_i(W).
\]
If $\sigma=\infty$, player $i$ quits alone at a finite date and receives $0$. So if $m\le0$ is a lower bound for the seven numbers $g_i^q(W)$, $\emptyset\ne W\subseteq J\setminus\{i\}$, the payoff of the plan is at least $m$, and $Y_i(t)\ge m$ by Lemma~\ref{f2:b:lem:plans}(b). From Table~\ref{tab:game}, with $q=3/5$ for player $0$, $q=2/3$ for player $2$ and $q=2/7$ for player $3$:
\begin{center}
\begin{tabular}{l@{\hspace{1.2em}}lllllll}
\toprule
$i=0$, $q=\tfrac35$ & $\{1\}$: $2$ & $\{2\}$: $-\tfrac15$ & $\{1,2\}$: $\tfrac25$ & $\{3\}$: $-\tfrac65$ & $\{1,3\}$: $\tfrac85$ & $\{2,3\}$: $4$ & $\{1,2,3\}$: $-\tfrac65$\\[2pt]
$i=2$, $q=\tfrac23$ & $\{0\}$: $-\tfrac53$ & $\{1\}$: $-1$ & $\{0,1\}$: $-\tfrac73$ & $\{3\}$: $-1$ & $\{0,3\}$: $-\tfrac73$ & $\{1,3\}$: $\tfrac{10}3$ & $\{0,1,3\}$: $-\tfrac53$\\[2pt]
$i=3$, $q=\tfrac27$ & $\{0\}$: $\tfrac37$ & $\{1\}$: $-\tfrac87$ & $\{0,1\}$: $-\tfrac87$ & $\{2\}$: $-\tfrac17$ & $\{0,2\}$: $\tfrac47$ & $\{1,2\}$: $-\tfrac67$ & $\{0,1,2\}$: $-\tfrac67$\\
\bottomrule
\end{tabular}
\end{center}
Each entry is a set $W$ of opponents followed by $g_i^q(W)$. The smallest entries of the three lines are $-6/5$, $-7/3$ and $-8/7$. For player $1$ we use the plan that never quits: it pays $r_1(W)$ if $\sigma<\infty$, and the seven numbers $r_1(W)$, $\emptyset\ne W\subseteq\{0,2,3\}$, are $-2,-1,1,3,4,2,4$ in the order of the rows of Table~\ref{tab:game}; it pays $-1$ if $\sigma=\infty$. So $Y_1(t)\ge-2$.

\emph{Upper bounds.} All rewards are at most $4$, so $Y_0(t)\le4$ and $Y_1(t)\le4$. Let $i\in\{2,3\}$ and put $c_2=3$, $c_3=1$. The rewards $r_i(W)$ of player $i$ when a nonempty set $W$ of opponents quits and $i$ does not are, in the order of the rows of Table~\ref{tab:game}, $3,3,-3,-3,-1,2,-1$ for $i=2$ and $-1,-2,0,1,0,0,-2$ for $i=3$; so $r_i(W)\le c_i$ for these $W$. Write $s_i(t)=\Prm_{-i}^t(\emptyset)=\prod_{j\ne i}(1-p_j(t))$. By Lemma~\ref{f2:lem:nocert}, $Y_i(t)=N_i(t)$, and by~\eqref{eq:QN}
\[
Y_i(t)\le\bigl(1-s_i(t)\bigr)c_i+s_i(t)\,Y_i(t+1),\qquad\text{that is}\qquad Y_i(t)-c_i\le s_i(t)\bigl(Y_i(t+1)-c_i\bigr).
\]
Iterating, for every $u>t$,
\begin{equation}\label{f2:b:eq:unroll}
Y_i(t)-c_i\le\pi(u)\bigl(Y_i(u)-c_i\bigr),\qquad \pi(u)=\prod_{r=t}^{u-1}s_i(r).
\end{equation}
The numbers $\pi(u)$ decrease to a limit $\pi_\infty\ge0$. If $\pi_\infty=0$, the right side of~\eqref{f2:b:eq:unroll} is at most $4\pi(u)$, which tends to $0$, and $Y_i(t)\le c_i$. Let $\pi_\infty>0$. Given that date $u$ is reached, the probability that no opponent of $i$ quits at any date from $u$ on is $\prod_{r\ge u}s_i(r)=\pi_\infty/\pi(u)$, by Lemma~\ref{f2:b:lem:plans}(a). On that event player $i$ receives $0$ if it quits at some date and $-1$ if it never quits; on the complementary event it receives at most $4$. Hence $Y_i(u)\le4\bigl(1-\pi_\infty/\pi(u)\bigr)$, which tends to $0$ as $u\to\infty$, and the right side of~\eqref{f2:b:eq:unroll} has upper limit at most $-\pi_\infty c_i<0$. Again $Y_i(t)\le c_i$.
\end{proof}

In the next lemma the \emph{box} is the set of vectors $v\in\R^4$ with $(-\frac65,-2,-\frac73,-\frac87)\le v\le(4,4,3,1)$. The lemma is stated for stages, so that it can be applied to limits of dates; the list of supports is not used.

\begin{lemma}\label{lem:caps}
Let $(p,X,Y)$ be a stage whose next value $X$ lies in the box, let $(a,s,b,c)$ be its odds and $M$ a mark of it. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $a\le1$, $s\le1$, $b\le\frac43$ and $c\le\frac43$, that is $p_0,p_1\le\frac12$ and $p_2,p_3\le\frac47$; hence $1-h\ge\varrho$, where $\varrho=\frac9{196}$;
\item if $p_2=0$, in particular if $M$ is one of $\{0,1\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, then $a\le\frac15$ and $s\le\frac13$, that is $p_0\le\frac16$ and $p_1\le\frac14$;
\item if $1\in M$, in particular if player $1$ is active, then $c\le\frac25$, that is $p_3\le\frac27$.
\end{enumerate}
In particular, at every date $t$ of an equilibrium: $p_0(t),p_1(t)\le\frac12$, $p_2(t),p_3(t)\le\frac47$ and $1-h(t)\ge\varrho$; if the support is $\{0,1\}$, $\{0,3\}$ or $\{0,1,3\}$, then $p_0(t)\le\frac16$; if it is $\{0,1\}$, $\{1,3\}$ or $\{0,1,3\}$, then $p_1(t)\le\frac14$; and if player $1$ is active, then $p_3(t)\le\frac27$.
\end{lemma}

\begin{proof}
The last sentence follows from the first part by Lemmas~\ref{f2:lem:nocert} and~\ref{f2:lem:box}, with $X=Y(t+1)$ and $M$ the support of date $t$. For a stage, \eqref{f2:eq:thresholds} and the position of $X$ give
\begin{equation}\label{f2:b:eq:used}
\begin{gathered}
H_0\le4,\qquad H_2\le4,\qquad H_3\le1;\\
H_0\ge-\tfrac65\text{ if }a>0,\quad\ H_1\ge-2\text{ if }1\in M,\quad\ H_2\ge-\tfrac73\text{ if }b>0,\quad\ H_3\ge-\tfrac87\text{ if }c>0 ,
\end{gathered}
\end{equation}
because $H_i\le X_i$ for every $i$ and $H_i=X_i$ for the players of $M$, which include the active players. We use~\eqref{f2:eq:H} throughout.

(iii) Let $1\in M$. By~\eqref{f2:b:eq:used}, $c\,(5+a+6b+8ab)\le2+2a(b-1)$. Since
\[
\tfrac25\,(5+a+6b+8ab)-\bigl[2+2a(b-1)\bigr]=\tfrac{12}5a+\tfrac{12}5b+\tfrac65ab\ \ge0 ,
\]
we get $c\,(5+a+6b+8ab)\le\frac25(5+a+6b+8ab)$, and $c\le\frac25$.

(i) We bound the four odds in the order $s$, $c$, $b$, $a$; in each step the cases are distinguished by which of the other odds vanish, and they exhaust all possibilities.

\emph{The bound $s<1$.} Suppose $s\ge1$. Player $1$ is active, so $c\le\frac25$ by (iii). Now $H_0=s\,(5+4b+6c+3bc)+3b-7c$ is increasing in $s$, hence $H_0\ge5+7b-c+3bc\ge5-c\ge\frac{23}5>4$, against~\eqref{f2:b:eq:used}.

\emph{The bound $c\le\frac43$.} If $s>0$, then $c\le\frac25$ by (iii). If $s=0$ and $a=0$, then $H_2=3c$, and $c\le\frac43$ by $H_2\le4$. Let $s=0$ and $a>0$. Then $H_0=3b-7c\ge-\frac65$, that is
\begin{equation}\label{f2:b:eq:c023}
c\le\frac{15b+6}{35} .
\end{equation}
If $b=0$ this gives $c\le\frac6{35}$. Let $b>0$; we may assume $c>0$, so that the support is $\{0,2,3\}$. Then $H_3=5a-b(4-2a)\ge-\frac87$ and $H_2=-7a+c(3-2a)\ge-\frac73$, that is
\[
a\,(35+14b)\ge28b-8\qquad\text{and}\qquad a\le\frac{7+9c}{21+6c} .
\]
The last fraction is increasing in $c$, and at $c=(15b+6)/35$ it equals $(299+135b)/(771+90b)$. With~\eqref{f2:b:eq:c023} we get $(28b-8)(771+90b)\le(299+135b)(35+14b)$, that is
\[
630b^2+11957b-16633\le0 .
\]
The left side is increasing in $b\ge0$ and equals $\frac{1289}3>0$ at $b=\frac43$. Hence $b<\frac43$, and $c<\frac{26}{35}$ by~\eqref{f2:b:eq:c023}.

\emph{The bound $b\le\frac43$.} If $c=0$, then $H_0=5s+3b+4sb\ge3b$, and $b\le\frac43$ by $H_0\le4$. If $c>0$ and $a=0$, then $H_3=3s-b(4+3s)\ge-\frac87$, so $b\le(3s+\frac87)/(3s+4)<1$. If $c>0$, $a>0$ and $s=0$, then $b<\frac43$ was shown in the preceding step. Let $a,s,b,c>0$ and suppose $b\ge\frac43$. By the steps above, $s<1$ and $c\le\frac25$. From $3b-7c\le H_0\le4$ we get $b\le(4+7c)/3\le\frac{34}{15}<\frac{14}5$. Hence
\[
\tfrac2{13}\,(5+a+6b+8ab)-\bigl[2+2a(b-1)\bigr]=\tfrac1{13}\bigl[12b-16+a\,(28-10b)\bigr]\ \ge0 ,
\]
and as in (iii) this gives $c\le\frac2{13}$. Next,
\begin{equation}\label{f2:b:eq:H2up}
H_2-(-6a+3c)=-a\,(1-s)-2s\,(3-c)-ac\,(2+s)\ \le0\qquad\text{when }s\le1\text{ and }c\le3 ,
\end{equation}
so $-\frac73\le H_2\le-6a+3c$ and $a\le\frac7{18}+\frac c2\le\frac{109}{234}<\frac34$. Finally $H_3=5a-(4-2a)\,b+s\,(3-4a)(1-b)$, where the last term is negative because $a<\frac34$ and $b>1$. So $-\frac87\le H_3\le5a-(4-2a)\,b$, that is $a\ge(28b-8)/(35+14b)$. This fraction is increasing in $b$ and equals $\frac{88}{161}$ at $b=\frac43$. But $\frac{88}{161}>\frac{109}{234}$, a contradiction. So $b<\frac43$.

\emph{The bound $a\le1$.} If $b=0$ and $s>0$, then $H_1=-2a-c\,(5+a)\ge-2$, so $a\le1$. If $b=0$ and $s=0$, then $H_3=5a\le1$. If $b>0$ and $s>0$, then $s<1$ and $c\le\frac25$, so by~\eqref{f2:b:eq:H2up} $-\frac73\le H_2\le-6a+3c$ and $a\le\frac7{18}+\frac c2\le\frac{53}{90}$. If $b>0$ and $s=0$, then $H_2=-7a+c(3-2a)\ge-\frac73$ gives $a\le(7+9c)/(21+6c)$, which is at most $1$ because $c\le\frac43$.

Finally $1-h=\prod_i(1-p_i)\ge(\frac12)^2(\frac37)^2=\frac9{196}$.

(ii) Let $b=0$. Then $H_3=a\,(5-4s)+3s\le1$ by~\eqref{f2:b:eq:used}. By (i), $s\le1$, so $5-4s\ge1$. Hence $3s\le1$ and
\[
a\le\frac{1-3s}{5-4s}\le\frac15 ,\qquad\text{because }5\,(1-3s)-(5-4s)=-11s\le0 .
\]
If $M$ is contained in $\{0,1,3\}$, then $p_2=0$, because a mark contains the support.
\end{proof}

\begin{remark}\label{f2:b:rem:used}
The proof of Lemma~\ref{lem:caps} uses the following and nothing else. Part (iii) uses $X_1=H_1$ and $X_1\ge-2$. Part (i) uses the conditions~\eqref{f2:eq:thresholds} of a stage, the four lower bounds of the box, and the upper bounds $X_0\le4$, $X_2\le4$, $X_3\le4$ (in the step for $a$ with $b=s=0$, the bound $H_3\le4$ gives $a\le\frac45$). Part (ii) uses in addition $X_3\le1$. Hence (i) and (iii) hold for every stage with $(-\frac65,-2,-\frac73,-\frac87)\le X\le(4,4,4,4)$. The bound $b\le\frac43$ is attained: $p=(0,0,\frac47,0)$, $X=(4,0,0,0)$, $Y=(\frac47,-\frac47,0,\frac47)$ is a stage with $X$ in the box.
\end{remark}

\begin{lemma}\label{f2:lem:hazard}
In an equilibrium, $\sum_{t\ge u}h(t)=\infty$ for every date $u$. Consequently, given that date $u$ is reached, the game ends with probability one.
\end{lemma}

\begin{proof}
Suppose $\sum_{t\ge u}h(t)<\infty$ for some $u$. For $v\ge u$, given that date $v$ is reached, the probability that somebody quits at some date from $v$ on is
\[
\varepsilon_v=1-\prod_{r\ge v}\bigl(1-h(r)\bigr)\le\sum_{r\ge v}h(r),
\]
which tends to $0$ as $v\to\infty$. The payoff of a player is $-1$ if nobody ever quits and at most $4$ otherwise, so $Y_i(v)\le-(1-\varepsilon_v)+4\varepsilon_v=-1+5\varepsilon_v$. On the other hand $Y_i(v)\ge Q_i(v)\ge-4h(v)$ by Lemma~\ref{f2:lem:onedate}(ii). Hence $-4h(v)\le-1+5\varepsilon_v$ for all $v\ge u$; the left side tends to $0$ and the right side to $-1$, which is impossible. For the second statement, the probability that nobody quits from date $u$ on, given that $u$ is reached, is $\prod_{t\ge u}(1-h(t))\le\exp\bigl(-\sum_{t\ge u}h(t)\bigr)=0$.
\end{proof}

The last two lemmas are bounds for the payoff from quitting. A polynomial in several variables is \emph{multiaffine} if it is affine in each variable when the others are fixed. On a box $\prod_j[0,u_j]$ the value of a multiaffine function $f$ at a point $x$ is a weighted average of its values at the corners, the corner $e$ having the weight $\prod_jw_j$ with $w_j=x_j/u_j$ if $e_j=u_j$ and $w_j=1-x_j/u_j$ if $e_j=0$; so $f$ lies between its smallest and its largest corner value, and the weight of the corner $0$ is $1$ only at $x=0$. By~\eqref{f2:eq:Q}, $Q_i$ is multiaffine in the probabilities of the opponents of $i$.

\begin{lemma}\label{f2:b:lem:cur1}
Let $p\in[0,1)^4$ with $p_0\le\frac12$ and $p_2,p_3\le\frac47$; in particular, let $p_0\le\frac12$, $p_2\le\frac47$ and $p_3\le\frac27$. Then $Q_1\le0$, and $Q_1<0$ if some opponent of player $1$ has positive probability. In particular, at a stage with these bounds and with a mark that contains player $1$, $Y_1\le0$, and $Y_1<0$ if some opponent of player $1$ is active.
\end{lemma}

\begin{proof}
By~\eqref{f2:eq:Q}, the values of $Q_1$ at the corners $(p_0,p_2,p_3)$ of the box $[0,\frac12]\times[0,\frac47]\times[0,\frac47]$ are
\begin{center}
\begin{tabular}{cccccccc}
\toprule
$(0,0,0)$ & $(\frac12,0,0)$ & $(0,\frac47,0)$ & $(0,0,\frac47)$ & $(\frac12,\frac47,0)$ & $(\frac12,0,\frac47)$ & $(0,\frac47,\frac47)$ & $(\frac12,\frac47,\frac47)$\\
\midrule
$0$ & $-2$ & $-\frac47$ & $-\frac87$ & $-\frac27$ & $-\frac47$ & $-\frac{100}{49}$ & $-\frac{64}{49}$\\
\bottomrule
\end{tabular}
\end{center}
All are negative except the value $0$ at the corner $0$, whose weight is less than $1$ unless $p_0=p_2=p_3=0$. This proves the statement on $Q_1$. If player $1$ belongs to a mark of a stage, then $Y_1=Q_1$.
\end{proof}

\begin{lemma}\label{f2:b:lem:q0}
Let $p\in[0,1)^4$ with $p_1\le\frac12$ and $p_2,p_3\le\frac47$. Then $Q_0\le2$.
\end{lemma}

\begin{proof}
By~\eqref{f2:eq:Q}, the values of $Q_0$ at the corners $(p_1,p_2,p_3)$ of the box $[0,\frac12]\times[0,\frac47]\times[0,\frac47]$ are
\begin{center}
\begin{tabular}{cccccccc}
\toprule
$(0,0,0)$ & $(\frac12,0,0)$ & $(0,\frac47,0)$ & $(0,0,\frac47)$ & $(\frac12,\frac47,0)$ & $(\frac12,0,\frac47)$ & $(0,\frac47,\frac47)$ & $(\frac12,\frac47,\frac47)$\\
\midrule
$0$ & $2$ & $\frac47$ & $-\frac{16}7$ & $\frac{12}7$ & $\frac67$ & $\frac47$ & $\frac{68}{49}$\\
\bottomrule
\end{tabular}
\end{center}
and the largest of them is $2$.
\end{proof}

\subsection{The supports that occur}\label{f2:sec:alphabet}

\begin{lemma}\label{lem:alphabet}
In an equilibrium the support of every date is empty or one of the nine sets
\[
\{0,1\},\quad\{0,2\},\quad\{0,1,2\},\quad\{0,3\},\quad\{1,3\},\quad\{0,1,3\},\quad\{0,2,3\},\quad\{1,2,3\},\quad\{0,1,2,3\}.
\]
In particular, at least two players are active at every non-idle date.
\end{lemma}

The lemma says that the six supports $\{3\}$, $\{2,3\}$, $\{1\}$, $\{2\}$, $\{1,2\}$ and $\{0\}$ do not occur. We exclude them in this order, in Lemmas~\ref{f2:al:lem:no3}, \ref{f2:al:lem:no1}, \ref{f2:al:lem:no12} and~\ref{f2:al:lem:no0}; the proof of Lemma~\ref{lem:alphabet} is completed at the end of the subsection. The exclusions of the first five supports are proved by hand. The exclusion of the support $\{0\}$ is computer-assisted: Lemmas~\ref{f2:al:lem:exit} to~\ref{f2:al:lem:second} reduce it by hand to a statement about a recursion that depends on two parameters ranging over a rectangle (Lemma~\ref{f2:al:lem:cover}), and that statement is verified by a program, in integer arithmetic, on a cover of the rectangle; the program examines $14{,}995$ boxes. The computation is described in the proof of Lemma~\ref{f2:al:lem:cover} and listed in Section~\ref{f2:sec:computer}.

Throughout this subsection an equilibrium is fixed. By Lemma~\ref{f2:lem:nocert}, every date $t$ gives the stage $\bigl(p(t),Y(t+1),Y(t)\bigr)$; as in Section~\ref{f2:sec:setup} we write $Y$ for the current value and $X$ for the next value of the date under consideration, $(a,s,b,c)$ for its odds, and we omit the odds of the players who are not active. All current and next values lie in the box of Lemma~\ref{f2:lem:box}, and we use the bounds $a\le1$, $s\le1$, $b\le\frac43$, $c\le\frac43$ of Lemma~\ref{lem:caps}(i), that is $p_0,p_1\le\frac12$ and $p_2,p_3\le\frac47$, without further mention. An idle date has $Y(t)=Y(t+1)$, and by Lemma~\ref{f2:lem:hazard} every date is followed by a non-idle date. So for every date $t$ there is the \emph{next non-idle date} $u>t$, and
\[
Y(u)=Y(t+1):
\]
the current value of $u$ is the next value of $t$. All arguments below compare what date $t$ requires of its next value with what the support of date $u$ allows for its current value. Recall from~\eqref{f2:eq:rows}, \eqref{f2:eq:odds} and~\eqref{f2:eq:thresholds} that $Y_i\ge Q_i=A_i/D_i$ and $X_i\ge H_i$ for every player $i$, with equality for the active players, and that $D_i>0$.

\paragraph{Signs of the current values.}

\begin{lemma}\label{f2:al:lem:signs}
At a date with support $S\ne\emptyset$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $Y_1=0$ if $S=\{1\}$, and $Y_1<0$ if $1\in S$ and $S\ne\{1\}$;
\item $Y_0=0$ if $S=\{0\}$; $Y_0>0$ if $S\subseteq\{0,1,2\}$ and $S\ne\{0\}$; and $Y_0<0$ if $S=\{0,3\}$;
\item $Y_2=0$ if $S=\{2\}$ or $S=\{2,3\}$; $Y_2\ge0$ if $S=\{3\}$; and $Y_2<0$ if $2\in S$ and $S$ contains $0$ or $1$;
\item $Y_3=0$ if $S=\{3\}$; $Y_3<0$ if $S=\{2,3\}$; and $Y_3>0$ if $S\subseteq\{0,1,3\}$ and $S\ne\{3\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
A player who is active alone has $Y_i=Q_i=r_i(\{i\})=0$. This gives the statements for $S=\{1\}$ in~(i), $S=\{0\}$ in~(ii), $S=\{2\}$ in~(iii) and $S=\{3\}$ in~(iv).

(i) If $1\in S$ and $S\ne\{1\}$, then $Y_1=Q_1<0$ by Lemma~\ref{f2:b:lem:cur1}.

(ii) If $S\subseteq\{0,1,2\}$, then $c=0$ and $A_0=4s+b+2sb$ by~\eqref{f2:eq:A}; this is positive when $S\ne\{0\}$, and $Y_0\ge Q_0=A_0/D_0$. If $S=\{0,3\}$, then $Y_0=Q_0=-4p_3<0$ by~\eqref{f2:eq:Q}.

(iii) By~\eqref{f2:eq:Q}, $Q_2=0$ when $p_0=p_1=0$. Hence $Y_2=Q_2=0$ if $S$ is $\{2\}$ or $\{2,3\}$, and $Y_2\ge Q_2=0$ if $S=\{3\}$. Let $2\in S$. Then $Y_2=A_2/D_2$, and by~\eqref{f2:eq:A}
\[
A_2=-4a-2as-3ac-2asc-s\,(3-4c).
\]
If $s>0$, then player $1$ is active and $c\le\frac25$ by Lemma~\ref{lem:caps}(iii), so that $3-4c>0$. Hence $A_2<0$ as soon as $a>0$ or $s>0$.

(iv) By~\eqref{f2:eq:Q}, $Y_3=Q_3=-3p_2<0$ if $S=\{2,3\}$. If $S\subseteq\{0,1,3\}$, then $p_2=0$ and
\[
Y_3\ge Q_3=4p_0+p_1-9p_0p_1=4p_0\,(1-2p_1)+p_1\,(1-p_0).
\]
Both terms are nonnegative because $p_1\le\frac12$; the second is positive if $p_1>0$, and the first is $4p_0>0$ if $p_1=0$ and $p_0>0$. So $Y_3>0$ when $S\ne\{3\}$.
\end{proof}

\begin{corollary}\label{f2:al:cor:ledger}
If $Y_2>0$ and $Y_3\le0$ at a non-idle date, then its support is $\{3\}$.
\end{corollary}

\begin{proof}
By Lemma~\ref{f2:al:lem:signs}(iii), $Y_2\le0$ for the eight supports that contain player $2$. By Lemma~\ref{f2:al:lem:signs}(iv), $Y_3>0$ for the six nonempty subsets of $\{0,1,3\}$ other than $\{3\}$. These are fourteen of the fifteen supports.
\end{proof}

\begin{lemma}\label{f2:al:lem:no3}
The supports $\{2,3\}$ and $\{3\}$ do not occur.
\end{lemma}

\begin{proof}
Let $t$ be a date with support $\{2,3\}$ and odds $(b,c)$. By~\eqref{f2:eq:H} with $a=s=0$, $X_2=H_2=3c>0$ and $X_3=H_3=-4b<0$. The next non-idle date then has $Y_2>0$ and $Y_3<0$. By Corollary~\ref{f2:al:cor:ledger} its support is $\{3\}$, but then $Y_3=0$. This is a contradiction.

Let $t$ be a date with support $\{3\}$ and odds $c$. Then $X_3=H_3=0$ and $X_2\ge H_2=3c>0$. By Corollary~\ref{f2:al:cor:ledger} the next non-idle date has support $\{3\}$, and by induction every non-idle date after $t$ has support $\{3\}$. By Lemma~\ref{f2:lem:hazard} the game, once date $t+1$ is reached, ends with probability one, and it ends with the quitting set $\{3\}$. Hence $Y_2(t+1)=r_2(\{3\})=-3$, which contradicts $X_2>0$.
\end{proof}

\paragraph{Dates with support $\{0,2\}$ or $\{0,2,3\}$.} The next lemma collects the formulas for these two supports. In~(iii), and in the rest of this subsection, $U$, $V$ and $W$ are real numbers.

\begin{lemma}\label{f2:al:lem:formulas}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item At a date with support $\{0,2\}$ and odds $(a,b)$,
\[
\begin{gathered}
Y_0=p_2,\qquad Y_2=-4p_0,\qquad Y_3\ge4p_0-(3-p_0)\,p_2,\\
X_0=3b,\qquad X_2=-7a,\qquad X_3\ge5a-4b+2ab,\qquad X_1=(1+a)(1+b)\,Y_1+2a+b-ab,
\end{gathered}
\]
and $a\le\frac13$.
\item At a date with support $\{0,2,3\}$, odds $(a,b,c)$ and quit probabilities $(p_0,p_2,p_3)$,
\[
\begin{gathered}
Y_0=p_2-(4-7p_2)\,p_3,\qquad Y_2=-p_0\,(4-p_3),\qquad Y_3=4p_0-(3-p_0)\,p_2,\\
X_0=3b-7c,\qquad X_2=-(7+2c)\,a+3c,\qquad X_3=5a-(4-2a)\,b,\\
Y_1=F_1+(1-p_0)(1-p_2)(1-p_3)\,X_1,\qquad F_1=-2p_0-p_2+3p_3+4p_0p_2+3p_0p_3-3p_0p_2p_3 .
\end{gathered}
\]
Moreover $Y_0\le p_2\le\frac47$ and $3p_0\le-Y_2\le\frac{19}{14}$.
\item If a date with support $\{0,2,3\}$ has the current values $Y_0=V$, $Y_2=-U$ and $Y_3=W$, then $x=p_3$ is a zero of the polynomial
\begin{equation}\label{f2:al:eq:quad}
P(x)=e_0+e_1x+e_2x^2,\qquad
\begin{aligned}
e_0&=4U-(12-U)\,V-4W,\\
e_1&=32U+3V-48-27W,\\
e_2&=12+7W,
\end{aligned}
\end{equation}
the other two probabilities are $p_0=U/(4-x)$ and $p_2=(V+4x)/(1+7x)$, and $e_2\ge4$. More precisely, $P(x)=(4-x)(1+7x)\bigl(\Phi(x)-W\bigr)$, where
\[
\Phi(x)=\frac{4U}{4-x}-\Bigl(3-\frac{U}{4-x}\Bigr)\frac{V+4x}{1+7x}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The current values are read off~\eqref{f2:eq:Q} with $p_1=p_3=0$; for the inactive player $3$, $Y_3\ge Q_3$. The next values are read off~\eqref{f2:eq:H} with $s=c=0$; for player $3$, $X_3\ge H_3$. For the inactive player $1$, \eqref{f2:eq:odds} gives $D_1Y_1=B_1+X_1$ with $D_1=(1+a)(1+b)$ and $B_1=-2a-b+ab$ by~\eqref{f2:eq:B}. Finally $-7a=X_2\ge-\frac73$ by Lemma~\ref{f2:lem:box}.

(ii) The current values are read off~\eqref{f2:eq:Q} with $p_1=0$, the next values off~\eqref{f2:eq:H} with $s=0$. For the inactive player $1$, Lemma~\ref{f2:lem:onedate}(i) gives $Y_1=F_1+(1-h)X_1$; the rewards of player $1$ for the quitting sets $\{0\}$, $\{2\}$, $\{3\}$, $\{0,2\}$, $\{0,3\}$, $\{2,3\}$, $\{0,2,3\}$ are $-2$, $-1$, $3$, $1$, $4$, $2$, $4$ by Table~\ref{tab:game}, and the expansion of
\[
\begin{aligned}
F_1={}&-2p_0(1-p_2)(1-p_3)-p_2(1-p_0)(1-p_3)+3p_3(1-p_0)(1-p_2)\\
&+p_0p_2(1-p_3)+4p_0p_3(1-p_2)+2p_2p_3(1-p_0)+4p_0p_2p_3
\end{aligned}
\]
is the polynomial of the statement. Since $p_2\le\frac47$, $Y_0\le p_2$; since $p_3\le1$, $-Y_2\ge3p_0$. For the upper bound, $X_2\ge-\frac73$ by Lemma~\ref{f2:lem:box}, which reads $a\,(21+6c)\le7+9c$, that is $p_0=a/(1+a)\le(7+9c)/(28+15c)$. With $4-p_3=(4+3c)/(1+c)$ we obtain
\[
-Y_2=p_0\,\frac{4+3c}{1+c}\le\frac{(7+9c)(4+3c)}{(28+15c)(1+c)}\le\frac{19}{14},
\]
the last step because $19\,(28+15c)(1+c)-14\,(7+9c)(4+3c)=(4-3c)(35+31c)\ge0$ for $c\le\frac43$.

(iii) The first two equations of~(ii) give $p_0=U/(4-x)$ and $p_2=(V+4x)/(1+7x)$. Inserted into the third, they give $W=\Phi(x)$, and
\[
(4-x)(1+7x)\,\Phi(x)=4U(1+7x)-(12-3x-U)(V+4x)=4U-(12-U)\,V+(32U+3V-48)\,x+12x^2 ,
\]
while $(4-x)(1+7x)=4+27x-7x^2$. Hence $(4-x)(1+7x)\bigl(\Phi(x)-W\bigr)=P(x)$. Finally $W=Y_3\ge-\frac87$ by Lemma~\ref{f2:lem:box}, so $e_2\ge4$.
\end{proof}

\begin{lemma}\label{f2:al:lem:next}
If a date has $X_0>0$, $X_1>0$ and $X_2<0$, then the next non-idle date has support $\{0,2\}$ or $\{0,2,3\}$.
\end{lemma}

\begin{proof}
Let $S$ be the support of the next non-idle date; its current value is $Y=X$. By Lemma~\ref{f2:al:lem:signs}(i), $Y_1>0$ gives $1\notin S$. By Lemma~\ref{f2:al:lem:signs}(ii), $Y_0>0$ excludes $\{0\}$ and $\{0,3\}$. By Lemma~\ref{f2:al:lem:signs}(iii), $Y_2<0$ excludes $\{2\}$, $\{2,3\}$ and $\{3\}$. The remaining subsets of $\{0,2,3\}$ are $\{0,2\}$ and $\{0,2,3\}$.
\end{proof}

\begin{lemma}\label{f2:al:lem:trap}
There is no date with support $\{0,2\}$ and odds $(a,b)$ at which $Y_1\ge0$ and $b\ge\frac{24}{47}\,a$.
\end{lemma}

\begin{proof}
Call such a date a \emph{trap date}, and let $t$ be one. By Lemma~\ref{f2:al:lem:formulas}(i), $X_0=3b>0$, $X_2=-7a<0$ and $X_1\ge2a+b-ab=a\,(2-b)+b>0$. By Lemma~\ref{f2:al:lem:next} the next non-idle date $u$ has support $\{0,2\}$ or $\{0,2,3\}$. In both cases $3b=Y_0(u)\le p_2(u)\le\frac47$ by Lemma~\ref{f2:al:lem:formulas}, so $b\le\frac4{21}$.

\emph{The date $u$ does not have support $\{0,2,3\}$.} Suppose it has. Its current values are $Y_0=V$, $Y_2=-U$ and $Y_3=W$ with $V=3b$, $U=7a$ and $W=X_3(t)\ge5a-4b+2ab$. By Lemma~\ref{f2:al:lem:formulas}(ii), $U\le\frac{19}{14}$, so $a\le\frac{19}{98}$. By Lemma~\ref{f2:al:lem:formulas}(iii), $x=p_3(u)\in(0,\frac47]$ is a zero of the polynomial $P$ of~\eqref{f2:al:eq:quad}, which is convex because $e_2\ge4$, and $P(0)=4\,(\Phi(0)-W)$, $P(\frac47)=\frac{120}7\,(\Phi(\frac47)-W)$. With $U=7a$ and $V=3b$ a direct computation gives
\[
\begin{aligned}
W-\Phi(0)&\ge5a-4b+2ab-\Phi(0)=b\,\Bigl(5-\frac{13}4\,a\Bigr)-2a\ \ge\ \frac{47}{12}\,b-2a\ \ge\ 0,\\
W-\Phi\bigl(\tfrac47\bigr)&\ge5a-4b+2ab-\Phi\bigl(\tfrac47\bigr)=\frac{48}{35}-\frac{41}{10}\,a-\frac{11}5\,b+\frac{31}{40}\,ab\\
&\ge\frac{48}{35}-\frac{41}{10}\cdot\frac{19}{98}-\frac{11}5\cdot\frac4{21}=\frac{463}{2940},
\end{aligned}
\]
where the first line uses $a\le\frac13$ and $b\ge\frac{24}{47}a$, and the second $a\le\frac{19}{98}$ and $b\le\frac4{21}$. So $P(0)\le0$ and $P(\frac47)<0$, and by convexity $P(x)\le(1-\frac74x)\,P(0)+\frac74x\,P(\frac47)<0$ for $0<x\le\frac47$. Thus $P$ has no zero in $(0,\frac47]$, a contradiction.

\emph{The date $u$ is a trap date.} By the first part, $u$ has support $\{0,2\}$; let $(a',b')$ be its odds. Then $Y_1(u)=X_1(t)>0$. By Lemma~\ref{f2:al:lem:formulas}(i) at $u$, $p_2(u)=Y_0(u)=3b$ and $4p_0(u)=-Y_2(u)=7a$, that is
\[
b'=\frac{3b}{1-3b}\ge3b,\qquad a'=\frac{7a}{4-7a},\qquad \frac{b'}{a'}=\frac ba\cdot\frac{12-21a}{7-21b}.
\]
Here $7-21b>0$ because $3b=p_2(u)<1$, and $12-21a\ge7-21b$ because $a-b\le\frac{23}{47}a\le\frac{23}{141}<\frac5{21}$. So $b'/a'\ge b/a\ge\frac{24}{47}$.

\emph{Conclusion.} By induction there are trap dates $t=t_0<t_1<t_2<\cdots$ such that the odds of player $2$ at $t_k$ are at least $3^kb$. This contradicts the bound $\frac43$ for these odds.
\end{proof}

\begin{lemma}\label{f2:al:lem:transfer}
Let $t$ be a date with support $\{0,2,3\}$ at which $X_0>0$ and $X_2<0$, and suppose that the next non-idle date $u$ has support $\{0,2\}$, with odds $(a',b')$. Then $b'\ge\frac{18}{31}\,a'$.
\end{lemma}

\begin{proof}
Let $(a,b,c)$ be the odds of $t$ and put $V=X_0=3b-7c>0$, $U=-X_2=(7+2c)\,a-3c>0$ and $W=X_3=5a-(4-2a)\,b$ (Lemma~\ref{f2:al:lem:formulas}(ii)). By Lemma~\ref{f2:al:lem:formulas}(i) at $u$, $p_2(u)=V$ and $4p_0(u)=U$, so that
\[
b'=\frac V{1-V},\qquad a'=\frac U{4-U},\qquad \frac{b'}{a'}=\frac V{1-V}\cdot\frac{4-U}U ;
\]
moreover $a'\le\frac13$, hence $p_0(u)\le\frac14$ and $U\le1$. Also $U=7a-(3-2a)\,c\le7a$. The inequality for $Y_3(u)=W$ in Lemma~\ref{f2:al:lem:formulas}(i) reads $W\ge U-3V+\frac14UV$. Therefore
\[
0<\tfrac14UV\le W+3V-U=-2a+(5+2a)\,b-(18+2a)\,c ,
\]
and consequently
\[
V=3b-7c>\frac{3\,\bigl(2a+(18+2a)\,c\bigr)}{5+2a}-7c=\frac{6a+(19-8a)\,c}{5+2a}\ge\frac{6a}{5+2a}.
\]
Since $V/(1-V)$ increases with $V$, this gives $b'\ge6a/(5-4a)$. Since $(4-U)/U$ decreases with $U$: if $a\le\frac17$, we use $U\le7a$ and obtain
\[
\frac{b'}{a'}\ge\frac{6a}{5-4a}\cdot\frac{4-7a}{7a}=\frac67\cdot\frac{4-7a}{5-4a}\ge\frac{18}{31},
\]
because $(4-7a)/(5-4a)$ has the derivative $-19/(5-4a)^2$ and equals $\frac{21}{31}$ at $a=\frac17$; if $a\ge\frac17$, we use $U\le1$ and obtain $b'/a'\ge18a/(5-4a)\ge\frac{18}{31}$.
\end{proof}

\begin{corollary}\label{f2:al:cor:stay}
If a date with support $\{0,2,3\}$ has $X_0>0$, $X_1>0$ and $X_2<0$, then the next non-idle date has support $\{0,2,3\}$.
\end{corollary}

\begin{proof}
By Lemma~\ref{f2:al:lem:next} the next non-idle date $u$ has support $\{0,2\}$ or $\{0,2,3\}$. If it had support $\{0,2\}$, then $Y_1(u)=X_1>0$, and its odds would satisfy $b'\ge\frac{18}{31}a'>\frac{24}{47}a'$ by Lemma~\ref{f2:al:lem:transfer}, because $18\cdot47=846>744=24\cdot31$. This contradicts Lemma~\ref{f2:al:lem:trap}.
\end{proof}

\paragraph{The supports $\{1\}$, $\{2\}$ and $\{1,2\}$.}

\begin{lemma}\label{f2:al:lem:no1}
The supports $\{1\}$ and $\{2\}$ do not occur.
\end{lemma}

\begin{proof}
Let $t$ be a date with support $\{1\}$ or $\{2\}$. By~\eqref{f2:eq:H}, if the support is $\{1\}$, with odds $s$, then
\begin{equation}\label{f2:al:eq:solo1}
X_1=0,\qquad X_0\ge5s,\qquad X_2\ge-6s,\qquad X_3\ge3s ,
\end{equation}
and if the support is $\{2\}$, with odds $b$, then $X_2=0$, $X_0\ge3b$ and $X_1\ge0$. In both cases $X_0>0$ and $X_1\ge0$.

We claim that the next non-idle date $u$ has support $\{1\}$ or $\{2\}$. Its current value is $Y=X$. The supports $\{3\}$ and $\{2,3\}$ do not occur (Lemma~\ref{f2:al:lem:no3}). Since $Y_0>0$, Lemma~\ref{f2:al:lem:signs}(ii) excludes $\{0\}$ and $\{0,3\}$; since $Y_1\ge0$, Lemma~\ref{f2:al:lem:signs}(i) excludes every support that contains player $1$ and another player. There remain $\{1\}$, $\{2\}$, $\{0,2\}$ and $\{0,2,3\}$. If $t$ has support $\{2\}$, then $Y_2=X_2=0$, whereas $Y_2<0$ at the supports $\{0,2\}$ and $\{0,2,3\}$ by Lemma~\ref{f2:al:lem:signs}(iii). Let $t$ have support $\{1\}$, so that $Y=Y(u)$ satisfies~\eqref{f2:al:eq:solo1} in place of $X$.

Suppose that $u$ has support $\{0,2\}$, with odds $(a',b')$. Then $Y_1=0$, and by Lemma~\ref{f2:al:lem:formulas}(i), $p_2(u)=Y_0\ge5s$ and $4p_0(u)=-Y_2\le6s$. Hence $6p_2(u)\ge20p_0(u)$, that is $3b'(1+a')\ge10a'(1+b')$, which gives $3b'\ge10a'$. So $u$ is a date with support $\{0,2\}$, $Y_1\ge0$ and $b'\ge\frac{24}{47}a'$, contrary to Lemma~\ref{f2:al:lem:trap}.

Suppose that $u$ has support $\{0,2,3\}$, with quit probabilities $(p_0,p_2,p_3)$, and put $U=-Y_2$. By Lemma~\ref{f2:al:lem:formulas}(ii), $U\ge3p_0>0$, and by~\eqref{f2:al:eq:solo1}, $U\le6s$, so that $Y_0\ge5s\ge\frac56U\ge\frac52p_0$ and $Y_3\ge3s\ge\frac12U\ge\frac32p_0$. The second inequality and $Y_3=4p_0-(3-p_0)\,p_2$ give $\frac52p_2\le(3-p_0)\,p_2\le\frac52p_0$, that is $p_2\le p_0$. Then $Y_0\le p_2\le p_0<\frac52p_0\le Y_0$, a contradiction. This proves the claim.

By induction, every non-idle date after $t$ has support $\{1\}$ or $\{2\}$. By Lemma~\ref{f2:lem:hazard} the game, once date $t+1$ is reached, ends with probability one, and it ends with the quitting set $\{1\}$ or $\{2\}$. Since $r_0(\{1\})=-1$ and $r_0(\{2\})=-2$, we get $Y_0(t+1)\le-1$, which contradicts $X_0>0$.
\end{proof}

\begin{lemma}\label{f2:al:lem:no12}
The support $\{1,2\}$ does not occur.
\end{lemma}

\begin{proof}
Let $t$ be a date with support $\{1,2\}$ and odds $(s,b)$. By~\eqref{f2:eq:H} with $a=c=0$,
\begin{equation}\label{f2:al:eq:pair12}
X_1=0,\qquad X_2=-6s,\qquad X_0\ge5s+3b+4sb,\qquad X_3\ge3s-4b-3sb .
\end{equation}
Let $u$ be the next non-idle date; its current value is $Y=X$. The supports $\{1\}$, $\{2\}$, $\{3\}$ and $\{2,3\}$ do not occur (Lemmas~\ref{f2:al:lem:no3} and~\ref{f2:al:lem:no1}). Since $Y_0>0$, Lemma~\ref{f2:al:lem:signs}(ii) excludes $\{0\}$ and $\{0,3\}$; since $Y_1=0$, Lemma~\ref{f2:al:lem:signs}(i) excludes every support that contains player $1$ and another player. So $u$ has support $\{0,2\}$ or $\{0,2,3\}$.

Suppose that $u$ has support $\{0,2\}$, with odds $(a',b')$. Then $Y_1=0$, $p_2(u)=Y_0\ge5s$ and $4p_0(u)=-Y_2=6s$. As in the proof of Lemma~\ref{f2:al:lem:no1} this gives $3b'\ge10a'$ and contradicts Lemma~\ref{f2:al:lem:trap}.

Suppose that $u$ has support $\{0,2,3\}$, with odds $(a',b',c')$, and consider the linear function $\ell(v)=v_3+\frac43v_0+v_2$ on $\R^4$. By~\eqref{f2:al:eq:pair12},
\[
\ell(X)\ge(3s-4b-3sb)+\tfrac43\,(5s+3b+4sb)-6s=\tfrac{11}3\,s+\tfrac73\,sb>0 .
\]
On the other hand, the current values of the three active players of $u$ are $Y_i=A_i/D_i$, and by~\eqref{f2:eq:A} with $s=0$ and the odds of $u$,
\[
\begin{aligned}
3\,(1+a')(1+b')(1+c')\,\ell(Y)&=3\,(1+c')A_3+4\,(1+a')A_0+3\,(1+b')A_2\\
&=(-5b'-16c'+7b'c')+a'\,(-2b'-13c'+13b'c') .
\end{aligned}
\]
This is affine in $a'\in[0,1]$. At $a'=0$ it is at most $-5b'-\frac{20}3c'<0$, and at $a'=1$ it equals $-7b'-29c'+20b'c'\le-7b'-\frac73c'<0$; both bounds use $b'\le\frac43$. So $\ell(Y)<0$, which contradicts $Y=X$.
\end{proof}

\paragraph{The support $\{0\}$: what follows it.}

\begin{lemma}\label{f2:al:lem:exit}
Let $t$ be a date with support $\{0\}$. Then there is a date $t'\ge t$ with support $\{0\}$ such that the next non-idle date $u$ after $t'$ has support $\{0,2,3\}$, and the current value $Y=Y(u)$ satisfies
\begin{equation}\label{f2:al:eq:exit}
Y_0=0,\qquad Y_3>0,\qquad 5Y_1+2Y_3\ge0,\qquad 5Y_2+7Y_3\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
At a date with support $\{0\}$ and odds $\zeta$, \eqref{f2:eq:H} gives $X_0=0$, $X_1\ge-2\zeta$, $X_2\ge-7\zeta$ and $X_3\ge5\zeta>0$; hence its next value $X$ satisfies~\eqref{f2:al:eq:exit} in place of $Y$. If every non-idle date after $t$ had support $\{0\}$, the game would end with the quitting set $\{0\}$ with probability one once date $t+1$ is reached (Lemma~\ref{f2:lem:hazard}), and $Y_3(t+1)=r_3(\{0\})=-1$ would contradict $X_3(t)>0$. So there is a non-idle date after $t$ whose support is not $\{0\}$; let $u$ be the earliest one and $t'$ the last non-idle date before $u$. Then $t'\ge t$ has support $\{0\}$, and $Y=Y(u)=X(t')$ satisfies~\eqref{f2:al:eq:exit}. Let $S$ be the support of $u$; it is not empty and not $\{0\}$. It remains to show that $S=\{0,2,3\}$.

\emph{Supports decided by one sign.} If $S\subseteq\{0,1,2\}$, then $Y_0>0$ by Lemma~\ref{f2:al:lem:signs}(ii), and if $S=\{0,3\}$, then $Y_0<0$; both contradict $Y_0=0$. If $S$ is $\{3\}$ or $\{2,3\}$, then $Y_3\le0$ by Lemma~\ref{f2:al:lem:signs}(iv), contrary to $Y_3>0$. There remain $\{1,3\}$, $\{1,2,3\}$, $\{0,1,3\}$ and $\{0,1,2,3\}$. Let $(a,s,b,c)$ be the odds of $u$.

\emph{$S=\{1,3\}$ or $S=\{1,2,3\}$.} Here $a=0$, and $A_0=D_0Q_0\le D_0Y_0=0$. By~\eqref{f2:eq:A} this reads $4c\,(1-s)\ge4s+b+2sb+4bc\ge4s$, so $c\ge s\,(1+c)$ and $p_3\ge s\ge p_1$. For the active players $1$ and $3$, \eqref{f2:eq:A} with $a=0$ gives
\[
Y_1=\frac{-b-2c-4bc}{(1+b)(1+c)}\le\frac{-2c\,(1+b)}{(1+b)(1+c)}=-2p_3,\qquad
Y_3=\frac{s-3b-3sb}{(1+s)(1+b)}\le\frac s{1+s}=p_1 .
\]
Hence $5Y_1+2Y_3\le-10p_3+2p_1\le-8p_3<0$, contrary to~\eqref{f2:al:eq:exit}.

\emph{$S=\{0,1,3\}$.} Now $b=0$ and $A_0=0$, that is $s=c\,(1-s)$, so $p_3=s\ge p_1$. By Lemma~\ref{lem:caps}(ii), $p_0\le\frac16$. By~\eqref{f2:eq:Q} with $p_2=0$,
\[
\begin{aligned}
5Y_1+2Y_3&=5\,(-4p_0-2p_3+9p_0p_3)+2\,(4p_0+p_1-9p_0p_1)\\
&\le-12p_0+2p_1-10p_3+45p_0p_3\ \le\ -12p_0-\tfrac12\,p_3<0,
\end{aligned}
\]
contrary to~\eqref{f2:al:eq:exit}.

\emph{$S=\{0,1,2,3\}$.} All four odds are positive. By~\eqref{f2:eq:A}, $A_0=0$ reads
\[
4c\,(1-s-b)=4s+b+2sb>0 .
\]
Hence $s+b<1$; moreover $4c\ge4s$, so $s\le c$, and $4c\,(1-b)\ge b$, so $b\le4c/(1+4c)$. By~\eqref{f2:eq:H} and Lemma~\ref{f2:lem:box}, $-2\le X_1=-2a\,(1-b)-c\,(5+a+6b+8ab)\le-c\,(5+6b)$, so $c\le2/(5+6b)\le\frac25$. Since $4c/(1+4c)$ increases with $c$, we get $b\le8/(13+6b)$, that is $(2b-1)(3b+8)\le0$, so $b\le\frac12$. Now
\[
5Y_1+2Y_3=\frac{\Gamma}{(1+a)(1+s)(1+b)(1+c)},\qquad \Gamma=5\,(1+s)A_1+2\,(1+c)A_3=\Gamma_0+a\,\Gamma_1 ,
\]
where, by~\eqref{f2:eq:A},
\[
\begin{aligned}
\Gamma_0&=2\,(1+c)(s-3b-3sb)+5\,(1+s)(-b-2c-4bc),\\
\Gamma_1&=2\,(1+c)(4-4s+2b+2sb)+5\,(1+s)(-4+3b+3c-4bc).
\end{aligned}
\]
Dropping nonpositive terms and using $s\le c\le\frac25$,
\[
\Gamma_0\le2\,(1+c)\,s-6b-5b-10c\le-11b-8c+2c^2\le-11b-\tfrac{36}5\,c<0 .
\]
The derivative of $\Gamma_1$ with respect to $s$ is $2\,(1+c)(2b-4)+5\,(-4+3b+3c-4bc)$, which is negative because $b<2$ and $-4+3b+3c\le-4+\frac32+\frac65<0$. So $\Gamma_1$ is at most its value at $s=0$:
\[
\Gamma_1\le2\,(1+c)(4+2b)+5\,(-4+3b+3c-4bc)=-12+19b+23c-16bc .
\]
If $\Gamma_1\le0$, then $\Gamma\le\Gamma_0<0$. If $\Gamma_1>0$, then, since $a\le1$,
\[
\Gamma\le\Gamma_0+\Gamma_1\le-12+8b+\tfrac{79}5\,c-16bc\le-12+4+\tfrac{79}5\cdot\tfrac25=-\tfrac{42}{25}<0 .
\]
In both cases $5Y_1+2Y_3<0$, contrary to~\eqref{f2:al:eq:exit}.
\end{proof}

\begin{lemma}\label{f2:al:lem:first}
Let $u_1$ be a date with support $\{0,2,3\}$ whose current value satisfies~\eqref{f2:al:eq:exit}, and let $(a,b,c)$ be its odds. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $b=\dfrac{4c}{1+4c}$,\quad $a\,(8+21c+48c^2)\ge84\,c\,(1+c)$,\quad $c<\frac1{25}$\quad and\quad $c<\frac3{29}\,a$;
\item $X_0>0$, $X_2<0$, $X_3>-\frac12X_2$, and
\begin{equation}\label{f2:al:eq:q1}
X_1\ge q_1>0,\qquad\text{where}\quad q_1=\frac{29c-76c^2+a\,(2-56c-208c^2)}{5\,(1+4c)} ;
\end{equation}
\item the next non-idle date after $u_1$ has support $\{0,2,3\}$, and $a\le\frac{57}{280}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By~\eqref{f2:eq:A} with $s=0$, the current values of the three active players are
\[
Y_0=\frac{b-4c+4bc}{(1+b)(1+c)},\qquad Y_2=-\frac{a\,(4+3c)}{(1+a)(1+c)},\qquad Y_3=\frac{4a-3b+2ab}{(1+a)(1+b)} .
\]
So $Y_0=0$ gives $b=4c/(1+4c)$, and then $1+b=(1+8c)/(1+4c)$ and $Y_3=\bigl(4a+(24a-12)\,c\bigr)/\bigl((1+a)(1+8c)\bigr)$. Hence
\[
(1+a)(1+c)(1+8c)\,(5Y_2+7Y_3)=a\,(8+21c+48c^2)-84\,c\,(1+c),
\]
which is nonnegative by~\eqref{f2:al:eq:exit}. As in the proof of Lemma~\ref{f2:al:lem:formulas}(ii), $X_2\ge-\frac73$ gives $a\,(21+6c)\le7+9c$. The two inequalities for $a$ imply $84\,c\,(1+c)(21+6c)\le(7+9c)(8+21c+48c^2)$, that is
\[
56-1545c-1743c^2-72c^3\ge0 .
\]
The left side decreases with $c\ge0$ and is negative at $c=\frac1{25}$ (it equals $-\frac{134272}{15625}$ there); so $c<\frac1{25}$. Finally
\[
3\cdot84\,(1+c)-29\,(8+21c+48c^2)=20-357c-1392c^2>0\qquad\text{for }0\le c\le\tfrac1{25},
\]
since this decreases with $c$ and equals $\frac{2183}{625}$ at $c=\frac1{25}$. Hence $a\ge84\,c\,(1+c)/(8+21c+48c^2)>\frac{29}3\,c$.

(ii) By Lemma~\ref{f2:al:lem:formulas}(ii) and~(i),
\[
X_0=3b-7c=\frac{c\,(5-28c)}{1+4c}>0,\qquad X_2=-(7+2c)\,a+3c<-7a+3c<0 ,
\]
and, using $b\le4c$ and $4-2a>0$,
\[
X_3+\tfrac12X_2=\tfrac32\,a+\bigl(\tfrac32-a\bigr)\,c-(4-2a)\,b\ \ge\ \tfrac32\,a-\bigl(\tfrac{29}2-7a\bigr)\,c\ >\ \tfrac32\,a-\tfrac{29}2\,c\ >\ 0 .
\]
For the inactive player $1$, \eqref{f2:eq:odds} gives $X_1=D_1Y_1-B_1$ with $D_1=(1+a)(1+b)(1+c)$. By~\eqref{f2:al:eq:exit}, $Y_1\ge-\frac25Y_3$, and $D_1Y_3=(1+c)A_3$. With $A_3=4a-3b+2ab$ and $B_1=-2a-b+3c+ab+4ac+2bc+4abc$ from~\eqref{f2:eq:A} and~\eqref{f2:eq:B}, and with $b=4c/(1+4c)$,
\[
X_1\ge-\tfrac25\,(1+c)\,A_3-B_1=\frac{29c-76c^2+a\,(2-56c-208c^2)}{5\,(1+4c)}=q_1 .
\]
The numerator is affine in $a\in[0,1]$; at $a=0$ it is $c\,(29-76c)>0$, and at $a=1$ it is $2-27c-284c^2>2-\frac{27}{25}-\frac{284}{625}=\frac{291}{625}$. So $q_1>0$.

(iii) By~(ii) and Corollary~\ref{f2:al:cor:stay}, the next non-idle date $u_2$ has support $\{0,2,3\}$. By Lemma~\ref{f2:al:lem:formulas}(ii) at $u_2$ and by~(i),
\[
\tfrac{19}{14}\ge-Y_2(u_2)=-X_2(u_1)=(7+2c)\,a-3c\ge7a-\tfrac9{29}\,a\ge\tfrac{20}3\,a ,
\]
so $a\le\frac{19}{14}\cdot\frac3{20}=\frac{57}{280}$.
\end{proof}

\begin{lemma}\label{f2:al:lem:second}
Let $u_1$ be as in Lemma~\ref{f2:al:lem:first} and let $u_2$ be the next non-idle date after $u_1$. Then, at the date $u_2$, $X_0>0$, $X_1>0$ and $X_2<0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{f2:al:lem:first}, $u_2$ has support $\{0,2,3\}$, and its current value $Y(u_2)=X(u_1)$ has the form $(V,\,x_1,\,-U,\,W)$ with $V>0$, $x_1>0$, $U>0$ and $W>\frac12U$. Let $(p_0,p_2,p_3)$ be the quit probabilities of $u_2$. By Lemma~\ref{f2:al:lem:formulas}(ii),
\[
U=p_0\,(4-p_3)\le\tfrac{19}{14},\qquad V=(1+7p_3)\,p_2-4p_3,\qquad W=4p_0-(3-p_0)\,p_2 .
\]
So $V>0$ and $W>\frac12U$ read
\begin{equation}\label{f2:al:eq:two}
p_2>\frac{4p_3}{1+7p_3},\qquad p_0\,\bigl(2+\tfrac12p_3\bigr)-(3-p_0)\,p_2>0 .
\end{equation}
\emph{Bounds on the probabilities.} Inserting the first inequality of~\eqref{f2:al:eq:two} into the second, and then $p_0=U/(4-p_3)\le\frac{19}{14}/(4-p_3)$ into the result, which increases with $p_0$,
\[
0<p_0\,\Bigl(2+\frac{p_3}2+\frac{4p_3}{1+7p_3}\Bigr)-\frac{12p_3}{1+7p_3}\le\frac{76-641p_3+469p_3^2}{28\,(4-p_3)(1+7p_3)} .
\]
The polynomial $76-641x+469x^2$ is convex and takes the values $-\frac{3839}{400}$ at $x=\frac3{20}$ and $-\frac{960}7$ at $x=\frac47$. So it is negative on $[\frac3{20},\frac47]$, and therefore $p_3<\frac3{20}$. It follows that
\[
p_0<\frac{19}{14\,(4-\frac3{20})}=\frac{190}{539}<\frac9{25},\qquad
p_2<\frac{2+\frac3{40}}{3-\frac9{25}}\,p_0=\frac{2075}{2640}\,p_0,\qquad
p_3<\frac{41}{80}\,p_2<\frac{85075}{211200}\,p_0 ,
\]
the second from the second inequality of~\eqref{f2:al:eq:two}, the third from the first one in the form $4p_3<(1+7p_3)\,p_2<\frac{41}{20}p_2$.

\emph{The sign of $X_1$.} By these bounds,
\[
\begin{aligned}
F_1&=-2p_0+(4p_0-1)\,p_2+3\,(1+p_0)\,p_3-3p_0p_2p_3
\le-2p_0+\tfrac{11}{25}\,p_2+\tfrac{102}{25}\,p_3\\
&<\Bigl(-2+\tfrac{11}{25}\cdot\tfrac{2075}{2640}+\tfrac{102}{25}\cdot\tfrac{85075}{211200}\Bigr)\,p_0=-\tfrac{1127}{105600}\,p_0<0 .
\end{aligned}
\]
By Lemma~\ref{f2:al:lem:formulas}(ii), $x_1=Y_1(u_2)=F_1+(1-p_0)(1-p_2)(1-p_3)\,X_1$, so $X_1>0$ at $u_2$.

\emph{The signs of $X_0$ and $X_2$.} Let $(a,b,c)$ be the odds of $u_2$. Then $c=p_3/(1-p_3)<\frac3{17}<\frac5{28}$. The first inequality of~\eqref{f2:al:eq:two} is $Y_0>0$, that is $b-4c+4bc>0$, so $b>4c/(1+4c)$ and
\[
X_0=3b-7c>\frac{12c}{1+4c}-7c=\frac{c\,(5-28c)}{1+4c}>0 .
\]
Finally $c<\frac{20}{17}\,p_3<\frac{20}{17}\cdot\frac{85075}{211200}\,p_0<p_0\le a$, so $X_2=-(7+2c)\,a+3c<-7a+3a<0$.
\end{proof}

\paragraph{The support $\{0\}$: chains of dates with support $\{0,2,3\}$.} By Lemmas~\ref{f2:al:lem:exit} to~\ref{f2:al:lem:second} and Corollary~\ref{f2:al:cor:stay}, a date with support $\{0\}$ would be followed by at least three consecutive non-idle dates with support $\{0,2,3\}$. By Lemma~\ref{f2:al:lem:formulas}, each of them determines the next one up to the choice of a zero of a quadratic polynomial, as long as the three signs of Corollary~\ref{f2:al:cor:stay} persist. The next definition isolates this recursion. For real numbers $a,b,c$ and $p_0,p_2,x$ we put
\[
\begin{gathered}
V(a,b,c)=3b-7c,\qquad U(a,b,c)=(7+2c)\,a-3c,\qquad W(a,b,c)=5a-(4-2a)\,b,\\
F_1(p_0,p_2,x)=-2p_0-p_2+3x+4p_0p_2+3p_0x-3p_0p_2x ,
\end{gathered}
\]
as in Lemma~\ref{f2:al:lem:formulas}(ii).

\begin{definition}\label{f2:al:def:chain}
Let $\rho>0$ and $g>0$. A \emph{chain from $(\rho,g)$ of length $n\ge1$} is a sequence of quadruples of real numbers $(a_j,b_j,c_j,q_j)$, $1\le j\le n$, with the following three properties, in which $V_j=V(a_j,b_j,c_j)$, $U_j=U(a_j,b_j,c_j)$ and $W_j=W(a_j,b_j,c_j)$.
\begin{enumerate}[label=\textup{(K\arabic*)},nosep]
\item $a_1=\rho$, $c_1=\rho g$, $b_1=4c_1/(1+4c_1)$, $q_1$ is the number of~\eqref{f2:al:eq:q1} for $(a,c)=(a_1,c_1)$, and
\[
a_1\,(8+21c_1+48c_1^2)\ge84\,c_1\,(1+c_1).
\]
\item For every $j\le n$: $U_j\le\frac73$, $V_j\ge-\frac65$, $W_j\ge-\frac87$ and $q_j\le4$.
\item For every $j<n$: $0\le U_j\le\frac{19}{14}$, $0\le V_j\le\frac47$, $W_j\le4$, and there is a number $x$ with
\[
0\le x\le\tfrac47,\qquad x\le\tfrac12\bigl(\tfrac76\,U_j-W_j\bigr),\qquad P_j(x)=0,
\]
where $P_j$ is the polynomial~\eqref{f2:al:eq:quad} for $(U,V,W)=(U_j,V_j,W_j)$, such that the numbers $p_0=U_j/(4-x)$ and $p_2=(V_j+4x)/(1+7x)$ satisfy $p_0\le\frac12$ and $p_2\le\frac47$, and
\[
a_{j+1}=\frac{p_0}{1-p_0},\qquad b_{j+1}=\frac{p_2}{1-p_2},\qquad c_{j+1}=\frac x{1-x},\qquad
q_{j+1}=\frac{q_j-F_1(p_0,p_2,x)}{(1-p_0)(1-p_2)(1-x)} .
\]
\end{enumerate}
\end{definition}

In a chain, $(a_j,b_j,c_j)$ stands for the odds of the $j$-th date with support $\{0,2,3\}$, the numbers $V_j$, $-U_j$, $W_j$ for its next values $X_0$, $X_2$, $X_3$, and $q_j$ for a lower bound of its next value $X_1$; (K2) holds for the dates of an equilibrium by Lemma~\ref{f2:lem:box}. The precise relation is established in the proof of Lemma~\ref{f2:al:lem:no0}.

\begin{lemma}[computer-assisted]\label{f2:al:lem:cover}
Let $0<\rho\le\frac{57}{280}$ and $0<g\le\frac19$. Then every chain from $(\rho,g)$ has length at most $6$, and every chain $(a_j,b_j,c_j,q_j)_{1\le j\le n}$ from $(\rho,g)$ satisfies $U_j>0$, $V_j>0$ and $q_j>0$ for all $j$ with $3\le j\le n$.
\end{lemma}

\begin{proof}
The proof is a computation in interval arithmetic on a finite cover of the closed rectangle
\[
\mathcal R=\bigl[0,\tfrac{57}{280}\bigr]\times\bigl[0,\tfrac19\bigr]
\]
of the parameters $(\rho,g)$. We describe what the program does.

\emph{Arithmetic.} The program works with intervals whose endpoints are integer multiples of $2^{-40}$. The endpoints are stored as integers of unlimited size, and all comparisons are comparisons of integers; no floating-point number is used. A rational constant is replaced by the smallest such interval that contains it. Sums and differences of intervals are exact. A product is formed from the four products of endpoints and rounded outward, the lower endpoint down and the upper endpoint up, by integer division. A quotient is formed only when the lower endpoint of the divisor is positive: the reciprocal of the divisor is enclosed, with outward rounding by integer division, and multiplied by the dividend as above. The square root of an interval is the interval from the integer square root of its lower endpoint, or $0$ if that endpoint is negative, to the integer square root of its upper endpoint, increased by one unit if the latter is not exact. Consequently, when an expression is evaluated on intervals that contain the values of its arguments, the resulting interval contains the value of the expression.

\emph{Normalization.} A \emph{box} is a rectangle $[\rho^-,\rho^+]\times[g^-,g^+]$ with endpoints in $2^{-40}\mathbb{Z}$. For $(\rho,g)$ in a box with $\rho>0$ and $g>0$, the program encloses the quantities of a chain from $(\rho,g)$ after division by $\rho$: the numbers $a_j/\rho$, $b_j/\rho$, $c_j/\rho$, $q_j/\rho$, $U_j/\rho$, $V_j/\rho$, $W_j/\rho$ and $x/\rho$. In these variables (K1) reads $a_1/\rho=1$, $c_1/\rho=g$, $b_1/\rho=4g/(1+4\rho g)$,
\[
\begin{gathered}
\frac{V_1}\rho=\frac{g\,(5-28\rho g)}{1+4\rho g},\qquad
\frac{q_1}\rho=\frac{g\,(29-76\rho g)+2-56\rho g-208\rho^2g^2}{5\,(1+4\rho g)},\\
8+21\rho g+48\rho^2g^2\ge84\,g\,(1+\rho g),
\end{gathered}
\]
where the first formula is $V_1=3b_1-7c_1$ with $b_1=4c_1/(1+4c_1)$; the program encloses $V_1/\rho$ by this formula, which gives a narrower interval than the difference $3b_1/\rho-7c_1/\rho$, and the numbers of boxes reported below refer to this choice. The equation $P_j(x)=0$ reads, for $r=x/\rho$,
\[
\Bigl(4\,\frac{U_j}\rho-(12-U_j)\,\frac{V_j}\rho-4\,\frac{W_j}\rho\Bigr)+(32U_j+3V_j-48-27W_j)\,r+\rho\,(12+7W_j)\,r^2=0 .
\]
In the normalized variables the formulas of Definition~\ref{f2:al:def:chain} contain $\rho$ only as a factor, never as a divisor, and their divisors ($1+4\rho g$, $4-x$, $1+7x$, $1-p_0$, $1-p_2$, $1-x$) are bounded below by positive constants. So boxes that touch the side $\rho=0$ of $\mathcal R$ are treated like the others; the only quotient with $\rho$ in the divisor, in step~(b3) below, is formed with the lower endpoint $\rho^-$ of a box, and only when $\rho^->0$.

\emph{What is done on one box.} Enclosures are computed for all $(\rho,g)$ of the box at once, and, from the index $2$ on, for all chains from these points at once.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The program encloses $8+21\rho g+48\rho^2g^2-84\,g\,(1+\rho g)$. If the upper endpoint is negative, the inequality of (K1) fails on the whole box, and the box is \emph{rejected}.
\item Otherwise it encloses the quadruple of index $1$ and then, for $j=1,2,\dots,6$ in turn, does the following.
\begin{enumerate}[label=\textup{(b\arabic*)},nosep]
\item It encloses $U_j$, $V_j$, $W_j$ and $q_j$. If the lower endpoint for $U_j$ exceeds $\frac73$, or the upper endpoint for $V_j$ is below $-\frac65$, or the upper endpoint for $W_j$ is below $-\frac87$, or the lower endpoint for $q_j$ exceeds $4$, then (K2) fails at the index $j$, and the box is rejected.
\item If $j\ge3$ and the lower endpoint for one of $U_j/\rho$, $V_j/\rho$, $q_j/\rho$ is not positive, the box is \emph{split}.
\item It encloses the set of all $r=x/\rho$ for which $x$ is admitted by (K3) at the index $j$, as described below. If this shows that there is no such $x$, the box is rejected. Otherwise it encloses the quadruple of index $j+1$ by the formulas of (K3).
\end{enumerate}
\item If the index $j=6$ is passed without a decision, the box is split.
\end{enumerate}
In step~(b3), the intervals for $U_j$, $V_j$, $W_j$ are first intersected with $[0,\frac{19}{14}]$, $[0,\frac47]$ and $[-\frac87,4]$; an empty intersection means that (K3) cannot hold. An upper bound $\bar r$ for $r$ is the upper endpoint for $\frac12\bigl(\frac76U_j-W_j\bigr)/\rho$, lowered to the upper endpoint for $\frac47/\rho^-$ when $\rho^->0$; if $\bar r<0$, there is no $x$. The coefficients of the equation for $r$ are enclosed; its leading coefficient $\rho\,(12+7W_j)$ is nonnegative, and positive when $\rho>0$. There is no $x$ if the upper endpoint for the discriminant is negative, or if the upper endpoints for the values of the quadratic at $r=0$ and at $r=\bar r$ are both negative, since the quadratic is convex. Otherwise each of the two zeros is enclosed: the larger one by the quotient of $-e_1+\sqrt{\Delta}$ and twice the leading coefficient, where $e_1$ is the coefficient of $r$ and $\Delta$ the discriminant, unless the enclosures show that this zero exceeds $\bar r$, in which case it is discarded; the smaller one by the quotient of twice the constant coefficient and $-e_1+\sqrt{\Delta}$ when the interval for the latter is positive, and otherwise by the quotient of $-e_1-\sqrt{\Delta}$ and twice the leading coefficient. Where the divisor needed is an interval that is not positive, the whole interval $[0,\bar r]$ is taken in place of the zero. The enclosures of the zeros are intersected with $[0,\bar r]$; if both intersections are empty, there is no $x$; otherwise $r$ is enclosed by the smallest interval that contains them, and $x=\rho r$ is intersected with $[0,\frac47]$. Finally $p_0$ and $p_2$ are enclosed and intersected with $[0,\frac12]$ and $[0,\frac47]$; an empty intersection again means that there is no $x$.

\emph{The cover.} The program starts with the single box $[0,\rho^*]\times[0,g^*]$, where $\rho^*$ and $g^*$ are $\frac{57}{280}$ and $\frac19$ rounded up to multiples of $2^{-40}$; it contains $\mathcal R$. A box that is split is replaced by two boxes with a common side, obtained by halving the $\rho$-interval if the box results from an even number of splits and the $g$-interval otherwise, the midpoint being rounded down to a multiple of $2^{-40}$; the two halves cover the box. The program stops when no box is left. It examines $14{,}995$ boxes. Of these, $7{,}497$ are split and $7{,}498$ are rejected: $15$ in step~(a), $1{,}761$ in step~(b1) and $5{,}722$ in step~(b3). No box is left undecided, and no box results from more than $19$ splits. Since splitting preserves the union, the $7{,}498$ rejected boxes cover $\mathcal R$.

\emph{Conclusion.} Let $(\rho,g)\in\mathcal R$ with $\rho>0$ and $g>0$, and take a rejected box that contains it. By (K1), (K3) and the property of the arithmetic, as long as the program proceeds on this box, the intervals that it computes at the index $i$ contain the quadruple of index $i$, divided by $\rho$, of every chain from $(\rho,g)$ of length at least $i$. If the box is rejected in step~(a), there is no chain from $(\rho,g)$. If it is rejected in step~(b1) at the index $j\le6$, there is no chain from $(\rho,g)$ of length $j$ or more, because the quadruple of index $j$ of such a chain would violate (K2). If it is rejected in step~(b3) at the index $j\le6$, there is no chain of length $j+1$ or more, because (K3) would fail at the index $j$. So every chain from $(\rho,g)$ has length at most $6$. Moreover, in each of the three cases the box has passed step~(b2) at every index $i\ge3$ that is at most the length of a chain from $(\rho,g)$; hence $U_i>0$, $V_i>0$ and $q_i>0$ for the quadruples of index $i\ge3$ of every such chain.
\end{proof}

\begin{lemma}\label{f2:al:lem:no0}
The support $\{0\}$ does not occur.
\end{lemma}

\begin{proof}
Suppose that some date has support $\{0\}$. By Lemma~\ref{f2:al:lem:exit} there is a date $u_1$ with support $\{0,2,3\}$ whose current value satisfies~\eqref{f2:al:eq:exit}. Let $u_1<u_2<\cdots$ be the longest sequence of consecutive non-idle dates with support $\{0,2,3\}$ that starts at $u_1$, and let $n\le\infty$ be the number of its terms. For $j\le n$ let $(a_j,b_j,c_j)$ be the odds of $u_j$, let $V_j$, $U_j$, $W_j$ be as in Definition~\ref{f2:al:def:chain}, and let $x_j=X_1(u_j)$. By Lemma~\ref{f2:al:lem:formulas}(ii), the next value of $u_j$ is
\[
X(u_j)=(V_j,\,x_j,\,-U_j,\,W_j) .
\]
Put $\rho=a_1$ and $g=c_1/a_1$. By Lemma~\ref{f2:al:lem:first}(i) and~(iii), $0<\rho\le\frac{57}{280}$ and $0<g<\frac3{29}<\frac19$. Let $q_1$ be the number of~\eqref{f2:al:eq:q1} for $u_1$, and for $j<n$ define $q_{j+1}$ from $q_j$ by the last formula of (K3), with $(p_0,p_2,x)$ the quit probabilities of players $0,2,3$ at $u_{j+1}$.

\emph{Step 1: $q_j\le x_j$ for every $j\le n$.} For $j=1$ this is~\eqref{f2:al:eq:q1}. If $q_j\le x_j$ and $j<n$, then Lemma~\ref{f2:al:lem:formulas}(ii) at the date $u_{j+1}$, whose current value is $X(u_j)$, gives $x_j=F_1+(1-p_0)(1-p_2)(1-x)\,x_{j+1}$, so that
\[
x_{j+1}=\frac{x_j-F_1}{(1-p_0)(1-p_2)(1-x)}\ge\frac{q_j-F_1}{(1-p_0)(1-p_2)(1-x)}=q_{j+1} .
\]

\emph{Step 2: if $m\le n$ is finite and $V_j\ge0$ for all $j<m$, then $(a_j,b_j,c_j,q_j)_{1\le j\le m}$ is a chain from $(\rho,g)$.} (K1) holds by Lemma~\ref{f2:al:lem:first}(i). (K2) holds by Lemma~\ref{f2:lem:box}, applied to $X(u_j)$, and by Step~1: $-U_j\ge-\frac73$, $V_j\ge-\frac65$, $W_j\ge-\frac87$ and $q_j\le x_j\le4$. For (K3) let $j<m$, and let $(p_0,p_2,x)$ be the quit probabilities at $u_{j+1}$; they are positive, $p_0\le\frac12$, $p_2\le\frac47$ and $x\le\frac47$. The current values of $u_{j+1}$ are $Y_0=V_j$, $Y_2=-U_j$ and $Y_3=W_j$. By Lemma~\ref{f2:al:lem:formulas}(ii), $0\le U_j\le\frac{19}{14}$ and $V_j\le\frac47$; $V_j\ge0$ by hypothesis, and $W_j\le4$. By Lemma~\ref{f2:al:lem:formulas}(iii), $P_j(x)=0$, $p_0=U_j/(4-x)$ and $p_2=(V_j+4x)/(1+7x)$, and the odds of $u_{j+1}$ and the number $q_{j+1}$ are given by the formulas of (K3). It remains to show that $x\le\frac12\bigl(\frac76U_j-W_j\bigr)$. Since $x\le\frac47$, $p_0\le\frac7{24}U_j$. Since $W_j=4p_0-(3-p_0)\,p_2$ and $3-p_0\ge\frac52$,
\[
\tfrac52\,p_2\le(3-p_0)\,p_2=4p_0-W_j\le\tfrac76\,U_j-W_j .
\]
Since $V_j=(1+7x)\,p_2-4x\ge0$, we have $4x\le(1+7x)\,p_2\le5p_2$. Hence $x\le\frac54\,p_2\le\frac12\bigl(\frac76U_j-W_j\bigr)$.

\emph{Step 3: $n\ge3$; and $V_j>0$, $U_j>0$, $x_j>0$ for every finite $j\le n$.} By Lemma~\ref{f2:al:lem:first}(ii), $V_1>0$, $U_1>0$ and $x_1>0$, and by Lemma~\ref{f2:al:lem:first}(iii), $n\ge2$. By Lemma~\ref{f2:al:lem:second}, $V_2>0$, $x_2>0$ and $U_2>0$, and then $n\ge3$ by Corollary~\ref{f2:al:cor:stay}. Let $3\le m\le n$ be finite and suppose that the three inequalities hold for all $j<m$. By Step~2, $(a_j,b_j,c_j,q_j)_{1\le j\le m}$ is a chain from $(\rho,g)$. By Lemma~\ref{f2:al:lem:cover}, $U_m>0$, $V_m>0$ and $q_m>0$, and $x_m\ge q_m>0$ by Step~1.

\emph{Conclusion.} If $n=\infty$, then Steps~2 and~3 give a chain from $(\rho,g)$ of length $7$, contrary to Lemma~\ref{f2:al:lem:cover}. If $n$ is finite, then by Step~3 the date $u_n$ has support $\{0,2,3\}$ and next values $X_0>0$, $X_1>0$, $X_2<0$; by Corollary~\ref{f2:al:cor:stay} the next non-idle date after $u_n$ has support $\{0,2,3\}$, contrary to the choice of $n$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:alphabet}]
By Lemmas~\ref{f2:al:lem:no3}, \ref{f2:al:lem:no1}, \ref{f2:al:lem:no12} and~\ref{f2:al:lem:no0}, none of the supports $\{3\}$, $\{2,3\}$, $\{1\}$, $\{2\}$, $\{1,2\}$, $\{0\}$ occurs. The other nine nonempty sets of players are those of the statement, and each of them has at least two elements.
\end{proof}

The order of the exclusions matters only at two places: the proof for $\{1\}$ and $\{2\}$ uses that $\{3\}$ and $\{2,3\}$ do not occur, and the proof for $\{1,2\}$ uses that $\{1\}$, $\{2\}$, $\{3\}$ and $\{2,3\}$ do not occur. The proof for $\{0\}$, including Lemmas~\ref{f2:al:lem:next} to~\ref{f2:al:cor:stay}, uses none of the other exclusions: every support that it has to rule out is ruled out by a sign of Lemma~\ref{f2:al:lem:signs} or by an explicit inequality. None of the proofs of this subsection uses Theorem~\ref{thm:exact}.

\subsection{A compact set of values that is left for good}\label{f2:sec:corridor}

This section defines a compact set $K^*$ of value vectors and shows that the values of an equilibrium lie in $K^*$ only during an initial stretch of dates, and that the total activity of this stretch is bounded by a number that does not depend on the equilibrium (Lemma~\ref{lem:corridor}). The two parts of the lemma on which this rests are statements about stages in the sense of Definition~\ref{f2:def:stage}; they assume no equilibrium and therefore hold for limits of dates as well. The list of supports of Lemma~\ref{lem:alphabet} is not used in this section: idle stages and stages with one active player are admitted throughout.

Let
\[
\mathcal B=\bigl\{v\in\R^4:\ -\tfrac65\le v_0\le4,\quad -2\le v_1\le4,\quad -\tfrac73\le v_2\le4,\quad -\tfrac87\le v_3\le4\bigr\}
\]
be the \emph{box}. By Lemma~\ref{f2:lem:box} all values of an equilibrium lie in $\mathcal B$.

\begin{definition}\label{f2:def:Kstar}
For $v\in\mathcal B$ put $t=-v_1$, $w=v_3$ and
\[
E(v)=v_2-t+w\Bigl(\frac32+\frac{3t}{26}\Bigr).
\]
Let
\begin{align*}
O&=\{v\in\mathcal B:\ v_i\ge0\ \text{for } i=0,1,2,3\},\\
K_0&=\bigl\{v\in\mathcal B:\ v_0\ge0,\ w\ge0,\ t\ge0,\ v_2\ge\tfrac35t,\ E(v)\ge0,\ \text{and}\ \bigl[\,v_2+w\ge\tfrac{21}{25}t\ \ \text{or}\ \ t\le\tfrac47\,\bigr]\bigr\},\\
I_2&=\bigl\{v\in\mathcal B:\ v_2=0,\ 0\le t\le\tfrac{37}{64},\ v_0\ge t,\ w\ge t\bigr\},
\end{align*}
and $K^*=O\cup K_0\cup I_2$. A vector $v\in\mathcal B$ is \emph{signed} if $t>0$, that is, if $v_1<0$.
\end{definition}

The sets $O$, $K_0$ and $I_2$ are closed subsets of the box (the condition in square brackets describes a union of two closed sets), so $K^*$ is compact. A vector of $K_0\cup I_2$ with $t=0$ has $v_1=0$ and $v_0,v_2,v_3\ge0$, so it lies in $O$, and no vector of $O$ is signed. Hence
\begin{equation}\label{f2:k:eq:split}
K^*=O\ \cup\ \{v\in K_0:\ v_1<0\}\ \cup\ \{v\in I_2:\ v_1<0\},
\end{equation}
the signed vectors of $K^*$ are those of the last two sets, and every signed vector of $K^*$ has $v_0,v_2,v_3\ge0>v_1$. The letter $t$ stands for $-v_1$ in Definition~\ref{f2:def:Kstar} and in the statements about one stage that follow; in Lemma~\ref{lem:corridor}\,(c) and its proof, where no single stage is considered, $t$ is a date as in the rest of the paper.

\begin{remark}\label{f2:k:rem:interior}
We say that a vector $v$ lies in the \emph{interior of $K_0$ relative to the box} if there is $\epsilon>0$ such that every $v'\in\mathcal B$ with $|v'-v|<\epsilon$ lies in $K_0$. This is the case if $v\in\mathcal B$ satisfies the strict inequalities $v_0>0$, $w>0$, $t>0$, $v_2>\frac35t$, $E(v)>0$, and $v_2+w>\frac{21}{25}t$ or $t<\frac47$: by continuity the same inequalities hold at all vectors of $\mathcal B$ close enough to $v$.
\end{remark}

\begin{lemma}\label{lem:corridor}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $(p,X,Y)$ be a stage with
\begin{equation}\label{f2:k:eq:hyp}
p_0\le\tfrac12,\qquad p_1\le\tfrac12,\qquad p_2\le\tfrac{37}{64},\qquad p_3\le\tfrac{37}{64},\qquad X\in\mathcal B,\qquad Y\in\mathcal B .
\end{equation}
If $X\in K^*$, then $Y\in K^*$.
\item Let $(p^{(k)},X^{(k)},Y^{(k)})$, $k=1,\dots,n$, be stages that satisfy~\eqref{f2:k:eq:hyp}, with $X^{(k)}=Y^{(k+1)}$ for $1\le k<n$, and let $\lambda^{(k)}$ be the activity of the $k$-th stage. If $Y^{(1)},\dots,Y^{(n)}$ and $X^{(n)}$ all lie in $K^*$, then
\[
\sum_{k=1}^{n}\lambda^{(k)}\ \le\ 2\cdot2464+\log\frac{35}{3}+2\cdot\frac{69}{32}.
\]
If $Y^{(1)},\dots,Y^{(n)}$ lie in $K^*$ and $X^{(n)}$ does not, then $\sum_{k=1}^{n}\lambda^{(k)}\le T_K$, where
\begin{equation}\label{f2:eq:TK}
T_K=2\cdot2464+\log\frac{35}{3}+3\cdot\frac{69}{32}\ <\ 4937 .
\end{equation}
\item In an equilibrium, the dates $t$ with $Y(t)\in K^*$ form an initial segment $\{1,\dots,t^*-1\}$ of the dates, possibly empty; $t^*$ is finite; and
\[
\sum_{t<t^*}\lambda(t)\ \le\ T_K .
\]
\end{enumerate}
\end{lemma}

Part~(b) bounds a sum of quit probabilities, not a number of stages. The proof occupies the rest of this section. Until the proof of part~(c), \emph{every stage is assumed to satisfy~\eqref{f2:k:eq:hyp}}; in odds this means $a\le1$, $s\le1$, $b\le\frac{37}{27}$ and $c\le\frac{37}{27}$. For a stage $(p,X,Y)$ we write
\[
t=-X_1,\qquad w=X_3,\qquad t'=-Y_1,\qquad w'=Y_3 .
\]
We use~\eqref{f2:eq:thresholds} in the following form: $X_i=H_i$ for every active player $i$ and $X_i\ge H_i$ for every player, where the odds of the players that are not active are put equal to zero in the polynomials~\eqref{f2:eq:H}; and~\eqref{f2:eq:rows} in the form $Y_i=Q_i$ for every active player and $Y_i=N_i\ge Q_i$ for every player, with $Q_i$ as in~\eqref{f2:eq:Q}. Every monomial of $H_i$ contains the odds of a player other than $i$. Hence $X_i\ge0$ for every $i$ at an idle stage, and at a stage whose only active player is $j$ we have $X_j=H_j=0$ and $Y_j=Q_j=0$.

\paragraph{Two restrictions on the support.}

\begin{lemma}\label{f2:k:lem:neg}
Let $(p,X,Y)$ be a stage.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If at least two players are active, then $X$ has a negative coordinate. If, moreover, the support is not one of $\{0,1\}$, $\{1,3\}$, $\{0,1,3\}$, $\{1,2,3\}$, $\{0,1,2,3\}$, then one of $X_0$, $X_2$, $X_3$ is negative.
\item If players $1$ and $2$ are both active, then $X_2+\frac35X_1<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For each support we read the coordinates of the active players off~\eqref{f2:eq:H}. For the six supports with two players,
\[
\begin{array}{lll}
\{0,1\}:\ X_1=-2a, &\quad \{0,2\}:\ X_2=-7a, &\quad \{0,3\}:\ X_0=-7c,\\[2pt]
\{1,2\}:\ X_2=-6s, &\quad \{1,3\}:\ X_1=-5c, &\quad \{2,3\}:\ X_3=-4b,
\end{array}
\]
and for three of the supports with three players,
\[
\{0,1,2\}:\ X_2=-7a-s(6-a),\qquad \{0,1,3\}:\ X_1=-2a-5c-ac,\qquad \{1,2,3\}:\ X_1=-5c-6bc .
\]
All these are negative, since the odds of the active players are positive and $a\le1$. For the support $\{0,2,3\}$,
\[
3X_0+4X_2+3X_3=-13a-3b-9c-8ac+6ab=-\tfrac{43}{9}a-6a\bigl(\tfrac{37}{27}-b\bigr)-3b-9c-8ac<0 ,
\]
so one of $X_0,X_2,X_3$ is negative. For the support $\{0,1,2,3\}$,
\begin{align*}
X_1+X_2&=-9a-6s+as+2ab-2c-3ac+2sc-6bc-8abc-asc\\
&=-\tfrac{169}{27}a-\tfrac{61}{27}s-2c-s(1-a)-2a\bigl(\tfrac{37}{27}-b\bigr)-2s\bigl(\tfrac{37}{27}-c\bigr)-3ac-6bc-8abc-asc<0 ,
\end{align*}
so $X_1$ or $X_2$ is negative. The negative coordinate exhibited is one of $X_0,X_2,X_3$ for the supports $\{0,2\}$, $\{0,3\}$, $\{1,2\}$, $\{2,3\}$, $\{0,1,2\}$ and $\{0,2,3\}$, which are all the supports with two or more players outside the list in the statement.

(ii) From~\eqref{f2:eq:H}, with $X_1=H_1$ and $X_2=H_2$,
\begin{align*}
X_2+\tfrac35X_1&=-7a-6s+as-\tfrac65a(1-b)+c\bigl[-\tfrac{13}{5}a+2s-as-\tfrac{18}{5}b-\tfrac{24}{5}ab\bigr]\\
&=-\tfrac{50}{9}a-\tfrac{88}{27}s-a(1-s)-\tfrac65a\bigl(\tfrac{37}{27}-b\bigr)-2s\bigl(\tfrac{37}{27}-c\bigr)-c\bigl[\tfrac{13}{5}a+as+\tfrac{18}{5}b+\tfrac{24}{5}ab\bigr],
\end{align*}
which is negative because $s>0$ and every bracket is nonnegative.
\end{proof}

\paragraph{The three supports $\{0,1\}$, $\{1,3\}$ and $\{0,1,3\}$.}

\begin{lemma}\label{f2:k:lem:joint}
Let $(p,X,Y)$ be a stage with support $\{0,1\}$, $\{1,3\}$ or $\{0,1,3\}$, and let $X\in K_0$ or $X\in I_2$. Then
\[
Y_0>0,\qquad Y_1<0,\qquad Y_3>0,\qquad\text{and}\qquad Y\in K_0 .
\]
If $X\in I_2$, then moreover $Y$ lies in the interior of $K_0$ relative to the box \textup{(}Remark~\ref{f2:k:rem:interior}\textup{)}.
\end{lemma}

\begin{proof}
At each of the three supports $X_1<0$ by Lemma~\ref{f2:k:lem:neg}, so $t>0$. We have to show that $Y_0>0$, $w'>0$, $t'>0$, and that
\begin{equation}\label{f2:k:eq:guards}
Y_2\ge\tfrac35t',\qquad E(Y)\ge0,\qquad\text{and}\qquad Y_2+w'\ge\tfrac{21}{25}t'\ \ \text{or}\ \ t'\le\tfrac47 ;
\end{equation}
then $Y\in K_0$, because $Y\in\mathcal B$ by~\eqref{f2:k:eq:hyp}. For $X\in I_2$ we show in addition that the inequalities of~\eqref{f2:k:eq:guards} are strict, with $Y_2+w'>\frac{21}{25}t'$ or $t'<\frac47$ as the last condition; then $Y$ lies in the interior of $K_0$ relative to the box. If $X\in K_0$ we use $X_0\ge0$, $X_2\ge\frac35t$, $E(X)\ge0$, and $X_2+w\ge\frac{21}{25}t$ or $t\le\frac47$. If $X\in I_2$ we use $X_2=0$, $t\le\frac{37}{64}$, $X_0\ge t$ and $w\ge t$.

\smallskip\noindent\emph{Support $\{0,1\}$.} Here $b=c=0$, and
\[
X_1=-2a,\qquad X_0=5s,\qquad X_3\ge H_3=5a+(3-4a)s,\qquad Y_0=4p_1>0,\qquad Y_1=-4p_0 ,
\]
so $t=2a$ and $t'=4p_0>0$. Since $X_0\le4$ we have $s\le\frac45$, that is, $p_1\le\frac49$. If $a>\frac34$, then $(3-4a)s\ge(3-4a)\frac45$ and $4\ge X_3\ge\frac95a+\frac{12}5$, so $a\le\frac89$; thus $a\le\frac89$ in every case, that is, $p_0\le\frac8{17}$. Next,
\[
w'=Y_3\ge Q_3=4p_0+p_1-9p_0p_1=p_1+9p_0\bigl(\tfrac49-p_1\bigr)\ \ge\ p_1>0 .
\]
Player $2$ is not active, so $Y_2=N_2$, which by~\eqref{eq:QN} and Table~\ref{tab:game} is
\[
Y_2=(1-p_0)(1-p_1)X_2+3p_0+3p_1-9p_0p_1 .
\]
Let $X\in K_0$. Then $X_2\ge\frac35t=\frac65a$, and $(1-p_0)a=p_0$ gives $(1-p_0)(1-p_1)X_2\ge\frac65p_0(1-p_1)$. Moreover $\frac{3t'}{26}w'\ge\frac6{13}p_0p_1$. Inserting these bounds and the bound for $w'$,
\begin{align*}
Y_2-\tfrac35t'&\ \ge\ \tfrac95p_0+3p_1-\tfrac{51}{5}p_0p_1,\\
Y_2+w'-\tfrac{21}{25}t'&\ \ge\ \tfrac{121}{25}p_0+4p_1-\tfrac{96}{5}p_0p_1,\\
E(Y)&\ \ge\ \tfrac{31}{5}p_0+\tfrac92p_1-\tfrac{3021}{130}p_0p_1 .
\end{align*}
Let $X\in I_2$. Then $X_2=0$, and $2a=t\le\frac{37}{64}$ gives $a\le\frac{37}{128}$, that is, $p_0\le\frac{37}{165}$. With $\frac{3t'}{26}w'\ge0$,
\begin{align*}
Y_2-\tfrac35t'&\ =\ \tfrac35p_0+3p_1-9p_0p_1,\\
Y_2+w'-\tfrac{21}{25}t'&\ \ge\ \tfrac{91}{25}p_0+4p_1-18p_0p_1,\\
E(Y)&\ \ge\ 5p_0+\tfrac92p_1-\tfrac{45}{2}p_0p_1 .
\end{align*}
Each of the six right-hand sides has the form $\alpha p_0+\beta p_1-\gamma p_0p_1$ with $\alpha,\beta,\gamma>0$. Such a function is affine in each variable, so on a rectangle $[0,P]\times[0,\frac49]$ it is smallest at a corner; at the corners $(0,0)$, $(P,0)$ and $(0,\frac49)$ it is nonnegative. At the corner $(\frac8{17},\frac49)$ the three functions of the case $X\in K_0$ take the values $\frac4{85}$, $\frac{152}{3825}$ and $\frac{38}{663}$, and at the corner $(\frac{37}{165},\frac49)$ the three functions of the case $X\in I_2$ take the values $\frac{157}{275}$, $\frac{9901}{12375}$ and $\frac{29}{33}$. Moreover such a function is positive at every point of the rectangle with $p_0>0$ if its value at the corner $(P,\frac49)$ is positive: for fixed $p_0>0$ it is affine in $p_1$, with the positive value $\alpha p_0$ at $p_1=0$, and its value at $p_1=\frac49$ is affine in $p_0$ and positive at $p_0=0$ and at $p_0=P$. This proves~\eqref{f2:k:eq:guards} with strict inequalities, the last condition through the alternative $Y_2+w'>\frac{21}{25}t'$.

\smallskip\noindent\emph{Support $\{1,3\}$.} Here $a=b=0$, and
\[
X_1=-5c,\qquad X_3=3s,\qquad Y_1=-2p_3,\qquad Y_3=p_1 ,
\]
so $t=5c$, $w=3s$, $t'=2p_3>0$ and $w'=p_1>0$. Put $q=(1-p_1)(1-p_3)$. The players $0$ and $2$ are not active, so by~\eqref{eq:QN} and Table~\ref{tab:game}
\[
Y_0=qX_0-p_1+3p_3-4p_1p_3,\qquad Y_2=qX_2+3p_1-3p_3+2p_1p_3,\qquad Y_0\ge Q_0=4p_1-4p_3+4p_1p_3 .
\]
Since $X_0\ge0$, the number $Y_0$ is at least $-p_1+3p_3-4p_1p_3$ and at least $4p_1-4p_3+4p_1p_3$. If both of these were $\le0$, we would have $3p_3/(1+4p_3)\le p_1\le p_3/(1+p_3)$, hence $3(1+p_3)\le1+4p_3$ and $p_3\ge2$, which is false. So $Y_0>0$. From $qt=5p_3(1-p_1)$, $qw=3p_1(1-p_3)$ and $qtw=15p_1p_3$ we obtain the two identities
\begin{equation}\label{f2:k:eq:id13}
Y_2-t'=q\,(X_2-t+w),\qquad E(Y)=q\,E(X) .
\end{equation}
Indeed $q(w-t)=3p_1-5p_3+2p_1p_3$, which gives the identity on the left; and $E(X)=(X_2-t+w)+\frac12w+\frac3{26}tw$, where $q\bigl(\frac12w+\frac3{26}tw\bigr)=\frac32p_1(1-p_3)+\frac{45}{26}p_1p_3=\frac32p_1+\frac3{13}p_1p_3=w'\bigl(\frac32+\frac{3t'}{26}\bigr)$, which gives the identity on the right. Finally $t'=2t/(t+5)\le\frac47$, because $t\le2$. So the last condition of~\eqref{f2:k:eq:guards} holds, through the alternative $t'\le\frac47$, and it remains to prove $Y_2\ge\frac35t'$ and $E(Y)\ge0$.

Let $X\in I_2$. Then $X_2=0$ and $w\ge t$, so $E(X)\ge-t+\frac32w\ge\frac12t>0$, and by~\eqref{f2:k:eq:id13} $E(Y)>0$ and $Y_2-t'=q(w-t)\ge0$, so that $Y_2\ge t'>\frac35t'$. Moreover $t\le\frac{37}{64}<2$ gives $t'<\frac47$. So all inequalities are strict in this case.

Let $X\in K_0$. Then $E(Y)=qE(X)\ge0$. If $X_2+w\ge\frac{21}{25}t$, then by~\eqref{f2:k:eq:id13}
\[
Y_2-\tfrac35t'=q\,(X_2+w-t)+\tfrac45p_3\ \ge\ -\tfrac4{25}\,qt+\tfrac45p_3=\tfrac45p_1p_3>0 .
\]
If $X_2+w<\frac{21}{25}t$, then $t\le\frac47$ by the definition of $K_0$, and $X_2\ge\frac35t$ gives $w<\frac6{25}t$. Now
\[
\frac{w'}{t'}=\frac{p_1}{2p_3}=\frac wt\cdot\frac{t+5}{2(w+3)}\ \le\ \frac wt\ <\ \frac6{25},
\]
because $t+5\le6\le2(w+3)$. With $E(Y)\ge0$ and $t'\le\frac47$,
\[
\frac{Y_2}{t'}\ \ge\ 1-\frac{w'}{t'}\Bigl(\frac32+\frac{3t'}{26}\Bigr)\ \ge\ 1-\frac6{25}\Bigl(\frac32+\frac3{26}\cdot\frac47\Bigr)=\frac{284}{455}>\frac35 .
\]

\smallskip\noindent\emph{Support $\{0,1,3\}$.} Here $b=0$, and
\begin{equation}\label{f2:k:eq:X013}
t=2a+(5+a)c,\qquad X_0=(5+6c)s-7c,\qquad X_3=5a+(3-4a)s .
\end{equation}
We collect four bounds. Since $t\le2$, we have $(5+a)c\le2(1-a)$, hence
\begin{equation}\label{f2:k:eq:capc}
c\le\tfrac25(1-a)\le\tfrac25 .
\end{equation}
Since $X_0\ge0$ and $5+6c\le\frac{37}{5}$,
\begin{equation}\label{f2:k:eq:lows}
s\ \ge\ \frac{7c}{5+6c}\ \ge\ \frac{35}{37}\,c .
\end{equation}
Since $X_0\le4$ and $\bigl(\frac45+\frac{11}{25}c\bigr)(5+6c)=4+7c+\frac{66}{25}c^2$, and by~\eqref{f2:k:eq:capc},
\begin{equation}\label{f2:k:eq:ups}
s\ \le\ \frac{4+7c}{5+6c}\ \le\ \frac45+\frac{11}{25}\,c\ \le\ \frac{122}{125}-\frac{22}{125}\,a\ <1 .
\end{equation}
Finally
\begin{equation}\label{f2:k:eq:capa}
a<\tfrac9{10} :
\end{equation}
if $a\ge\frac34$, then $3-4a\le0$ and by~\eqref{f2:k:eq:ups} $X_3\ge5a+(3-4a)\bigl(\frac{122}{125}-\frac{22}{125}a\bigr)=\frac1{125}(366+71a+88a^2)$, which increases with $a$ and equals $\frac{25059}{6250}>4$ at $a=\frac9{10}$, while $X_3\le4$.

The players $0$, $1$, $3$ are active, so $Y_i=Q_i=A_i/D_i$ for them, and by~\eqref{f2:eq:A}
\[
D_0Y_0=4\bigl[s(1+c)-c\bigr],\qquad D_3Y_3=4a(1-s)+s,\qquad t'=\frac{4a+2c-3ac}{(1+a)(1+c)} .
\]
Here $Y_0>0$ because $s\ge7c/(5+6c)>c/(1+c)$; $Y_3>0$ because $s<1$; and $t'>0$ because $3ac<4a$. Player $2$ is not active, so with $d=D_2=(1+a)(1+s)(1+c)$, by~\eqref{f2:eq:odds} and~\eqref{f2:eq:B},
\[
d\,Y_2=X_2+3a+3s-3c-3as-ac+2sc-asc .
\]
Expanding, with $t$ from~\eqref{f2:k:eq:X013}, $d\,t'=(1+s)(4a+2c-3ac)$ and $d\,w'=(1+c)\bigl(4a(1-s)+s\bigr)$, we find
\begin{equation}\label{f2:k:eq:GJU}
\begin{aligned}
d\,\bigl(Y_2-\tfrac35t'\bigr)&=\bigl(X_2-\tfrac35t\bigr)+G,\\
25\,d\,\bigl(Y_2+w'-\tfrac{21}{25}t'\bigr)&=25\bigl(X_2-\tfrac35t\bigr)+J,\\
10\,d\,\bigl(Y_2+\tfrac32w'-t'\bigr)&=10\bigl(X_2-\tfrac35t\bigr)+U,
\end{aligned}
\end{equation}
where
\begin{align*}
G&=\tfrac95a+\bigl(3-\tfrac{27}{5}a\bigr)s+c\,\bigl[-\tfrac65+\tfrac75a+\tfrac45s(1+a)\bigr],\\
J&=121a+(100-259a)s+c\,\bigl[-42+153a+(33-62a)s\bigr],\\
U&=62a+(45-130a)s+c\,\bigl[-20+86a+(15-40a)s\bigr].
\end{align*}
\emph{The case $X\in K_0$.} Then $X_2-\frac35t\ge0$, and we show that $G\ge0$, $J\ge0$ and $E(Y)\ge0$, using only~\eqref{f2:k:eq:capc} to~\eqref{f2:k:eq:capa} and $0<s<1$.

\emph{$G\ge0$.} Let $G_0=G-\frac45sc(1+a)\le G$. If $a\le\frac59$, then $3-\frac{27}5a\ge0$ and
\[
G_0=\tfrac{293}{925}a+\tfrac{303}{185}c+\bigl(3-\tfrac{27}5a\bigr)\bigl(s-\tfrac{35}{37}c\bigr)+\tfrac{686}{185}a\bigl(\tfrac25-c\bigr)\ \ge0
\]
by~\eqref{f2:k:eq:lows} and~\eqref{f2:k:eq:capc}. If $a\ge\frac59$, then $\frac{27}5a-3\ge0$ and $\frac{122}{125}a-\frac3{25}>0$, and
\begin{align*}
G_0&=g_1+\bigl(\tfrac{27}5a-3\bigr)\bigl(\tfrac45+\tfrac{11}{25}c-s\bigr), & g_1&=\tfrac{12}5-\tfrac{63}{25}a+c\,\bigl(\tfrac3{25}-\tfrac{122}{125}a\bigr),\\
g_1&=g_2+\bigl(\tfrac{122}{125}a-\tfrac3{25}\bigr)\bigl(\tfrac25(1-a)-c\bigr), & g_2&=\tfrac{306}{125}-\tfrac{1849}{625}a+\tfrac{244}{625}a^2 .
\end{align*}
By~\eqref{f2:k:eq:ups} and~\eqref{f2:k:eq:capc}, $G_0\ge g_1\ge g_2$. The quadratic $g_2$ decreases on $[0,\frac9{10}]$, since its derivative $-\frac{1849}{625}+\frac{488}{625}a$ is negative there, and $g_2(\frac9{10})=\frac{3177}{31250}>0$. So $G>0$.

\emph{$J\ge0$.} If $a\le\frac15$, then $100-259a\ge\frac{241}5$, $33-62a>0$, and
\[
J=121a+c\,\bigl[153a+(33-62a)s\bigr]+(100-259a)\bigl(s-\tfrac{35}{37}c\bigr)+c\,\bigl[\tfrac{35}{37}(100-259a)-42\bigr]\ \ge0,
\]
the last bracket being at least $\frac{35}{37}\cdot\frac{241}5-42=\frac{133}{37}$. If $\frac15\le a\le\frac25$, then $121a\ge\frac{121}5$; $(100-259a)s\ge-\frac{18}5$, because $100-259a\ge-\frac{18}5$ and $0\le s\le1$; and $c\,[-42+153a+(33-62a)s]\ge-42c\ge-\frac{84}5$, because $33-62a>0$ and $c\le\frac25$. So $J\ge\frac{121}5-\frac{18}5-\frac{84}5=\frac{19}5$. If $a\ge\frac25$, then $259a-100>0$ and
\[
J=j_1+(259a-100)\bigl(\tfrac45+\tfrac{11}{25}c-s\bigr),\qquad j_1=80-\tfrac{431}5a+c\,\bigl[2+\tfrac{976}{25}a+(33-62a)s\bigr].
\]
By~\eqref{f2:k:eq:ups}, $J\ge j_1$. Here $80-\frac{431}5a>80-\frac{431}5\cdot\frac9{10}=\frac{121}{50}$, and the bracket is affine in $s\in[0,1]$ with the values $2+\frac{976}{25}a>0$ at $s=0$ and $35-\frac{574}{25}a>0$ at $s=1$. So $J>0$.

\emph{$E(Y)\ge0$.} By~\eqref{f2:k:eq:GJU},
\begin{equation}\label{f2:k:eq:dE}
d\,E(Y)=\bigl(X_2-\tfrac35t\bigr)+\tfrac1{10}U+d\,\tfrac{3t'}{26}\,w' .
\end{equation}
We bound $U$ from below. If $a\le\frac3{20}$, then $45-130a\ge\frac{51}2$, $15-40a>0$, and
\[
U=62a+c\,\bigl[86a+(15-40a)s\bigr]+(45-130a)\bigl(s-\tfrac{35}{37}c\bigr)+c\,\bigl[\tfrac{35}{37}(45-130a)-20\bigr]\ \ge0,
\]
the last bracket being at least $\frac{35}{37}\cdot\frac{51}2-20=\frac{305}{74}$. For the next two cases note that $86a+(15-40a)s\ge0$, because it is affine in $s\in[0,1]$ with the values $86a$ and $15+46a$ at the ends; hence $c\,[-20+86a+(15-40a)s]\ge-20c\ge-8$. If $\frac3{20}\le a\le\frac3{10}$, then $62a\ge\frac{93}{10}$ and $(45-130a)s\ge0$, so $U\ge\frac{93}{10}-8>0$. If $\frac3{10}\le a\le\frac25$, then $62a\ge\frac{93}5$ and $(45-130a)s\ge-7$, so $U\ge\frac{93}5-7-8>0$. If $a\ge\frac25$, then $130a-45>0$ and
\[
U=u_1+(130a-45)\bigl(\tfrac45+\tfrac{11}{25}c-s\bigr),\qquad u_1=36-42a+c\,\bigl[-\tfrac15+\tfrac{144}5a+(15-40a)s\bigr],
\]
and the bracket is affine in $s\in[0,1]$ with the values $-\frac15+\frac{144}5a>0$ at $s=0$ and $\frac{74}5-\frac{56}5a>0$ at $s=1$. By~\eqref{f2:k:eq:ups}, $U\ge u_1\ge36-42a$. Altogether $U\ge0$ if $a\le\frac67$, and then $E(Y)\ge0$ by~\eqref{f2:k:eq:dE}. Let $\frac67<a<\frac9{10}$. Then $U>36-42\cdot\frac9{10}=-\frac95$, so $\frac1{10}U>-\frac9{50}$, and $c<\frac25\cdot\frac17=\frac2{35}$ by~\eqref{f2:k:eq:capc}. The formula for $t'$ increases with $a$ and decreases with $c$ in this range, since
\[
\frac{\partial t'}{\partial a}=\frac{4-5c}{(1+a)^2(1+c)}>0,\qquad \frac{\partial t'}{\partial c}=\frac{2-7a}{(1+a)(1+c)^2}<0 ;
\]
its value at $a=\frac67$, $c=\frac2{35}$ is $\frac{64}{37}$, so $t'\ge\frac{64}{37}>\frac85$. Also $4a(1-s)+s-1=(4a-1)(1-s)>0$, so $d\,w'=(1+c)(4a(1-s)+s)>1$. Therefore $d\,\frac{3t'}{26}w'>\frac3{26}\cdot\frac85=\frac{12}{65}>\frac9{50}$, and $E(Y)>0$ by~\eqref{f2:k:eq:dE}.

By~\eqref{f2:k:eq:GJU}, $G\ge0$ and $J\ge0$ give $Y_2\ge\frac35t'$ and $Y_2+w'\ge\frac{21}{25}t'$. This proves~\eqref{f2:k:eq:guards} in the case $X\in K_0$.

\emph{The case $X\in I_2$.} Now $X_2=0$, so the right-hand sides of~\eqref{f2:k:eq:GJU} are $G-\frac35t$, $J-15t$ and $U-6t$, and by~\eqref{f2:k:eq:X013}
\begin{align*}
G-\tfrac35t&=\tfrac35a+\bigl(3-\tfrac{27}5a\bigr)s-c\,\bigl(\tfrac{21}5-\tfrac45a\bigr)+\tfrac45(1+a)\,sc,\\
J-15t&=91a+(100-259a)s-c\,(117-138a)+(33-62a)\,sc,\\
U-6t&=50a+(45-130a)s-c\,(50-80a)+(15-40a)\,sc .
\end{align*}
From $t\le\frac{37}{64}$ and~\eqref{f2:k:eq:X013} we get $a\le\frac{37}{128}<\frac3{10}$ and $c\le\frac{37}{320}<\frac3{25}$. From $X_0\ge t$ we get $(5+6c)s\ge2a+12c+ac$, hence
\[
s\ \ge\ \frac{2a+12c}{5+6c}.
\]
For $a<\frac3{10}$ the coefficients $3-\frac{27}5a$, $100-259a$, $45-130a$ of $s$ and the coefficients of $sc$ are positive. We drop the terms in $sc$, insert the lower bound for $s$, and multiply by $5+6c$:
\begin{align*}
(5+6c)\bigl(G-\tfrac35t\bigr)&\ge 9a+15c-\tfrac{54}5a^2-\tfrac{126}5c^2-\tfrac{286}5ac+\tfrac{24}5ac^2,\\
(5+6c)(J-15t)&\ge 655a+615c-518a^2-702c^2-1872ac+828ac^2,\\
(5+6c)(U-6t)&\ge 340a+290c-260a^2-300c^2-860ac+480ac^2 .
\end{align*}
In each polynomial on the right we drop the term in $ac^2$ and use $a^2\le\frac3{10}a$, $c^2\le\frac3{25}c$ and $ac\le\frac12\cdot\frac3{25}a+\frac12\cdot\frac3{10}c$. The three polynomials are then bounded below by
\[
\tfrac{291}{125}\,a+\tfrac{849}{250}\,c,\qquad 387.28\,a+249.96\,c,\qquad 210.4\,a+125\,c
\]
respectively, which are positive. Hence $Y_2>\frac35t'$ and $Y_2+w'>\frac{21}{25}t'$, and $Y_2+\frac32w'-t'>0$, so that $E(Y)=Y_2+\frac32w'-t'+\frac{3t'}{26}w'>0$. This proves~\eqref{f2:k:eq:guards} in the case $X\in I_2$, with strict inequalities.
\end{proof}

\paragraph{All stages with next value in $K^*$.} The following lemma contains part~(a) of Lemma~\ref{lem:corridor} and records which stages occur.

\begin{lemma}\label{f2:k:lem:pred}
Let $(p,X,Y)$ be a stage.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Let $X\in O$. Then the stage is idle, and $Y=X$, or exactly one player $j$ is active, and $X_j=Y_j=0$. In the second case $Y\in O$, with two exceptions: if $j=0$ and $Y_1<0$, then $Y\in K_0$ and $Y_3\ge4p_0>0$; if $j=2$ and $Y_1<0$, then $Y\in I_2$ and $Y_3\ge p_2>0$.
\item Let $X\in K_0$ be signed. Then the support is one of $\{0,1\}$, $\{1,3\}$, $\{0,1,3\}$, $\{0\}$, $\{3\}$. For the three supports with more than one player, $Y$ is a signed vector of $K_0$ with $Y_3>0$. For $\{0\}$, $X_0=0$, and $Y$ is a signed vector of $K_0$ with $Y_3\ge4p_0>0$. For $\{3\}$, $X_3=0$, and $Y$ is a signed vector of $K_0$ or $Y\in O$.
\item Let $X\in I_2$ be signed. Then the support is one of $\{0,1\}$, $\{1,3\}$, $\{0,1,3\}$, and $Y$ is a signed vector of $K_0$ with $Y_3>0$; it lies in the interior of $K_0$ relative to the box.
\end{enumerate}
In particular $X\in K^*$ implies $Y\in K^*$.
\end{lemma}

\begin{proof}
The last sentence follows from (i) to (iii) by~\eqref{f2:k:eq:split}. At a stage whose only active player is $j$, with $p=p_j$, we have for every $i\ne j$, by~\eqref{eq:QN},
\begin{equation}\label{f2:k:eq:single}
Y_i=(1-p)X_i+p\,r_i(\{j\}),\qquad Y_i\ \ge\ Q_i=p\,r_i(\{i,j\}) .
\end{equation}

(i) By Lemma~\ref{f2:k:lem:neg}\,(i) at most one player is active. Let $j$ be the only active player. For $i\ne j$, if $Y_i<0$, then~\eqref{f2:k:eq:single} and $X_i\ge0$ give $r_i(\{j\})<0$ and $r_i(\{i,j\})<0$. By Table~\ref{tab:game} the pairs $(i,j)$ with these two properties are $(1,0)$ and $(1,2)$: the negative entries of $r(\{0\})$, $r(\{1\})$, $r(\{2\})$, $r(\{3\})$ at other players are $r_1(\{0\})=-2$, $r_3(\{0\})=-1$, $r_0(\{1\})=-1$, $r_3(\{1\})=-2$, $r_0(\{2\})=-2$, $r_1(\{2\})=-1$, $r_2(\{3\})=-3$, and $r_3(\{0,3\})=4$, $r_0(\{0,1\})=4$, $r_3(\{1,3\})=1$, $r_0(\{0,2\})=1$, $r_2(\{2,3\})=0$, while $r_1(\{0,1\})=-4$ and $r_1(\{1,2\})=-1$. Hence $Y\in O$ unless $j\in\{0,2\}$ and $Y_1<0$, and in every case $Y_i\ge0$ for $i\ne1$.

Let $j=0$ and $Y_1<0$. By~\eqref{f2:k:eq:single} and $X\ge0$: $t'=-(1-p)X_1+2p\le2p$, $Y_2=(1-p)X_2+3p\ge3p$, and $w'\ge Q_3=4p$; also $Y_0=0$. Then $Y_2\ge3p\ge\frac35t'$, $E(Y)\ge Y_2-t'+\frac32w'\ge3p-2p+6p>0$, and $Y_2+w'\ge7p\ge\frac{21}{25}t'$. So $Y\in K_0$.

Let $j=2$ and $Y_1<0$. By~\eqref{f2:k:eq:single}: $t'=-(1-p)X_1+p\le p\le\frac{37}{64}$, $Y_0\ge Q_0=p\,r_0(\{0,2\})=p\ge t'$, and $w'=(1-p)X_3+p\ge p\ge t'$; also $Y_2=0$. So $Y\in I_2$.

(ii) Now $X_0,X_2,X_3\ge0$, $X_1<0$ and $X_2+\frac35X_1\ge0$. By Lemma~\ref{f2:k:lem:neg} a support with two or more players is one of $\{0,1\}$, $\{1,3\}$, $\{0,1,3\}$, and for these Lemma~\ref{f2:k:lem:joint} applies. An idle stage and a stage with player $1$ alone active have $X_1\ge0$, and a stage with player $2$ alone active has $X_1\ge H_1=0$, since every monomial of $H_1$ contains $a$ or $c$. These are excluded.

Let player $0$ alone be active, $p=p_0$. Then $X_0=0$ and $Y_0=0$, and by~\eqref{f2:k:eq:single}
\[
t'=(1-p)t+2p>0,\qquad Y_1\ge Q_1=-4p,\qquad Y_3\ge Q_3=4p,\qquad Y_2=(1-p)X_2+3p ,
\]
so $t'\le4p\le w'$, and $Y_2-\frac35t'=(1-p)\bigl(X_2-\frac35t\bigr)+\frac95p\ge0$. Since $w'\ge t'$ and $Y_2\ge\frac35t'$, also $E(Y)\ge Y_2-t'+\frac32w'\ge\frac{11}{10}t'\ge0$ and $Y_2+w'\ge\frac85t'\ge\frac{21}{25}t'$. So $Y$ is a signed vector of $K_0$.

Let player $3$ alone be active, $p=p_3$. Then $w=X_3=0$, so $E(X)=X_2-t\ge0$, and $w'=Y_3=0$. By~\eqref{f2:k:eq:single}
\[
Y_0=(1-p)X_0+3p\ge0,\qquad t'=(1-p)t-3p,\qquad Y_2=(1-p)X_2-3p,\qquad Y_2\ge Q_2=0 ,
\]
so $Y_2-t'=(1-p)(X_2-t)\ge0$. If $t'>0$, then $Y_2\ge t'\ge\frac35t'$, $E(Y)=Y_2-t'\ge0$ and $Y_2+w'\ge\frac{21}{25}t'$, so $Y$ is a signed vector of $K_0$. If $t'\le0$, then $Y_1\ge0$, and with $Y_0\ge0$, $Y_2\ge0$, $Y_3=0$ we get $Y\in O$.

(iii) Now $X_2=0$, $0<t\le\frac{37}{64}$, $X_0\ge t$ and $w\ge t$; in particular $X_0>0$, $X_3>0$, $X_1<0$. A stage with one active player $j$ has $X_j=0$, so $j=2$; but then $X_1\ge H_1=0$ as in (ii). An idle stage has $X_1\ge0$. By Lemma~\ref{f2:k:lem:neg}\,(i) a support with two or more players is one of $\{0,1\}$, $\{1,3\}$, $\{0,1,3\}$, $\{1,2,3\}$, $\{0,1,2,3\}$. We exclude the last two; Lemma~\ref{f2:k:lem:joint} then completes the proof.

Support $\{1,2,3\}$: here $a=0$, and $0=X_2=H_2=-6s+3c+2sc$ gives $s=3c/(6-2c)$. Further $t=-H_1=5c+6bc\ge5c$, and $X_3=H_3=3s-b(4+3s)\le3s=9c/(6-2c)<5c$, because $9<30-10c$ for $c\le\frac{37}{27}$. So $w<t$, a contradiction.

Support $\{0,1,2,3\}$: by~\eqref{f2:eq:H},
\[
0=X_2=H_2=-6(a+s)+5c-a(1-s)-2c(1-s)-c(2a+as)\ \le\ -6(a+s)+5c ,
\]
so $5c\ge6(a+s)$. Next,
\[
t=-H_1=2a(1-b)+c(5+a+6b+8ab)\ \ge\ -\tfrac{20}{27}a+5c\ \ge\ \tfrac{142}{27}a+6s ,
\]
using $b\le\frac{37}{27}$. Finally $X_3=H_3=(5-4s)a+3s-b(4-2a+3s-4as)$, and the coefficient $4-2a+3s-4as$ is affine in each of $a,s\in[0,1]$ with the values $4,2,7,1$ at the four corners, so it is positive. Hence $w=X_3\le5a+3s<\frac{142}{27}a+6s\le t$, a contradiction.
\end{proof}

\paragraph{Counting activity.} A \emph{chain} is a finite sequence of stages $(p^{(k)},X^{(k)},Y^{(k)})$, $k=1,\dots,n$, with $X^{(k)}=Y^{(k+1)}$ for $1\le k<n$. Its \emph{values} are $V_k=Y^{(k)}$ for $k\le n$ and $V_{n+1}=X^{(n)}$, so that the $k$-th stage has current value $V_k$ and next value $V_{k+1}$. We write $\lambda^{(k)}$ and $h^{(k)}$ for the activity and the hazard of the $k$-th stage. For $v\in\R^4$ let
\[
\Phi(v)=v_0+2v_2+8v_3 .
\]
Since $v_i\le4$ on the box, and $v_0,v_2,v_3\ge0$ on $K^*$, we have $0\le\Phi\le44$ on $K^*$.

\begin{lemma}\label{f2:k:lem:drift}
Let $(p,X,Y)$ be a stage such that $X$ and $Y$ are signed vectors of $K^*$. Then
\[
\Phi(X)-\Phi(Y)\ \ge\ \frac{\lambda}{56}.
\]
Consequently a chain all of whose values are signed vectors of $K^*$ has $\sum_k\lambda^{(k)}\le44\cdot56=2464$.
\end{lemma}

\begin{proof}
By Lemma~\ref{f2:k:lem:pred}\,(ii) and~(iii) the support is one of $\{0\}$, $\{3\}$, $\{0,1\}$, $\{1,3\}$, $\{0,1,3\}$. Let $e=\Phi(F)$, where $F$ is the expected reward vector collected at the stage. Thus $e=\sum_S\pi(S)\,\Phi(r(S))$, the sum being over the nonempty subsets $S$ of the support and $\pi(S)$ being the probability that exactly the players of $S$ quit. By Table~\ref{tab:game},
\[
\begin{array}{c|ccccccc}
S&\{0\}&\{1\}&\{3\}&\{0,1\}&\{0,3\}&\{1,3\}&\{0,1,3\}\\\hline
\Phi(r(S))&-2&-11&-3&-2&26&10&-30
\end{array}
\]
We show that $e\le-\lambda/56$ in each case. If only player $0$ or only player $3$ is active, $e=-2p_0$ or $e=-3p_3$. At the support $\{0,1\}$,
\[
e=-2p_0(1-p_1)-11p_1(1-p_0)-2p_0p_1=-2p_0-\tfrac{11}2p_1-11p_1\bigl(\tfrac12-p_0\bigr)\ \le\ -2\lambda .
\]
At the support $\{1,3\}$ we have $5c=t\le2$, so $p_3\le\frac27$, and
\[
e=-11p_1(1-p_3)-3p_3(1-p_1)+10p_1p_3=-\tfrac{29}7p_1-3p_3-24p_1\bigl(\tfrac27-p_3\bigr)\ \le\ -3\lambda .
\]
At the support $\{0,1,3\}$ we have $\pi(S)=\prod_{j\in S}\omega_j/D$ with $D=(1+a)(1+s)(1+c)$, so $e=R/D$ with
\[
R=-2a-11s-3c-2as+26ac+10sc-30asc .
\]
The bounds~\eqref{f2:k:eq:capc} and~\eqref{f2:k:eq:lows} hold, because $t\le2$ and $X_0\ge0$. They give
\begin{align*}
R+\tfrac1{10}(a+s+c)&=-\tfrac{19}{10}a+c\,\bigl(26a-\tfrac{1744}{185}\bigr)-\tfrac{69}{10}\bigl(s-\tfrac{35}{37}c\bigr)-s\,\bigl[10\bigl(\tfrac25-c\bigr)+2a+30ac\bigr]\\
&\le-\tfrac{19}{10}a+c\,\bigl(26a-\tfrac{1744}{185}\bigr).
\end{align*}
If $26a\le\frac{1744}{185}$, the right-hand side is negative. Otherwise we insert $c\le\frac25(1-a)$; the right-hand side is then at most
\[
-\tfrac{19}{10}a+\tfrac25(1-a)\bigl(26a-\tfrac{1744}{185}\bigr)=\tfrac1{1850}\bigl(-19240a^2+22701a-6976\bigr)<0 ,
\]
the quadratic having negative leading coefficient and negative discriminant $22701^2-4\cdot19240\cdot6976=-21537559$. So $R\le-\frac1{10}(a+s+c)$. Since $D\le2\cdot2\cdot\frac75=\frac{28}5$ and $p_i\le\omega_i$, we get $e\le-\frac1{56}(a+s+c)\le-\frac{\lambda}{56}$.

By Lemma~\ref{f2:lem:onedate}\,(i), $Y=F+(1-h)X$, so $\Phi(Y)=e+(1-h)\Phi(X)$ and
\[
\Phi(X)-\Phi(Y)=\frac{h\,\Phi(Y)-e}{1-h}\ \ge\ -e\ \ge\ \frac{\lambda}{56},
\]
because $\Phi(Y)\ge0$ and $0<1-h\le1$. For a chain with values $V_1,\dots,V_{n+1}$ that are signed vectors of $K^*$, summation gives $\sum_k\lambda^{(k)}\le56\,\bigl(\Phi(V_{n+1})-\Phi(V_1)\bigr)\le56\cdot44$.
\end{proof}

\begin{lemma}\label{f2:k:lem:orth}
A chain all of whose values lie in $O$ has $\sum_k\lambda^{(k)}\le\log\frac{35}3$.
\end{lemma}

\begin{proof}
By Lemma~\ref{f2:k:lem:pred}\,(i) every stage of the chain is idle or has exactly one active player. An idle stage has $\lambda=0$ and $Y=X$; removing the idle stages leaves a chain with the same sum and with values in $O$. So let every stage have exactly one active player, $j_k$ at the $k$-th stage, with probability $p^{(k)}=\lambda^{(k)}$.

Suppose that $j_k=i$ and $j_{k+1}=j\ne i$, and let $V=V_{k+1}$, $\omega=\omega_i^{(k)}$ and $p'=p^{(k+1)}$. Then $V_i=X^{(k)}_i=0$ and $V_j=Y^{(k+1)}_j=0$. At the $k$-th stage player $j$ is not active, and $H_j=\bigl(r_j(\{i,j\})-r_j(\{i\})\bigr)\,\omega$, so $0=V_j\ge H_j$ gives $r_j(\{i,j\})\le r_j(\{i\})$. At the $(k+1)$-st stage player $i$ is not active, and by~\eqref{f2:k:eq:single} $0=V_i\ge p'\,r_i(\{i,j\})$ gives $r_i(\{i,j\})\le0$. By Table~\ref{tab:game},
\[
r_0(\{0,1\})=4,\quad r_0(\{0,2\})=1,\quad r_3(\{0,3\})=4,\quad r_3(\{1,3\})=1 ,
\]
which excludes a change from $i=0$ to $1$ or $2$ and from $i=3$ to $0$ or $1$; and
\begin{align*}
r_3(\{0,3\})&=4>r_3(\{0\})=-1, & r_0(\{0,1\})&=4>r_0(\{1\})=-1, & r_3(\{1,3\})&=1>r_3(\{1\})=-2,\\
r_0(\{0,2\})&=1>r_0(\{2\})=-2, & r_2(\{2,3\})&=0>r_2(\{3\})=-3 ,
\end{align*}
which excludes the changes from $0$ to $3$, from $1$ to $0$, from $1$ to $3$, from $2$ to $0$ and from $3$ to $2$. The changes that remain are from $1$ to $2$, from $2$ to $1$ and from $2$ to $3$. Hence either $j_k=0$ for all $k$, or there is $m\in\{0,\dots,n\}$ such that $j_k\in\{1,2\}$ for $k\le m$ and $j_k=3$ for $k>m$.

By~\eqref{f2:k:eq:single} and Table~\ref{tab:game}, a stage with one active player, with probability $p$, satisfies
\begin{align*}
Y_3+1&=(1-p)(X_3+1) &&\text{if the active player is $0$},\\
Y_0+1&\le(1-p)(X_0+1) &&\text{if the active player is $1$ or $2$},\\
Y_2+3&=(1-p)(X_2+3) &&\text{if the active player is $3$},
\end{align*}
because $r_3(\{0\})=-1$, $r_0(\{1\})=-1$, $r_0(\{2\})=-2$ and $r_2(\{3\})=-3$. On $O$ the numbers $v_3+1$ and $v_0+1$ lie in $[1,5]$ and $v_2+3$ lies in $[3,7]$. Multiplying along consecutive stages, we obtain $\prod_k(1-p^{(k)})\ge\frac15$ over any run of stages with active player $0$, and likewise over any run with active players in $\{1,2\}$, and $\prod_k(1-p^{(k)})\ge\frac37$ over any run with active player $3$. In both cases of the preceding paragraph, therefore, $\prod_{k=1}^n(1-p^{(k)})\ge\frac15\cdot\frac37=\frac3{35}$, and $\sum_kp^{(k)}\le-\sum_k\log(1-p^{(k)})\le\log\frac{35}3$.
\end{proof}

\begin{lemma}\label{f2:k:lem:interval}
In a chain all of whose values $V_1,\dots,V_{n+1}$ lie in $K^*$, the set of indices $k$ with $V_k\in O$ is empty or consists of consecutive integers.
\end{lemma}

\begin{proof}
By~\eqref{f2:k:eq:split} a value of the chain that is not in $O$ is signed. If the statement failed, there would be indices $l<m-1$ with $V_l\in O$, $V_m\in O$ and $V_{m-1}$ signed: take a value outside $O$ between two values in $O$, and let $m$ be the smallest larger index with $V_m\in O$. We show by descending induction on $k$ that $V_k$ is signed and has a positive coordinate $3$ for $l\le k\le m-1$; this contradicts $V_l\in O$. For $k=m-1$ it is Lemma~\ref{f2:k:lem:pred}\,(i), applied to the stage with current value $V_{m-1}$ and next value $V_m$. If it holds for $k+1\le m-1$, apply Lemma~\ref{f2:k:lem:pred}\,(ii) or~(iii) to the stage with next value $X=V_{k+1}$ and current value $Y=V_k$: its support is not $\{3\}$, because $X_3>0$, so $Y$ is signed and $Y_3>0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:corridor}]
(a) is the last statement of Lemma~\ref{f2:k:lem:pred}.

(b) Let all values $V_1,\dots,V_{n+1}$ of the chain lie in $K^*$. Every stage has $\lambda\le\frac12+\frac12+\frac{37}{64}+\frac{37}{64}=\frac{69}{32}$. If no value lies in $O$, all values are signed and $\sum_k\lambda^{(k)}\le2464$ by Lemma~\ref{f2:k:lem:drift}. Otherwise, by Lemma~\ref{f2:k:lem:interval} and~\eqref{f2:k:eq:split}, there are $1\le l\le m\le n+1$ such that $V_k\in O$ exactly for $l\le k\le m$, and $V_k$ is signed for $k<l$ and for $k>m$. The stages $k\le l-2$ form a chain whose values $V_1,\dots,V_{l-1}$ are signed, and so do the stages $k\ge m+1$, with values $V_{m+1},\dots,V_{n+1}$; by Lemma~\ref{f2:k:lem:drift} each of the two groups has total activity at most $2464$. The stages $l\le k\le m-1$ form a chain with values in $O$, of total activity at most $\log\frac{35}3$ by Lemma~\ref{f2:k:lem:orth}. There remain at most two stages, $k=l-1$ and $k=m$, each with activity at most $\frac{69}{32}$. This gives the bound for chains with all values in $K^*$. If $V_1,\dots,V_n\in K^*$ and $V_{n+1}\notin K^*$, that bound applies to the chain of the stages $k\le n-1$ (empty if $n=1$), whose values are $V_1,\dots,V_n$, and the last stage adds at most $\frac{69}{32}$; the total is at most $T_K$. Numerically $T_K=4936.92\ldots$

(c) Consider an equilibrium. By Lemma~\ref{f2:lem:nocert}, $\bigl(p(t),Y(t+1),Y(t)\bigr)$ is a stage for every date $t$. It satisfies~\eqref{f2:k:eq:hyp}: the values lie in $\mathcal B$ by Lemma~\ref{f2:lem:box}, and $p_0(t),p_1(t)\le\frac12$ and $p_2(t),p_3(t)\le\frac47<\frac{37}{64}$ by Lemma~\ref{lem:caps}. By part~(a), $Y(t+1)\in K^*$ implies $Y(t)\in K^*$ for every $t$. Hence the set of dates $t$ with $Y(t)\in K^*$ is either the set of all dates or a set $\{1,\dots,t^*-1\}$ with $t^*\ge1$ finite. For every $n$ with $Y(1),\dots,Y(n+1)\in K^*$, the stages of the dates $1,\dots,n$ form a chain with these values, and by part~(b) $\sum_{t\le n}\lambda(t)\le T_K$. If all dates had values in $K^*$, we would get $\sum_{t\ge1}h(t)\le\sum_{t\ge1}\lambda(t)\le T_K$, contradicting Lemma~\ref{f2:lem:hazard}. So $t^*$ is finite, $Y(t)\in K^*$ for $t<t^*$ and $Y(t^*)\notin K^*$. If $t^*\ge2$, the stages of the dates $1,\dots,t^*-1$ form a chain whose values $Y(1),\dots,Y(t^*-1)$ lie in $K^*$ and whose last next value $Y(t^*)$ does not, and part~(b) gives $\sum_{t<t^*}\lambda(t)\le T_K$. If $t^*=1$ the sum is empty.
\end{proof}

\begin{remark}\label{f2:k:rem:example}
The set $O$ cannot be omitted from $K^*$: the union $K_0\cup I_2$ alone does not have the property of Lemma~\ref{lem:corridor}\,(a). Let $X=(1,0,4,0)$ and $p=(0,0,0,\frac1{10})$. Then $Y=\bigl(\frac65,\frac3{10},\frac{33}{10},0\bigr)$ by~\eqref{f2:k:eq:single}, and $(p,X,Y)$ is a stage satisfying~\eqref{f2:k:eq:hyp}: $Y_3=Q_3=0$, and $Q_0=-\frac25$, $Q_1=-\frac15$, $Q_2=0$ lie below $Y_0,Y_1,Y_2$. Here $X\in K_0$, since $t=w=0$ and $E(X)=4$ (this $X$ also lies in $O$), whereas $Y_1>0$, so $Y$ lies neither in $K_0$ nor in $I_2$; it lies in $O$.
\end{remark}

\paragraph{What is used later.} The later sections use Lemma~\ref{lem:corridor} in two forms. One is part~(c) itself: in an equilibrium the dates with value in $K^*$ are the dates before a finite date $t^*$, and their total activity, hence also their total hazard, is at most $T_K$; for the dates from a given date $u$ on this gives that those with value in $K^*$ are the dates $u\le t<t^*$, with $\sum_{u\le t<t^*}\lambda(t)\le T_K$. The other is the following consequence of part~(a), obtained in the proof of part~(c): \emph{if a date of an equilibrium has current value in $K^*$, then so have all earlier dates.} Equivalently, if $Y(t)\notin K^*$, then $Y(t')\notin K^*$ for every $t'\ge t$. Parts~(a) and~(b) hold for every stage that satisfies~\eqref{f2:k:eq:hyp}, in particular for limits of dates of equilibria, at which some players may be ghosts.

\subsection{Intervals with small inclusion mass}\label{f2:sec:blocks}

We now begin the proof of Proposition~\ref{f2:prop:uniform}, which is by contradiction and ends in Section~\ref{f2:sec:end}. In this section, $K^*$ is the compact set of Definition~\ref{f2:def:Kstar} and $T_K$ is the constant of~\eqref{f2:eq:TK}. Lemma~\ref{lem:corridor} is used in the following form: in an equilibrium the dates $t$ with $Y(t)\in K^*$ form an initial segment $\{1,\dots,t^*-1\}$ of the dates, $t^*$ is finite, and $\sum_{t<t^*}\lambda(t)\le T_K$. We recall that an idle date has $h(t)=0$ and $Y(t)=Y(t+1)$, that every date of an equilibrium is followed by a non-idle date (Lemma~\ref{f2:lem:hazard}), and that $1-h(t)\ge\varrho=\frac9{196}$ at every date of an equilibrium (Lemma~\ref{lem:caps}).

\begin{definition}\label{f2:def:block}
A \emph{block} consists of an equilibrium and of dates $t_1<t_2<\dots<t_N$ of it, $N\ge1$, such that
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $t_1,\dots,t_N$ are all the non-idle dates of a finite interval of dates;
\item there is a non-idle date before $t_1$; the last such date is denoted by $t_0$;
\item $Y(t)\notin K^*$ for every date $t\ge t_0$.
\end{enumerate}
The date $t_0$ is part of the block, but it is not counted among \emph{the dates of the block}, which are $t_1,\dots,t_N$. For a block we write $h_k=h(t_k)$ and
\[
S_1=1,\qquad S_{k+1}=S_k\,(1-h_k)\quad(1\le k\le N).
\]
The \emph{hazard} of the block is $\sum_{k=1}^Nh_k$, and its \emph{mass} is $M=\sum_{k=1}^NS_k\,p_1(t_k)\,p_2(t_k)$.
\end{definition}

Since idle dates have hazard zero, $S_k$ is the probability, given that date $t_1$ is reached, that date $t_k$ is reached, and $M$ is the probability, given that $t_1$ is reached, that the game ends at a date of the block with players $1$ and $2$ among those who quit. By Lemma~\ref{lem:corridor}, condition~(c) holds as soon as $Y(t_0)\notin K^*$. Every date of a block keeps the support that it has in the equilibrium; in particular, dates at which players $1$ and $2$ are both active are not excluded.

\begin{lemma}\label{f2:lem:trim}
Let $\varphi_1(p)=p_1p_2$, and let $\varphi_2,\dots,\varphi_m$ be continuous functions from $[0,1]^4$ to $[0,1]$; here $m\ge1$. Suppose that for every integer $n\ge1$ there are an equilibrium and a finite interval $I$ of its dates such that
\begin{equation}\label{f2:c:eq:hyp}
\sum_{t\in I}h(t)\ \ge\ T_K+1+n
\qquad\text{and}\qquad
\sum_{t\in I}S_I(t)\,\varphi_j\bigl(p(t)\bigr)\ \le\ \frac{e^{-(T_K+1)/\varrho}}{n}\quad\text{for }1\le j\le m .
\end{equation}
Then for every $n\ge1$ there is a block with hazard at least $n$ such that
\begin{equation}\label{f2:c:eq:small}
\sum_{k=1}^{N}S_k\,\varphi_j\bigl(p(t_k)\bigr)\ \le\ \frac1n
\qquad\text{and}\qquad
\varphi_j\bigl(p(t_0)\bigr)\ \le\ \frac1n\qquad\text{for }1\le j\le m .
\end{equation}
The blocks for different $n$ may belong to different equilibria. In particular, if Proposition~\ref{f2:prop:uniform} fails, then there is a sequence of blocks, possibly of different equilibria, the $n$-th of which has hazard at least $n$, mass $M\le\frac1n$, and $p_1(t_0)\,p_2(t_0)\le\frac1n$.
\end{lemma}

\begin{proof}
Fix $n$, and let the equilibrium and $I=\{u,\dots,v\}$ satisfy~\eqref{f2:c:eq:hyp}. Let $t^*$ be as in Lemma~\ref{lem:corridor} and $u'=\max(u,t^*)$. The dates of $I$ before $u'$ are dates before $t^*$, and $h\le\lambda$, so their total hazard is at most $\sum_{t<t^*}\lambda(t)\le T_K$. Hence $\sum_{t\in I,\,t\ge u'}h(t)\ge1+n>0$, and $I$ contains a non-idle date $t\ge u'$. Let $t_0$ be the earliest one. The dates $r$ with $u'\le r<t_0$ are idle and $h(t_0)<1$, so
\[
\sum_{u\le r\le t_0}h(r)\ \le\ T_K+1\qquad\text{and}\qquad\sum_{t_0<t\le v}h(t)\ \ge\ n\ >\ 0 .
\]
Let $I'=\{t_0+1,\dots,v\}$ and let $t_1<\dots<t_N$ be the non-idle dates of $I'$; by the second inequality $N\ge1$. Then $t_0$ is the last non-idle date before $t_1$, and $Y(t)\notin K^*$ for every $t\ge t_0$ because $t_0\ge t^*$. So these dates form a block, and its hazard is $\sum_{t\in I'}h(t)\ge n$.

It remains to prove~\eqref{f2:c:eq:small}. Put $\sigma=S_I(t_0)$ and $\sigma'=S_I(t_0+1)=\sigma\,(1-h(t_0))$. For $0\le h<1$ we have $-\log(1-h)=\log\bigl(1+\frac h{1-h}\bigr)\le\frac h{1-h}$, and $\frac{h(r)}{1-h(r)}\le\frac{h(r)}{\varrho}$ at every date. Therefore
\[
-\log\sigma'\ \le\ \frac1\varrho\sum_{u\le r\le t_0}h(r)\ \le\ \frac{T_K+1}{\varrho},\qquad\text{that is,}\qquad \sigma\ \ge\ \sigma'\ \ge\ e^{-(T_K+1)/\varrho}.
\]
For $t\in I'$ we have $S_I(t)=\sigma'\,S_{I'}(t)$, and $S_k=S_{I'}(t_k)$ because idle dates have hazard zero. All terms of the sums in~\eqref{f2:c:eq:hyp} are nonnegative. Hence, for every $j$,
\[
\sum_{k=1}^{N}S_k\,\varphi_j\bigl(p(t_k)\bigr)\ \le\ \sum_{t\in I'}S_{I'}(t)\,\varphi_j\bigl(p(t)\bigr)\ =\ \frac1{\sigma'}\sum_{t\in I'}S_I(t)\,\varphi_j\bigl(p(t)\bigr)\ \le\ e^{(T_K+1)/\varrho}\cdot\frac{e^{-(T_K+1)/\varrho}}{n}\ =\ \frac1n ,
\]
and in the same way $\varphi_j(p(t_0))=\sigma^{-1}S_I(t_0)\,\varphi_j(p(t_0))\le\frac1n$, since $t_0\in I$.

Finally, suppose that Proposition~\ref{f2:prop:uniform} fails. Then for all $C<\infty$ and $d>0$ there are an equilibrium and a finite interval $I$ of its dates with $\sum_{t\in I}h(t)\ge C$ and $M_{\{1,2\}}(I)<d$. Since $M_{\{1,2\}}(I)=\sum_{t\in I}S_I(t)\,\varphi_1(p(t))$, the choice $C=T_K+1+n$ and $d=e^{-(T_K+1)/\varrho}/n$ gives~\eqref{f2:c:eq:hyp} with $m=1$, and the block obtained above has the stated properties.
\end{proof}

Three features of this construction are used later. Whether a date is removed is decided by its \emph{current} value $Y(t)$: all dates with current value in $K^*$ are removed, and so are the dates up to and including $t_0$; consequently every date of the block, the date $t_0$, and every later date of the equilibrium have current values outside $K^*$. Secondly, exactly one non-idle date before the block is kept, namely $t_0$; of the dates before $t_0$ nothing is assumed, and they may have values in $K^*$. Thirdly, the blocks for different $n$ need not come from one equilibrium; every bound used below is uniform over all equilibria. The general functions $\varphi_j$ are needed in Section~\ref{f2:sec:real}; for the proof of Proposition~\ref{f2:prop:uniform} only $\varphi_1=p_1p_2$ is used.

\subsection{The clock limit}\label{f2:sec:clock}

On a block we measure time by the probability that the game has ended.

\begin{definition}\label{f2:def:clock}
For a block with dates $t_1<\dots<t_N$, the \emph{nodes} are $\tau_k=1-S_k$ for $1\le k\le N+1$; so $0=\tau_1<\tau_2<\dots<\tau_{N+1}<1$. The \emph{cell} of the date $t_k$ is the interval $[\tau_k,\tau_{k+1}]$, of width $S_kh_k>0$, and the \emph{mark} of the cell is the support of the date $t_k$, which is one of the nine sets of Lemma~\ref{lem:alphabet}. Let $W:[0,1]\to\R^4$ be the continuous function that is affine on every cell and on $[\tau_{N+1},1]$ and satisfies
\[
W(\tau_k)=S_k\,Y(t_k)\quad(1\le k\le N),\qquad W(\tau_{N+1})=S_{N+1}\,Y(t_N+1),\qquad W(1)=0,
\]
and let $V(\tau)=W(\tau)/(1-\tau)$ for $0\le\tau<1$. For a nonempty set $S$ of players and $p\in[0,1)^4$ let $q_S(p)=\prod_{i\in S}p_i\prod_{i\notin S}(1-p_i)$, and let $\alpha_S:[0,1]\to[0,1]$ be the function that is equal to $q_S(p(t_k))/h_k$ on the interior of the cell of $t_k$, for every $k$, and to $0$ elsewhere.
\end{definition}

Thus $\tau_k$ is the probability, given that $t_1$ is reached, that the game ends before date $t_k$, and on the cell of $t_k$ the function $\alpha_S$ is the probability that exactly the set $S$ quits at date $t_k$, given that somebody quits at that date. The interval $[\tau_{N+1},1]$ is not a cell.

\begin{lemma}\label{f2:c:lem:clock}
For a block:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $W(\tau_{k+1})=S_{k+1}\,Y(t_k+1)$ for $1\le k\le N$; so $V$ is equal to the current value $Y(t_k)$ at the left end of the cell of $t_k$ and to the next value $Y(t_k+1)$ at its right end;
\item on the interior of the cell of $t_k$, $W'=-F(p(t_k))/h_k=-\sum_S\alpha_S\,r(S)$ and $\sum_S\alpha_S=1$, the sums being over the nonempty sets $S$ of players; on $(\tau_{N+1},1)$, $W'=-Y(t_N+1)$;
\item every coordinate of $W$ is $4$-Lipschitz on $[0,1]$, and $|W_i(\tau)|\le4(1-\tau)$;
\item $1-\tau_{N+1}=S_{N+1}\le\exp\bigl(-\sum_{k=1}^Nh_k\bigr)$;
\item on the interior of the cell of $t_k$, $\sum_{|S|\ge2}\alpha_S\le6h_k$, and $\alpha_{\{i\}}=0$ if player $i$ is not active at $t_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $k=N$ this is the definition. For $k<N$ the dates strictly between $t_k$ and $t_{k+1}$ are idle, so $Y(t_k+1)=Y(t_{k+1})$. (ii) By Lemma~\ref{f2:lem:onedate}(i), $Y(t_k)=F(p(t_k))+(1-h_k)\,Y(t_k+1)$. Hence $W(\tau_{k+1})-W(\tau_k)=S_k\bigl[(1-h_k)Y(t_k+1)-Y(t_k)\bigr]=-S_k\,F(p(t_k))$, and the width of the cell is $S_kh_k$. By definition $F(p)=\sum_Sq_S(p)\,r(S)$, and $\sum_Sq_S(p)=h(p)$. On $[\tau_{N+1},1]$ the function $W$ goes from $S_{N+1}Y(t_N+1)$ to $0$ over a length $1-\tau_{N+1}=S_{N+1}$. (iii) By (ii), each coordinate of $W'$ is bounded by $4$ in absolute value off the nodes, because $|r_i(S)|\le4$ and $|Y_i|\le4$; and $W(1)=0$. (iv) $1-h\le e^{-h}$. (v) The probability that at least two players quit at $t_k$ is at most $\sum_{i<j}p_i(t_k)p_j(t_k)\le6h_k^2$, since $p_i\le h$; and $q_{\{i\}}(p)=0$ if $p_i=0$.
\end{proof}

\begin{proposition}[The clock limit]\label{f2:prop:limit}
Let $\varphi_1,\dots,\varphi_m$ be as in Lemma~\ref{f2:lem:trim}, and let $\Gamma_1,\Gamma_2,\dots$ be blocks, possibly of different equilibria, such that $\Gamma_n$ has hazard at least $n$ and satisfies~\eqref{f2:c:eq:small}. The objects of $\Gamma_n$ are written $t^n_j$, $N_n$, $S^n_j$, $\tau^n_j$, $W_n$, $V_n$, $\alpha^n_S$. In each block the cells are ranked by decreasing width, ties being broken by date; $\Gamma_n$ has $N_n\ge n$ cells, and for $n\ge k$ we denote by $t^n(k)$ the date of $\Gamma_n$ whose cell has rank $k$, by $[a^n_k,b^n_k]$ this cell, and
\[
p^n_k=p\bigl(t^n(k)\bigr),\qquad Y^n_k=Y\bigl(t^n(k)\bigr),\qquad X^n_k=Y\bigl(t^n(k)+1\bigr).
\]
Then there is a subsequence of the blocks, again indexed by $n$, with the following properties. The functions $W_n$ converge uniformly on $[0,1]$ to a function $W$ whose coordinates are $4$-Lipschitz and satisfy $|W_i(\tau)|\le4(1-\tau)$; we put $V(\tau)=W(\tau)/(1-\tau)$ for $0\le\tau<1$. For every rank $k\ge1$, as $n\to\infty$,
\[
a^n_k\to a_k,\qquad b^n_k\to b_k,\qquad p^n_k\to p_k,\qquad Y^n_k\to Y_k,\qquad X^n_k\to X_k,
\]
where $a_k\le b_k$, and the mark of the cell of rank $k$ of $\Gamma_n$ is one and the same set $m_k$ for all large $n$. A \emph{limit cell} is a rank $k$ with $a_k<b_k$; we also call the interval $[a_k,b_k]$ a limit cell, $m_k$ its \emph{mark}, and $(p_k,X_k,Y_k)$ its stage. Moreover:
\begin{enumerate}[label=\textup{(L\arabic*)},leftmargin=*,itemsep=2pt,topsep=3pt]
\item\label{f2:c:L1} Two different limit cells have disjoint interiors. For every limit cell, $a_k<1$,
\[
b_k-a_k=(1-a_k)\,h(p_k)\qquad\text{and}\qquad 1-b_k\ \ge\ \varrho\,(1-a_k)\ >\ 0 .
\]
\item\label{f2:c:L2} For every limit cell, $(p_k,X_k,Y_k)$ is a stage in the sense of Definition~\ref{f2:def:stage}, and $m_k$ is a mark of it: if $p_{k,i}>0$ then $i\in m_k$, and $Y_{k,i}=Q_i$ (equivalently $X_{k,i}=H_i$) for every $i\in m_k$, also for the ghosts, that is, for the players $i\in m_k$ with $p_{k,i}=0$. The vectors $X_k$ and $Y_k$ satisfy the bounds of Lemma~\ref{f2:lem:box}; the bounds of Lemma~\ref{lem:caps} hold with $m_k$ in the place of the support; and Lemma~\ref{f2:lem:onedate} applies to the stage.
\item\label{f2:c:L3} For every limit cell, $W(a_k)=(1-a_k)\,Y_k$, $W(b_k)=(1-b_k)\,X_k$, and $W$ is affine on $[a_k,b_k]$, with $W'=-F(p_k)/h(p_k)$ there. Hence $V(a_k)=Y_k$ and $V(b_k)=X_k$; each coordinate of $V$ is monotone on $[a_k,b_k]$; and if two limit cells have a common endpoint $x$, then the value of the one that ends at $x$ and the value of the one that starts at $x$ agree there: both are $V(x)$.
\item\label{f2:c:L4} There are measurable functions $\alpha_S\ge0$ on $(0,1)$, one for each nonempty set $S$ of players, with $\sum_S\alpha_S=1$ almost everywhere and
\[
W'=-\sum_S\alpha_S\,r(S)\qquad\text{almost everywhere on }(0,1);
\]
$\alpha_S$ is the weak-star limit in $L^\infty(0,1)$ of the functions $\alpha^n_S$ of Definition~\ref{f2:def:clock}. On a limit cell, $\alpha_S=q_S(p_k)/h(p_k)$ almost everywhere.
\item\label{f2:c:L5} For every limit cell, $p_{k,1}\,p_{k,2}=0$, and $\varphi_j(p_k)=0$ for $1\le j\le m$.
\item\label{f2:c:L6} \textup{(Origin of a limit cell.)} For every limit cell $k$ and all large $n$, the date $t^n(k)$ of $\Gamma_n$ has support $m_k$, its cell $[a^n_k,b^n_k]$ converges to $[a_k,b_k]$, and $\bigl(p,Y,X\bigr)$ at this date converges to $(p_k,Y_k,X_k)$. The date $t^n(k)$, the next non-idle date after it, and the last non-idle date before it, which is the date $t^n_0$ of $\Gamma_n$ if $t^n(k)=t^n_1$, all have current values outside $K^*$. If $u_n$ denotes the last non-idle date before $t^n(k)$, then $p_1(u_n)\,p_2(u_n)\to0$ and $\varphi_j(p(u_n))\to0$ for every $j$ as $n\to\infty$.
\end{enumerate}
\end{proposition}

A subsequence of blocks with these limits is called a \emph{clock limit}; in a clock limit, $n$ always runs through the subsequence. The dates $t^n(k)$ are called the \emph{dates of origin} of the limit cell $k$.

\begin{proof}
\emph{Extraction.} By Lemma~\ref{f2:c:lem:clock}(iii) the coordinates of the functions $W_n$ are $4$-Lipschitz on $[0,1]$ and bounded by $4$. By the theorem of Arzel\`a and Ascoli a subsequence converges uniformly on $[0,1]$, and the limit $W$ inherits the Lipschitz constant and the bound $|W_i(\tau)|\le4(1-\tau)$. The functions $\alpha^n_S$ lie in the unit ball of $L^\infty(0,1)$, which is the dual of the separable space $L^1(0,1)$; this ball is sequentially compact in the weak-star topology. Passing to a subsequence for each of the fifteen sets $S$ in turn, we may assume that $\alpha^n_S\to\alpha_S$ weak-star for every $S$. Each block $\Gamma_n$ has at least $n$ dates, because its hazard is at least $n$ and every $h<1$; so the cell of rank $k$ exists for $n\ge k$. By Lemmas~\ref{lem:alphabet}, \ref{f2:lem:box} and~\ref{lem:caps}, for every $k$ and every $n\ge k$ the tuple formed by $a^n_k$, $b^n_k$, the support of $t^n(k)$, $p^n_k$, $Y^n_k$ and $X^n_k$ lies in the compact metric space $[0,1]^2\times\mathcal S\times[0,\frac47]^4\times[-4,4]^4\times[-4,4]^4$, where $\mathcal S$ is the finite set of the nine supports with the discrete metric. A countable product of compact metric spaces is a compact metric space, so there is a further subsequence along which these tuples converge for every $k$ simultaneously (this is the diagonal argument); convergence in $\mathcal S$ means that the support is the same set $m_k$ for all large $n$. Since $a^n_k<b^n_k$, we get $a_k\le b_k$.

\emph{\ref{f2:c:L1}.} If $t^n(k)$ is the $j$-th date of $\Gamma_n$, then $a^n_k=1-S^n_j$ and $b^n_k=1-S^n_j(1-h(p^n_k))$, so that
\[
b^n_k-a^n_k=(1-a^n_k)\,h(p^n_k),\qquad 1-b^n_k=(1-a^n_k)\bigl(1-h(p^n_k)\bigr)\ \ge\ \varrho\,(1-a^n_k).
\]
Both relations pass to the limit, because $h(p)$ is continuous in $p$. If $a_k<b_k$, the first shows $(1-a_k)h(p_k)>0$, hence $a_k<1$, and then $1-b_k>0$ by the second. If two limit cells $k\ne l$ had a common interior point $x$, then for large $n$ the point $x$ would be interior to the cells of ranks $k$ and $l$ of $\Gamma_n$, which are two different cells of one block and have disjoint interiors.

\emph{\ref{f2:c:L2}.} For large $n$, $(p^n_k,X^n_k,Y^n_k)$ is a stage with support $m_k$ (Lemma~\ref{f2:lem:nocert}). The conditions~\eqref{f2:eq:rows}, with equality $Y_i=Q_i$ for all $i\in m_k$, are closed conditions on $(p,X,Y)$, and $p_k\in[0,\frac47]^4\subset[0,1)^4$; so the limit is a stage and $Y_{k,i}=Q_i$ for $i\in m_k$. If $p_{k,i}>0$, then $p^n_{k,i}>0$ for large $n$, so $i\in m_k$. The inequalities of Lemmas~\ref{f2:lem:box} and~\ref{lem:caps} hold at the dates $t^n(k)$, whose support is $m_k$, and they are closed. Lemma~\ref{f2:lem:onedate} applies because $|X_{k,i}|\le4$.

\emph{\ref{f2:c:L3}.} By Lemma~\ref{f2:c:lem:clock}(i), $W_n(a^n_k)=(1-a^n_k)Y^n_k$ and $W_n(b^n_k)=(1-b^n_k)X^n_k$. Since $|W_n(a^n_k)-W(a_k)|\le4|a^n_k-a_k|+\sup|W_n-W|\to0$, and likewise at $b_k$, we obtain the two endpoint relations. Every compact subinterval of $(a_k,b_k)$ lies in $[a^n_k,b^n_k]$ for large $n$, where $W_n$ is affine; so $W$ is affine on $(a_k,b_k)$ and, by continuity, on $[a_k,b_k]$. Its slope is, by~\ref{f2:c:L1} and Lemma~\ref{f2:lem:onedate}(i),
\[
\frac{(1-b_k)X_k-(1-a_k)Y_k}{b_k-a_k}=\frac{(1-h(p_k))X_k-Y_k}{h(p_k)}=-\frac{F(p_k)}{h(p_k)} .
\]
The values $V(a_k)=Y_k$ and $V(b_k)=X_k$ follow because $1-a_k$ and $1-b_k$ are positive. On the cell, $W_i(\tau)=\beta+\gamma\tau$ with constants $\beta,\gamma$, and $V_i(\tau)=(\beta+\gamma\tau)/(1-\tau)$ has the derivative $(\beta+\gamma)/(1-\tau)^2$, of constant sign; so $V_i$ is monotone on the cell.

\emph{\ref{f2:c:L4}.} Weak-star limits of nonnegative functions are nonnegative almost everywhere. By Lemma~\ref{f2:c:lem:clock}(ii), $\sum_S\alpha^n_S$ is equal to $1$ almost everywhere on $(0,\tau^n_{N_n+1})$ and to $0$ on $(\tau^n_{N_n+1},1)$, and for $0\le x<y\le1$
\begin{equation}\label{f2:c:eq:incr}
W_n(y)-W_n(x)=-\int_x^y\sum_S\alpha^n_S(\tau)\,r(S)\,d\tau+R_n,\qquad |R_{n,i}|\le4\,(1-\tau^n_{N_n+1}),
\end{equation}
where $R_n$ is the increment of $W_n$ over the part of $[x,y]$ that lies in $[\tau^n_{N_n+1},1]$. By Lemma~\ref{f2:c:lem:clock}(iv), $1-\tau^n_{N_n+1}\le e^{-n}\to0$: the interval beyond the last node disappears in the limit. Testing against integrable functions gives $\sum_S\alpha_S=1$ almost everywhere, and the limit of~\eqref{f2:c:eq:incr} is $W(y)-W(x)=-\int_x^y\sum_S\alpha_S\,r(S)\,d\tau$ for all $x<y$. By Lebesgue's differentiation theorem, $W'=-\sum_S\alpha_Sr(S)$ almost everywhere. If $k$ is a limit cell, every compact subinterval of $(a_k,b_k)$ lies in $(a^n_k,b^n_k)$ for large $n$, where $\alpha^n_S$ is the constant $q_S(p^n_k)/h(p^n_k)$, which tends to $q_S(p_k)/h(p_k)$ because $h(p_k)>0$; so $\alpha_S$ is equal to this limit almost everywhere on the cell.

\emph{\ref{f2:c:L5}.} Let $k$ be a limit cell and $t^n(k)=t^n_j$. By~\eqref{f2:c:eq:small}, in which all terms are nonnegative, the single term of the date $t^n(k)$ satisfies $S^n_j\,\varphi_i(p^n_k)\le\frac1n$ for every $i\le m$. Here $S^n_j=1-a^n_k\to1-a_k>0$ and $\varphi_i(p^n_k)\to\varphi_i(p_k)$ by continuity. Hence $(1-a_k)\,\varphi_i(p_k)=0$, and $\varphi_i(p_k)=0$. The bound is applied to one term at a time; no limit is exchanged with a sum.

\emph{\ref{f2:c:L6}.} The first sentence restates the extraction. All dates $t\ge t^n_0$ of the equilibrium of $\Gamma_n$ have $Y(t)\notin K^*$ by Definition~\ref{f2:def:block}(c); this covers $t^n(k)$, the next non-idle date after it (which may lie beyond the block), and the last non-idle date $u_n$ before it, which is $t^n_{j-1}$ if $t^n(k)=t^n_j$ with $j\ge2$, and $t^n_0$ if $j=1$. In the first case~\eqref{f2:c:eq:small} gives $S^n_{j-1}\,\varphi_i(p(u_n))\le\frac1n$ with $S^n_{j-1}\ge S^n_j=1-a^n_k$, and in the second case it gives $\varphi_i(p(u_n))\le\frac1n$ directly. In both cases $\varphi_i(p(u_n))\le\frac1{n(1-a^n_k)}\to0$, because $1-a^n_k\to1-a_k>0$.
\end{proof}

\begin{remark}\label{f2:c:rem:notprofile}
A clock limit is a family of stages indexed by intervals of $[0,1]$ with disjoint interiors. It is not a profile, and it is not treated as one before Section~\ref{f2:sec:real}: the limit cells are not ordered into dates, a limit cell need not be followed or preceded by another limit cell, and infinitely many limit cells may accumulate at a point of $(0,1)$. What a limit cell carries is the set of closed conditions of one date, namely those of a stage with mark $m_k$, together with its dates of origin in the blocks. Arguments about limit cells therefore use either the conditions of one stage, or finitely many dates of the equilibria of the blocks near a date of origin. The mark $m_k$ records which players are active at the dates of origin; a player of $m_k$ may have probability zero in the limit, and the stage of a limit cell may have a single player with positive probability, although no date of an equilibrium has (Lemma~\ref{lem:alphabet}).

The hypothesis~\eqref{f2:c:eq:small} is used only for~\ref{f2:c:L5}, for the last sentence of~\ref{f2:c:L6}, and for the statements $p'_1p'_2=0$ and $\varphi_j(p')=0$ in Lemma~\ref{f2:lem:lift} below. The other statements of this section, in particular Lemma~\ref{f2:lem:outside} and Proposition~\ref{f2:prop:dust}, hold for every sequence of blocks $\Gamma_n$ with hazard at least $n$, whether or not~\eqref{f2:c:eq:small} holds.
\end{remark}

The next lemma describes the points that are not covered by limit cells.

\begin{lemma}\label{f2:lem:outside}
In a clock limit, let $G$ be the union of the closed limit cells $[a_k,b_k]$, and let $E$ be the countable set of all numbers $a_k$ and $b_k$, $k\ge1$, the ranks with $a_k=b_k$ included.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Let $x\in[0,1)$ lie outside $G$. For all large $n$ the point $x$ lies in a cell of $\Gamma_n$; let $c_n$ be such a cell (if $x$ is a node there are two, and either may be taken). Then the width of $c_n$ and the hazard of its date tend to $0$ as $n\to\infty$. Moreover $V(x)\ge0$ coordinatewise; there is a set of at least two players that is the mark of $c_n$ for infinitely many $n$, and $V_i(x)=0$ for every player $i$ of every such set; and if $V_i(x)>0$, then $i$ belongs to the mark of $c_n$ for finitely many $n$ only.
\item Let $x\in(0,1)$ be the limit of a sequence of endpoints of infinitely many distinct limit cells. Then $V(x)\ge0$ coordinatewise, and $V_i(x)=0$ for all players $i$ of a set of at least two players, which is the mark $m_k$ of infinitely many of these limit cells.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\tau^n_{N_n+1}\ge1-e^{-n}$ by Lemma~\ref{f2:c:lem:clock}(iv), $x$ lies in a cell of $\Gamma_n$ for large $n$. Suppose that the width of $c_n$ is at least $\epsilon>0$ for infinitely many $n$. In a block the widths of the cells add up to less than $1$, so the cell of rank $r$ has width at most $1/r$; hence the rank of $c_n$ is at most $1/\epsilon$ for these $n$, and some rank $r$ occurs infinitely often. Along these $n$ we have $a^n_r\le x\le b^n_r$ and $b^n_r-a^n_r\ge\epsilon$, so that $a_r\le x\le b_r$ and $b_r-a_r\ge\epsilon$: the point $x$ lies in a limit cell, against the hypothesis. So the width of $c_n$ tends to $0$. If $c_n=[\tau,\tau']$ is the cell of the date $t$, with survival $S=1-\tau\ge1-x>0$, then its width is $S\,h(t)$, so $h(t)\le(\tau'-\tau)/(1-x)\to0$.

By Lemma~\ref{f2:lem:onedate}, $Y_i(t)\ge-4h(t)$ for every player, and $|Y_i(t)|\le4h(t)$ for every player in the mark of $c_n$. Now $W_n(\tau)=S\,Y(t)$, and $|W_{n,i}(x)-W_{n,i}(\tau)|\le4(\tau'-\tau)$ because $W_n$ is $4$-Lipschitz. Hence
\[
W_{n,i}(x)\ \ge\ -8\,(\tau'-\tau)\quad\text{for every }i,\qquad |W_{n,i}(x)|\ \le\ 8\,(\tau'-\tau)\quad\text{for every $i$ in the mark of $c_n$.}
\]
Letting $n\to\infty$ gives $W_i(x)\ge0$ for every $i$. There are finitely many possible marks, so some set is the mark of $c_n$ for infinitely many $n$; it has at least two players by Lemma~\ref{lem:alphabet}; and for every such set and every player $i$ of it, the second bound gives $W_i(x)=0$ along these $n$. In particular, a player $i$ with $W_i(x)>0$ can belong to the mark of $c_n$ for finitely many $n$ only. Finally $V(x)=W(x)/(1-x)$.

(ii) Let $k_1,k_2,\dots$ be distinct limit cells with endpoints $e_j\to x$. Limit cells have disjoint interiors, so the sum of their widths is at most $1$ and $b_{k_j}-a_{k_j}\to0$; hence $a_{k_j}\to x$ and, by~\ref{f2:c:L1}, $h(p_{k_j})=(b_{k_j}-a_{k_j})/(1-a_{k_j})\to0$, because $1-a_{k_j}\to1-x>0$. By~\ref{f2:c:L2} and Lemma~\ref{f2:lem:onedate}, $Y_{k_j,i}\ge-4h(p_{k_j})$ for all $i$ and $|Y_{k_j,i}|\le4h(p_{k_j})$ for $i\in m_{k_j}$. Some set of the nine is equal to $m_{k_j}$ for infinitely many $j$. Since $Y_{k_j}=V(a_{k_j})\to V(x)$ by~\ref{f2:c:L3} and the continuity of $V$ on $[0,1)$, the claims follow.
\end{proof}

\begin{proposition}\label{f2:prop:dust}
In a clock limit, the set $[0,1)\setminus G$ has Lebesgue measure zero.
\end{proposition}

No hypothesis on $p_1p_2$ is used in the proof: by Remark~\ref{f2:c:rem:notprofile}, the statement holds for every sequence of blocks whose hazards tend to infinity. The proof uses Lemma~\ref{lem:alphabet} through Lemma~\ref{f2:lem:outside}: at every non-idle date at least two players are active.

\begin{proof}
Let $\Delta=[0,1)\setminus(G\cup E)$, a Borel set. Since $E$ is countable, it suffices to show that $\Delta$ is a null set. Let $N_0$ be the countable set of all nodes of all blocks $\Gamma_n$. For $x\in\Delta\setminus N_0$ and large $n$, let $c_n(x)$ be the cell of $\Gamma_n$ that contains $x$, and $h_n(x)$ the hazard of its date; by Lemma~\ref{f2:lem:outside}(i), $h_n(x)\to0$.

\emph{Step 1: $\alpha_S=0$ almost everywhere on $\Delta$ for every $S$ with at least two players.} Let $g_n=\sum_{|S|\ge2}\alpha^n_S$. By Lemma~\ref{f2:c:lem:clock}(v), $0\le g_n(x)\le6h_n(x)\to0$ for every $x\in\Delta\setminus N_0$, and $0\le g_n\le1$. By dominated convergence, $\int_\Delta g_n\to0$. By weak-star convergence, tested against the indicator function of $\Delta$, $\int_\Delta g_n\to\int_\Delta\sum_{|S|\ge2}\alpha_S$. Hence this integral is zero, and the functions $\alpha_S$ are nonnegative.

\emph{Step 2: $\alpha_{\{i\}}=0$ almost everywhere on $\Delta_i=\{x\in\Delta:V_i(x)>0\}$, for every player $i$.} For $x\in\Delta_i\setminus N_0$, player $i$ is not in the mark of $c_n(x)$ for large $n$, by Lemma~\ref{f2:lem:outside}(i); then $\alpha^n_{\{i\}}(x)=0$ by Lemma~\ref{f2:c:lem:clock}(v). So $\alpha^n_{\{i\}}\to0$ pointwise on $\Delta_i\setminus N_0$, and as in Step~1, $\int_{\Delta_i}\alpha_{\{i\}}=0$.

\emph{Step 3: $W_i'=0$ almost everywhere on $\{x:W_i(x)=0\}$.} A subset of $\R$ has at most countably many isolated points. If $x$ is a point of $\{W_i=0\}$ that is not isolated in this set and at which $W_i$ is differentiable, then $W_i'(x)$ is the limit of difference quotients that vanish, so $W_i'(x)=0$; and the Lipschitz function $W_i$ is differentiable almost everywhere.

\emph{Conclusion.} Suppose that $\Delta$ has positive measure. By~\ref{f2:c:L4} and Steps~1 to~3 there is a point $x\in\Delta$ at which: $W$ is differentiable with $W'(x)=-\sum_S\alpha_S(x)\,r(S)$; $\alpha_S(x)\ge0$ and $\sum_S\alpha_S(x)=1$; $\alpha_S(x)=0$ whenever $|S|\ge2$; $\alpha_{\{i\}}(x)=0$ whenever $V_i(x)>0$; and $W_i'(x)=0$ whenever $W_i(x)=0$. Let $Z=\{i:V_i(x)=0\}$ and $u_j=\alpha_{\{j\}}(x)$. By Lemma~\ref{f2:lem:outside}(i), $V(x)\ge0$ and $Z$ has at least two players. The vector $u$ is nonnegative, its coordinates add up to $1$, and $u_j=0$ for $j\notin Z$. For $i\in Z$ we have $W_i(x)=0$, hence
\[
0=W_i'(x)=-\sum_{j\in Z}r_i(\{j\})\,u_j .
\]
So the nonzero vector $(u_j)_{j\in Z}$ is annihilated by the principal submatrix, with rows and columns in $Z$, of the matrix $\bigl(r_i(\{j\})\bigr)_{i,j}$ of the rewards when one player quits alone, which by Table~\ref{tab:game} is
\[
\begin{pmatrix}
0&-1&-2&3\\
-2&0&-1&3\\
3&3&0&-3\\
-1&-2&1&0
\end{pmatrix}
\]
(row $i$, column $j$, both in the order $0,1,2,3$). Its principal minors for the sets $\{0,1\}$, $\{0,2\}$, $\{0,3\}$, $\{1,2\}$, $\{1,3\}$, $\{2,3\}$ are $-2$, $6$, $3$, $3$, $6$, $3$; for $\{0,1,2\}$, $\{0,1,3\}$, $\{0,2,3\}$, $\{1,2,3\}$ they are $15$, $15$, $3$, $3$; and the determinant is $3$. None of these eleven numbers is zero, a contradiction. Hence $\Delta$ is a null set.
\end{proof}

\begin{lemma}\label{f2:lem:pin}
In a clock limit, let $x\in(0,1)$ and suppose that $V_i(x)<0$ for some player $i$. Then $x$ is an interior point of a limit cell or the common endpoint of two limit cells. If $x=b_k<1$ is the right end of a limit cell and $V_i(x)<0$ for some $i$, then a limit cell starts at $x$.
\end{lemma}

\begin{proof}
Let $\delta=-V_i(x)>0$. Since $V$ is continuous on $[0,1)$, there is $\eta>0$ with $U=(x-\eta,x+\eta)\subset(0,1)$, $x+\eta<1$, and $V_i<-\delta/2$ on $U$. By Lemma~\ref{f2:lem:outside}(i), every point of $U$ lies in $G$. Let $k$ be a limit cell that contains a point $y$ of $U$. By~\ref{f2:c:L3}, $V_i$ is monotone on the cell with end values $Y_{k,i}$ and $X_{k,i}$, so $\min(Y_{k,i},X_{k,i})\le V_i(y)<-\delta/2$. By~\ref{f2:c:L2} and Lemma~\ref{f2:lem:onedate}, $Y_{k,i}\ge-4h(p_k)$ and $X_{k,i}\ge Y_{k,i}-8h(p_k)\ge-12h(p_k)$. Hence $h(p_k)>\delta/24$, and by~\ref{f2:c:L1} the width of the cell is $(1-a_k)h(p_k)>(1-x-\eta)\,\delta/24$, because $a_k\le y<x+\eta$. Limit cells have disjoint interiors, so finitely many limit cells meet $U$; they are closed intervals and they cover $U$. Suppose that $x$ is not interior to one of them. One of these finitely many cells contains points $x-\epsilon_j$ with $\epsilon_j\downarrow0$; being closed, it contains $x$, and so it ends at $x$. In the same way one of them contains points $x+\epsilon_j$ with $\epsilon_j\downarrow0$ and starts at $x$. For the second statement, note that $x=b_k>a_k\ge0$. The point $x$ is not interior to a limit cell, because that cell and the cell $k$ would have a common interior point; so $x$ is the common endpoint of two limit cells, and one of them starts at $x$.
\end{proof}

A limit cell is tied to the dates of its blocks through its dates of origin. The next lemma shows when the neighbouring dates of the dates of origin give neighbouring limit cells.

\begin{lemma}\label{f2:lem:lift}
In a clock limit, let $k$ be a limit cell.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textup{(Predecessor.)} Suppose that $Y_{k,i}<0$ for some player $i$, and let $u_n$ be the last non-idle date before $t^n(k)$. Then $h(u_n)\ge-\frac1{12}Y_i(t^n(k))$, so that $h(u_n)\ge\frac1{12}|Y_{k,i}|-o(1)$ as $n\to\infty$. Along a subsequence, the dates $u_n$ have one and the same support $m'$, and $\bigl(p(u_n),Y(u_n+1),Y(u_n)\bigr)$ converges to a stage $(p',X',Y')$ with
\[
X'=Y_k,\qquad h(p')>0,\qquad p'_1\,p'_2=0,\qquad\varphi_j(p')=0\quad(1\le j\le m),
\]
of which $m'$ is a mark; in particular this mark contains the support of the stage. The bounds of Lemmas~\ref{f2:lem:box} and~\ref{lem:caps} hold for this stage with $m'$ in the place of the support, and $Y'$ is a limit of values $Y(t)$ of equilibria at dates with $Y(t)\notin K^*$. If $a_k>0$, then $(p',X',Y')$ is the stage of a limit cell $l$ that ends at $a_k$, that is, $b_l=a_k$; moreover $m'=m_l$, no subsequence is needed, and $u_n=t^n(l)$ for all large $n$. If $a_k=0$, then $u_n$ is the date $t^n_0$ of $\Gamma_n$ for all large $n$.
\item \textup{(Successor.)} Suppose that $b_k<1$ and that the next non-idle date $v_n$ after $t^n(k)$ satisfies $h(v_n)\ge\eta$ for all large $n$, with a constant $\eta>0$. Then a limit cell $l$ starts at $b_k$, that is, $a_l=b_k$, and its dates of origin are the dates $v_n$: $t^n(l)=v_n$ for all large $n$, and in particular along a subsequence. The hypothesis holds if $X_{k,i}<0$ for some player $i$; it also holds if, for all large $n$, some player who is active at $v_n$ has a current value of absolute value at least $4\eta$ there.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The dates strictly between $u_n$ and $t^n(k)$ are idle, so the next value of the date $u_n$ is $Y(u_n+1)=Y(t^n(k))=Y^n_k$. By Lemma~\ref{f2:lem:onedate} at the date $u_n$, $Y_i(u_n)\ge-4h(u_n)$ and $|Y_i(u_n+1)-Y_i(u_n)|\le8h(u_n)$; hence $Y^n_{k,i}\ge-12h(u_n)$, which is the first claim, and $Y^n_{k,i}\to Y_{k,i}<0$. The supports of the dates $u_n$ are among nine sets, and their probability vectors and values lie in compact sets (Lemmas~\ref{lem:caps} and~\ref{f2:lem:box}). So along a subsequence the support is one set $m'$ and $\bigl(p(u_n),Y(u_n+1),Y(u_n)\bigr)$ converges to a limit $(p',X',Y')$. As in the proof of~\ref{f2:c:L2}, the limit is a stage with mark $m'$, for which the bounds of Lemmas~\ref{f2:lem:box} and~\ref{lem:caps} hold. We have $X'=\lim Y^n_k=Y_k$ and $h(p')=\lim h(u_n)\ge\frac1{12}|Y_{k,i}|>0$. By~\ref{f2:c:L6}, $p_1(u_n)p_2(u_n)\to0$ and $\varphi_j(p(u_n))\to0$, which gives $p'_1p'_2=0$ and $\varphi_j(p')=0$; and $Y(u_n)\notin K^*$.

Let $a_k>0$. For large $n$ we have $a^n_k>0$, so $t^n(k)$ is not the date $t^n_1$, whose cell starts at $0$; hence $u_n$ is a date of $\Gamma_n$, and its cell ends at $a^n_k$. If $u_n=t^n_j$, the width of this cell is $S^n_jh(u_n)\ge S^n_{j+1}h(u_n)=(1-a^n_k)\,h(u_n)$, whose lower limit is at least $\epsilon=(1-a_k)|Y_{k,i}|/12>0$. So for large $n$ the cell of $u_n$ has width at least $\epsilon/2$ and rank at most $2/\epsilon$. If a rank $l$ occurs for infinitely many $n$, then along these $n$ we have $b^n_l=a^n_k$ and $b^n_l-a^n_l\ge\epsilon/2$, so that $b_l=a_k$ and $a_l<b_l$: $l$ is a limit cell that ends at $a_k$. Two different limit cells that end at $a_k$ would have a common interior point; so one rank $l$ occurs for all large $n$, that is, $u_n=t^n(l)$. Then $(p',X',Y')=(p_l,X_l,Y_l)$ and $m'=m_l$ by the definition of the clock limit.

Let $a_k=0$, and suppose that $u_n$ is a date $t^n_j$ of $\Gamma_n$ for infinitely many $n$. Its cell is contained in $[0,a^n_k]$ and has width at least $(1-a^n_k)\,h(u_n)$, as before. The lower limit of this bound is positive, while $a^n_k\to0$; this is impossible. So $u_n=t^n_0$ for all large $n$.

(ii) If $t^n(k)$ were the last date of $\Gamma_n$ for infinitely many $n$, we would have $b^n_k=\tau^n_{N_n+1}\to1$ along these $n$, against $b_k<1$. So for large $n$ the date $v_n$ is a date of $\Gamma_n$, its cell starts at $b^n_k$, and the width of this cell is $(1-b^n_k)\,h(v_n)\ge\frac12(1-b_k)\,\eta$ for large $n$. Hence the rank of this cell is bounded. As in (i), every rank $l$ that occurs infinitely often has $a_l=b_k$ and $a_l<b_l$, two different limit cells cannot both start at $b_k$, and therefore $v_n=t^n(l)$ for one limit cell $l$ and all large $n$. For the last sentence: the current value of $v_n$ is $Y(v_n)=X^n_k$, and by Lemma~\ref{f2:lem:onedate}, $Y_i(v_n)\ge-4h(v_n)$ for every $i$ and $|Y_i(v_n)|\le4h(v_n)$ for every player who is active at $v_n$. If $X_{k,i}<0$, this gives $h(v_n)\ge-\frac14X^n_{k,i}\ge\frac18|X_{k,i}|$ for large $n$.
\end{proof}

By the last sentence of (ii), the second statement of Lemma~\ref{f2:lem:pin} also follows from Lemma~\ref{f2:lem:lift}(ii), since $V(b_k)=X_k$.

\begin{remark}\label{f2:c:rem:late}
Let $k$ be a limit cell. By~\ref{f2:c:L6}, $Y_k$ is a limit of values $Y(t)$ of equilibria at dates with $Y(t)\notin K^*$; so is $X_k$, because $X^n_k$ is the current value of the next non-idle date after $t^n(k)$; and so is the vector $Y'$ of Lemma~\ref{f2:lem:lift}(i). All values of equilibria lie in $\mathcal B$ (Lemma~\ref{f2:lem:box}). Consequently, if $v$ is one of the vectors $Y_k$, $X_k$, $Y'$, then there is no $\epsilon>0$ such that every vector $v'\in\mathcal B$ with $|v'-v|<\epsilon$ lies in $K^*$; in particular $v$ does not lie in the interior of $K_0$ relative to the box in the sense of Remark~\ref{f2:k:rem:interior}. This is how the removal of the dates with values in $K^*$ is used in the sections that follow.
\end{remark}

\begin{remark}\label{f2:c:rem:collar}
The date $t_0$ of a block is needed for part~(i) of Lemma~\ref{f2:lem:lift} when the limit cell starts at $a_k=0$: its dates of origin are then the dates $t^n_1$, at least if some coordinate of $Y_k$ is negative, and their predecessors $t^n_0$ are not dates of the blocks. By Definition~\ref{f2:def:block} and~\eqref{f2:c:eq:small} these predecessors still have current values outside $K^*$ and products $p_1p_2$ that tend to zero. This is available for \emph{one} date before the block only. The limit stage $(p',X',Y')$ obtained in this case need not be the stage of a limit cell, and part~(i) cannot be applied to it a second time: the dates before $t^n_0$ may have values in $K^*$, and nothing is known about their probabilities. Wherever a predecessor of a predecessor is taken below, the cell in question must therefore start at a positive point of $[0,1)$.
\end{remark}

\subsection{Marks in the limit}\label{f2:sec:proj}

This section collects what is known about player $1$ at the dates of an equilibrium and in a clock limit, excludes one sign pattern of values, and reduces the marks of the limit cells to six sets.

\begin{lemma}\label{f2:lem:sign1}
In an equilibrium:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item at a date at which player $1$ and at least one other player are active, $Y_1<0$;
\item at every date at which player $1$ is active, the next value satisfies $X_1<0$.
\end{enumerate}
Consequently, in a clock limit, $X_{k,1}\le0$ for every limit cell $k$ with $1\in m_k$.
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:caps}, $p_0\le\frac12$, $p_2\le\frac47$ and, because player $1$ is active, $p_3\le\frac27$. Since $Y_1=Q_1$, the claim is Lemma~\ref{f2:b:lem:cur1}.

(ii) Let $(a,s,b,c)$ be the odds at the date; $s>0$. Since player $1$ is active, $X_1=H_1$, and by~\eqref{f2:eq:H}
\[
X_1=2a(b-1)-c\,(5+a+6b+8ab).
\]
\emph{Case $a=0$.} Then $X_1=-c\,(5+6b)$. If $c=0$, the support of the date would be $\{1\}$ or $\{1,2\}$, and neither occurs (Lemma~\ref{lem:alphabet}). So $c>0$ and $X_1<0$.

\emph{Case $a>0$.} Suppose that $X_1\ge0$. Then $2a(b-1)\ge c\,(5+a+6b+8ab)\ge0$, so $b\ge1$; in particular players $0$ and $2$ are active. By Lemma~\ref{lem:caps}, $a\le1$, $s\le1$ and $b\le\frac43$. Hence $2a(b-1)\le\frac23a$ and $5+a+6b+8ab\ge11$, so that
\[
c\ \le\ \frac{2a}{33}\ \le\ \frac2{33}.
\]
Since players $0$ and $2$ are active, $X_0=H_0$ and $X_2=H_2$, and by~\eqref{f2:eq:H}
\begin{align*}
X_0&=3b-7c+s\,(5+4b+6c+3bc)\ \ge\ 3-\tfrac{14}{33}\ =\ \tfrac{85}{33}\ >\ 2,\\
X_2&=-6a-6s+5c-a(1-s)-c\,\bigl(2(1-s)+2a+as\bigr)\ \le\ -6a-6s+5c\ \le\ -\tfrac{188}{33}\,a-6s\ <\ 0 .
\end{align*}
Let $t'$ be the next non-idle date; it exists by Lemma~\ref{f2:lem:hazard}, and $Y(t')=X$ because the dates in between are idle. By Lemmas~\ref{lem:caps} and~\ref{f2:b:lem:q0}, $Q_0(t')\le2<Y_0(t')$, so player $0$ is not active at $t'$. If player $1$ were not active at $t'$ either, then only players $2$ and $3$ could be active, and~\eqref{f2:eq:Q} would give $Q_2(t')=0$ (indeed $r_2(\{2\})=r_2(\{2,3\})=0$), against $Y_2(t')=X_2<0$ and $Y_2\ge Q_2$. So player $1$ is active at $t'$. The support $\{1\}$ does not occur, so another player is active at $t'$ as well, and (i) gives $Y_1(t')<0$. This contradicts $Y_1(t')=X_1\ge0$. Hence $X_1<0$.

For a limit cell $k$ with $1\in m_k$, player $1$ is active at the dates of origin $t^n(k)$ for large $n$, so $X^n_{k,1}<0$ and $X_{k,1}=\lim X^n_{k,1}\le0$.
\end{proof}

Of the list of supports of Lemma~\ref{lem:alphabet}, the proof of (ii) uses only that the supports $\{1\}$ and $\{1,2\}$ do not occur; the support $\{1,2\}$ enters only in the case $a=0$, and only for the strict inequality. In a clock limit the weak inequalities are what remains. Let $k$ be a limit cell with $1\in m_k$. Then $X_{k,1}\le0$ by the lemma, and by~\ref{f2:c:L2} and Lemma~\ref{f2:b:lem:cur1}, $Y_{k,1}\le0$, with $Y_{k,1}<0$ if $p_{k,j}>0$ for some $j\ne1$. In the same way, the stage $(p',X',Y')$ of Lemma~\ref{f2:lem:lift}(i) has $X'_1\le0$ and $Y'_1\le0$ if $1\in m'$.

\begin{lemma}\label{f2:lem:closed}
Let $V\in\R^4$ be a limit of values $Y(t_n)$, where for every $n$ the vector $Y(t_n)$ is the value at some date $t_n$ of some equilibrium; the equilibria may differ with $n$. Then it is not the case that $V_2\ge0$ and $V_3<0$.
\end{lemma}

The proof uses Lemmas~\ref{f2:lem:nocert}, \ref{f2:lem:box}, \ref{lem:caps} and~\ref{f2:lem:hazard}. It does not use the list of supports of Lemma~\ref{lem:alphabet}: every nonempty set of players is admitted as a support below.

\begin{proof}
\emph{A statement about one stage.} Let $(p,X,Y)$ be a stage that is a limit of stages $\bigl(p(t),Y(t+1),Y(t)\bigr)$ of dates of equilibria which all have the same support $\sigma$. It is a stage with mark $\sigma$, its vectors $X$ and $Y$ lie in the box of Lemma~\ref{f2:lem:box}, and Lemma~\ref{lem:caps} applies to it with $M=\sigma$. Let $(a,s,b,c)$ be its odds. We claim: \emph{if $Y_3<0$, then $Y_2\le0$; and if $Y_3<0$ and $Y_2=0$, then $p_0=p_1=0$ and $b>0$, and either $c>0$, $X_2>0$ and $X_3<0$, or $c=0$, $X_2=0$ and $X_3\le\frac43Y_3$.}

Let $Y_3<0$. If $2\notin\sigma$, then $p_2=0$ and, by~\eqref{f2:eq:Q}, $Y_3\ge Q_3=4p_0+p_1-9p_0p_1$. This function is affine in each of $p_0$ and $p_1$, and its values at the four corners of $[0,\frac12]^2$ are $0$, $2$, $\frac12$ and $\frac14$; since $p_0,p_1\le\frac12$, we get $Y_3\ge0$, a contradiction. So $2\in\sigma$, and by~\eqref{f2:eq:Q}
\[
-Y_2=-Q_2=(4-p_3)\,p_0+(3-7p_3)\,p_1+(-5+8p_3)\,p_0p_1 .
\]
If $1\in\sigma$, then $p_3\le\frac27$ by Lemma~\ref{lem:caps}(iii), and with $p_1\le\frac12$
\[
-Y_2-\tfrac{17}{14}p_0-p_1=\bigl(\tfrac27-p_3\bigr)p_0+(2-7p_3)\,p_1+5p_0\bigl(\tfrac12-p_1\bigr)+8p_0p_1p_3\ \ge\ 0 .
\]
If $1\notin\sigma$, then $p_1=0$ and $-Y_2=(4-p_3)\,p_0\ge\frac{24}7p_0$. In both cases $Y_2\le0$, and $Y_2=0$ only if $p_0=p_1=0$.

Let now $Y_3<0$ and $Y_2=0$, so that $a=s=0$. By~\eqref{f2:eq:Q}, $Y_3\ge Q_3=-3p_2$, hence $p_2\ge-\frac13Y_3>0$ and $b\ge p_2>0$. Since $2\in\sigma$, \eqref{f2:eq:H} gives $X_2=H_2=3c$. If $c>0$, then $p_3>0$, so $3\in\sigma$ and $X_3=H_3=-4b<0$, while $X_2=3c>0$. If $c=0$, then $X_2=0$, and there are two cases. If $3\in\sigma$, then $Y_3=Q_3=-3p_2=-3b/(1+b)$ and $X_3=H_3=-4b=\frac43(1+b)\,Y_3\le\frac43Y_3$. If $3\notin\sigma$, then by~\eqref{f2:eq:odds} and~\eqref{f2:eq:B}, with $D_3=1+b$ and $B_3=b$, we have $X_3=(1+b)Y_3-b$, and
\[
X_3-\tfrac43Y_3=b\,Y_3-\bigl(b+\tfrac13Y_3\bigr)\ \le\ 0,
\]
because $Y_3<0$ and $b\ge p_2\ge-\frac13Y_3$. This proves the claim.

\emph{A finite chain of dates.} Suppose that $V_2\ge0$ and $V_3<0$, and choose an integer $N\ge1$ with $(\frac43)^N|V_3|>\frac87$. For every $n$ let $u^n_0<u^n_1<\dots<u^n_N$ be the $N+1$ earliest non-idle dates $t\ge t_n$ of the $n$-th equilibrium (Lemma~\ref{f2:lem:hazard}). Then $Y(u^n_0)=Y(t_n)$ and $Y(u^n_j+1)=Y(u^n_{j+1})$, because idle dates do not change the value. By Lemmas~\ref{f2:lem:box} and~\ref{lem:caps} and the finiteness of the set of supports, there is a subsequence along which, for every $j\le N$, the support of $u^n_j$ is one set $\sigma_j$ and $\bigl(p(u^n_j),Y(u^n_j+1),Y(u^n_j)\bigr)$ converges to a stage $(p^{(j)},X^{(j)},Y^{(j)})$ as in the first part of the proof. These $N+1$ stages satisfy
\[
Y^{(0)}=V,\qquad Y^{(j+1)}=X^{(j)}\quad(0\le j<N).
\]
We show by induction that $Y^{(j)}_2=0$ and $Y^{(j)}_3\le(\frac43)^jV_3$ for $0\le j\le N$. For $j=0$ we have $Y^{(0)}_3=V_3<0$ and $Y^{(0)}_2=V_2\ge0$, and the claim gives $Y^{(0)}_2\le0$. Let the statement hold for some $j<N$. By the claim for the stage $j$, either $X^{(j)}_2>0$ and $X^{(j)}_3<0$, or $X^{(j)}_2=0$ and $X^{(j)}_3\le\frac43Y^{(j)}_3$. In the first case the stage $j+1$ has $Y^{(j+1)}_3<0$ and $Y^{(j+1)}_2>0$, against the claim. So the second case holds, which is the statement for $j+1$. For $j=N$ we obtain $Y^{(N)}_3\le(\frac43)^NV_3<-\frac87$, against the lower bound $-\frac87$ for the value of player $3$ in Lemma~\ref{f2:lem:box}.
\end{proof}

\begin{corollary}[Reduced marks]\label{f2:cor:reduce}
In a clock limit, for every limit cell $k$ there is a set $m'_k$, the \emph{reduced mark}, such that $m'_k\subseteq m_k$, $m'_k$ contains every player $i$ with $p_{k,i}>0$, $m'_k$ has at least two players, and $m'_k$ is one of the six sets
\[
\{0,1\},\quad\{0,2\},\quad\{0,3\},\quad\{1,3\},\quad\{0,1,3\},\quad\{0,2,3\}.
\]
Namely: if $m_k=\{0,1,2\}$, then $m'_k=\{0,1\}$ if $p_{k,2}=0$ and $m'_k=\{0,2\}$ otherwise; if $m_k=\{0,1,2,3\}$, then $m'_k=\{0,1,3\}$ if $p_{k,2}=0$ and $m'_k=\{0,2,3\}$ otherwise; if $m_k=\{1,2,3\}$, then $p_{k,2}=0$ and $m'_k=\{1,3\}$; and $m'_k=m_k$ for the other six marks. The triple $(p_k,X_k,Y_k)$ is a stage with mark $m'_k$, and the bounds of Lemma~\ref{lem:caps} hold for it with $M=m'_k$.
\end{corollary}

\begin{proof}
By~\ref{f2:c:L5}, $p_{k,1}\,p_{k,2}=0$, and by~\ref{f2:c:L2} every player with positive probability belongs to $m_k$. If $m_k$ is $\{0,1,2\}$ or $\{0,1,2,3\}$ and $p_{k,2}=0$, then removing player $2$ from $m_k$ removes no player with positive probability; if $p_{k,2}>0$, then $p_{k,1}=0$, and the same holds for the removal of player $1$. Let $m_k=\{1,2,3\}$, so that $p_{k,0}=0$, and suppose that $p_{k,2}>0$. Then $p_{k,1}=0$; the odds of the stage are $(0,0,b,c)$ with $b>0$, and since players $2$ and $3$ belong to the mark, \eqref{f2:eq:H} gives $X_{k,2}=H_2=3c\ge0$ and $X_{k,3}=H_3=-4b<0$. But $X_k$ is the limit of the values $Y(t^n(k)+1)$ of equilibria, so this contradicts Lemma~\ref{f2:lem:closed}. Hence $p_{k,2}=0$, and player $2$ can be removed. A subset of a mark that contains the support is a mark, by Definition~\ref{f2:def:stage}; and Lemma~\ref{lem:caps} applies to every stage with $X$ in the box and to every mark of it.
\end{proof}

\paragraph{Warning.} The reduced mark is a property of the stage $(p_k,X_k,Y_k)$ of a limit cell, and it serves to compute with this stage: the conditions $Y_{k,i}=Q_i$ and $X_{k,i}=H_i$ hold for $i\in m'_k$, and the probabilities of the players outside $m'_k$ are zero. It does not say that the dates of origin $t^n(k)$ have support $m'_k$; their support is $m_k$. Facts that are proved for \emph{dates} of an equilibrium with a given support, in particular statements about which supports can follow or precede a date with a given support, must not be applied to a limit cell on the strength of its reduced mark. Where such a fact is needed for a limit cell, it has to be applied to the dates of origin, with the mark $m_k$, or proved for stages.

The last lemma of this section transfers monotonicity from the limit cells to intervals.

\begin{lemma}\label{f2:lem:mono}
In a clock limit, let $U\subseteq(0,1)$ be an open interval, and let $g$ be one of the following functions on $[0,1)$: a coordinate $V_i$ of $V$; the positive part $V_i^+=\max(V_i,0)$ of a coordinate of $V$; or a linear function $\sum_i\ell_iW_i$ of $W$ with real coefficients $\ell_i$. Suppose that
\[
g(b_k)\ \ge\ g(a_k)\qquad\text{for every limit cell $k$ that meets $U$.}
\]
Then $g$ is nondecreasing on $U$. For $g=V_i$ the hypothesis reads $X_{k,i}\ge Y_{k,i}$, and for $g=V_i^+$ it reads $X_{k,i}^+\ge Y_{k,i}^+$; for a linear function of $W$ it says that its derivative on the cell, which is the constant $-\sum_i\ell_iF_i(p_k)/h(p_k)$, is nonnegative. The same statement holds with both inequalities reversed and \textup{``nonincreasing''} in the place of \textup{``nondecreasing''}.
\end{lemma}

\begin{proof}
On every compact subinterval of $[0,1)$ the function $V=W/(1-\tau)$ is Lipschitz, and so is $g$ in each of the three cases. Hence $g$ is absolutely continuous on every compact subinterval of $U$, differentiable almost everywhere, and $g(y)-g(x)=\int_x^yg'(\tau)\,d\tau$ for $x<y$ in $U$. Let $k$ be a limit cell that meets $U$. On $[a_k,b_k]$ the function $g$ is monotone: this is~\ref{f2:c:L3} for $V_i$; the positive part of a monotone function is monotone; and a linear function of $W$ is affine on the cell. A monotone function on $[a_k,b_k]$ with $g(b_k)\ge g(a_k)$ is nondecreasing, so $g'\ge0$ at every interior point of the cell at which $g$ is differentiable. By Proposition~\ref{f2:prop:dust}, almost every point of $U$ lies in a limit cell, and all but countably many of these points are interior points of their cells. So $g'\ge0$ almost everywhere on $U$, and $g$ is nondecreasing on $U$. The reversed statement follows in the same way.
\end{proof}

\subsection{Accumulation points with a nonzero value}\label{f2:sec:walls}

From here to Section~\ref{f2:sec:real} we fix a clock limit as in Proposition~\ref{f2:prop:limit}: the function $W$ on $[0,1]$, the function $V(\tau)=W(\tau)/(1-\tau)$ on $[0,1)$, the limit cells $[a_k,b_k]$ with their marks $m_k$ and their stages $(p_k,X_k,Y_k)$, and the dates of origin $t^n(k)$. Since $W$ is Lipschitz, $V$ is continuous on $[0,1)$. A limit cell $k$ \emph{meets} a set if the closed interval $[a_k,b_k]$ does; it \emph{starts at} $a_k$ and \emph{ends at} $b_k$. By (L1) two different limit cells have disjoint interiors. The limit is not yet a profile, because nothing orders the limit cells: they could accumulate at a point of $(0,1)$. This section and the next one show that they do not. Here we treat the points at which $V$ is not the zero vector.

\paragraph{What is used about a limit cell.} For a limit cell $k$ we write $(a,s,b,c)$ for the odds of the probability vector $p_k$, and $p_i$ for $p_{k,i}$ when the cell is fixed; $h(p_k)$ is the hazard of the stage $(p_k,X_k,Y_k)$, and the polynomials $H_i$, $A_i$, $B_i$, $D_i$ and $Q_i$ of Section~\ref{f2:sec:setup} are evaluated at these odds and probabilities. We use the following facts.
\begin{enumerate}[label=\textup{(C\arabic*)},nosep,leftmargin=*]
\item \emph{The conditions of a stage.} By (L2), \eqref{f2:eq:rows} and~\eqref{f2:eq:thresholds}: the odds of the players outside $m_k$ are zero; for every player $i$,
\[
Y_{k,i}\ge Q_i,\qquad X_{k,i}\ge H_i,\qquad D_iY_{k,i}=B_i+X_{k,i};
\]
and $Y_{k,i}=Q_i$, $X_{k,i}=H_i$ for every $i\in m_k$, whether $p_{k,i}$ is positive or zero.
\item \emph{Bounds.} By (L2) and Lemma~\ref{lem:caps}, $a\le1$, $s\le1$, $b\le\frac43$, $c\le\frac43$. By (L5), $sb=0$. By (L1), $h(p_k)=(b_k-a_k)/(1-a_k)>0$, so the odds of the cell are not all zero; and $p_{k,i}\le h(p_k)$ for every $i$. By (L2) and Lemma~\ref{f2:lem:onedate}, $Y_{k,i}\ge-4h(p_k)$ for every $i$ and $|Y_{k,i}|\le4h(p_k)$ for $i\in m_k$.
\item \emph{Values.} By (L3), $V(a_k)=Y_k$ and $V(b_k)=X_k$, and $W'=-F(p_k)/h(p_k)$ on the cell. If $j$ is the only player with $p_{k,j}>0$, then $F(p_k)=p_{k,j}\,r(\{j\})$ and $h(p_k)=p_{k,j}$, so that $W'=-r(\{j\})$ on the cell; by Table~\ref{tab:game}, $r(\{0\})=(0,-2,3,-1)$ and $r(\{3\})=(3,3,-3,0)$.
\item \emph{Player $1$.} If $1\in m_k$, then $X_{k,1}\le0$ (Lemma~\ref{f2:lem:sign1}).
\item \emph{Origin.} By (L6), for all large $n$ the date $t^n(k)$ of the $n$-th block has support $m_k$, its probability vector, current value and next value converge to $p_k$, $Y_k$, $X_k$, and its current value lies outside $K^*$.
\end{enumerate}
Facts about the dates of an equilibrium, such as Lemma~\ref{f2:lem:sign1}\,(i) or the list of supports of the date that follows, are applied below to the dates $t^n(k)$ and their neighbours only, never to a limit cell on the strength of its mark: in a limit cell a player of the mark may be a ghost.

For the marks with two players, (C1), \eqref{f2:eq:Q} and~\eqref{f2:eq:H} give
\begin{equation}\label{f2:w:eq:pairs}
\begin{array}{lllll}
m_k=\{0,1\}: & Y_{k,0}=4p_1, & Y_{k,1}=-4p_0, & X_{k,0}=5s, & X_{k,1}=-2a;\\[2pt]
m_k=\{0,2\}: & Y_{k,0}=p_2, & Y_{k,2}=-4p_0, & X_{k,0}=3b, & X_{k,2}=-7a;\\[2pt]
m_k=\{0,3\}: & Y_{k,0}=-4p_3, & Y_{k,3}=4p_0, & X_{k,0}=-7c, & X_{k,3}=5a;\\[2pt]
m_k=\{1,3\}: & Y_{k,1}=-2p_3, & Y_{k,3}=p_1, & X_{k,1}=-5c, & X_{k,3}=3s.
\end{array}
\end{equation}
For $s=0$ the polynomials~\eqref{f2:eq:H} of players $0$, $2$, $3$ are
\begin{equation}\label{f2:w:eq:H023}
H_0=3b-7c,\qquad H_2=-7a+c\,(3-2a),\qquad H_3=5a-b\,(4-2a).
\end{equation}
The same formulas hold at a date of an equilibrium whose support is the set in question, with the probabilities and odds of that date and with $Y(t)$, $Y(t+1)$ in place of $Y_k$, $X_k$: by Lemma~\ref{f2:lem:nocert} the date gives a stage with that support.

We write $|v|=\max_i|v_i|$ for $v\in\R^4$, and $\mathcal B$ for the box of Section~\ref{f2:sec:corridor}. Membership in $K_0$ (Definition~\ref{f2:def:Kstar}) will be tested through the following sufficient condition:
\begin{equation}\label{f2:w:eq:K0}
v\in\mathcal B,\qquad v_0\ge0,\qquad v_3\ge0,\qquad 0\le-v_1\le\tfrac47,\qquad v_2\ge-v_1\qquad\Longrightarrow\qquad v\in K_0 .
\end{equation}
Indeed, with $t=-v_1$ and $w=v_3$ as in Definition~\ref{f2:def:Kstar}, we have $t\ge0$, $v_2\ge t\ge\frac35t$, $E(v)=(v_2-t)+w\bigl(\frac32+\frac{3t}{26}\bigr)\ge0$, and $t\le\frac47$.

\begin{definition}\label{f2:def:acc}
A point $x\in(0,1)$ is a \emph{left accumulation point} if for every $\delta>0$ the interval $(x-\delta,x)$ meets infinitely many limit cells, and a \emph{right accumulation point} if for every $\delta>0$ the interval $(x,x+\delta)$ meets infinitely many limit cells. It is an \emph{accumulation point} if it is one or the other. For $x\in[0,1)$ let $Z(x)=\{i:V_i(x)=0\}$.
\end{definition}

\begin{lemma}\label{f2:lem:acc}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item No limit cell ends at a left accumulation point, none starts at a right accumulation point, and none contains an accumulation point in its interior.
\item If $x\in(0,1)$ is not a left accumulation point, then a limit cell ends at $x$ or $x$ is an interior point of a limit cell. If $x$ is not a right accumulation point, then a limit cell starts at $x$ or $x$ is an interior point of a limit cell.
\item Let $x$ be a left accumulation point. Then $V(x)\ge0$ coordinatewise, $Z(x)$ has at least two players, and for every $\varepsilon>0$ there is $\delta\in(0,x)$ such that every limit cell $k$ that meets $(x-\delta,x)$ satisfies
\begin{equation}\label{f2:w:eq:window}
x-\delta\le a_k<b_k<x,\qquad h(p_k)<\varepsilon,\qquad |Y_k-V(x)|<\varepsilon,\qquad |X_k-V(x)|<\varepsilon,\qquad m_k\subseteq Z(x).
\end{equation}
The same holds for a right accumulation point $x$, with $\delta\in(0,1-x)$, the interval $(x,x+\delta)$, and $x<a_k<b_k\le x+\delta$ in place of the first condition. In both cases $Z(x)$ contains one of the nine sets of Lemma~\ref{lem:alphabet}.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $k$ be a limit cell. If a limit cell $j$ meets the open interval $(a_k,b_k)$, then the open interval $(a_j,b_j)$ meets it as well, because $a_j<b_j$; hence $j=k$ by (L1). So $(a_k,b_k)$ meets no limit cell other than $k$. If $b_k=x$, the interval $(x-\delta,x)$ with $\delta=x-a_k$ meets one limit cell only, and $x$ is not a left accumulation point. In the same way $a_k$ is not a right accumulation point, and a point of $(a_k,b_k)$ is not an accumulation point.

(ii) Let $\delta\in(0,x)$ be such that $(x-\delta,x)$ meets only finitely many limit cells, and let $C$ be their union, a closed set. The set $(x-\delta,x)\setminus C$ is open, and it is contained in the complement of the union of all limit cells, which has measure zero by Proposition~\ref{f2:prop:dust}. So it is empty, and $(x-\delta,x)\subseteq C$. One of the finitely many cells contains points $y_n\to x$ with $y_n<x$; this cell $k$ contains $x$ and has $a_k<x$. So $b_k=x$ or $a_k<x<b_k$. The proof on the right is the same.

(iii) Let $x$ be a left accumulation point and $\varepsilon>0$. Choose $\delta_0\in(0,x)$ with $\delta_0\le\varepsilon(1-x)$ and such that $|V(y)-V(x)|<\varepsilon$ whenever $|y-x|\le\delta_0$. A limit cell $k$ that meets $(x-\delta_0,x)$ has $a_k<x$, and by (i) it neither ends at $x$ nor contains $x$ in its interior; so $b_k<x$. At most one such cell has $a_k<x-\delta_0$, since two of them would have a common interior point. If there is one, say $j$, put $\delta=x-b_j$; otherwise put $\delta=\delta_0$. Then $0<\delta\le\delta_0$, and every limit cell $k$ that meets $(x-\delta,x)$ has $x-\delta\le a_k<b_k<x$ (in the first case because its interior is disjoint from that of $j$). For such a cell, $h(p_k)=(b_k-a_k)/(1-a_k)<\delta_0/(1-x)\le\varepsilon$, and $Y_k=V(a_k)$, $X_k=V(b_k)$ are at distance less than $\varepsilon$ from $V(x)$. Since $x$ is a left accumulation point, such cells exist. For one of them and every player $i$, by (C2),
\[
V_i(x)>Y_{k,i}-\varepsilon\ge-4h(p_k)-\varepsilon>-5\varepsilon .
\]
As $\varepsilon$ is arbitrary, $V(x)\ge0$. If $V(x)=0$, then $Z(x)=J$ and~\eqref{f2:w:eq:window} is proved. Otherwise let $\eta>0$ be the least positive coordinate of $V(x)$. It is enough to prove~\eqref{f2:w:eq:window} for $\varepsilon\le\eta/5$, since the $\delta$ of a smaller $\varepsilon$ serves for a larger one. For $\varepsilon\le\eta/5$, a cell $k$ as above and $i\in m_k$, (C2) gives $V_i(x)<Y_{k,i}+\varepsilon\le4h(p_k)+\varepsilon<5\varepsilon\le\eta$, so $V_i(x)=0$. Hence $m_k\subseteq Z(x)$. The mark $m_k$ is one of the nine sets of Lemma~\ref{lem:alphabet}, and each of them has at least two players; so $Z(x)$ has at least two players and contains one of the nine sets.

For a right accumulation point choose $\delta_0\le(1-x)/2$ with $\delta_0\le\varepsilon(1-x)/2$ and with the same continuity property. A limit cell that meets $(x,x+\delta_0)$ has $a_k>x$ by (i); at most one has $b_k>x+\delta_0$; if there is one, say $j$, put $\delta=a_j-x$, otherwise $\delta=\delta_0$. The cells that meet $(x,x+\delta)$ have $x<a_k<b_k\le x+\delta$ and $h(p_k)<\delta_0/(1-x-\delta_0)\le\varepsilon$, and the rest of the argument is unchanged.
\end{proof}

When Lemma~\ref{f2:lem:acc}\,(iii) is applied with some $\varepsilon$ at a left accumulation point, we call $U=(x-\delta,x)$ the \emph{window} and the limit cells that meet it \emph{the cells of $U$}; there are infinitely many, and each of them is contained in the closure $[x-\delta,x]$ of $U$. Lemma~\ref{f2:lem:mono} will be used in the following form. Let $g$ be a coordinate of $V$ or the positive part of one, with $g(b_k)\ge g(a_k)$ on every cell of $U$, or let $g=\ell(W)$ for a linear function $\ell$ on $\R^4$ such that the derivative of $\ell(W)$ is nonnegative on every cell of $U$. Then $g$ is nondecreasing on $U$. If moreover $g(x)=0$, then by continuity
\begin{equation}\label{f2:w:eq:mono}
g\le0\quad\text{on }[x-\delta,x],\ \text{in particular at both ends of every cell of }U .
\end{equation}

\paragraph{The strict predecessor.} The next lemma is a statement about one stage. It will be applied to the limit of the dates that precede the dates of origin of a limit cell in which player $2$ alone is active.

\begin{lemma}\label{f2:lem:strict}
Let $(p,X,Y)$ be a stage with $h>0$, $p_1p_2=0$, $p_0,p_1\le\frac12$, $p_2,p_3\le\frac47$, $Y\in\mathcal B$, and
\[
X=(r,-r,0,r)\qquad\text{with}\qquad 0<r\le\tfrac47 .
\]
Then its support is $\{1,3\}$, its odds are $s=\frac r3$ and $c=\frac r5$, and
\begin{equation}\label{f2:w:eq:Ystrict}
Y=\Bigl(\frac{19r-2r^2}{(3+r)(5+r)},\ -\frac{2r}{5+r},\ \frac{2r}{5+r},\ \frac{r}{3+r}\Bigr).
\end{equation}
The vector $Y$ lies in the interior of $K_0$ relative to the box: there is $\epsilon>0$ such that every $v\in\mathcal B$ with $|v-Y|<\epsilon$ lies in $K_0$, hence in $K^*$.
\end{lemma}

\begin{proof}
Let $(a,s,b,c)$ be the odds of $p$; then $a,s\le1$ and $sb=0$. By~\eqref{f2:eq:thresholds}, $X_i=H_i$ for every player $i$ of the support and $X_i\ge H_i$ for every $i$, where the odds of the players outside the support are zero in~\eqref{f2:eq:H}. Since $h>0$ the support is not empty, and since $sb=0$ it does not contain both $1$ and $2$. There are eleven such sets, and we go through them. Every monomial of $H_i$ contains the odds of a player other than $i$. The formulas~\eqref{f2:w:eq:pairs} and~\eqref{f2:w:eq:H023} hold for the stage $(p,X,Y)$, with $X$, $Y$ in place of $X_k$, $Y_k$ and the support in place of $m_k$, since they are~\eqref{f2:eq:rows} and~\eqref{f2:eq:thresholds} for the players of the support.

\emph{Supports $\{0\}$, $\{1\}$, $\{3\}$.} The active player $j$ has $X_j=H_j=0$; but $X_0$, $X_1$, $X_3$ are not zero.

\emph{Support $\{2\}$.} Here $a=c=0$, so $H_1=2a(b-1)-c(5+a+6b+8ab)=0$, and $X_1\ge H_1$ reads $-r\ge0$.

\emph{Supports $\{0,2\}$, $\{0,3\}$, $\{2,3\}$.} By~\eqref{f2:w:eq:pairs}, the support $\{0,2\}$ has $X_2=-7a<0$ and the support $\{0,3\}$ has $X_0=-7c<0$; the support $\{2,3\}$ has $X_2=H_2=3c>0$. But $X_2=0$ and $X_0=r>0$.

\emph{Support $\{0,2,3\}$.} By~\eqref{f2:w:eq:H023}, $X_2=0$ gives $c=7a/(3-2a)\ge\frac73a$, because $1\le3-2a\le3$. Then $X_0=3b-7c=r>0$ gives $b>\frac73c\ge\frac{49}{9}a$, and so
\[
X_3=5a-b\,(4-2a)\le5a-2b<5a-\tfrac{98}{9}a<0,
\]
against $X_3=r>0$.

\emph{Support $\{0,1\}$.} By~\eqref{f2:w:eq:pairs}, $5s=r$ and $-2a=-r$, so $s=\frac r5$ and $a=\frac r2$. The condition $X_3\ge H_3=5a+3s-4as$ of player $3$ reads
\[
r\ \ge\ \tfrac{31}{10}r-\tfrac25r^2,\qquad\text{that is,}\qquad \tfrac{r}{10}\,(21-4r)\le0,
\]
which is false for $0<r\le\frac47$.

\emph{Support $\{0,1,3\}$.} Here $b=0$ and $a,s,c>0$, and the three active players give
\[
-2a-5c-ac=-r,\qquad 5a+3s-4as=r,\qquad 5s-7c+6sc=r .
\]
The first equation gives $c=(r-2a)/(5+a)$, and $c>0$ gives $a<\frac r2\le\frac27$. Then $3-4a>0$, the second equation gives $s=(r-5a)/(3-4a)$, and $s>0$ gives $a<\frac r5$. Inserting both in the third,
\[
(3-4a)(5+a)\,\bigl(r-(5s-7c+6sc)\bigr)=r\,(11-6r)+a\,(83-8r)+a^2\,(21-4r),
\]
a polynomial identity in $a$ and $r$. The right-hand side is positive for $0<r\le\frac47$ and $a\ge0$, and $(3-4a)(5+a)>0$. So $5s-7c+6sc<r$, a contradiction.

\emph{Support $\{1,3\}$.} This is the only set left, so it is the support. By~\eqref{f2:w:eq:pairs}, $-5c=-r$ and $3s=r$. With $a=b=0$ the polynomials~\eqref{f2:eq:B} are $B_0=-s+3c-2sc$ and $B_2=3s-3c+2sc$, and $D_0=D_2=(1+s)(1+c)=(3+r)(5+r)/15$. By~\eqref{f2:eq:thresholds},
\[
Y_0=\frac{r-s+3c-2sc}{(1+s)(1+c)}=\frac{19r-2r^2}{(3+r)(5+r)},\qquad
Y_2=\frac{3s-3c+2sc}{(1+s)(1+c)}=\frac{2r\,(3+r)}{(3+r)(5+r)}=\frac{2r}{5+r},
\]
and by~\eqref{f2:w:eq:pairs}, $Y_1=-2p_3=-2c/(1+c)=-2r/(5+r)$ and $Y_3=p_1=s/(1+s)=r/(3+r)$. This is~\eqref{f2:w:eq:Ystrict}.

\emph{The interior.} Put $t=-Y_1=2r/(5+r)$ and $w=Y_3$, as in Definition~\ref{f2:def:Kstar}. Then
\[
Y_0>0,\qquad w>0,\qquad 0<t\le\tfrac{8}{39}<\tfrac47,\qquad Y_2-\tfrac35t=\tfrac25t>0,\qquad E(Y)=w\Bigl(\frac32+\frac{3t}{26}\Bigr)>0 ,
\]
where we used $Y_2=t$, and that $t$ increases with $r$ and equals $\frac{8}{39}$ at $r=\frac47$. These are strict inequalities between continuous functions of the vector. So there is $\epsilon>0$ such that every $v\in\R^4$ with $|v-Y|<\epsilon$ satisfies $v_0>0$, $v_3>0$, $0<-v_1<\frac47$, $v_2>-\frac35v_1$ and $E(v)>0$. If such a $v$ lies in $\mathcal B$, it satisfies all conditions of $K_0$ in Definition~\ref{f2:def:Kstar}, the last one through $t\le\frac47$.
\end{proof}

The lemma holds for every $r$ in the interval $(0,\frac47]$, which is the range of $p_2$; no smallness of $r$ is used. The hypothesis $Y\in\mathcal B$ is not used in the proof: the vector~\eqref{f2:w:eq:Ystrict} lies in $\mathcal B$.

\paragraph{Limit cells whose dates of origin would have values in $K_0$.}

\begin{lemma}\label{f2:w:lem:late}
Let $k$ be a limit cell.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $m_k=\{0,1\}$, then $Y_{k,3}\le0$, or $Y_{k,2}\le4p_{k,0}$, or $p_{k,0}\ge\frac17$.
\item If $m_k=\{1,3\}$, then $Y_{k,0}\le0$, or $Y_{k,2}\le2p_{k,3}$, or $p_{k,3}\ge\frac27$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Suppose that $Y_{k,3}>0$, $Y_{k,2}>4p_{k,0}$ and $p_{k,0}<\frac17$. By (C5), for large $n$ the date $t^n(k)$ has support $\{0,1\}$. By Lemma~\ref{f2:lem:nocert} it gives a stage with this support, so its value $v=Y(t^n(k))$ has $v_0=4p_1(t^n(k))>0$ and $v_1=-4p_0(t^n(k))<0$ by~\eqref{f2:w:eq:pairs}. As $n\to\infty$, $-v_1\to4p_{k,0}<\frac47$, $v_2\to Y_{k,2}>4p_{k,0}$ and $v_3\to Y_{k,3}>0$. So for large $n$ we have $v_0\ge0$, $v_3\ge0$, $0\le-v_1\le\frac47$ and $v_2\ge-v_1$; also $v\in\mathcal B$ by Lemma~\ref{f2:lem:box}. By~\eqref{f2:w:eq:K0}, $Y(t^n(k))\in K_0\subseteq K^*$. This contradicts (C5): the dates of origin have their value outside $K^*$.

(ii) Suppose that $Y_{k,0}>0$, $Y_{k,2}>2p_{k,3}$ and $p_{k,3}<\frac27$. For large $n$ the date $t^n(k)$ has support $\{1,3\}$, so $v=Y(t^n(k))$ has $v_1=-2p_3(t^n(k))<0$ and $v_3=p_1(t^n(k))>0$ by~\eqref{f2:w:eq:pairs}. As $n\to\infty$, $-v_1\to2p_{k,3}<\frac47$, $v_2\to Y_{k,2}>2p_{k,3}$ and $v_0\to Y_{k,0}>0$. As in (i), $Y(t^n(k))\in K_0$ for large $n$, against (C5).
\end{proof}

The argument is about the dates $t^n(k)$ and not about the stage of the limit cell: the vector $Y_k$ is a limit of vectors outside the closed set $K^*$ and may well lie in $K^*$; what cannot lie in $K^*$ is the value of a date of origin.

\paragraph{Limit cells that end at a given value.} The next four lemmas determine the limit cells $k$ for which $X_k=V(b_k)$ has prescribed zero coordinates. They are proved from the equations $X_{k,i}=H_i$ of the players of the mark, ghosts included, and from the inequalities $X_{k,i}\ge H_i$ of the other players.

\begin{lemma}\label{f2:w:lem:elim}
Let $a\in[0,1]$, $b\ge0$, $c\ge0$, and let $H_0$, $H_2$, $H_3$ be the polynomials~\eqref{f2:w:eq:H023}.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $H_0=H_3=0$, then $b=\frac73c$, $a=\dfrac{28c}{15+14c}$ and $H_2=-\dfrac{c\,(151+14c)}{15+14c}$.
\item If $H_0=H_2=0$, then $b=\frac73c$, $a=\dfrac{3c}{7+2c}$ and $H_3=-\dfrac{c\,(151+14c)}{3\,(7+2c)}$.
\item If $H_2=H_3=0$, then $a=\dfrac{3c}{7+2c}$, $b=\dfrac{15c}{28+2c}$ and $H_0=-\dfrac{c\,(151+14c)}{28+2c}$.
\end{enumerate}
Consequently, if two of $H_0,H_2,H_3$ vanish and the third is nonnegative, then $a=b=c=0$. In particular a limit cell $k$ with $\{0,2,3\}\subseteq m_k$ and $p_{k,1}=0$ does not have two of the coordinates $X_{k,0},X_{k,2},X_{k,3}$ equal to zero and the third nonnegative.
\end{lemma}

\begin{proof}
$H_0=0$ means $b=\frac73c$; $H_2=0$ means $a\,(7+2c)=3c$; $H_3=0$ means $a\,(5+2b)=4b$, and also $b\,(4-2a)=5a$ with $4-2a>0$. (i) With $b=\frac73c$ we get $a=4b/(5+2b)=28c/(15+14c)$, and
\[
H_2=3c-a\,(7+2c)=\frac{3c\,(15+14c)-28c\,(7+2c)}{15+14c}=-\frac{c\,(151+14c)}{15+14c}.
\]
(ii) With $a=3c/(7+2c)$ and $b=\frac73c$,
\[
H_3=a\,(5+2b)-4b=\frac{c\,(15+14c)}{7+2c}-\frac{28c}{3}=\frac{3c\,(15+14c)-28c\,(7+2c)}{3\,(7+2c)}=-\frac{c\,(151+14c)}{3\,(7+2c)}.
\]
(iii) With $a=3c/(7+2c)$ we get $4-2a=(28+2c)/(7+2c)$, so $b=5a/(4-2a)=15c/(28+2c)$ and
\[
H_0=3b-7c=\frac{45c-7c\,(28+2c)}{28+2c}=-\frac{c\,(151+14c)}{28+2c}.
\]
In each case the third polynomial is nonpositive and vanishes only for $c=0$, and then $a=b=0$ by the displayed formulas. For the last statement: by (C1) and (C2) the cell has $s=0$, $a\le1$, the equations $X_{k,i}=H_i$ for $i=0,2,3$ with the polynomials~\eqref{f2:w:eq:H023}, and odds that are not all zero.
\end{proof}

\begin{lemma}\label{f2:w:lem:succ}
Let $k$ be a limit cell with $m_k=\{0,3\}$ and $X_{k,3}>0$. Then a limit cell starts at $b_k$.
\end{lemma}

\begin{proof}
Write $t^n=t^n(k)$. For large $n$ the date $t^n$ has support $\{0,3\}$ by (C5), so $\omega_3(t^n)>0$, and by~\eqref{f2:w:eq:pairs} its next value has $Y_0(t^n+1)=-7\,\omega_3(t^n)<0$; moreover $Y_3(t^n+1)\to X_{k,3}>0$. Let $u_n$ be the next non-idle date after $t^n$; it exists by Lemma~\ref{f2:lem:hazard}. At an idle date the current value equals the next value, so $Y(u_n)=Y(t^n+1)$. Hence
\[
Y_0(u_n)<0\qquad\text{and}\qquad Y_3(u_n)\to X_{k,3}>0 .
\]
Suppose that player $3$ is not active at $u_n$. By Lemma~\ref{lem:alphabet} the support of $u_n$ is then $\{0,1\}$, $\{0,2\}$ or $\{0,1,2\}$. So player $0$ is active and $p_3(u_n)=0$, and by~\eqref{f2:eq:rows} and~\eqref{f2:eq:Q}
\[
Y_0(u_n)=Q_0=4p_1+p_2-3p_1p_2=p_1+p_2+3p_1\,(1-p_2)>0
\]
with the probabilities of date $u_n$, a contradiction. So player $3$ is active at $u_n$, and Lemma~\ref{f2:lem:onedate}\,(iii) gives $4h(u_n)\ge Y_3(u_n)$. Therefore $h(u_n)\ge\frac18X_{k,3}$ for all large $n$. Since $b_k<1$ by (L1), Lemma~\ref{f2:lem:lift}\,(ii) shows that a limit cell starts at $b_k$.
\end{proof}

\begin{lemma}\label{f2:w:lem:endpos1}
Let $k$ be a limit cell with
\[
X_{k,0}=0,\qquad X_{k,1}>0,\qquad X_{k,2}\ge0,\qquad X_{k,3}\ge0,\qquad X_{k,2}\,X_{k,3}=0 .
\]
Then $m_k=\{0,3\}$, $X_{k,2}=0<X_{k,3}$, and a limit cell starts at $b_k$.
\end{lemma}

\begin{proof}
By (C4), $1\notin m_k$. The sets of Lemma~\ref{lem:alphabet} without player $1$ are $\{0,2\}$, $\{0,3\}$ and $\{0,2,3\}$; in all of them $s=0$.

If $m_k=\{0,2\}$, then $c=0$, and~\eqref{f2:w:eq:pairs} gives $3b=X_{k,0}=0$ and $-7a=X_{k,2}\ge0$. So all odds are zero, against (C2).

If $m_k=\{0,2,3\}$, then $X_{k,0}=0$, one of $X_{k,2}$, $X_{k,3}$ is zero and the other is nonnegative. This is excluded by Lemma~\ref{f2:w:lem:elim}.

So $m_k=\{0,3\}$. Then $b=0$, and~\eqref{f2:w:eq:pairs} gives $-7c=X_{k,0}=0$, hence $a>0$ by (C2), and $X_{k,3}=5a>0$. So $X_{k,2}=0$, and a limit cell starts at $b_k$ by Lemma~\ref{f2:w:lem:succ}.
\end{proof}

\begin{lemma}\label{f2:w:lem:endzero1}
Let $k$ be a limit cell with $X_{k,1}=0$ such that one of the coordinates $X_{k,0}$, $X_{k,2}$, $X_{k,3}$ is positive and the other two are zero. Then $X_{k,3}>0$, $m_k=\{0,3\}$, and a limit cell starts at $b_k$. In particular there is no limit cell with $X_k=(v_0,0,0,0)$, $v_0>0$, and none with $X_k=(0,0,v_2,0)$, $v_2>0$.
\end{lemma}

\begin{proof}
We go through the nine sets of Lemma~\ref{lem:alphabet}; $m_k$ is one of them. We use (C1) and (C2) throughout: equations for the players of the mark, inequalities for the others, $X_k\ge0$, $a,s\le1$, $sb=0$, and not all odds are zero.

\emph{$m_k=\{0,1\}$.} Here $b=c=0$. By~\eqref{f2:w:eq:pairs}, $-2a=X_{k,1}=0$, so $s>0$ and $X_{k,0}=5s>0$. Then $X_{k,3}=0$; but player $3$ requires $X_{k,3}\ge H_3=5a+3s-4as=3s>0$.

\emph{$m_k=\{1,3\}$.} Here $a=b=0$. By~\eqref{f2:w:eq:pairs}, $-5c=X_{k,1}=0$, so $s>0$ and $X_{k,3}=3s>0$. Then $X_{k,0}=0$; but player $0$ requires $X_{k,0}\ge H_0=5s-7c+6sc=5s>0$.

\emph{$m_k=\{0,1,3\}$.} Here $b=0$, and $X_{k,1}=H_1=-2a-5c-ac=0$ gives $a=c=0$. Then $s>0$, and $X_{k,0}=H_0=5s$ and $X_{k,3}=H_3=3s$ are both positive.

\emph{$m_k=\{1,2,3\}$.} Here $a=0$. Then $X_{k,1}=H_1=-c\,(5+6b)=0$ gives $c=0$; $X_{k,2}=H_2=-6s\ge0$ gives $s=0$; and $X_{k,3}=H_3=-4b\ge0$ gives $b=0$. All odds are zero.

\emph{$m_k=\{0,2,3\}$.} Two of $X_{k,0},X_{k,2},X_{k,3}$ are zero and the third is positive, against Lemma~\ref{f2:w:lem:elim}.

\emph{$m_k=\{0,1,2,3\}$.} If $s=0$, Lemma~\ref{f2:w:lem:elim} applies as before. If $s>0$, then $b=0$, and $X_{k,1}=H_1=-2a-5c-ac=0$ gives $a=c=0$; then $X_{k,2}=H_2=-6s<0$.

\emph{$m_k=\{0,3\}$.} Here $s=b=0$. By~\eqref{f2:w:eq:pairs}, $-7c=X_{k,0}\ge0$ gives $c=0$, so $a>0$ and $X_{k,3}=5a>0$. This is the case of the statement, and a limit cell starts at $b_k$ by Lemma~\ref{f2:w:lem:succ}.

\emph{$m_k=\{0,2\}$ or $\{0,1,2\}$.} Here $c=0$, and $X_{k,2}=H_2=-7a-6s+as\le-7a-5s$, because $as\le s$. With $X_{k,2}\ge0$ this gives $a=s=0$. So $b>0$: player $2$ is the only active player of the cell, $X_{k,0}=H_0=3b>0$, and therefore $X_k=(3b,0,0,0)$. We show that this is impossible, which completes the proof. With $a=s=c=0$ the polynomials~\eqref{f2:eq:B} are $B_0=-2b$, $B_1=-b$, $B_2=0$, $B_3=b$, and $D_0=D_1=D_3=1+b$, $D_2=1$. By (C1),
\[
Y_k=\Bigl(\frac{3b-2b}{1+b},\ \frac{-b}{1+b},\ 0,\ \frac{b}{1+b}\Bigr)=(r,-r,0,r),\qquad r=p_{k,2}\in\bigl(0,\tfrac47\bigr],
\]
the bound on $r$ being $b\le\frac43$. Since $Y_{k,1}=-r<0$, Lemma~\ref{f2:lem:lift}\,(i) applies: along a subsequence, the last non-idle dates before the dates $t^n(k)$ have probability vectors, next values and current values that converge to a stage $(p',X',Y')$ with
\[
X'=Y_k=(r,-r,0,r),\qquad h(p')>0,\qquad p'_1p'_2=0,
\]
and $Y'$ is the limit of the values $Y(u_n)$ of these dates $u_n$, which lie outside $K^*$ by (L6). Being limits of probabilities and values of dates of equilibria, $p'$ and $Y'$ satisfy $p'_0,p'_1\le\frac12$, $p'_2,p'_3\le\frac47$ (Lemma~\ref{lem:caps}) and $Y'\in\mathcal B$ (Lemma~\ref{f2:lem:box}). So Lemma~\ref{f2:lem:strict} applies to the stage $(p',X',Y')$: there is $\epsilon>0$ such that every vector of $\mathcal B$ at distance less than $\epsilon$ from $Y'$ lies in $K^*$. For large $n$ the vector $Y(u_n)$ is such a vector, by Lemma~\ref{f2:lem:box}. So $Y(u_n)\in K^*$, a contradiction.
\end{proof}

\begin{proposition}\label{f2:prop:nonzero}
Let $x\in(0,1)$ with $V(x)\ne0$. Then
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $x$ is not a left accumulation point;
\item if a limit cell ends at $x$, then $x$ is not a right accumulation point.
\end{enumerate}
Consequently no $x\in(0,1)$ with $V(x)\ne0$ is an accumulation point.
\end{proposition}

\begin{proof}
The last sentence follows from (a) and (b): if $x$ is a right accumulation point, it is not a left one by (a), so by Lemma~\ref{f2:lem:acc}\,(ii) and~(i) a limit cell ends at $x$, against (b).

Let $x$ be an accumulation point with $V(x)\ne0$. By Lemma~\ref{f2:lem:acc}\,(iii), $V(x)\ge0$, and $Z=Z(x)$ has at least two players and contains one of the nine sets of Lemma~\ref{lem:alphabet}; and $Z\ne J$. Of the six sets of two players, $\{1,2\}$ and $\{2,3\}$ are not among the nine sets. So $Z$ is one of
\[
\{0,1\},\quad\{1,3\},\quad\{0,2\},\quad\{0,3\},\quad\{1,2,3\},\quad\{0,2,3\},\quad\{0,1,3\},\quad\{0,1,2\},
\]
that is, $V(x)$ has exactly two zero coordinates, in one of four positions, or exactly one positive coordinate. We treat the eight cases in this order. In each case we show that $x$ is not a left accumulation point, and that $x$ is not a right accumulation point at which a limit cell ends. In the proofs of (a), $U=(x-\delta,x)$ is the window of Lemma~\ref{f2:lem:acc}\,(iii) for an $\varepsilon$ chosen in each case, so that the cells of $U$ satisfy~\eqref{f2:w:eq:window}. In the proofs of (b), $k$ is a limit cell that ends at $x$, so that $X_k=V(x)$ by (C3).

\medskip\noindent\emph{Case $Z=\{0,1\}$: $V(x)=(0,0,v_2,v_3)$ with $v_2,v_3>0$.} Let $x$ be a left or a right accumulation point, and apply Lemma~\ref{f2:lem:acc}\,(iii) on that side with $\varepsilon=\min\{\frac17,\frac16v_2,\frac12v_3\}$. A limit cell $k$ that meets the interval obtained has $m_k\subseteq\{0,1\}$, hence $m_k=\{0,1\}$, and
\[
p_{k,0}\le h(p_k)<\tfrac17,\qquad Y_{k,3}>v_3-\varepsilon>0,\qquad Y_{k,2}>v_2-\varepsilon\ge5\varepsilon>4p_{k,0}.
\]
This contradicts Lemma~\ref{f2:w:lem:late}\,(i). So $x$ is not an accumulation point.

\medskip\noindent\emph{Case $Z=\{1,3\}$: $V(x)=(v_0,0,v_2,0)$ with $v_0,v_2>0$.} In the same way, with $\varepsilon=\min\{\frac27,\frac12v_0,\frac14v_2\}$, a limit cell $k$ close to $x$ on the side in question has $m_k=\{1,3\}$, $p_{k,3}<\frac27$, $Y_{k,0}>v_0-\varepsilon>0$ and $Y_{k,2}>v_2-\varepsilon\ge3\varepsilon>2p_{k,3}$. This contradicts Lemma~\ref{f2:w:lem:late}\,(ii).

\medskip\noindent\emph{Case $Z=\{0,2\}$: $V(x)=(0,v_1,0,v_3)$ with $v_1,v_3>0$.}
(a) Suppose that $x$ is a left accumulation point, and let $U$ be the window for $\varepsilon=1$. Every cell $k$ of $U$ has $m_k=\{0,2\}$, and by~\eqref{f2:w:eq:pairs} $V_0$ goes from $Y_{k,0}=p_2=b/(1+b)\ge0$ at $a_k$ to $X_{k,0}=3b\ge Y_{k,0}$ at $b_k$. By~\eqref{f2:w:eq:mono} for $g=V_0$, $Y_{k,0}\le0$. Hence $b=0$ in every cell of $U$, and player $0$ is the only active player. By (C3), $W_2'=-3$ on every cell of $U$, so~\eqref{f2:w:eq:mono} for $g=-W_2$ gives $W_2\ge0$ at $a_k$. But $W_2(a_k)=(1-a_k)Y_{k,2}=-4(1-a_k)p_{k,0}<0$ by~\eqref{f2:w:eq:pairs}. This is a contradiction.

(b) The cell $k$ that ends at $x$ has $X_k=(0,v_1,0,v_3)$. By Lemma~\ref{f2:w:lem:endpos1} a limit cell starts at $x$, and by Lemma~\ref{f2:lem:acc}\,(i) $x$ is not a right accumulation point.

\medskip\noindent\emph{Case $Z=\{0,3\}$: $V(x)=(0,v_1,v_2,0)$ with $v_1,v_2>0$.}
(a) Let $U$ be the window for $\varepsilon=1$. Every cell $k$ of $U$ has $m_k=\{0,3\}$, and by~\eqref{f2:w:eq:pairs} $V_3$ goes from $Y_{k,3}=4p_0=4a/(1+a)\ge0$ to $X_{k,3}=5a\ge Y_{k,3}$. By~\eqref{f2:w:eq:mono} for $g=V_3$, $a=0$ in every cell of $U$, and player $3$ is the only active player. By (C3), $W_0'=-3$ on every cell of $U$, so~\eqref{f2:w:eq:mono} for $g=-W_0$ gives $W_0(a_k)\ge0$. But $W_0(a_k)=-4(1-a_k)p_{k,3}<0$.

(b) A limit cell that ends at $x$ has $X_k=(0,v_1,v_2,0)$ with $X_{k,2}X_{k,3}=0$ and $X_{k,2}>0$, against Lemma~\ref{f2:w:lem:endpos1}. So no limit cell ends at $x$.

\medskip\noindent\emph{Case $Z=\{1,2,3\}$: $V(x)=(v_0,0,0,0)$ with $v_0>0$.}
(a) Let $U$ be the window for $\varepsilon=1$. Every cell $k$ of $U$ has $m_k=\{1,3\}$ or $m_k=\{1,2,3\}$, so $a=0$. Also $b=0$: for $m_k=\{1,2,3\}$ the reduced mark of Corollary~\ref{f2:cor:reduce} is $\{1,3\}$, and it contains every player with positive probability. With $p_0=p_2=0$ and $a=b=0$, (C1), \eqref{f2:eq:Q} and~\eqref{f2:eq:H} give for both marks
\[
Y_{k,1}=-2p_3,\qquad Y_{k,3}=p_1=\frac{s}{1+s},\qquad X_{k,3}=3s\ \ge\ Y_{k,3}\ \ge\ 0 .
\]
By~\eqref{f2:w:eq:mono} for $g=V_3$, $s=0$ in every cell of $U$, and player $3$ is the only active player. By (C3), $W_1'=-3$ on every cell of $U$, so~\eqref{f2:w:eq:mono} for $g=-W_1$ gives $W_1(a_k)\ge0$. But $W_1(a_k)=-2(1-a_k)p_{k,3}<0$.

(b) By Lemma~\ref{f2:w:lem:endzero1} no limit cell ends at $x$.

\medskip\noindent\emph{Case $Z=\{0,2,3\}$: $V(x)=(0,v_1,0,0)$ with $v_1>0$.}
(a) Let $U$ be the window for $\varepsilon=\frac1{26}$. Every cell $k$ of $U$ has $m_k=\{0,2\}$, $\{0,3\}$ or $\{0,2,3\}$, so $s=0$; and $p_{k,i}<\frac1{26}$ gives
\[
0\le a,\,b,\,c\le\tfrac1{25}.
\]

\emph{Step 1.} Let $\ell(v)=-v_0-v_2-\frac{21}{10}v_3$. For a stage with $s=0$ we have $F=(1-h)\sum_Sr(S)\prod_{j\in S}\omega_j$, the sum over the nonempty subsets $S$ of $\{0,2,3\}$, and by Table~\ref{tab:game}
\[
\ell(F)=(1-h)\,\sigma,\qquad \sigma=-\tfrac{9}{10}a-\tfrac1{10}b+3ab-\tfrac{17}{5}ac+\tfrac{23}{10}bc-\tfrac{26}{5}abc .
\]
Since
\[
\sigma+\tfrac{39}{50}a+\tfrac1{125}b=-3a\bigl(\tfrac1{25}-b\bigr)-\tfrac{23}{10}b\bigl(\tfrac1{25}-c\bigr)-\tfrac{17}{5}ac-\tfrac{26}{5}abc\ \le\ 0,
\]
we have $\sigma\le0$ on every cell of $U$, and the derivative $-\ell(F(p_k))/h(p_k)$ of $\ell(W)$ is nonnegative there. As $\ell(V(x))=0$, \eqref{f2:w:eq:mono} for $g=\ell(W)$ gives
\begin{equation}\label{f2:w:eq:ell}
\ell(Y_k)\le0\qquad\text{and}\qquad\ell(X_k)\le0\qquad\text{for every cell $k$ of $U$.}
\end{equation}

\emph{Step 2: $V_0\le0$ on $U$.} We show that the positive part of $V_0$ does not decrease along a cell of $U$. For $m_k=\{0,2\}$, $X_{k,0}=3b\ge b/(1+b)=Y_{k,0}\ge0$ by~\eqref{f2:w:eq:pairs}. For $m_k=\{0,3\}$, $Y_{k,0}=-4p_3\le0$, so the positive part of $V_0$ is zero at $a_k$. Let $m_k=\{0,2,3\}$; if $Y_{k,0}\le0$ there is nothing to prove, so let $Y_{k,0}>0$. By (C1), $D_0Y_{k,0}=A_0=b-4c+4bc$, with $D_0=(1+b)(1+c)\ge1$. So $b\,(1+4c)>4c$, and by~\eqref{f2:w:eq:H023} and $c\le\frac1{25}$
\[
X_{k,0}-A_0=(2-4c)\,b-3c\ \ge\ \frac{(2-4c)\,4c}{1+4c}-3c=\frac{c\,(5-28c)}{1+4c}\ \ge\ 0 .
\]
Hence $X_{k,0}\ge D_0Y_{k,0}\ge Y_{k,0}$. By~\eqref{f2:w:eq:mono} for the positive part of $V_0$, $Y_{k,0}\le0$ on every cell of $U$. In particular a cell with $m_k=\{0,2\}$ has $b=0$ and $a>0$.

\emph{Step 3: $V_3$ does not decrease along a cell of $U$, and $Y_{k,3}>0$ unless $m_k=\{0,3\}$ and $a=0$.} For $m_k=\{0,3\}$, $X_{k,3}=5a\ge4a/(1+a)=Y_{k,3}\ge0$ by~\eqref{f2:w:eq:pairs}, and $Y_{k,3}>0$ if $a>0$. For $m_k=\{0,2\}$ we have $b=c=0<a$ by Step~2; player $3$ is not in the mark, and by (C1) and~\eqref{f2:eq:Q}, \eqref{f2:eq:B}
\[
Y_{k,3}\ge Q_3=4p_0>0,\qquad X_{k,3}=D_3Y_{k,3}-B_3=(1+a)\,Y_{k,3}+a>Y_{k,3}.
\]
For $m_k=\{0,2,3\}$, \eqref{f2:w:eq:ell} and~\eqref{f2:w:eq:H023} give
\[
0\ \ge\ \ell(X_k)=-\tfrac72a+\tfrac{27}{5}b+4c+2ac-\tfrac{21}{5}ab,\qquad\text{that is,}\qquad
\bigl(\tfrac72+\tfrac{21}{5}b-2c\bigr)\,a\ \ge\ \tfrac{27}{5}b+4c .
\]
The coefficient of $a$ lies between $\frac72-\frac2{25}>0$ and $\frac72+\frac{21}{125}<\frac{27}{5}$. If $a=0$, then $b=c=0$, against (C2). So $a>0$, and $\frac{27}{5}a>\frac{27}{5}b$, that is, $a>b$. By (C1), $D_3Y_{k,3}=A_3=4a-3b+2ab>a>0$ and $X_{k,3}-A_3=H_3-A_3=a-b>0$, with $D_3=(1+a)(1+b)\ge1$. Hence $X_{k,3}>D_3Y_{k,3}\ge Y_{k,3}>0$.

\emph{Conclusion.} By Step~3 and~\eqref{f2:w:eq:mono} for $g=V_3$, $Y_{k,3}\le0$ on every cell of $U$. So every cell of $U$ has $m_k=\{0,3\}$ and $a=0$: player $3$ is the only active player. As in the case $Z=\{0,3\}$, $W_0'=-3$ on every cell of $U$, so $W_0(a_k)\ge0$ by~\eqref{f2:w:eq:mono}, while $W_0(a_k)=-4(1-a_k)p_{k,3}<0$. This is a contradiction.

(b) A limit cell that ends at $x$ has $X_k=(0,v_1,0,0)$, against Lemma~\ref{f2:w:lem:endpos1}, which requires $X_{k,3}>0$. So no limit cell ends at $x$.

\medskip\noindent\emph{Case $Z=\{0,1,3\}$: $V(x)=(0,0,v_2,0)$ with $v_2>0$.}
(a) Let $U$ be the window for $\varepsilon=1$. Every cell $k$ of $U$ has $m_k=\{0,1\}$, $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$, so $b=0$. For $b=0$, \eqref{f2:eq:A} and~\eqref{f2:eq:B} give $A_3=4a\,(1-s)+s\ge0$ and $B_3=-a-2s$. By (C1), for player $3$, in the mark or not,
\[
Y_{k,3}\ge Q_3=\frac{A_3}{D_3}\ge0,\qquad X_{k,3}=D_3Y_{k,3}-B_3\ \ge\ Y_{k,3}+a+2s .
\]
By~\eqref{f2:w:eq:mono} for $g=V_3$, $Y_{k,3}\le0$ and $X_{k,3}\le0$ on every cell of $U$. So $Y_{k,3}=0$ and $a=s=0$: player $3$ is the only active player, $3\in m_k$, and $m_k$ contains player $0$ or player $1$ as a ghost. By (C1) and~\eqref{f2:eq:Q}, $Y_{k,0}=Q_0=-4p_3<0$ if $0\in m_k$, and $Y_{k,1}=Q_1=-2p_3<0$ if $1\in m_k$. By (C3), $W_0'=W_1'=-3$ on every cell of $U$, and $V_0(x)=V_1(x)=0$. So~\eqref{f2:w:eq:mono} for $g=-W_0$ and for $g=-W_1$ gives $Y_{k,0}\ge0$ and $Y_{k,1}\ge0$ on every cell of $U$. This is a contradiction.

(b) By Lemma~\ref{f2:w:lem:endzero1} no limit cell ends at $x$.

\medskip\noindent\emph{Case $Z=\{0,1,2\}$: $V(x)=(0,0,0,v_3)$ with $v_3>0$.}
(a) Let $U$ be the window for $\varepsilon=\min\{\frac17,\frac12v_3\}$. Every cell $k$ of $U$ has $m_k=\{0,1\}$, $\{0,2\}$ or $\{0,1,2\}$, so $c=0$ and $0\in m_k$. For $c=0$ and $sb=0$, \eqref{f2:eq:A} and~\eqref{f2:eq:H} give $A_0=4s+b$ and $H_0=5s+3b$, so by (C1)
\[
Y_{k,0}=\frac{4s+b}{D_0}\ge0,\qquad X_{k,0}=5s+3b\ \ge\ 4s+b=D_0Y_{k,0}\ \ge\ Y_{k,0} .
\]
By~\eqref{f2:w:eq:mono} for $g=V_0$, $Y_{k,0}\le0$. So $s=b=0$ in every cell of $U$: player $0$ is the only active player. By (C3), $W_1'=2$ and $W_2'=-3$ on every cell of $U$. By~\eqref{f2:w:eq:mono} for $g=-W_2$, $Y_{k,2}\ge0$. If $2\in m_k$, then $Y_{k,2}=Q_2=-4p_0<0$ by (C1) and~\eqref{f2:eq:Q}. Hence every cell of $U$ has $m_k=\{0,1\}$, and $Y_{k,1}=-4p_{k,0}$ by~\eqref{f2:w:eq:pairs}. The function $2W_2+3W_1$ has derivative zero on every cell of $U$ and vanishes at $x$. By~\eqref{f2:w:eq:mono} for $g=2W_2+3W_1$ and for $g=-(2W_2+3W_1)$, it vanishes at $a_k$. So, for every cell $k$ of $U$,
\[
Y_{k,2}=-\tfrac32Y_{k,1}=6p_{k,0}>4p_{k,0},\qquad p_{k,0}\le h(p_k)<\tfrac17,\qquad Y_{k,3}>v_3-\varepsilon>0 .
\]
This contradicts Lemma~\ref{f2:w:lem:late}\,(i).

(b) The cell $k$ that ends at $x$ has $X_k=(0,0,0,v_3)$. By Lemma~\ref{f2:w:lem:endzero1} a limit cell starts at $x$, and by Lemma~\ref{f2:lem:acc}\,(i) $x$ is not a right accumulation point.
\end{proof}

In the cases $Z=\{0,3\}$, $\{1,2,3\}$, $\{0,2,3\}$ and $\{0,1,3\}$ the proof of (b) shows more than is stated: no limit cell ends at $x$, whether or not $x$ is a right accumulation point. For $V(x)=(v_0,0,0,0)$ with $v_0>0$ this is the statement of Lemma~\ref{f2:w:lem:endzero1} that will be used again in Section~\ref{f2:sec:zero}.

\subsection{Accumulation points with value zero}\label{f2:sec:zero}

We keep the clock limit of Section~\ref{f2:sec:walls} and treat the points $x\in(0,1)$ with $V(x)=0$. The results are Lemma~\ref{f2:lem:noabut} (no limit cell has an endpoint with value zero) and Proposition~\ref{f2:prop:zero} (such a point is not a left accumulation point). The proof of the proposition has three parts. Near a left accumulation point $x$ with $V(x)=0$ all limit cells have small odds, and $W_3\ge0$ (Lemmas~\ref{f2:z:lem:nbhd} and~\ref{f2:z:lem:w3}). A lemma about two stages (Lemma~\ref{f2:z:lem:cone}) shows that a positive value of player~$0$ together with a negative value of player~$2$ is passed on from a limit cell to the limit cell that starts where it ends, and that the value of player~$2$ does not come back towards zero; since a limit cell at which player~$2$ has a value below a negative constant has a width bounded below, this excludes, near $x$, every limit cell with reduced mark $\{0,2\}$ at which player~$2$ is active (Lemma~\ref{f2:z:lem:no02}). Finally a second passage to the limit, at the scale of the distance to $x$, shows that such limit cells exist near $x$ (Lemmas~\ref{f2:z:lem:scale} and~\ref{f2:z:lem:heavy}).

\paragraph{Stages with a reduced mark.} For a limit cell $k$ we write $M$ for its reduced mark $m'_k$ (Corollary~\ref{f2:cor:reduce}), which is one of the six sets
\[
\{0,1\},\quad\{0,2\},\quad\{0,3\},\quad\{1,3\},\quad\{0,1,3\},\quad\{0,2,3\},
\]
and, when the cell is fixed, $(p,X,Y)$ for its stage $(p_k,X_k,Y_k)$ and $(a,s,b,c)$ for the odds of $p$. By Corollary~\ref{f2:cor:reduce}, $(p,X,Y)$ is a stage with mark $M$. By Definition~\ref{f2:def:stage} and~\eqref{f2:eq:thresholds} this means:
\begin{equation}\label{f2:z:eq:stage}
\begin{gathered}
p_i=0\ \text{ for }i\notin M;\qquad Y_i=Q_i\ \text{ and }\ X_i=H_i\ \text{ for }i\in M;\\
Y_i\ge Q_i\ \text{ and }\ X_i\ge H_i\ \text{ for }i\notin M;\qquad D_iY_i=B_i+X_i\ \text{ for every player }i .
\end{gathered}
\end{equation}
A player $i\in M$ may have $p_i=0$, that is, be a ghost; the two equalities hold for it all the same. Putting the probabilities and the odds of the players outside $M$ equal to zero in~\eqref{f2:eq:Q} and~\eqref{f2:eq:H}, we get the current and next values of the players of $M$:
\begin{equation}\label{f2:z:eq:marks}
\begin{array}{ll}
M=\{0,1\}: & Y_0=4p_1,\quad Y_1=-4p_0;\qquad X_0=5s,\quad X_1=-2a;\\[2pt]
M=\{0,2\}: & Y_0=p_2,\quad Y_2=-4p_0;\qquad X_0=3b,\quad X_2=-7a;\\[2pt]
M=\{0,3\}: & Y_0=-4p_3,\quad Y_3=4p_0;\qquad X_0=-7c,\quad X_3=5a;\\[2pt]
M=\{1,3\}: & Y_1=-2p_3,\quad Y_3=p_1;\qquad X_1=-5c,\quad X_3=3s;\\[2pt]
M=\{0,1,3\}: & Y_0=4p_1-4p_3+4p_1p_3,\quad Y_1=-4p_0-2p_3+9p_0p_3,\quad Y_3=4p_0+p_1-9p_0p_1;\\
 & X_0=5s-7c+6sc,\quad X_1=-2a-(5+a)c,\quad X_3=(5-4s)a+3s;\\[2pt]
M=\{0,2,3\}: & Y_0=p_2-4p_3+7p_2p_3,\quad Y_2=-(4-p_3)p_0,\quad Y_3=4p_0-3p_2+p_0p_2;\\
 & X_0=3b-7c,\quad X_2=-7a+(3-2a)c,\quad X_3=5a-(4-2a)b .
\end{array}
\end{equation}
Besides~\eqref{f2:z:eq:stage} we use the following consequences of Proposition~\ref{f2:prop:limit}: by (L1), $h(p)=(b_k-a_k)/(1-a_k)>0$, so the odds of a limit cell are not all zero, and $p_i\le h(p)$; by (L2), $p_0\le\frac12$ and $p_1\le\frac12$, and Lemma~\ref{f2:lem:onedate} applies, so that $Y_i\ge-4h(p)$ for every player and $|Y_i|\le4h(p)$ for $i\in M$; by (L3), $V(a_k)=Y$, $V(b_k)=X$, and $W$ is affine on the cell with $W'=-F(p)/h(p)$. Everything that is said below about a limit cell is derived from these relations. In accordance with the warning after Corollary~\ref{f2:cor:reduce}, no fact that was proved for the dates of an equilibrium with a given support is applied to a limit cell on the strength of its reduced mark.

\begin{lemma}\label{f2:lem:noabut}
No limit cell ends at, and none starts at, a point $x\in(0,1)$ with $V(x)=0$.
\end{lemma}

\begin{proof}
Let $k$ be a limit cell with reduced mark $M$. Suppose first that it ends at $x$, so that $X=V(x)=0$. We show that all odds vanish, which contradicts $h(p)>0$. The odds of the players outside $M$ are zero. For the four marks with two players, the two next values of~\eqref{f2:z:eq:marks} are $(5s,-2a)$, $(3b,-7a)$, $(-7c,5a)$ and $(-5c,3s)$, and each pair vanishes only if both odds of the mark do. For $M=\{0,1,3\}$, $X_1=-2a-(5+a)c=0$ gives $a=c=0$, and then $X_0=5s=0$. For $M=\{0,2,3\}$, $X_0=0$ gives $b=\frac73c$, $X_2=0$ gives $a=3c/(7+2c)$, and then
\[
X_3=5a-(4-2a)b=\frac{15c}{7+2c}-\frac{28c}{3}+\frac{14c^2}{7+2c}=-\frac{c\,(151+14c)}{3\,(7+2c)} ,
\]
so that $X_3=0$ gives $c=0$, hence $a=b=0$.

Suppose now that the cell starts at $x$, so that $Y=V(x)=0$. We show that all probabilities vanish. For the four marks with two players, the two current values of~\eqref{f2:z:eq:marks} are $(4p_1,-4p_0)$, $(p_2,-4p_0)$, $(-4p_3,4p_0)$ and $(-2p_3,p_1)$. For $M=\{0,1,3\}$ consider $Y_3=4p_0+p_1-9p_0p_1$. For fixed $p_1$ it is affine in $p_0\in[0,\frac12]$, with the values $p_1$ at $p_0=0$ and $2-\frac72p_1\ge\frac14$ at $p_0=\frac12$; so it is positive if $p_1>0$, and it is equal to $4p_0$ if $p_1=0$. Hence $Y_3=0$ gives $p_0=p_1=0$, and then $Y_1=-2p_3=0$. For $M=\{0,2,3\}$, $Y_2=-(4-p_3)p_0=0$ gives $p_0=0$; then $Y_3=-3p_2=0$ gives $p_2=0$; and then $Y_0=-4p_3=0$.
\end{proof}

\begin{proposition}\label{f2:prop:zero}
No $x\in(0,1)$ with $V(x)=0$ is a left accumulation point.
\end{proposition}

The proof is given at the end of this subsection. From here to that proof, $x\in(0,1)$ is a left accumulation point with $V(x)=0$; the lemmas that follow describe what this would imply, and the last two of them contradict each other.

\paragraph{A neighbourhood with small odds.} We call an interval $[\ell,x)$ with $0<\ell<x$ a \emph{small left neighbourhood} of $x$ if $\ell$ is the left end of a limit cell, every limit cell that meets the open interval $(\ell,x)$ is contained in $[\ell,x)$, and all four odds of every such limit cell are at most $\frac1{1000}$. The limit cells contained in $[\ell,x)$ are called the \emph{cells of the neighbourhood}. For the odds $\omega_i$ and the probabilities $p_i$ of such a cell,
\begin{equation}\label{f2:z:eq:pw}
p_i\le\omega_i\le\tfrac1{1000},\qquad \omega_i=\frac{p_i}{1-p_i}\le\tfrac{1000}{999}\,p_i ,\qquad p_i=\frac{\omega_i}{1+\omega_i}\ge\tfrac{1000}{1001}\,\omega_i .
\end{equation}

\begin{lemma}\label{f2:z:lem:nbhd}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item There is a small left neighbourhood $[\ell,x)$ of $x$. If $[\ell,x)$ is one and $\ell'\in(\ell,x)$ is the left end of a limit cell, then $[\ell',x)$ is one; and there are such $\ell'$ arbitrarily close to $x$.
\item A small left neighbourhood has infinitely many cells; they cover $[\ell,x)$ up to a set of measure zero; and every cell $k$ of it has $h(p_k)\le(b_k-a_k)/(1-x)\le(x-\ell)/(1-x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\delta=\frac{1-x}{1001}$. Limit cells have disjoint interiors, so finitely many of them have width at least $\delta$. By Lemma~\ref{f2:lem:acc}\,(i), no limit cell ends at $x$ and none contains $x$ in its interior; hence a limit cell that meets $[0,x)$ has $b_k<x$. Let $\beta\in(0,x)$ be larger than the right ends of the finitely many limit cells of width at least $\delta$ that meet $[0,x)$. Since $x$ is a left accumulation point, infinitely many limit cells meet $(\beta,x)$; all but at most two of them have their left end in $(\beta,x)$, because at most one limit cell contains $\beta$ in its interior and at most one starts at $\beta$. Let $\ell$ be such a left end. A limit cell $k$ that meets $(\ell,x)$ does not contain $\ell$ in its interior, since $\ell$ is an endpoint of a limit cell; so $\ell\le a_k<b_k<x$. Its right end is larger than $\beta$, so its width is less than $\delta$, and by (L1)
\[
h(p_k)=\frac{b_k-a_k}{1-a_k}<\frac{\delta}{1-x}=\frac1{1001},
\]
so that $p_{k,i}\le\frac1{1001}$ and the odds of the cell are at most $\frac1{1000}$. The same argument shows that $[\ell',x)$ is a small left neighbourhood if $[\ell,x)$ is one and $\ell'\in(\ell,x)$ is a left end, and the choice of $\ell$ shows that left ends exist in every interval $(\beta',x)$.

(ii) Infinitely many limit cells meet $(\ell,x)$, and they are cells of the neighbourhood. By Proposition~\ref{f2:prop:dust}, almost every point of $(\ell,x)$ lies in a limit cell, which then meets $(\ell,x)$. The bound on $h(p_k)$ is (L1) with $a_k<x$.
\end{proof}

\paragraph{The sign of the derivative of $W$.} For a player $i$ let
\[
\Theta_i=B_i+\omega_iA_i=\sum_{\emptyset\ne S\subseteq J}r_i(S)\prod_{j\in S}\omega_j ,
\]
a polynomial in the odds; the second expression follows from the definitions of $A_i$ and $B_i$ after~\eqref{f2:eq:odds}, the sets $S$ that do not contain $i$ giving $B_i$ and those that contain $i$ giving $\omega_iA_i$. Dividing the definition of $F$ by $\prod_j(1-p_j)$ shows $F_i(p)=\Theta_i\prod_j(1-p_j)$. Hence, on a limit cell,
\begin{equation}\label{f2:z:eq:slope}
W_i'=-\frac{F_i(p)}{h(p)}=-\frac{\prod_j(1-p_j)}{h(p)}\,\Theta_i ,
\end{equation}
and $W_i$ is nonincreasing on the cell if and only if $\Theta_i\ge0$ at the odds of the cell. From~\eqref{f2:eq:A} and~\eqref{f2:eq:B},
\begin{equation}\label{f2:z:eq:theta}
\begin{aligned}
\Theta_2&=B_2=3a(1-s)+3s-(3+a)c+(2-a)sc && \text{if }b=0,\\
\Theta_2&=3a-3c-4ab-ac-3abc && \text{if }s=0,\\
\Theta_3&=-a+b+4ac-3bc+2abc=(b-a)(1-3c)+ac+2abc && \text{if }s=0.
\end{aligned}
\end{equation}

\begin{lemma}\label{f2:z:lem:barrier}
Let $[\ell,x)$ be a small left neighbourhood of $x$, let $i$ be a player and $\eta\ge0$. Suppose that $\Theta_i\ge0$ at the odds of every cell $k$ of the neighbourhood with $W_i(a_k)<-\eta$. Then $W_i\ge-\eta$ on $[\ell,x]$.
\end{lemma}

\begin{proof}
Suppose that $W_i(\tau_0)<-\eta$ for some $\tau_0\in[\ell,x)$, and let $\tau_1$ be the supremum of the $\tau\in[\tau_0,x]$ such that $W_i<-\eta$ on $[\tau_0,\tau]$. Then $\tau_1>\tau_0$ and $W_i<-\eta$ on $[\tau_0,\tau_1)$. Moreover $W_i(\tau_1)\ge-\eta$: if $\tau_1=x$ because $W_i(x)=0$, and if $\tau_1<x$ by the maximality of $\tau_1$. So $W_i(\tau_1)>W_i(\tau_0)$. On the other hand, by Lemma~\ref{f2:z:lem:nbhd}\,(ii) almost every $\tau\in(\tau_0,\tau_1)$ is an interior point of a cell $k$ of the neighbourhood, on which $W_i$ is affine. If its slope there were positive, we would have $W_i(a_k)\le W_i(\tau)<-\eta$, hence $\Theta_i\ge0$ by hypothesis and a slope $\le0$ by~\eqref{f2:z:eq:slope}. So $W_i'\le0$ almost everywhere on $(\tau_0,\tau_1)$, and since $W_i$ is Lipschitz, $W_i(\tau_1)\le W_i(\tau_0)$: a contradiction.
\end{proof}

\begin{lemma}\label{f2:z:lem:w3}
Let $[\ell,x)$ be a small left neighbourhood of $x$. Then $W_3\ge0$ on $[\ell,x]$. Consequently $Y_3\ge0$ and $X_3\ge0$ for every cell of the neighbourhood.
\end{lemma}

\begin{proof}
We apply Lemma~\ref{f2:z:lem:barrier} with $i=3$ and $\eta=0$. Let $k$ be a cell of the neighbourhood with $W_3(a_k)<0$, that is, $Y_3<0$. By~\eqref{f2:z:eq:stage}, $Y_3\ge Q_3$ whether or not $3\in M$. If $2\notin M$, then $p_2=0$ and $Q_3=4p_0+p_1-9p_0p_1=4p_0(1-\frac94p_1)+p_1\ge0$ by~\eqref{f2:eq:Q} and~\eqref{f2:z:eq:pw}, which is impossible. So $M$ is $\{0,2\}$ or $\{0,2,3\}$ and $s=0$. By~\eqref{f2:eq:odds} and~\eqref{f2:eq:A}, $D_3Q_3=A_3=4a-(3-2a)b$. Since $Q_3<0$ we get $(3-2a)b>4a$, hence $b>a$: if $a>0$ because $4/(3-2a)>1$, and if $a=0$ because $b>0$. Then $\Theta_3=(b-a)(1-3c)+ac+2abc>0$ by~\eqref{f2:z:eq:theta}. The consequence follows from $Y=V(a_k)=W(a_k)/(1-a_k)$ and $X=W(b_k)/(1-b_k)$.
\end{proof}

\paragraph{Two stages with a common value.} The next lemma is a statement about stages. It is written for stages, and not for limit cells or for dates, in order to make clear what it uses: the relations~\eqref{f2:z:eq:stage} of each of the two stages for its own mark, ghosts being allowed; the bound $\frac1{1000}$ on the odds; the sign of the two values of player~$3$; and the equality of the next value of the one stage and the current value of the other. This equality is all that two limit cells with a common endpoint have in common.

\begin{definition}\label{f2:z:def:small}
A \emph{small stage} is a stage $(p,X,Y)$ with $h(p)>0$ together with a mark $M$ of it such that $M$ is one of the six sets $\{0,1\}$, $\{0,2\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, $\{0,2,3\}$, all four odds are at most $\frac1{1000}$, and $Y_3\ge0$, $X_3\ge0$. A small stage $(p^+,X^+,Y^+)$ with mark $M^+$ \emph{follows} the small stage $(p,X,Y)$ with mark $M$ if $Y^+=X$. The odds of the second stage are then written $(a^+,s^+,b^+,c^+)$.
\end{definition}

A small stage satisfies~\eqref{f2:z:eq:stage}, \eqref{f2:z:eq:marks} and~\eqref{f2:z:eq:pw}. By Lemmas~\ref{f2:z:lem:nbhd} and~\ref{f2:z:lem:w3}, every cell of a small left neighbourhood of $x$, with its reduced mark, is a small stage; and if a cell of the neighbourhood starts where another one ends, its stage follows the stage of the other, by (L3). For odds $s,c\ge0$ let
\[
L(s,c)=\max\{3c-s,\,0\}+\max\bigl\{\tfrac{38}{5}c-3s,\,0\bigr\}.
\]

\begin{definition}\label{f2:z:def:good}
A small stage $(p,X,Y)$ with mark $M$ is \emph{good} if
\begin{enumerate}[label=\textup{(G\arabic*)},nosep,leftmargin=*]
\item $Y_0>0$ and $Y_2<0$;
\item if $M=\{0,1,3\}$ or $M=\{0,2,3\}$, then $-Y_1\le Y_3$;
\item if $M=\{1,3\}$, then $p_3\le\frac37p_1$ and $Y_0>L(s,c)$.
\end{enumerate}
\end{definition}

The number $L(s,c)$ bounds what the value of player~$0$ can lose along consecutive stages with mark $\{1,3\}$, as the proof will show. We shall use the following remark: if $p_1>0$ and $p_3\le\vartheta p_1$ with $\vartheta\le1$, then
\begin{equation}\label{f2:z:eq:ratio}
c=\frac{p_3}{p_1}\cdot\frac{1-p_1}{1-p_3}\,s\le\vartheta s .
\end{equation}

\begin{lemma}\label{f2:z:lem:cone}
Let $(p,X,Y)$ with mark $M$ be a good small stage.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $M\ne\{0,3\}$, $X_0>0$ and $X_2\le Y_2<0$. Moreover:
\begin{itemize}[nosep]
\item if $M=\{0,2\}$, then $a>0$, $b>0$, $X_0=3b$, $X_2=-7a$, $-X_1\le2a$ and $X_3\ge5a-4b+2ab$;
\item if $M=\{0,1\}$, then $s>0$ and $-X_1\le\frac56X_3$;
\item if $M=\{0,1,3\}$, then $s>0$, $c\le\frac12s$, $X_0\ge\frac32s$ and $-X_1\le\frac56X_3$;
\item if $M=\{1,3\}$, then $s>0$, $c\le\frac37s$, $X_0>\max\{\frac{38}{5}c-3s,0\}$ and $-X_1\le\frac56X_3$;
\item if $M=\{0,2,3\}$, then $a>0$, $b>0$ and $-X_1\le\frac23X_3$.
\end{itemize}
\item Every small stage that follows $(p,X,Y)$ is good. In particular its mark is not $\{0,3\}$, and its current value satisfies $Y_2^+\le Y_2$.
\end{enumerate}
\end{lemma}

In the five cases of~(a) the only players of $M$ that can be ghosts are player~$0$ for $M=\{0,1\}$ and $M=\{0,1,3\}$, and player~$3$ for $M=\{1,3\}$, $\{0,1,3\}$ and $\{0,2,3\}$; the proof covers these cases, because it uses the equalities of~\eqref{f2:z:eq:marks} for all players of $M$ and no positivity other than the ones stated. The other ghosts are excluded by the definition: a small stage with mark $\{0,1\}$, $\{1,3\}$ or $\{0,1,3\}$ and $s=0$ is not good, and neither is a small stage with mark $\{0,2\}$ or $\{0,2,3\}$ and $a=0$ or $b=0$. The small stages with mark $\{0,2\}$ and $a=0<b$, in which player~$2$ is active alone and player~$0$ is a ghost, are treated separately in Lemma~\ref{f2:z:lem:no02}.

\begin{proof}
(a) We go through the six marks. In each case $D_2\ge1$, and $Y_2<0$ by (G1).

\emph{$M=\{0,3\}$.} Then $Y_0=-4p_3\le0$ by~\eqref{f2:z:eq:marks}, against (G1). So this mark does not occur.

\emph{$M=\{0,2\}$.} By~\eqref{f2:z:eq:marks} and (G1), $Y_0=p_2>0$ and $Y_2=-4p_0<0$, so $a>0$ and $b>0$. Further $X_0=3b>0$ and $X_2=-7a\le-4p_0=Y_2$, because $a\ge p_0$. Players $1$ and $3$ are not in $M$; by~\eqref{f2:z:eq:stage} and~\eqref{f2:eq:H} with $s=c=0$, $X_1\ge H_1=-2a(1-b)\ge-2a$ and $X_3\ge H_3=5a-4b+2ab$.

\emph{$M=\{0,1\}$.} Here $Y_0=4p_1>0$, so $s>0$, and $X_0=5s>0$. Player~$2$ is not in $M$, and $D_2Y_2=B_2+X_2$ with $B_2=3a(1-s)+3s\ge0$ by~\eqref{f2:z:eq:theta}; hence $X_2=D_2Y_2-B_2\le D_2Y_2\le Y_2$. Finally $-X_1=2a$ and $X_3\ge H_3=(5-4s)a+3s$, and $\frac56(5-4s)\ge2$, so $-X_1\le\frac56X_3$.

\emph{$M=\{0,1,3\}$.} By~\eqref{f2:z:eq:marks}, condition (G2) reads $4p_0+2p_3-9p_0p_3\le4p_0+p_1-9p_0p_1$, that is,
\[
(2-9p_0)\,p_3\le(1-9p_0)\,p_1 .
\]
If $p_1=0$, this gives $p_3=0$ and then $Y_0=4p_1-4p_3+4p_1p_3=0$, against (G1). So $s>0$, and $p_3\le\vartheta p_1$ with
\[
\vartheta=\frac{1-9p_0}{2-9p_0}=\frac{1-8a}{2-7a}\le\frac12 ,
\]
where we used $p_0=a/(1+a)$. By~\eqref{f2:z:eq:ratio}, $c\le\vartheta s\le\frac12s$. Hence $X_0=5s-7c+6sc\ge5s-\frac72s=\frac32s>0$. By~\eqref{f2:z:eq:theta},
\[
B_2\ \ge\ 3s-(3+a)c\ \ge\ 3s-\tfrac12(3+a)s=\tfrac12(3-a)s\ \ge\ 0,
\]
so that $X_2=D_2Y_2-B_2\le Y_2$ as before. Next, $(5+a)\vartheta\le\frac52$, because $5(2-7a)-2(5+a)(1-8a)=43a+16a^2\ge0$. Therefore
\[
-X_1=2a+(5+a)c\le2a+\tfrac52s\le\tfrac56(5-4s)a+\tfrac52s=\tfrac56X_3 .
\]

\emph{$M=\{1,3\}$.} By (G3), $p_3\le\frac37p_1$; since $h(p)>0$ this gives $p_1>0$, so $s>0$, and $c\le\frac37s$ by~\eqref{f2:z:eq:ratio}. Players $0$ and $2$ are not in $M$. For $a=b=0$, \eqref{f2:eq:B} gives $B_0=-s+3c-2sc$ and $B_2=3s-3c+2sc$, and $D_0=D_2=(1+s)(1+c)$. Hence, by~\eqref{f2:z:eq:stage},
\begin{equation}\label{f2:z:eq:x13}
X_0=(1+s)(1+c)\,Y_0+s-3c+2sc,\qquad X_2=(1+s)(1+c)\,Y_2-(3s-3c+2sc).
\end{equation}
Since $Y_0>0$, the first equation and (G3) give
\[
X_0\ \ge\ Y_0-\max\{3c-s,0\}\ >\ L(s,c)-\max\{3c-s,0\}=\max\bigl\{\tfrac{38}{5}c-3s,\,0\bigr\}\ \ge\ 0 .
\]
Since $c\le s$ and $Y_2<0$, the second gives $X_2\le Y_2$. Finally $-X_1=5c\le\frac{15}{7}s\le\frac56\cdot3s=\frac56X_3$.

\emph{$M=\{0,2,3\}$.} Here $s=0$. By (G1), $Y_2=-(4-p_3)p_0<0$, so $a>0$; and $Y_0=p_2(1+7p_3)-4p_3>0$, so $b>0$. Since $X_3=5a-(4-2a)b\ge0$ for a small stage,
\begin{equation}\label{f2:z:eq:ba}
b\le\frac{5a}{4-2a}\le\tfrac{2500}{1999}\,a .
\end{equation}
By~\eqref{f2:eq:odds} and~\eqref{f2:eq:A}, $D_0Y_0=A_0=b-4c+4bc$, and $Y_0>0$ gives
\begin{equation}\label{f2:z:eq:cb}
c<\frac{b}{4(1-b)}\le\tfrac{250}{999}\,b .
\end{equation}
Hence $X_0=3b-7c>\bigl(3-\frac{1750}{999}\bigr)b>0$. By~\eqref{f2:z:eq:ba} and~\eqref{f2:z:eq:cb}, $c<a$, and therefore
\[
X_2-Y_2=-7a+(3-2a)c+(4-p_3)p_0\le-7a+3c+4a=-3(a-c)<0 .
\]
Player~$1$ is not in $M$, so $D_1Y_1=B_1+X_1$ by~\eqref{f2:z:eq:stage}. By (G2), $-Y_1\le Y_3$; and $Y_3=Q_3=A_3/D_3$ with $A_3=4a-3b+2ab$, while $D_1=(1+c)D_3$ because $s=0$. Hence
\[
-X_1=D_1(-Y_1)+B_1\ \le\ (1+c)A_3+B_1 ,\qquad B_1=-2a-b+3c+ab+4ac+2bc+4abc,
\]
and a direct computation with $X_3=5a-4b+2ab$ gives
\[
-X_1-\tfrac23X_3\ \le\ \Psi:=-\tfrac43a-\tfrac43b+\tfrac53ab+c\,(3+8a-b+6ab).
\]
The coefficient of $c$ is positive, so by~\eqref{f2:z:eq:cb} we may replace $c$ by $b/(4(1-b))$:
\[
12(1-b)\,\Psi\ \le\ b\,(-7+13b)+a\,(-16+60b-2b^2)\ <\ 0 .
\]
Thus $-X_1\le\frac23X_3$.

(b) Let $(p^+,X^+,Y^+)$ with mark $M^+$ be a small stage with $Y^+=X$. By (a), $Y_0^+=X_0>0$ and $Y_2^+=X_2\le Y_2<0$; this is (G1) for the second stage. By the first case of the proof of (a), which uses only (G1), $M^+\ne\{0,3\}$. For $M^+=\{0,1\}$ and $M^+=\{0,2\}$ nothing else is required. It remains to prove (G2) when $M^+$ is $\{0,1,3\}$ or $\{0,2,3\}$, and (G3) when $M^+=\{1,3\}$.

\emph{Condition (G2).} We have to show $-X_1\le X_3$. If $M\ne\{0,2\}$, this holds by (a), because $-X_1\le\frac56X_3$ and $X_3\ge0$. Let $M=\{0,2\}$, so that $a>0$, $b>0$, $-Y_2^+=7a$, $-X_1\le2a$ and $X_3\ge5a-4b+2ab$ by (a).

If $M^+=\{0,1,3\}$, then $p_2^+=0$, and~\eqref{f2:eq:Q} gives
\[
Y_2^+\ \ge\ Q_2=-\bigl(4p_0^++3p_1^+-5p_0^+p_1^+\bigr)+p_3^+\bigl(p_0^++7p_1^+-8p_0^+p_1^+\bigr)\ \ge\ -\bigl(4p_0^++3p_1^+-5p_0^+p_1^+\bigr),
\]
the factor of $p_3^+$ being $p_0^+(1-8p_1^+)+7p_1^+\ge0$; so that $7a\le4p_0^++3p_1^+-5p_0^+p_1^+$. Since $Y_3^+=4p_0^++p_1^+-9p_0^+p_1^+$,
\[
7\,Y_3^+-2\cdot7a\ \ge\ 7\bigl(4p_0^++p_1^+-9p_0^+p_1^+\bigr)-2\bigl(4p_0^++3p_1^+-5p_0^+p_1^+\bigr)=20p_0^++p_1^+-53p_0^+p_1^+\ \ge\ 0 .
\]
Hence $X_3=Y_3^+\ge2a\ge-X_1$.

If $M^+=\{0,2,3\}$, then by~\eqref{f2:z:eq:marks} and~\eqref{f2:z:eq:pw}
\[
7a=-Y_2^+=(4-p_3^+)\,p_0^+\ \ge\ \tfrac{3999}{1000}\cdot\tfrac{1000}{1001}\,a^+,\qquad 3b=Y_0^+=p_2^+-(4-7p_2^+)\,p_3^+\ \le\ p_2^+\ \le\ b^+,
\]
and $b^+\le\frac{2500}{1999}a^+$ as in~\eqref{f2:z:eq:ba}, because $X_3^+\ge0$. Together,
\[
b\ \le\ \tfrac13\cdot\tfrac{2500}{1999}\cdot\tfrac{7007}{3999}\,a\ <\ \tfrac34\,a ,
\]
and therefore $X_3\ge5a-4b+2ab>2a\ge-X_1$.

\emph{Condition (G3).} Let $M^+=\{1,3\}$. By~\eqref{f2:z:eq:marks} for the second stage,
\begin{equation}\label{f2:z:eq:entry13}
p_1^+=Y_3^+=X_3,\qquad p_3^+=-\tfrac12Y_1^+=-\tfrac12X_1,\qquad Y_0^+=X_0,\qquad a^+=b^+=0 .
\end{equation}
We have to show $p_3^+\le\frac37p_1^+$ and $X_0>L(s^+,c^+)$. In each of the four cases below we first obtain $p_3^+\le\vartheta p_1^+$ with some $\vartheta\le\frac37$; then $p_1^+>0$, because $h(p^+)>0$, and $c^+\le\vartheta s^+$ by~\eqref{f2:z:eq:ratio}. Note that $L(s^+,c^+)=0$ if $c^+\le\frac13s^+$, and that $L(s^+,c^+)=\max\{3c^+-s^+,0\}$ if $c^+\le\frac{15}{38}s^+$.

\emph{Case $M=\{0,2,3\}$.} By (a), $-X_1\le\frac23X_3$, that is, $p_3^+\le\frac13p_1^+$. Then $c^+\le\frac13s^+$ and $L(s^+,c^+)=0<X_0$.

\emph{Case $M=\{1,3\}$.} By~\eqref{f2:z:eq:entry13} and~\eqref{f2:z:eq:marks}, $p_1^+=3s$ and $p_3^+=\frac52c$. By (a), $c\le\frac37s$, so $p_3^+\le\frac5{14}p_1^+$, and $c^+\le\frac5{14}s^+\le\frac{15}{38}s^+$. Further $s^+\ge p_1^+=3s$ and $c^+=5c/(2-5c)\le\frac{1000}{399}c$, so that $3c^+-s^+\le\frac{3000}{399}c-3s\le\frac{38}{5}c-3s$. By (a),
\[
L(s^+,c^+)=\max\{3c^+-s^+,0\}\ \le\ \max\bigl\{\tfrac{38}{5}c-3s,\,0\bigr\}\ <\ X_0 .
\]

\emph{Case $M=\{0,1\}$ or $M=\{0,1,3\}$.} Put $c=0$ if $M=\{0,1\}$. By (a), \eqref{f2:z:eq:marks} and~\eqref{f2:z:eq:stage}, in both cases $s>0$, $c\le\frac12s$, $X_0\ge\frac32s$ (for $M=\{0,1\}$, $X_0=5s$), $-X_1=2a+(5+a)c$, $X_3\ge(5-4s)a+3s$ and $-X_1\le\frac56X_3$. The last inequality is $p_3^+\le\frac5{12}p_1^+$, and $\frac5{12}\le\frac37$. By~\eqref{f2:z:eq:pw},
\[
s^+\ \ge\ p_1^+\ \ge\ \tfrac{4996}{1000}\,a+3s,\qquad c^+\ \le\ \tfrac{1000}{999}\,p_3^+=\tfrac{1000}{999}\bigl(a+\tfrac12(5+a)c\bigr)\ \le\ \tfrac{1000}{999}\,a+\tfrac{5001}{1998}\,c .
\]
In $3c^+-s^+$ and in $\frac{38}{5}c^+-3s^+$ the resulting coefficients of $a$ are $\frac{3000}{999}-\frac{4996}{1000}<0$ and $\frac{7600}{999}-\frac{14988}{1000}<0$. Dropping these terms and using $c\le\frac12s$,
\[
3c^+-s^+\le\bigl(\tfrac32\cdot\tfrac{5001}{1998}-3\bigr)s\le\tfrac{19}{25}\,s,\qquad \tfrac{38}{5}c^+-3s^+\le\bigl(\tfrac{19}{5}\cdot\tfrac{5001}{1998}-9\bigr)s\le\tfrac{13}{25}\,s .
\]
Hence $L(s^+,c^+)\le\frac{32}{25}s<\frac32s\le X_0$.

\emph{Case $M=\{0,2\}$.} By (a) and~\eqref{f2:z:eq:entry13}, $X_0=3b$ with $b>0$, $p_3^+\le a$, $p_1^+\ge5a-4b+2ab$ and $-Y_2^+=7a$ with $a>0$. Player~$2$ is not in $M^+$, so $Y_2^+\ge Q_2=-3p_1^++7p_1^+p_3^+\ge-3p_1^+$ by~\eqref{f2:eq:Q}. Hence
\[
p_1^+\ \ge\ \tfrac73\,a\qquad\text{and}\qquad p_3^+\ \le\ a\ \le\ \tfrac37\,p_1^+ .
\]
If $b\le\frac12a$, then $p_1^+\ge5a-4b\ge3a$, so $p_3^+\le\frac13p_1^+$, $c^+\le\frac13s^+$ and $L(s^+,c^+)=0<X_0$. If $b>\frac12a$, we use $s^+\ge p_1^+\ge\frac73a$ and $c^+\le\frac{1000}{999}p_3^+\le\frac{1000}{999}a$:
\[
L(s^+,c^+)\ \le\ \bigl(\tfrac{3000}{999}-\tfrac73\bigr)a+\bigl(\tfrac{7600}{999}-7\bigr)a=\tfrac{1276}{999}\,a\ <\ \tfrac32\,a\ <\ 3b=X_0 .
\]
This completes the proof of (G3) and of the lemma.
\end{proof}

The proof of (b) treats every pair $(M,M^+)$ with $M$ one of the five marks $\{0,1\}$, $\{0,2\}$, $\{1,3\}$, $\{0,1,3\}$, $\{0,2,3\}$ and $M^+$ one of the six: $M^+=\{0,3\}$ is impossible; $M^+=\{0,1\}$ and $M^+=\{0,2\}$ need (G1) only; for $M^+=\{0,1,3\}$ and $M^+=\{0,2,3\}$ the four marks $M\ne\{0,2\}$ are covered by $-X_1\le\frac56X_3$ and the mark $M=\{0,2\}$ by the two computations under (G2); and for $M^+=\{1,3\}$ the five marks $M$ are covered by the four cases under (G3).

\begin{lemma}\label{f2:z:lem:nogood}
No cell of a small left neighbourhood of $x$ is good.
\end{lemma}

\begin{proof}
Let $[\ell,x)$ be the neighbourhood and suppose that one of its cells, $k_1$, is good; let $\mu=-Y_{k_1,2}>0$. We construct cells $k_1,k_2,\dots$ of the neighbourhood such that $k_{j+1}$ starts where $k_j$ ends, every $k_j$ is good, and $-Y_{k_j,2}\ge\mu$. Suppose that $k_j$ has been found, and let $y=b_{k_j}<x$. By Lemma~\ref{f2:z:lem:cone}\,(a), $V_2(y)=X_{k_j,2}\le Y_{k_j,2}\le-\mu<0$. By Lemma~\ref{f2:lem:pin}, a limit cell $k_{j+1}$ starts at $y$. It meets $(\ell,x)$, so it is a cell of the neighbourhood, and a small stage; its stage follows that of $k_j$, because $Y_{k_{j+1}}=V(y)=X_{k_j}$ by (L3). By Lemma~\ref{f2:z:lem:cone}\,(b) it is good, and $-Y_{k_{j+1},2}=-X_{k_j,2}\ge\mu$.

For every $j$, Lemma~\ref{f2:lem:onedate} gives $-4h(p_{k_j})\le Y_{k_j,2}\le-\mu$, so that $h(p_{k_j})\ge\frac14\mu$, and by (L1) the width of $k_j$ is $(1-a_{k_j})\,h(p_{k_j})\ge\frac14(1-x)\,\mu$. The cells $k_j$ are pairwise different, since their left ends increase, and they are contained in $[\ell,x)$ with disjoint interiors. This is impossible for infinitely many intervals of width at least $\frac14(1-x)\mu$.
\end{proof}

\begin{lemma}\label{f2:z:lem:no02}
Let $[\ell,x)$ be a small left neighbourhood of $x$. Then $p_2=0$ for every cell of the neighbourhood with reduced mark $\{0,2\}$.
\end{lemma}

\begin{proof}
Let $k$ be a cell of the neighbourhood with $M=\{0,2\}$ and $b>0$. By~\eqref{f2:z:eq:marks}, $Y_0=p_2>0$ and $Y_2=-4p_0$. If $a>0$, the cell is good, since (G2) and (G3) do not concern the mark $\{0,2\}$; this contradicts Lemma~\ref{f2:z:lem:nogood}. So $a=0$: player~$2$ is the only active player of the cell, and player~$0$ is a ghost. By~\eqref{f2:z:eq:marks}, \eqref{f2:z:eq:stage}, \eqref{f2:eq:H} and Lemma~\ref{f2:z:lem:w3},
\begin{equation}\label{f2:z:eq:only2}
X_0=3b>0,\qquad X_2=-7a=0,\qquad X_1\ge H_1=-2a(1-b)=0,\qquad X_3\ge0 .
\end{equation}
\emph{Claim.} If a limit cell $k^+$ starts at the right end $y=b_k$ of such a cell $k$, then $k^+$ is a cell of the neighbourhood with reduced mark $\{0,2\}$, $a^+=0$ and $p_2^+=3b\ge3p_2$.

To prove the claim, note first that $y<x$, that $k^+$ meets $(\ell,x)$ and is therefore a cell of the neighbourhood, and that $Y^+=V(y)=X$ is given by~\eqref{f2:z:eq:only2}. Let $M^+$ be the reduced mark of $k^+$.

If $M^+=\{0,3\}$, then $Y_0^+=-4p_3^+\le0$, against $Y_0^+=3b>0$.

If $M^+=\{0,2,3\}$, then $Y_2^+=-(4-p_3^+)p_0^+=0$ gives $p_0^+=0$; then $Y_3^+=-3p_2^+\ge0$ gives $p_2^+=0$; so $p_3^+>0$ and $Y_0^+=-4p_3^+<0$, a contradiction.

If $M^+=\{0,2\}$, then $Y_2^+=-4p_0^+=0$ gives $a^+=0$, and $p_2^+=Y_0^+=3b$. This is the conclusion of the claim.

Let $M^+$ be $\{0,1\}$, $\{1,3\}$ or $\{0,1,3\}$; we show that this is impossible. Player~$1$ is in $M^+$ and $Y_1^+=X_1\ge0$. By~\eqref{f2:z:eq:marks}, $-Y_1^+$ is $4p_0^+$, or $2p_3^+$, or $4p_0^++2p_3^+-9p_0^+p_3^+=4p_0^+(1-\frac94p_3^+)+2p_3^+$, where $1-\frac94p_3^+>0$ by~\eqref{f2:z:eq:pw}; in each case $Y_1^+\ge0$ forces $Y_1^+=0$ and $p_0^+=p_3^+=0$. So player~$1$ is the only active player of $k^+$: the odds of $k^+$ are $(0,s^+,0,0)$ with $s^+>0$. We compute its next value. By~\eqref{f2:eq:H}, $H_0=5s^+$, $H_1=0$, $H_3=3s^+$ at these odds, and by~\eqref{f2:eq:B}, $B_0=-s^+$ and $B_2=3s^+$. Player~$1$ is in $M^+$, so $X_1^+=0$. Player~$3$ has $X_3^+\ge3s^+$, with equality if $3\in M^+$. Player~$2$ is not in $M^+$ and $Y_2^+=0$, so $X_2^+=D_2Y_2^+-B_2=-3s^+$. Player~$0$ has $X_0^+=5s^+$ if $0\in M^+$, and $X_0^+=D_0Y_0^+-B_0=(1+s^+)\,3b+s^+$ if $M^+=\{1,3\}$. Thus
\[
X_0^+>0,\qquad X_1^+=0,\qquad X_2^+=-3s^+<0,\qquad X_3^+\ge3s^+>0 .
\]
Let $y^+<x$ be the right end of $k^+$. Since $V_2(y^+)<0$, Lemma~\ref{f2:lem:pin} gives a limit cell $k^{++}$ that starts at $y^+$; it is a cell of the neighbourhood, and its current value is $X^+$. This cell is good: (G1) holds because $X_0^+>0>X_2^+$; (G2) holds because $-X_1^+=0\le X_3^+$; and if its reduced mark is $\{1,3\}$, then by~\eqref{f2:z:eq:marks} its probabilities are $p_3=-\frac12X_1^+=0$ and $p_1=X_3^+>0$, so that $c=0$, $L(s,0)=0<X_0^+$, and (G3) holds. This contradicts Lemma~\ref{f2:z:lem:nogood}, and the claim is proved.

Now start from the cell $k$ and apply the claim repeatedly, as long as a limit cell starts at the right end of the last cell obtained. Each cell so obtained has reduced mark $\{0,2\}$, $a=0$, and a probability of player~$2$ at least three times that of the cell before. Since these probabilities are at most $\frac1{1000}$, the construction stops: there is a cell $k'$ of the neighbourhood with reduced mark $\{0,2\}$, $a=0<b$, such that no limit cell starts at its right end $y<x$. The point $y$ is not interior to a limit cell, because it is an endpoint of one. By Lemma~\ref{f2:lem:acc}\,(ii), $y$ is a right accumulation point. By Lemma~\ref{f2:lem:acc}\,(iii), the set $Z(y)=\{i:V_i(y)=0\}$ contains one of the nine sets of Lemma~\ref{lem:alphabet}. Now $V_0(y)=3b>0$ by~\eqref{f2:z:eq:only2}, and the only sets of the nine that do not contain player~$0$ are $\{1,3\}$ and $\{1,2,3\}$. Hence $V_1(y)=V_3(y)=0$, and
\[
V(y)=(3b,0,0,0)\ne0 .
\]
A limit cell ends at $y$, and $y$ is a right accumulation point: this contradicts Proposition~\ref{f2:prop:nonzero}\,(b).
\end{proof}

\paragraph{The second scale.} Let $[\ell,x)$ be a small left neighbourhood of $x$. By Lemma~\ref{f2:z:lem:nbhd} there are left ends $\ell_1<\ell_2<\cdots$ of cells of the neighbourhood with $\ell_n\to x$, and each $[\ell_n,x)$ is a small left neighbourhood. Put
\[
\varepsilon_n=x-\ell_n,\qquad \mathcal C_n=\{\text{the limit cells contained in }[\ell_n,x)\},\qquad \lambda_n=\sup_{k\in\mathcal C_n}\lambda(p_k),
\]
where $\lambda(p)=\sum_ip_i$ is the activity. By Lemma~\ref{f2:z:lem:nbhd}\,(ii) and $\lambda\le4h$,
\begin{equation}\label{f2:z:eq:lam}
\lambda_n\le\frac{4\,\varepsilon_n}{1-x}\ \longrightarrow\ 0 .
\end{equation}
We look at $[\ell_n,x]$ through the variable $u=(x-\tau)/\varepsilon_n\in[0,1]$, which runs backwards from $x$, and put
\[
\zeta_n(u)=\frac{W(x-\varepsilon_nu)}{\varepsilon_n}\qquad(0\le u\le1).
\]
The \emph{rescaled cell} of $k\in\mathcal C_n$ is the interval $\bigl[(x-b_k)/\varepsilon_n,\,(x-a_k)/\varepsilon_n\bigr]\subseteq[0,1]$; its length is $(b_k-a_k)/\varepsilon_n$, and its right end is the image of the left end $a_k$ of the cell. The rescaled cells of $\mathcal C_n$ have disjoint interiors and cover $[0,1]$ up to a set of measure zero. For $p\in[0,1)^4$ with $h(p)>0$ and a nonempty set $S$ of players, $q_S(p)/h(p)$ is the probability that exactly the set $S$ quits, given that somebody quits; we write
\[
\sigma_i(p)=\frac{q_{\{i\}}(p)}{h(p)}=\frac{p_i\prod_{j\ne i}(1-p_j)}{h(p)}=\frac{\omega_i\prod_{j}(1-p_j)}{h(p)}
\]
for the sets with one player. Since $\sum_Sq_S(p)=h(p)$, since the probability that at least two players quit is at most $\sum_{i<j}p_ip_j\le\frac12\lambda(p)^2$, and since $h(p)\ge\max_ip_i\ge\frac14\lambda(p)$,
\begin{equation}\label{f2:z:eq:multi}
0\le\sigma_i(p)\le1,\qquad \sum_{|S|\ge2}\frac{q_S(p)}{h(p)}\le2\lambda(p),\qquad 1-2\lambda(p)\le\sum_{i}\sigma_i(p)\le1 .
\end{equation}
Let $\sigma^n=(\sigma^n_0,\dots,\sigma^n_3)$ be the function on $[0,1]$ that is equal to $\sigma(p_k)$ on the interior of the rescaled cell of $k$, for every $k\in\mathcal C_n$, and to $0$ elsewhere. By (L3) and $F(p)=\sum_Sq_S(p)\,r(S)$, at every interior point $u$ of a rescaled cell
\begin{equation}\label{f2:z:eq:dzeta}
\zeta_n'(u)=-W'(x-\varepsilon_nu)=\sum_{i}\sigma^n_i(u)\,r(\{i\})+e_n(u),\qquad |e_{n,i}(u)|\le8\lambda_n ,
\end{equation}
where $e_n(u)=\sum_{|S|\ge2}\bigl(q_S(p_k)/h(p_k)\bigr)\,r(S)$ is bounded by~\eqref{f2:z:eq:multi} and $|r_i(S)|\le4$.

For every $\delta>0$ only finitely many cells of $\mathcal C_n$ have a rescaled cell of length at least $\delta$, and $\mathcal C_n$ is infinite. So the cells of $\mathcal C_n$ can be listed as $k(n,1),k(n,2),\dots$ by decreasing length of their rescaled cells, ties being broken by position; $k(n,j)$ is the cell of \emph{rank} $j$. The rescaled cell of rank $j$ has length at most $1/j$, because the $j$ rescaled cells of ranks $1,\dots,j$ are at least as long and have disjoint interiors in $[0,1]$.

\begin{lemma}\label{f2:z:lem:scale}
In the situation just described there are a subsequence of the indices $n$, a function $\zeta:[0,1]\to\R^4$, measurable functions $\sigma_i:[0,1]\to[0,1]$ $(i\in J)$ and, for every rank $j\ge1$, numbers $0\le u_j^-\le u_j^+\le1$ and a vector $\bar\sigma_j\in[0,1]^4$, with the following properties, where $n$ runs through the subsequence.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\zeta_n\to\zeta$ uniformly on $[0,1]$; the coordinates of $\zeta$ are $4$-Lipschitz, and $\zeta(0)=0$.
\item $\int_0^1\varphi\,\sigma^n_i\,du\to\int_0^1\varphi\,\sigma_i\,du$ for every integrable function $\varphi$ on $[0,1]$ and every $i$. Moreover $\sum_i\sigma_i=1$ almost everywhere, and
\[
\zeta(u)=\int_0^u\sum_{i}\sigma_i(v)\,r(\{i\})\,dv\qquad(0\le u\le1).
\]
\item For every $j$, the left and right ends of the rescaled cell of $k(n,j)$ converge to $u_j^-$ and $u_j^+$, and $\sigma(p_{k(n,j)})\to\bar\sigma_j$. The open intervals $(u_j^-,u_j^+)$ are pairwise disjoint, and $\sigma=\bar\sigma_j$ almost everywhere on $(u_j^-,u_j^+)$.
\item The union of the intervals $(u_j^-,u_j^+)$, $j\ge1$, has measure $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Extraction.} Three kinds of compactness are used. The coordinates of $W$ are $4$-Lipschitz, so those of $\zeta_n$ are $4$-Lipschitz on $[0,1]$, and $\zeta_n(0)=W(x)/\varepsilon_n=0$; by the theorem of Arzel\`a and Ascoli a subsequence converges uniformly, and the limit is $4$-Lipschitz with $\zeta(0)=0$. The functions $\sigma^n_i$ lie in the unit ball of $L^\infty(0,1)$, the dual of the separable space $L^1(0,1)$, and this ball is sequentially compact in the weak-star topology; a further subsequence gives the limits $\sigma_i$ of (ii), with values in $[0,1]$ almost everywhere. For every $j$, the two ends of the rescaled cell of $k(n,j)$ and the vector $\sigma(p_{k(n,j)})$ form a point of the compact set $[0,1]^2\times[0,1]^4$; a countable product of compact metric spaces is compact, so a further subsequence makes these points converge for all $j$ simultaneously. This gives (i) and the convergences of (ii) and (iii).

\emph{Proof of the rest of (ii).} By~\eqref{f2:z:eq:multi}, $1-2\lambda_n\le\sum_i\sigma^n_i\le1$ on the interiors of the rescaled cells, hence almost everywhere; with~\eqref{f2:z:eq:lam}, testing against integrable functions gives $\sum_i\sigma_i=1$ almost everywhere. Since $\zeta_n$ is Lipschitz with $\zeta_n(0)=0$, \eqref{f2:z:eq:dzeta} gives $\zeta_n(u)=\int_0^u\sum_i\sigma^n_i\,r(\{i\})\,dv+\int_0^ue_n\,dv$. The second integral is at most $8\lambda_n$ in every coordinate and tends to $0$; in the first we pass to the limit with the indicator function of $[0,u]$ as test function.

\emph{Proof of the rest of (iii).} For $j\ne j'$ and each $n$, the rescaled cells of $k(n,j)$ and $k(n,j')$ have disjoint interiors; if $(u_j^-,u_j^+)$ and $(u_{j'}^-,u_{j'}^+)$ had a common point, it would be an interior point of both rescaled cells for large $n$. If $u_j^-<u_j^+$ and $\varphi$ is a continuous function with compact support in $(u_j^-,u_j^+)$, then for large $n$ this support lies in the interior of the rescaled cell of $k(n,j)$, where $\sigma^n$ is the constant $\sigma(p_{k(n,j)})$; hence $\int\varphi\,\sigma^n_i\to\bar\sigma_{j,i}\int\varphi$, and $\sigma_i=\bar\sigma_{j,i}$ almost everywhere on the interval.

\emph{Proof of (iv).} Let $\Delta$ be the set of all $u\in(0,1)$ such that $u$ lies in no interval $[u_j^-,u_j^+]$, $j\ge1$, and such that, for every $n$ of the subsequence, $u$ is an interior point of the rescaled cell of some $k_n=k_n(u)\in\mathcal C_n$. The points of $[0,1]$ that lie in an interval $[u_j^-,u_j^+]$ but in no open interval $(u_j^-,u_j^+)$ are countably many, and for each $n$ the points of $[0,1]$ that are not interior to a rescaled cell of $\mathcal C_n$ form a set of measure zero. So it suffices to show that the measurable set $\Delta$ has measure zero.

Let $u\in\Delta$, and let $\rho_n$ be the length of the rescaled cell of $k_n$. We claim that $\rho_n\to0$. Otherwise $\rho_n\ge\delta>0$ for infinitely many $n$; for these $n$ the rank of $k_n$ is at most $1/\delta$, so one rank $j$ occurs infinitely often, and along these $n$ the ends of the rescaled cell of $k(n,j)$, which contains $u$ and has length at least $\delta$, converge to $u_j^-$ and $u_j^+$. Then $u\in[u_j^-,u_j^+]$, against the definition of $\Delta$.

Write $a_n$ for the left end of the cell $k_n$, $Y^n$ for its current value, $h_n$ for its hazard, $M_n$ for its reduced mark, and $u_n=(x-a_n)/\varepsilon_n$. Then $|u_n-u|\le\rho_n$, and by (L1) and (L3)
\[
\zeta_n(u_n)=\frac{(1-a_n)\,Y^n}{\varepsilon_n},\qquad \frac{(1-a_n)\,h_n}{\varepsilon_n}=\rho_n .
\]
By Lemma~\ref{f2:lem:onedate}, $Y^n_i\ge-4h_n$ for every player $i$, and $|Y^n_i|\le4h_n$ for $i\in M_n$. Hence $\zeta_{n,i}(u_n)\ge-4\rho_n$ for every $i$ and $|\zeta_{n,i}(u_n)|\le4\rho_n$ for $i\in M_n$. Since $|\zeta_n(u_n)-\zeta(u)|\le4\rho_n+\sup|\zeta_n-\zeta|\to0$ in every coordinate, we conclude: $\zeta_i(u)\ge0$ for every $i$; $\zeta_i(u)=0$ for every player $i$ of a set that is equal to $M_n$ for infinitely many $n$, and there is such a set, with at least two players, because there are six reduced marks; and if $\zeta_i(u)>0$, then $i\notin M_n$ for all large $n$, so that $p_{k_n,i}=0$ and $\sigma^n_i(u)=0$ for all large $n$. To summarize, for every $u\in\Delta$:
\begin{equation}\label{f2:z:eq:delta}
\zeta(u)\ge0,\qquad \mathcal Z(u)=\{i:\zeta_i(u)=0\}\text{ has at least two players},\qquad \sigma^n_i(u)\,\zeta_i(u)\to0\text{ for every }i .
\end{equation}
By dominated convergence, $\int_\Delta\sigma^n_i\zeta_i\,du\to0$; by (ii) with the test function $\zeta_i$ times the indicator function of $\Delta$, the same integrals converge to $\int_\Delta\sigma_i\zeta_i\,du$. As $\sigma_i\ge0$ and $\zeta_i\ge0$ on $\Delta$, we get $\sigma_i\zeta_i=0$ almost everywhere on $\Delta$, for every $i$.

Suppose that $\Delta$ has positive measure. By (ii) and Lebesgue's differentiation theorem, $\zeta'=\sum_i\sigma_i\,r(\{i\})$ almost everywhere. For each $i$, $\zeta_i'=0$ at almost every point of the set $\{\zeta_i=0\}$: this holds at every point of the set that is not isolated in it and at which $\zeta_i$ is differentiable, and a subset of $\R$ has at most countably many isolated points. Hence there is a point $u\in\Delta$ at which all of the following hold: \eqref{f2:z:eq:delta}; $\sigma_i(u)\ge0$ and $\sum_i\sigma_i(u)=1$; $\sigma_i(u)\,\zeta_i(u)=0$ for every $i$; $\zeta'(u)=\sum_i\sigma_i(u)\,r(\{i\})$; and $\zeta_i'(u)=0$ for every $i\in\mathcal Z(u)$. Then $\sigma_j(u)=0$ for $j\notin\mathcal Z(u)$, and
\[
\sum_{j\in\mathcal Z(u)}r_i(\{j\})\,\sigma_j(u)=0\qquad\text{for every }i\in\mathcal Z(u).
\]
So a nonzero vector is annihilated by the principal submatrix with rows and columns in $\mathcal Z(u)$ of the matrix $\bigl(r_i(\{j\})\bigr)_{i,j}$, which by Table~\ref{tab:game} is
\[
\begin{pmatrix}
0&-1&-2&3\\
-2&0&-1&3\\
3&3&0&-3\\
-1&-2&1&0
\end{pmatrix}
\]
(row $i$, column $j$, in the order $0,1,2,3$). Its principal minors for the sets $\{0,1\}$, $\{0,2\}$, $\{1,2\}$, $\{0,3\}$, $\{1,3\}$, $\{2,3\}$ are $-2$, $6$, $3$, $3$, $6$, $3$; for $\{0,1,2\}$, $\{0,1,3\}$, $\{0,2,3\}$, $\{1,2,3\}$ they are $15$, $15$, $3$, $3$; and the determinant is $3$. None of them is zero, and $\mathcal Z(u)$ has at least two players: a contradiction. So $\Delta$ has measure zero.
\end{proof}

The proof of (iv) repeats, for the rescaled cells, the argument of Proposition~\ref{f2:prop:dust}. It is a separate argument: the rescaled cells of $\mathcal C_n$ are limit cells of the clock limit, not cells of a block, and what is used about them is Lemma~\ref{f2:lem:onedate} for their stages and the bound~\eqref{f2:z:eq:lam}.

\begin{lemma}\label{f2:z:lem:heavy}
Every small left neighbourhood of $x$ has a cell with reduced mark $\{0,2\}$ and $b>\frac{32}{25}a$; in particular $p_2>0$ for this cell.
\end{lemma}

\begin{proof}
Let $[\ell,x)$ be a small left neighbourhood, put $\gamma=\frac{32}{25}$, and suppose that $b\le\gamma a$ for every cell of the neighbourhood with reduced mark $\{0,2\}$. We use the notation of the last paragraph.

\emph{Step 1: $b\le\gamma a$ for every cell of the neighbourhood.} If $2\notin M$, then $b=0$. If $M=\{0,2,3\}$, then $X_3=5a-(4-2a)b\ge0$ by~\eqref{f2:z:eq:marks} and Lemma~\ref{f2:z:lem:w3}, so $b\le5a/(4-2a)\le\gamma a$, because $5\cdot25\le32\,(4-2a)$ for $a\le\frac{3}{64}$. Consequently, by the last expression for $\sigma_i$,
\begin{equation}\label{f2:z:eq:s2s0}
\sigma_2(p)\le\gamma\,\sigma_0(p)\qquad\text{for every cell of the neighbourhood.}
\end{equation}

\emph{Step 2: two lower bounds on $[\ell_n,x]$.} By Table~\ref{tab:game},
\[
r(\{0\})=(0,-2,3,-1),\quad r(\{1\})=(-1,0,3,-2),\quad r(\{2\})=(-2,-1,0,1),\quad r(\{3\})=(3,3,-3,0).
\]
So $r_1+r_2+r_3$ takes the values $0,1,0,0$ and $r_0+r_2$ takes the values $3,2,-2,0$ on the sets $\{0\}$, $\{1\}$, $\{2\}$, $\{3\}$. Let $\tau\in[\ell_n,x]$. Since $W(x)=0$ and $W$ is Lipschitz, $W(\tau)=-\int_\tau^xW'$, and at almost every point of $(\tau,x)$, which is interior to a cell $k\in\mathcal C_n$, $-W'=\sum_S\bigl(q_S(p_k)/h(p_k)\bigr)r(S)$. The sets with at least two players contribute at most $12\cdot2\lambda_n$ to $-(W_1+W_2+W_3)'$ and at most $8\cdot2\lambda_n$ to $-(W_0+W_2)'$ in absolute value, by~\eqref{f2:z:eq:multi}. With~\eqref{f2:z:eq:s2s0} and $3-2\gamma=\frac{11}{25}>0$ we get, for $\tau\in[\ell_n,x]$,
\begin{equation}\label{f2:z:eq:two}
\begin{aligned}
(W_1+W_2+W_3)(\tau)&\ \ge\ \int_\tau^x\sigma_1\,d\tau'-24\lambda_n\varepsilon_n\ \ge\ -24\lambda_n\varepsilon_n,\\
(W_0+W_2)(\tau)&\ \ge\ \int_\tau^x\bigl((3-2\gamma)\sigma_0+2\sigma_1\bigr)\,d\tau'-16\lambda_n\varepsilon_n\ \ge\ -16\lambda_n\varepsilon_n ,
\end{aligned}
\end{equation}
where $\sigma_i$ stands for $\sigma_i(p_k)$ on the cell $k$.

\emph{Step 3: $W_2\ge-24\lambda_n\varepsilon_n$ on $[\ell_n,x]$.} We apply Lemma~\ref{f2:z:lem:barrier} to the small left neighbourhood $[\ell_n,x)$ with $i=2$ and $\eta=24\lambda_n\varepsilon_n$. Let $k\in\mathcal C_n$ with $W_2(a_k)<-24\lambda_n\varepsilon_n$. By~\eqref{f2:z:eq:two} at $\tau=a_k$, $W_0(a_k)>8\lambda_n\varepsilon_n\ge0$ and $(W_1+W_3)(a_k)>0$; that is,
\[
Y_0>0\qquad\text{and}\qquad-Y_1<Y_3 .
\]
We show $\Theta_2\ge0$ for each reduced mark, using~\eqref{f2:z:eq:marks} and~\eqref{f2:z:eq:theta}. For $M=\{0,3\}$, $Y_0=-4p_3\le0$: this mark does not occur. For $M=\{0,1\}$, $\Theta_2=3a(1-s)+3s\ge0$. For $M=\{1,3\}$, $-Y_1<Y_3$ reads $2p_3<p_1$; for $M=\{0,1,3\}$ it reads $(2-9p_0)p_3<(1-9p_0)p_1$; in both cases $p_1>0$ and $p_3\le\frac12p_1$, so $c\le\frac12s$ by~\eqref{f2:z:eq:ratio}, and $\Theta_2=B_2\ge3s-(3+a)c\ge\frac12(3-a)s\ge0$. For $M=\{0,2\}$, $\Theta_2=3a-4ab\ge0$. For $M=\{0,2,3\}$, $Y_0>0$ gives $c<b/(4(1-b))\le\frac{250}{999}b$ as in~\eqref{f2:z:eq:cb}, and $b\le\gamma a$ by Step~1; so $c\le\frac25a$ and
\[
\Theta_2=3a-3c-4ab-ac-3abc\ \ge\ a\bigl(3-\tfrac65-4b-c-3bc\bigr)\ \ge\ 0 .
\]

\emph{Step 4: on the second scale, $\sigma_2=0$ almost everywhere.} Take the subsequence and the limits of Lemma~\ref{f2:z:lem:scale}. Let $j$ be a rank with $u_j^-<u_j^+$ and suppose that $\bar\sigma_{j,2}>0$. By~\eqref{f2:z:eq:s2s0}, $\bar\sigma_{j,0}\ge\bar\sigma_{j,2}/\gamma>0$. For large $n$ the cell $k=k(n,j)$ has $\sigma_2(p_k)>0$, so $p_2>0$ and its reduced mark is $\{0,2\}$ or $\{0,2,3\}$. By~\eqref{f2:z:eq:marks}, $Y_2=-(4-p_3)p_0\le-3p_0$ in both cases. Moreover $p_0\ge q_{\{0\}}(p)=\sigma_0(p)\,h(p)$ and $h(p)=(b_k-a_k)/(1-a_k)\ge b_k-a_k$. Hence
\[
\frac{W_2(a_k)}{\varepsilon_n}=\frac{(1-a_k)\,Y_2}{\varepsilon_n}\ \le\ -3\,(1-x)\,\sigma_0(p_k)\,\frac{b_k-a_k}{\varepsilon_n}\ \longrightarrow\ -3\,(1-x)\,\bar\sigma_{j,0}\,(u_j^+-u_j^-)\ <\ 0 ,
\]
while $W_2(a_k)/\varepsilon_n\ge-24\lambda_n\to0$ by Step~3 and~\eqref{f2:z:eq:lam}. This contradiction shows $\bar\sigma_{j,2}=0$ for every rank $j$ with $u_j^-<u_j^+$. By Lemma~\ref{f2:z:lem:scale}\,(iii) and (iv), $\sigma_2=0$ almost everywhere on $[0,1]$.

\emph{Step 5: conclusion.} By Lemma~\ref{f2:z:lem:w3} and Step~3, $\zeta_{n,3}\ge0$ and $\zeta_{n,2}\ge-24\lambda_n$ on $[0,1]$; hence $\zeta_3\ge0$ and $\zeta_2\ge0$. The third and fourth rows of the matrix of rewards displayed in the proof of Lemma~\ref{f2:z:lem:scale} are $(3,3,0,-3)$ and $(-1,-2,1,0)$. By Lemma~\ref{f2:z:lem:scale}\,(ii) and $\sigma_2=0$,
\[
0\ \le\ \zeta_3(u)=-\int_0^u(\sigma_0+2\sigma_1)\,dv\ \le\ 0\qquad(0\le u\le1),
\]
so $\sigma_0=\sigma_1=0$ almost everywhere, and then $\sigma_3=1$ almost everywhere. Therefore $\zeta_2(u)=\int_0^u(3\sigma_0+3\sigma_1-3\sigma_3)\,dv=-3u$, which is negative for $u>0$: a contradiction with $\zeta_2\ge0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{f2:prop:zero}]
Suppose that $x\in(0,1)$ is a left accumulation point with $V(x)=0$. By Lemma~\ref{f2:z:lem:nbhd} it has a small left neighbourhood. By Lemma~\ref{f2:z:lem:heavy} this neighbourhood has a cell with reduced mark $\{0,2\}$ and $p_2>0$; by Lemma~\ref{f2:z:lem:no02} it has none.
\end{proof}

\begin{corollary}\label{f2:z:cor:zero}
No $x\in(0,1)$ with $V(x)=0$ is an accumulation point.
\end{corollary}

\begin{proof}
By Proposition~\ref{f2:prop:zero}, $x$ is not a left accumulation point. By Lemma~\ref{f2:lem:acc}\,(ii), a limit cell ends at $x$ or contains $x$ in its interior. The first is excluded by Lemma~\ref{f2:lem:noabut}. In the second case $x$ is not an accumulation point, by Lemma~\ref{f2:lem:acc}\,(i).
\end{proof}

\subsection{From the limit to an equilibrium}\label{f2:sec:real}

We keep the clock limit of Sections~\ref{f2:sec:walls} and~\ref{f2:sec:zero}: the functions $W$ and $V$, the limit cells $[a_k,b_k]$ with their stages $(p_k,X_k,Y_k)$, and the functions $\varphi_1,\dots,\varphi_m$ of Proposition~\ref{f2:prop:limit}, of which $\varphi_1(p)=p_1p_2$. As in Lemma~\ref{f2:lem:outside}, $G$ is the union of the closed limit cells. This section has three steps. The results of the two preceding sections are put together: the limit cells do not accumulate in $(0,1)$ (Theorem~\ref{f2:thm:noacc}). Limit cells are then ordered into a sequence in which each starts where the one before it ends (Lemma~\ref{f2:r:lem:chain}). Finally the stages of such a sequence, taken as the dates of a profile, form an equilibrium of game 201/2 (Proposition~\ref{f2:prop:real}). Up to that proposition the clock limit is not treated as a profile.

\begin{theorem}\label{f2:thm:noacc}
In a clock limit no point of $(0,1)$ is an accumulation point; every compact subinterval of $(0,1)$ meets finitely many limit cells, and they cover it.
\end{theorem}

\begin{proof}
\emph{No accumulation point.} Let $x\in(0,1)$. It is not a left accumulation point: if $V(x)\ne0$ this is Proposition~\ref{f2:prop:nonzero}\,(a), and if $V(x)=0$ it is Proposition~\ref{f2:prop:zero}. Suppose that $x$ is a right accumulation point. Since $x$ is not a left accumulation point, Lemma~\ref{f2:lem:acc}\,(ii) shows that a limit cell ends at $x$ or that $x$ is an interior point of a limit cell. The second case is excluded by Lemma~\ref{f2:lem:acc}\,(i), because $x$ is an accumulation point. So a limit cell ends at $x$. If $V(x)\ne0$, this contradicts Proposition~\ref{f2:prop:nonzero}\,(b); if $V(x)=0$, it contradicts Lemma~\ref{f2:lem:noabut}. Hence $x$ is not a right accumulation point either.

\emph{Finitely many limit cells.} Let $[u,v]\subset(0,1)$ with $u\le v$, and suppose that infinitely many limit cells meet $[u,v]$. Let $k_1,k_2,\dots$ be pairwise different limit cells with points $y_j\in[a_{k_j},b_{k_j}]\cap[u,v]$. Passing to a subsequence we may assume that $y_j\to x$, where $x\in[u,v]$. By~\ref{f2:c:L1} the limit cells have disjoint interiors, and they lie in $[0,1]$; so the sum of their widths is at most $1$, and $b_{k_j}-a_{k_j}\to0$. Let $\delta>0$. For all large $j$ we have $|y_j-x|<\delta/2$ and $b_{k_j}-a_{k_j}<\delta/2$, so that the limit cell $k_j$ is contained in $(x-\delta,x+\delta)$; being an interval of positive length, it meets $(x-\delta,x)$ or $(x,x+\delta)$. Hence, for every $\delta>0$, at least one of these two intervals meets infinitely many limit cells. Since $x$ is not a left accumulation point, there is $\delta_0>0$ such that $(x-\delta_0,x)$ meets only finitely many limit cells. Then $(x,x+\delta)$ meets infinitely many limit cells for every $\delta\le\delta_0$, hence for every $\delta>0$: the point $x$ is a right accumulation point. This contradicts the first part of the proof.

\emph{Covering.} We show that every $y\in(0,1)$ lies in a limit cell; then every point of $[u,v]$ lies in one of the finitely many limit cells that meet $[u,v]$. Choose $u',v'$ with $0<u'<y<v'<1$. By the second part of the proof only finitely many limit cells meet $[u',v']$; their union $C$ is a closed set. If $y\notin C$, there is $\epsilon>0$ with $(y-\epsilon,y+\epsilon)\subseteq(u',v')\setminus C$. A limit cell that meets $(y-\epsilon,y+\epsilon)$ meets $[u',v']$ and is therefore contained in $C$; so no limit cell meets this interval, which is then a subset of $[0,1)\setminus G$ of positive length. This contradicts Proposition~\ref{f2:prop:dust}.
\end{proof}

The proof shows in particular that $(0,1)\subseteq G$. Moreover, by Lemma~\ref{f2:lem:acc}\,(ii), applied on the left and on the right of a point that is not an accumulation point, every point of $(0,1)$ is an interior point of a limit cell or the common endpoint of two limit cells, one ending and one starting there.

\begin{lemma}\label{f2:r:lem:chain}
In a clock limit:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item there is a limit cell that meets the interval $(1-\frac\varrho2,1-\frac\varrho4)$, and every such limit cell $k$ satisfies $\frac12<a_k<b_k<1$;
\item for every limit cell $k$ there is exactly one limit cell that starts at $b_k$; we call it the \emph{successor} of $k$;
\item if $c_0$ is a limit cell and $c_{j+1}$ is the successor of $c_j$ for every $j\ge0$, then the limit cells $c_0,c_1,c_2,\dots$ are pairwise different, their right ends form a strictly increasing sequence, and this sequence tends to $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The interval has positive length, so by Proposition~\ref{f2:prop:dust} it contains a point of $G$, that is, a point of some limit cell. Let $k$ be a limit cell that meets the interval. Then $b_k>1-\frac\varrho2$, and by~\ref{f2:c:L1}, $b_k<1$ and $\varrho\,(1-a_k)\le1-b_k<\frac\varrho2$; hence $a_k>\frac12$.

(ii) By~\ref{f2:c:L1}, $0\le a_k<b_k<1$, so $b_k\in(0,1)$. By Theorem~\ref{f2:thm:noacc} the point $b_k$ is not a right accumulation point, and by Lemma~\ref{f2:lem:acc}\,(ii) a limit cell $l$ starts at $b_k$ or $b_k$ is an interior point of a limit cell $l$. In the second case $l\ne k$ and $a_l<b_k<b_l$, so the points of the nonempty interval $(\max\{a_k,a_l\},b_k)$ are interior points of both $k$ and $l$, against~\ref{f2:c:L1}. So a limit cell starts at $b_k$. Two different limit cells that start at $b_k$ would have a common interior point; so there is only one.

(iii) Let $\theta$ be the left end of $c_0$ and $\theta'_j$ the right end of $c_j$. Since $c_{j+1}$ starts at $\theta'_j$ and has positive width, $\theta<\theta'_0<\theta'_1<\dots$; in particular the cells $c_j$ are pairwise different. Let $\theta^*=\lim_j\theta'_j\le1$, and suppose that $\theta^*<1$. Then $\theta^*\in(0,1)$, and for every $\delta>0$ the interval $(\theta^*-\delta,\theta^*)$ contains $\theta'_j$ for all large $j$, so it meets infinitely many limit cells. Thus $\theta^*$ is a left accumulation point, against Theorem~\ref{f2:thm:noacc}. Hence $\theta^*=1$.
\end{proof}

Part~(i) provides a limit cell whose left end is positive. Parts~(ii) and~(iii) follow the limit cells from a given one to the right, towards the point $1$. Nothing is said about the limit cells to the left of the given one: Theorem~\ref{f2:thm:noacc} concerns the points of the open interval $(0,1)$ only, the point $0$ may be a limit of endpoints of infinitely many limit cells, and in that case there is no limit cell that comes before all others. For this reason the sequence of dates constructed below starts at a limit cell and not at the point $0$; no enumeration of the limit cells near $0$ is needed.

\paragraph{From stages to a profile.} The next lemma is the converse of Lemma~\ref{f2:lem:nocert}\,(ii): a sequence of stages in which the next value of each is the current value of the following one is the sequence of dates of an equilibrium, provided that the values are bounded and that the game ends with probability one. The lemma concerns game 201/2 and does not involve the clock limit. Recall from Section~\ref{sec:game} that a strategy of player $i$ is a law of its quit date $\tau_i\in\{1,2,\dots\}\cup\{\infty\}$, that a profile is a product of such laws, and that a profile is an equilibrium if no player can raise its payoff by changing its own law.

\begin{lemma}\label{f2:r:lem:stages}
For $t=1,2,\dots$ let $\pi(t)\in[0,1)^4$ and $U(t)\in\R^4$ be such that
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\bigl(\pi(t),U(t+1),U(t)\bigr)$ is a stage for every $t\ge1$;
\item $|U_i(t)|\le4$ for every player $i$ and every $t\ge1$;
\item $\prod_{r<t}\bigl(1-h(\pi(r))\bigr)\to0$ as $t\to\infty$, where $h(p)=1-\prod_i(1-p_i)$.
\end{enumerate}
Let $\tau_0,\tau_1,\tau_2,\tau_3$ be independent with the laws
\begin{equation}\label{f2:r:eq:law}
\Prm(\tau_i=t)=\pi_i(t)\prod_{r<t}\bigl(1-\pi_i(r)\bigr)\quad(t=1,2,\dots),\qquad
\Prm(\tau_i=\infty)=\prod_{r\ge1}\bigl(1-\pi_i(r)\bigr).
\end{equation}
Then this profile is an equilibrium of game 201/2. Every date is reached, and at every date $t$ the quit probabilities and the values of the profile are $p(t)=\pi(t)$ and $Y(t)=U(t)$.
\end{lemma}

In words: player $i$ quits at date $t$ with probability $\pi_i(t)$, given that it has not quit before, and the players randomize independently.

\begin{proof}
\emph{The profile.} The numbers in~\eqref{f2:r:eq:law} are nonnegative, and $\sum_{t\le T}\Prm(\tau_i=t)=1-\prod_{r\le T}(1-\pi_i(r))$ for every $T$; so~\eqref{f2:r:eq:law} defines a probability law on $\{1,2,\dots\}\cup\{\infty\}$, and $\Prm(\tau_i\ge t)=\prod_{r<t}(1-\pi_i(r))>0$, because every $\pi_i(r)<1$. By independence every date is reached, the quit probability of player $i$ at date $t$ is $p_i(t)=\Prm(\tau_i=t\mid\tau_i\ge t)=\pi_i(t)$, and the hazard of date $t$ is $h(t)=h(\pi(t))$. The probability that date $t$ is reached is $\prod_{r<t}(1-h(r))$, which tends to $0$ by~(c).

\emph{The values.} Let $Y(t)$ be the value of the profile at date $t$, that is, the vector of expected payoffs given that date $t$ is reached. Given that date $t$ is reached, the players quit at date $t$ independently with the probabilities $\pi_j(t)$. So exactly the nonempty set $S$ quits at date $t$ with probability $\prod_{j\in S}\pi_j(t)\prod_{j\notin S}(1-\pi_j(t))$, and then the rewards are $r(S)$; with probability $1-h(t)$ nobody quits at date $t$, and date $t+1$ is reached. With the vector $F$ of Section~\ref{f2:sec:setup} this gives
\[
Y(t)=F\bigl(\pi(t)\bigr)+\bigl(1-h(t)\bigr)\,Y(t+1)\qquad(t\ge1).
\]
By (a), (b) and Lemma~\ref{f2:lem:onedate}\,(i), the vectors $U(t)$ satisfy the same relation: $U(t)=F(\pi(t))+(1-h(t))\,U(t+1)$. Subtracting and iterating, we get for $u>t$
\[
Y(t)-U(t)=\prod_{t\le r<u}\bigl(1-h(r)\bigr)\cdot\bigl(Y(u)-U(u)\bigr).
\]
Every payoff of the game lies in $[-4,4]$, so $|Y_i(u)|\le4$, and $|U_i(u)|\le4$ by~(b). The product is the quotient of the probabilities that the dates $u$ and $t$ are reached, and it tends to $0$ as $u\to\infty$ by~(c). Hence $Y(t)=U(t)$ for every $t$.

Consequently the numbers $Q_i(t)$ and $N_i(t)$ that~\eqref{eq:QN} attaches to the profile, which are computed from $p(t)=\pi(t)$ and $Y(t+1)=U(t+1)$, are the numbers $Q_i$ and $N_i$ of the stage $\bigl(\pi(t),U(t+1),U(t)\bigr)$, and by~\eqref{f2:eq:rows}
\begin{equation}\label{f2:r:eq:cond}
Y_i(t)=N_i(t)\qquad\text{and}\qquad Y_i(t)\ge Q_i(t)\qquad\text{for every player $i$ and every date $t$.}
\end{equation}
The third condition of~\eqref{f2:eq:rows}, the equality $Y_i=Q_i$ for the players with $\pi_i(t)>0$, has been used as well: the relation of Lemma~\ref{f2:lem:onedate}\,(i) rests on it.

\emph{Payoffs of a deviating player.} Fix a player $i$, and let the other players keep the laws~\eqref{f2:r:eq:law}. For a date $t$ put, in the notation of~\eqref{eq:QN},
\[
w_t=\Prm^t_{-i}(\emptyset)=\prod_{j\ne i}\bigl(1-\pi_j(t)\bigr),\qquad
\beta_t=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}\Prm^t_{-i}(S)\,r_i(S),\qquad
P_t=\prod_{r<t}w_r .
\]
Then $N_i(t)=\beta_t+w_t\,Y_i(t+1)$ by~\eqref{eq:QN}, and $P_t$ is the probability that no opponent of $i$ quits before date $t$. Since the rewards are bounded by $4$ in absolute value and $r_i(\{i\})=0$,
\begin{equation}\label{f2:r:eq:bq}
|\beta_t|\le4\,(1-w_t),\qquad |Q_i(t)|\le4\,(1-w_t).
\end{equation}
The numbers $P_t$ are nonincreasing; let $P_\infty=\lim_tP_t\ge0$, the probability that no opponent of $i$ ever quits. By~\eqref{f2:r:eq:bq}, $\sum_tP_t|\beta_t|\le4\sum_t(P_t-P_{t+1})\le4$, so the series $\sum_tP_t\beta_t$ converges absolutely.

For $u\in\{1,2,\dots\}$ let $g_u$ be the expected payoff of player $i$ when it quits at date $u$, unless the game has ended before, and let $g_\infty$ be its expected payoff when it never quits. We claim that
\begin{equation}\label{f2:r:eq:pure}
g_u=\sum_{r<u}P_r\,\beta_r+P_u\,Q_i(u)\quad(1\le u<\infty),\qquad g_\infty=\sum_{r\ge1}P_r\,\beta_r-P_\infty .
\end{equation}
Indeed, the quit dates of the opponents are independent. With probability $P_r\,\Prm^r_{-i}(S)$ no opponent quits before date $r$ and exactly the opponents of the nonempty set $S$ quit at date $r$. If $r<u$, player $i$ then receives $r_i(S)$; summing over $S$ gives $P_r\beta_r$. With probability $P_u\,\Prm^u_{-i}(S)$ no opponent quits before date $u$ and exactly the opponents in $S$, a set that may be empty, quit at date $u$; if player $i$ quits at $u$, the quitting set is $S\cup\{i\}$ and player $i$ receives $r_i(S\cup\{i\})$; summing over $S$ gives $P_u\,Q_i(u)$. If player $i$ never quits, it receives $r_i(S)$ in the first case, for every $r\ge1$, and $-1$ on the event that no opponent ever quits.

A strategy of player $i$ is a law $\mu$ of its quit date, drawn independently of the quit dates of the opponents. Conditioning on the date drawn, we see that its expected payoff against the laws~\eqref{f2:r:eq:law} of the opponents is the mixture
\[
\sum_{1\le u<\infty}\mu(\{u\})\,g_u+\mu(\{\infty\})\,g_\infty .
\]
The payoff of player $i$ in the profile itself is $Y_i(1)$, because date $1$ is reached with probability one. So the profile is an equilibrium as soon as
\begin{equation}\label{f2:r:eq:goal}
g_u\le Y_i(1)\quad\text{for every date }u,\qquad\text{and}\qquad g_\infty\le Y_i(1).
\end{equation}

\emph{Proof of~\eqref{f2:r:eq:goal}.} By~\eqref{f2:r:eq:cond}, $Y_i(t)=\beta_t+w_t\,Y_i(t+1)$ for every $t$. By induction on $u$,
\begin{equation}\label{f2:r:eq:unroll}
Y_i(1)=\sum_{r<u}P_r\,\beta_r+P_u\,Y_i(u)\qquad(u\ge1).
\end{equation}
Since $Y_i(u)\ge Q_i(u)$ by~\eqref{f2:r:eq:cond}, the right side is at least $\sum_{r<u}P_r\beta_r+P_u\,Q_i(u)=g_u$. This is the first part of~\eqref{f2:r:eq:goal}.

For the plan of never quitting, let $u\to\infty$ in~\eqref{f2:r:eq:unroll}. The sum converges, so $P_u\,Y_i(u)$ converges, to a limit $L$, and
\[
Y_i(1)=\sum_{r\ge1}P_r\,\beta_r+L,\qquad\text{hence}\qquad g_\infty=Y_i(1)-L-P_\infty .
\]
It suffices to show that $L\ge0$. If $P_\infty=0$, then $L=0$, because $|Y_i(u)|\le4$. If $P_\infty>0$, then $w_u=P_{u+1}/P_u\to1$, so $Q_i(u)\to0$ by~\eqref{f2:r:eq:bq}, and $L=\lim_uP_u\,Y_i(u)\ge\lim_uP_u\,Q_i(u)=0$. In both cases $g_\infty\le Y_i(1)$. The case $P_\infty>0$ has to be considered: by~(c) the game ends with probability one under the profile, but this does not exclude that the opponents of player $i$, taken together, quit with probability less than one.
\end{proof}

\paragraph{The profile of a chain.} A \emph{chain} is a sequence $c_0,c_1,c_2,\dots$ of limit cells such that $c_{j+1}$ starts where $c_j$ ends, for every $j\ge0$. By Lemma~\ref{f2:r:lem:chain}, every limit cell $c_0$ is the initial cell of exactly one chain, and the right ends of the cells of a chain increase to $1$. For a chain and a date $t\ge1$ we write
\[
\theta_t=\text{the left end of }c_{t-1},\qquad \pi(t)=p_{c_{t-1}},\qquad U(t)=V(\theta_t),
\]
so that $c_{t-1}=[\theta_t,\theta_{t+1}]$ and $\theta_t\to1$. The \emph{profile of the chain} is the profile~\eqref{f2:r:eq:law} with these vectors $\pi(t)$: the players randomize independently, and player $i$ quits at date $j+1$ with probability $p_{c_j,i}$, given that it has not quit before.

\begin{proposition}[Realization]\label{f2:prop:real}
In a clock limit there are limit cells $c_0,c_1,c_2,\dots$ such that $c_{j+1}$ starts where $c_j$ ends for every $j\ge0$, the left end of $c_0$ lies in $(0,1)$, and the right ends of the cells $c_j$ tend to $1$, with the following property: the profile in which the players randomize independently and player $i$ quits at date $j+1$ with probability $p_{c_j,i}$, given that it has not quit before, is an equilibrium of game 201/2, and its value at date $j+1$ is $V(\theta)$, where $\theta$ is the left end of $c_j$. The same holds for the chain started at any limit cell $c_0$ whose left end lies in $(0,1)$.

In each case, the probability vector, the next value and the current value of date $j+1$ of this equilibrium form the stage $(p_{c_j},X_{c_j},Y_{c_j})$ of the limit cell $c_j$. In particular the equilibrium has $p_1(t)\,p_2(t)=0$ and $\varphi_l(p(t))=0$ for $1\le l\le m$ at every date $t$.
\end{proposition}

\begin{proof}
By Lemma~\ref{f2:r:lem:chain}\,(i) there is a limit cell whose left end lies in $(\frac12,1)$. Let $c_0$ be any limit cell, let $c_0,c_1,\dots$ be the chain that starts with it (Lemma~\ref{f2:r:lem:chain}\,(ii)), and let $\theta_t$, $\pi(t)$, $U(t)$ be as above; by Lemma~\ref{f2:r:lem:chain}\,(iii), $\theta_t\to1$. We verify the hypotheses of Lemma~\ref{f2:r:lem:stages}.

(a) By~\ref{f2:c:L3} for the limit cell $c_{t-1}=[\theta_t,\theta_{t+1}]$, its current value is $Y_{c_{t-1}}=V(\theta_t)=U(t)$ and its next value is $X_{c_{t-1}}=V(\theta_{t+1})=U(t+1)$. The next value of the cell $c_{t-1}$ and the current value of the cell $c_t$ thus agree, both being the value of $V$ at the common endpoint. By~\ref{f2:c:L2}, $\bigl(\pi(t),U(t+1),U(t)\bigr)=(p_{c_{t-1}},X_{c_{t-1}},Y_{c_{t-1}})$ is a stage, and $\pi(t)\in[0,\frac47]^4\subset[0,1)^4$ by~\ref{f2:c:L2} and Lemma~\ref{lem:caps}\,(i). The mark of the limit cell is not needed here: a stage with a mark is in particular a stage, and a player of the mark with probability zero is, at date $t$ of the profile, a player who does not quit.

(b) By~\ref{f2:c:L2} the vectors $U(t)$ lie in the box of Lemma~\ref{f2:lem:box}; so $|U_i(t)|\le4$.

(c) By~\ref{f2:c:L1} for the cell $c_{r-1}$, $\theta_{r+1}-\theta_r=(1-\theta_r)\,h(\pi(r))$, that is, $1-h(\pi(r))=(1-\theta_{r+1})/(1-\theta_r)$. Hence
\[
\prod_{r<t}\bigl(1-h(\pi(r))\bigr)=\frac{1-\theta_t}{1-\theta_1}\ \longrightarrow\ 0\qquad(t\to\infty).
\]

By Lemma~\ref{f2:r:lem:stages} the profile of the chain is an equilibrium of game 201/2, with quit probabilities $p(t)=\pi(t)=p_{c_{t-1}}$ and values $Y(t)=U(t)=V(\theta_t)$ at date $t$; its next value at date $t$ is $Y(t+1)=U(t+1)=X_{c_{t-1}}$. This proves the first paragraph of the proposition, for the chain started at a limit cell with left end in $(\frac12,1)$ and for the chain started at any limit cell, and the first sentence of the second paragraph. Finally, by~\ref{f2:c:L5}, $p_{k,1}\,p_{k,2}=0$ and $\varphi_l(p_k)=0$ for every limit cell $k$ and every $l\le m$; with $k=c_{t-1}$ this is the last statement.
\end{proof}

\begin{remark}\label{f2:r:rem:after}
\textup{(a)} The proof does not use that the left end of $c_0$ is positive: it applies to the chain started at any limit cell. What is used of a limit cell is~\ref{f2:c:L1}, \ref{f2:c:L2}, \ref{f2:c:L3} and, for the last statement, \ref{f2:c:L5}; neither the dates of origin nor~\ref{f2:c:L6} are used. The step from one cell to the next uses Theorem~\ref{f2:thm:noacc}.

\textup{(b)} Once the profile of a chain is known to be an equilibrium, every statement of this appendix about equilibria applies to it. For instance, by Lemma~\ref{lem:alphabet} the set of players $i$ with $p_{c_j,i}>0$ is one of the nine supports; so in the stage of a limit cell at least two players have positive probability, which was not known before (Remark~\ref{f2:c:rem:notprofile}). A player of the mark of $c_j$ may still have probability zero: at date $j+1$ of the profile such a player is indifferent between quitting and continuing, and continues. None of this is used in the proof of Proposition~\ref{f2:prop:real}.

\textup{(c)} A condition on the probability vector that holds for every limit cell holds at every date of the profile of a chain. In the proof this was applied to the equations $\varphi_l(p)=0$, which hold in the limit cells because the functions $\varphi_l$ are continuous and the sums~\eqref{f2:c:eq:small} tend to zero.
\end{remark}

\begin{theorem}\label{f2:thm:transfer}
Let $\varphi_1(p)=p_1p_2$, and let $\varphi_2,\dots,\varphi_m$ be continuous functions from $[0,1]^4$ to $[0,1]$; here $m\ge1$. Suppose that for every integer $n\ge1$ there are an equilibrium and a finite interval $I$ of its dates such that
\[
\sum_{t\in I}h(t)\ \ge\ T_K+1+n
\qquad\text{and}\qquad
\sum_{t\in I}S_I(t)\,\varphi_j\bigl(p(t)\bigr)\ \le\ \frac{e^{-(T_K+1)/\varrho}}{n}\quad\text{for }1\le j\le m ,
\]
where $T_K$ is the constant of~\eqref{f2:eq:TK}. Then there is an equilibrium of game 201/2 such that $\varphi_j\bigl(p(t)\bigr)=0$ for every $j\le m$ and every date $t$.
\end{theorem}

\begin{proof}
The hypothesis is~\eqref{f2:c:eq:hyp}. By Lemma~\ref{f2:lem:trim} there are blocks $\Gamma_1,\Gamma_2,\dots$, possibly of different equilibria, such that $\Gamma_n$ has hazard at least $n$ and satisfies~\eqref{f2:c:eq:small} for $\varphi_1,\dots,\varphi_m$. By Proposition~\ref{f2:prop:limit} a subsequence of these blocks is a clock limit, and by~\ref{f2:c:L5} every limit cell $k$ of it has $\varphi_j(p_k)=0$ for all $j\le m$.

Sections~\ref{f2:sec:proj}, \ref{f2:sec:walls} and~\ref{f2:sec:zero} and the present section are written for an arbitrary clock limit in the sense of Proposition~\ref{f2:prop:limit}, whatever the functions $\varphi_2,\dots,\varphi_m$ are. Their proofs use the statements of Proposition~\ref{f2:prop:limit} and of Lemmas~\ref{f2:lem:outside} to~\ref{f2:lem:lift}, and facts about the dates of equilibria; of the hypothesis~\eqref{f2:c:eq:small} they use only what~\ref{f2:c:L5}, \ref{f2:c:L6} and Lemma~\ref{f2:lem:lift} say about the function $\varphi_1=p_1p_2$, which is present in every clock limit. In particular they do not use that the blocks come from a failure of Proposition~\ref{f2:prop:uniform}. So Theorem~\ref{f2:thm:noacc} and Proposition~\ref{f2:prop:real} hold for the clock limit obtained here. Proposition~\ref{f2:prop:real} gives an equilibrium of game 201/2 with $\varphi_l(p(t))=0$ for every $l\le m$ at every date $t$.
\end{proof}

Theorem~\ref{f2:thm:transfer} is all that the remainder of the proof of Proposition~\ref{f2:prop:uniform} needs from Sections~\ref{f2:sec:blocks} to~\ref{f2:sec:real}. With $m=1$ it turns a failure of Proposition~\ref{f2:prop:uniform} into an equilibrium in which players $1$ and $2$ are never active at the same date; this is how it is used in Section~\ref{f2:sec:end}. The form with further functions $\varphi_j$ produces equilibria that satisfy further equations at every date, and is provided for Section~\ref{f2:sec:floors}.

\subsection{Avoiding equilibria: successions that cannot occur}\label{f2:sec:avoid}

The equilibrium that Section~\ref{f2:sec:real} reads off the limit has $p_1(t)\,p_2(t)=0$ at every date. This subsection and the following ones show that game 201/2 has no such equilibrium.

\begin{definition}\label{f2:def:avoiding}
An \emph{avoiding equilibrium} is an equilibrium of game 201/2 with $p_1(t)\,p_2(t)=0$ at every date $t$.
\end{definition}

By Lemma~\ref{lem:alphabet}, every non-idle date of an avoiding equilibrium has one of the six supports
\[
\{0,1\},\qquad\{0,2\},\qquad\{0,3\},\qquad\{1,3\},\qquad\{0,1,3\},\qquad\{0,2,3\},
\]
and by Lemma~\ref{f2:lem:nocert}(iii) the continuation of an avoiding equilibrium from any date is an avoiding equilibrium. In the present subsection we prove that several successions of supports do not occur, some of them in every equilibrium and some in avoiding equilibria only, and we determine what follows a date with support $\{0,2,3\}$ in an avoiding equilibrium (Proposition~\ref{f2:prop:order}).

\paragraph{Conventions.} Throughout, an equilibrium is fixed. As in Section~\ref{f2:sec:alphabet}, every date $t$ gives the stage $\bigl(p(t),Y(t+1),Y(t)\bigr)$ (Lemma~\ref{f2:lem:nocert}); we write $Y$ for the current value and $X$ for the next value of the date under consideration and $(a,s,b,c)$ for its odds, omitting the odds of the players who are not active. All values lie in the box of Lemma~\ref{f2:lem:box}, and the bounds of Lemma~\ref{lem:caps} hold at every date. An idle date has $Y(t)=Y(t+1)$, and every date is followed by a non-idle date (Lemma~\ref{f2:lem:hazard}). We say that a date $t$ \emph{is followed by} the date $u$ if $u$ is the next non-idle date after $t$, and that $u$ \emph{is preceded by} $t$ if $t$ is the last non-idle date before $u$; in both cases
\[
Y(u)=Y(t+1),
\]
so that the next value of $t$ is the current value of $u$. A \emph{run} of dates with support $S$ is a finite or infinite sequence of non-idle dates with support $S$, each of which is followed by the next one. Where the quit probabilities or the odds of two dates occur together, those of the second date carry a prime or are given other letters, and this is said at the place.

\paragraph{Order of dependence.} Lemma~\ref{f2:o:lem:formulas} lists formulas. Lemmas~\ref{f2:lem:R1}, \ref{f2:lem:after01}, \ref{f2:o:lem:023to01}, \ref{f2:o:lem:conestep} and~\ref{f2:lem:clock023} hold in every equilibrium; they use only the results of Sections~\ref{f2:sec:setup} to~\ref{f2:sec:alphabet}, and none of them uses another lemma of this subsection. The remaining statements concern avoiding equilibria. Lemma~\ref{f2:lem:cone} uses Lemmas~\ref{f2:o:lem:conestep} and~\ref{f2:lem:R1}; Lemmas~\ref{f2:o:lem:023to03} and~\ref{f2:lem:excess} use Lemma~\ref{f2:lem:cone}; Lemma~\ref{f2:lem:double} uses Lemma~\ref{f2:lem:excess} and Lemma~\ref{f2:o:lem:cover}, which is computer-assisted; Proposition~\ref{f2:prop:order} uses Lemmas~\ref{f2:o:lem:023to01}, \ref{f2:o:lem:023to03}, \ref{f2:lem:clock023} and~\ref{f2:lem:double}, and Lemma~\ref{f2:lem:run02}, which is proved below and concerns all equilibria. Nothing in this subsection uses Theorem~\ref{thm:exact} or Propositions~\ref{prop:f2} and~\ref{f2:prop:uniform}.

\paragraph{Formulas.} For the supports $\{0,2\}$ and $\{0,2,3\}$ we use Lemma~\ref{f2:al:lem:formulas}. At a date with support $\{0,2,3\}$ and odds $(a,b,c)$ we need in addition the current values in terms of the odds and the conditions of the inactive player $1$: by~\eqref{f2:eq:odds}, \eqref{f2:eq:A}, \eqref{f2:eq:B}, \eqref{f2:eq:H} and~\eqref{f2:eq:thresholds} with $s=0$,
\begin{equation}\label{f2:o:eq:odds023}
\begin{gathered}
Y_0=\frac{b-4c+4bc}{(1+b)(1+c)},\qquad Y_2=-\frac{a\,(4+3c)}{(1+a)(1+c)},\qquad Y_3=\frac{4a-(3-2a)\,b}{(1+a)(1+b)},\\
(1+a)(1+b)(1+c)\,Y_1=-2a-b+3c+ab+4ac+2bc+4abc+X_1,\\
X_1\ge-2a+2ab-c\,(5+a+6b+8ab).
\end{gathered}
\end{equation}
The next lemma collects the formulas for the four supports without player $2$.

\begin{lemma}\label{f2:o:lem:formulas}
Consider a date at which player $2$ is not active, with quit probabilities $(p_0,p_1,p_3)$ and odds $(a,s,c)$. Then $p_0\le\frac16$ and $p_1\le\frac14$, that is $a\le\frac15$ and $s\le\frac13$; if player $1$ is active, then $p_3\le\frac27$, that is $c\le\frac25$. The expected rewards of players $0$, $2$ and $3$ collected at the date are
\begin{equation}\label{f2:o:eq:F}
\begin{aligned}
F_0&=-p_1+3p_3+5p_0p_1-7p_0p_3-4p_1p_3+8p_0p_1p_3,\\
F_2&=3p_0+3p_1-3p_3-9p_0p_1-p_0p_3+2p_1p_3+4p_0p_1p_3,\\
F_3&=-p_0-2p_1+3p_0p_1+5p_0p_3+3p_1p_3-12p_0p_1p_3 .
\end{aligned}
\end{equation}
Moreover:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item if the support is $\{0,1\}$, then $Y_0=4p_1$, $Y_1=-4p_0$,
\[
\begin{gathered}
Y_2\ge-4p_0-3p_1+5p_0p_1,\qquad Y_3\ge4p_0+p_1-9p_0p_1,\\
X_0=5s,\qquad X_1=-2a,\qquad X_3\ge5a+(3-4a)\,s ;
\end{gathered}
\]
\item if the support is $\{0,3\}$, then $Y_0=-4p_3$, $Y_3=4p_0$, $Y_2\ge-p_0\,(4-p_3)$, $X_0=-7c$, $X_3=5a$ and
\[
X_2=(1+a)(1+c)\,Y_2-3a+3c+ac ;
\]
\item if the support is $\{1,3\}$, then $Y_1=-2p_3$, $Y_3=p_1$, $X_1=-5c$, $X_3=3s$,
\[
\begin{gathered}
Y_0\ge4\,(p_1-p_3+p_1p_3),\qquad (1+s)(1+c)\,Y_0\ge4\,(s-c+sc),\\
Y_2\ge-p_1\,(3-7p_3),\qquad (1+s)(1+c)\,Y_2\ge-3s+4sc,\\
X_0=(1+s)(1+c)\,Y_0+s-3c+2sc,\qquad X_2=(1+s)(1+c)\,Y_2-3s+3c-2sc ;
\end{gathered}
\]
\item if the support is $\{0,1,3\}$, then
\[
\begin{gathered}
Y_0=4\,(p_1-p_3+p_1p_3)=\frac{4\,(s-c+sc)}{(1+s)(1+c)},\qquad Y_1=-4p_0-2p_3+9p_0p_3,\\
Y_3=4p_0+p_1-9p_0p_1=\frac{4a+s-4as}{(1+a)(1+s)},\\
Y_2\ge-(1-p_3)(4p_0+3p_1-5p_0p_1)-p_3\,(3p_0-4p_1+3p_0p_1),\\
X_0=5s-(7-6s)\,c,\qquad X_1=-2a-(5+a)\,c,\qquad X_3=5a+(3-4a)\,s,\\
X_2\ge-7a-6s+as+c\,\bigl(3-2a+(2-a)\,s\bigr).
\end{gathered}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
The bounds on the probabilities are Lemma~\ref{lem:caps}(ii) and~(iii). The polynomials~\eqref{f2:o:eq:F} are the expansions of $F_i=\sum_Sr_i(S)\prod_{j\in S}p_j\prod_{j\in\{0,1,3\}\setminus S}(1-p_j)$, the sum being over the nonempty subsets $S$ of $\{0,1,3\}$, with the rewards of Table~\ref{tab:game}. In (i) to (iv), the current values of the active players and the lower bounds $Y_i\ge Q_i$ for the inactive ones are read off~\eqref{f2:eq:Q} and~\eqref{f2:eq:rows} by putting the probabilities of the inactive players equal to zero; in the same way the next values of the active players and the lower bounds $X_i\ge H_i$ are read off~\eqref{f2:eq:H} and~\eqref{f2:eq:thresholds}. The expressions in the odds, and the equalities for the next values of inactive players, are $D_iY_i=B_i+X_i$ and $D_iQ_i=A_i$ with~\eqref{f2:eq:A} and~\eqref{f2:eq:B}: in (ii), $D_2=(1+a)(1+c)$ and $B_2=3a-3c-ac$; in (iii), $D_0=D_2=(1+s)(1+c)$, $A_0=4(s-c+sc)$, $B_0=-s+3c-2sc$, $A_2=-3s+4sc$ and $B_2=3s-3c+2sc$; in (iv), $D_0=(1+s)(1+c)$, $A_0=4(s-c+sc)$, $D_3=(1+a)(1+s)$ and $A_3=4a+s-4as$.
\end{proof}

\paragraph{Intervals without player $2$.}

\begin{lemma}\label{f2:lem:R1}
Let $I$ be a finite interval of dates of an equilibrium such that player $2$ is not active at any date of $I$. Then
\[
\sum_{t\in I}\lambda(t)\le\frac{107}9 .
\]
\end{lemma}

Nothing is assumed about the dates after $I$. By Lemma~\ref{lem:alphabet}, the dates of $I$ are idle or have one of the supports $\{0,1\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$.

\begin{proof}
Let $I=\{u,\dots,v\}$ and $P_i=\sum_{t\in I}p_i(t)$ for $i=0,1,3$, so that $\sum_{t\in I}\lambda(t)=P_0+P_1+P_3$. Fix $t\in I$ and let $(a,s,c)$ be its odds; $b=0$.

\emph{Players $0$ and $1$.} By~\eqref{f2:eq:Q} with $p_2=0$, $Q_3=4p_0\,(1-2p_1)+p_1\,(1-p_0)\ge0$, because $p_1\le\frac12$; hence $Y_3\ge0$. By~\eqref{f2:eq:thresholds} and~\eqref{f2:eq:B} with $b=0$, $(1+a)(1+s)\,Y_3=-a-2s+X_3$. Therefore
\[
X_3-Y_3=a+2s+(a+s+as)\,Y_3\ \ge\ a+2s\ \ge\ p_0+2p_1 .
\]
Summing over $t\in I$ and using $Y_3(v+1)\le1$ (Lemma~\ref{f2:lem:box}) and $Y_3(u)\ge0$, we get
\begin{equation}\label{f2:o:eq:P01}
P_0+2P_1\le Y_3(v+1)-Y_3(u)\le1 .
\end{equation}

\emph{Player $3$.} By~\eqref{f2:eq:thresholds} and~\eqref{f2:eq:H} with $b=0$,
\[
X_2\ \ge\ H_2=3c-\tfrac{29}3\,a-6s+a\,\bigl(\tfrac83-2c\bigr)+s\,\bigl(a+(2-a)\,c\bigr)\ \ge\ -\tfrac{29}3\,a-6s ,
\]
because $c\le\frac43$ and $a\le1$. Since $0\le h\le1$, this gives $hX_2\ge-\frac{29}3a-6s$, both when $X_2\ge0$ and when $X_2<0$; and $a\le2p_0$, $s\le2p_1$ because $p_0,p_1\le\frac12$. By~\eqref{f2:o:eq:F},
\[
F_2=-3p_3+3p_0+5p_1-2p_1\,(1-p_3)-p_0p_3-p_0p_1\,(9-4p_3)\ \le\ -3p_3+8p_0+8p_1 .
\]
By Lemma~\ref{f2:lem:onedate}(i), $Y_2=F_2+(1-h)X_2$, so that
\[
X_2-Y_2=hX_2-F_2\ \ge\ 3p_3-\tfrac{82}3\,p_0-20\,p_1 .
\]
Summing over $t\in I$ and using $-\frac73\le Y_2\le3$ (Lemma~\ref{f2:lem:box}) and~\eqref{f2:o:eq:P01},
\[
3P_3\le Y_2(v+1)-Y_2(u)+\tfrac{82}3\,P_0+20\,P_1\le\tfrac{16}3+\tfrac{82}3\,(P_0+2P_1)\le\tfrac{98}3 .
\]
Hence $P_0+P_1+P_3\le(P_0+2P_1)+P_3\le1+\frac{98}9=\frac{107}9$.
\end{proof}

\paragraph{What does not follow a date with support $\{0,1\}$.}

\begin{lemma}\label{f2:lem:after01}
In an equilibrium, a date with support $\{0,1\}$ is not followed by a date with support $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$.
\end{lemma}

The proof uses the conditions of the two dates and Lemma~\ref{lem:caps}(ii) for both of them; it does not use Lemma~\ref{lem:alphabet}.

\begin{proof}
Let $t$ be a date with support $\{0,1\}$ and odds $(a,s)$, followed by $u$. By Lemma~\ref{f2:o:lem:formulas}(i), the current value of $u$ satisfies
\begin{equation}\label{f2:o:eq:after01}
Y_0(u)=5s>0,\qquad Y_1(u)=-2a,\qquad Y_3(u)\ge5a+(3-4a)\,s,\qquad a\le\tfrac15 .
\end{equation}

\emph{Support $\{0,3\}$.} Then $Y_0(u)=-4p_3(u)<0$ by Lemma~\ref{f2:o:lem:formulas}(ii), against~\eqref{f2:o:eq:after01}.

\emph{Support $\{1,3\}$.} Let $(p_1',p_3')$ be the quit probabilities of $u$. By Lemma~\ref{f2:o:lem:formulas}(iii) and~\eqref{f2:o:eq:after01}, $-2p_3'=-2a$, so $p_3'=a$; $p_1'=Y_3(u)\ge5a+(3-4a)\,s$; and $5s=Y_0(u)\ge4\,(p_1'-p_3'+p_1'p_3')=4\,(1+a)\,p_1'-4a$. Hence
\[
0\ \ge\ 4\,(1+a)\bigl(5a+(3-4a)\,s\bigr)-4a-5s=16a+20a^2+s\,(7-4a-16a^2) .
\]
The right side is positive, because $a>0$ and $7-4a-16a^2\ge7-\frac45-\frac{16}{25}>0$. This is a contradiction.

\emph{Support $\{0,1,3\}$.} Let $(p_0',p_1',p_3')$ be the quit probabilities of $u$; $p_0'\le\frac16$. By Lemma~\ref{f2:o:lem:formulas}(iv) and~\eqref{f2:o:eq:after01},
\[
4\,(p_1'-p_3'+p_1'p_3')=5s,\qquad 4p_0'+2p_3'-9p_0'p_3'=2a,\qquad 4p_0'+p_1'-9p_0'p_1'\ge5a+(3-4a)\,s .
\]
Subtracting the second relation from the left side of the third, we get
\[
4p_0'+p_1'-9p_0'p_1'=2a+p_1'-2p_3'+9p_0'\,(p_3'-p_1') .
\]
If $p_3'\le p_1'$, the right side is at most $2a+(p_1'-p_3')\le2a+\frac54s$, by the first relation; but $5a+(3-4a)\,s\ge5a+\frac{11}5s>2a+\frac54s$. If $p_3'>p_1'$, the right side is at most $2a+p_1'-2p_3'+\frac32(p_3'-p_1')=2a-\frac12(p_1'+p_3')<2a$; but $5a+(3-4a)\,s>2a$. In both cases the third relation fails.
\end{proof}

\paragraph{A date with support $\{0,2,3\}$ is not followed by $\{0,1\}$.}

\begin{lemma}\label{f2:o:lem:023to01}
In an equilibrium, a date with support $\{0,2,3\}$ is not followed by a date with support $\{0,1\}$.
\end{lemma}

\begin{proof}
Let $t$ have support $\{0,2,3\}$ and odds $(a,b,c)$, and suppose that it is followed by a date $u$ with support $\{0,1\}$ and quit probabilities $(p_0',p_1')$. Put $U=(7+2c)\,a-3c$ and $W=5a-(4-2a)\,b$. By Lemma~\ref{f2:al:lem:formulas}(ii), $Y_0(u)=3b-7c$, $Y_2(u)=-U$ and $Y_3(u)=W$. By Lemma~\ref{f2:o:lem:formulas}(i) at $u$,
\[
3b-7c=4p_1',\qquad -U\ge-4p_0'-3p_1'+5p_0'p_1',\qquad W\ge4p_0'+p_1'-9p_0'p_1' .
\]
The first relation gives $c<\frac37b$ and $p_1'<\frac34b$. Adding the other two, and using $p_0'\le\frac16$ (Lemma~\ref{lem:caps}(ii) at $u$),
\[
U-W\le(2+4p_0')\,p_1'\le\tfrac83\,p_1'<2b .
\]
On the other hand $3-2a>0$ and $c<\frac37b$ give
\[
U-W=2a+(4-2a)\,b-(3-2a)\,c\ >\ 2a+(4-2a)\,b-\tfrac37\,(3-2a)\,b=2b+2a+\tfrac17\,(5-8a)\,b .
\]
If $a\le\frac58$, the right side is at least $2b+2a>2b$. If $a>\frac58$, then $2a+\frac17(5-8a)\,b\ge2a+\frac4{21}(5-8a)=\frac1{21}(10a+20)>0$, because $b\le\frac43$. So $U-W>2b$ in both cases, a contradiction.
\end{proof}

\paragraph{A cone of values.} Let
\begin{equation}\label{f2:o:eq:cone}
\mathcal C=\Bigl\{v\in\R^4:\ v_0<0,\quad v_3>0,\quad v_3\le-\tfrac45\,v_0,\quad -v_2\le\tfrac67\,v_3\Bigr\}.
\end{equation}

\begin{lemma}\label{f2:o:lem:conestep}
In an equilibrium:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item no date with support $\{0,1\}$, $\{0,2\}$, $\{0,1,2\}$ or $\{0,2,3\}$ has its current value in $\mathcal C$;
\item if a date with support $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$ has its current value in $\mathcal C$, then its next value lies in $\mathcal C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At a date with support $\{0,1\}$, $\{0,2\}$ or $\{0,1,2\}$, $Y_0>0$ by Lemma~\ref{f2:al:lem:signs}(ii). At a date with support $\{0,2,3\}$ and quit probabilities $(p_0,p_2,p_3)$, Lemma~\ref{f2:al:lem:formulas}(ii) gives
\[
7\,(-Y_2)-6\,Y_3=7p_0\,(4-p_3)-6\,\bigl(4p_0-(3-p_0)\,p_2\bigr)=p_0\,(4-7p_3)+6p_2\,(3-p_0)>0,
\]
because $p_3\le\frac47$, $p_0<1$ and $p_2>0$. So $-Y_2>\frac67Y_3$, and $Y\notin\mathcal C$.

(b) Let $Y\in\mathcal C$.

\emph{Support $\{0,3\}$.} Let $(p_0,p_3)$ be the quit probabilities and $(a,c)$ the odds; $a\le\frac15$. By Lemma~\ref{f2:o:lem:formulas}(ii), $Y_0=-4p_3$ and $Y_3=4p_0$, so that $Y\in\mathcal C$ gives $p_0\le\frac45p_3$ and $-Y_2\le\frac{24}7p_0$. The first of these reads $5a\,(1+c)\le4c\,(1+a)$, that is $a\,(5+c)\le4c$; hence $a\le\frac45c$. The next value has $X_0=-7c<0$, $X_3=5a>0$ and $X_3=5a\le4c<\frac{28}5c=-\frac45X_0$. Finally, since $(1+a)\,p_0=a$,
\[
-X_2=(1+a)(1+c)\,(-Y_2)+3a-3c-ac\ \le\ \tfrac{24}7\,a\,(1+c)+3a-3c-ac=\tfrac{45}7\,a-3c+\tfrac{17}7\,ac ,
\]
and therefore
\[
\tfrac67\,X_3+X_2\ \ge\ \tfrac{30}7\,a-\tfrac{45}7\,a+3c-\tfrac{17}7\,ac=\tfrac17\,(21c-15a-17ac)\ \ge\ \tfrac17\,\bigl(21-12-\tfrac{17}5\bigr)\,c>0,
\]
where we used $15a\le12c$ and $17ac\le\frac{17}5c$. So $X\in\mathcal C$.

\emph{Supports $\{1,3\}$ and $\{0,1,3\}$.} Let $(p_0,p_1,p_3)$ be the quit probabilities, with $p_0=0$ for the support $\{1,3\}$; then $p_0\le\frac16$, $0<p_1$ and $0<p_3\le\frac27$. By Lemma~\ref{f2:o:lem:formulas}(iii) and~(iv), $Y_3=4p_0+p_1-9p_0p_1$ and $Y_0\ge4\,(p_1-p_3+p_1p_3)$ for both supports. Since $5Y_3+4Y_0\le0$ on $\mathcal C$, the number
\begin{equation}\label{f2:o:eq:K}
K=5\,(4p_0+p_1-9p_0p_1)+16\,(p_1-p_3+p_1p_3)=20p_0+21p_1-45p_0p_1-16p_3+16p_1p_3
\end{equation}
satisfies $K\le0$. By~\eqref{f2:o:eq:F},
\[
\begin{aligned}
5F_3+4F_0&=-5p_0-14p_1+12p_3+35p_0p_1-3p_0p_3-p_1p_3-28p_0p_1p_3,\\
-7F_2-6F_3&=-15p_0-9p_1+21p_3+45p_0p_1-23p_0p_3-32p_1p_3+44p_0p_1p_3,
\end{aligned}
\]
and consequently
\[
\begin{aligned}
5F_3+4F_0+\tfrac23\,K&=\tfrac{25}3\,p_0+5p_0p_1+p_3\,\bigl(\tfrac43-3p_0\bigr)+p_1p_3\,\bigl(\tfrac{29}3-28p_0\bigr),\\
-7F_2-6F_3+\tfrac34\,K&=p_1\,\bigl(\tfrac{27}4-20p_3\bigr)+p_3\,(9-23p_0)+\tfrac{45}4\,p_0p_1+44p_0p_1p_3 .
\end{aligned}
\]
For $p_0\le\frac16$ and $p_3\le\frac27$ the four brackets are positive ($\frac43-\frac12$, $\frac{29}3-\frac{14}3$, $\frac{27}4-\frac{40}7$ and $9-\frac{23}6$), so both right sides are positive. With $K\le0$ this gives
\begin{equation}\label{f2:o:eq:scores}
5F_3+4F_0>0\qquad\text{and}\qquad 7F_2+6F_3<0 .
\end{equation}
By Lemma~\ref{f2:lem:onedate}(i), $(1-h)\,X=Y-F$ with $1-h>0$. Hence, by~\eqref{f2:o:eq:scores} and $Y\in\mathcal C$,
\[
\begin{aligned}
5\,(1-h)\bigl(X_3+\tfrac45X_0\bigr)&=(5Y_3+4Y_0)-(5F_3+4F_0)<0,\\
7\,(1-h)\bigl(\tfrac67X_3+X_2\bigr)&=(6Y_3+7Y_2)-(6F_3+7F_2)>0 .
\end{aligned}
\]
Finally $X_3=5a+(3-4a)\,s>0$ for both supports, where $(a,s)$ are the odds of players $0$ and $1$ ($a=0$ for the support $\{1,3\}$, and $a\le\frac15$), and then $X_0<-\frac54X_3<0$. So $X\in\mathcal C$.
\end{proof}

\begin{lemma}\label{f2:lem:cone}
In an avoiding equilibrium no date has its current value in the cone $\mathcal C$ of~\eqref{f2:o:eq:cone}.
\end{lemma}

\begin{proof}
Suppose that $Y(t)\in\mathcal C$. Replacing $t$ by the next non-idle date if necessary, which has the same current value, we may assume that $t$ is not idle. Let $t=t_1<t_2<\cdots$ be the non-idle dates from $t$ on. We show by induction that $Y(t_k)\in\mathcal C$ and that the support of $t_k$ is $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$. If $Y(t_k)\in\mathcal C$, then by Lemma~\ref{f2:o:lem:conestep}(a) the support of $t_k$ is none of $\{0,1\}$, $\{0,2\}$, $\{0,2,3\}$, so it is one of the other three supports of an avoiding equilibrium; by Lemma~\ref{f2:o:lem:conestep}(b), $Y(t_{k+1})=Y(t_k+1)\in\mathcal C$. Hence player $2$ is not active at any date from $t$ on, and Lemma~\ref{f2:lem:R1} gives $\sum_{r=t}^{v}h(r)\le\sum_{r=t}^{v}\lambda(r)\le\frac{107}9$ for every $v\ge t$. This contradicts Lemma~\ref{f2:lem:hazard}.
\end{proof}

\paragraph{A date with support $\{0,2,3\}$ is not followed by $\{0,3\}$.}

\begin{lemma}\label{f2:o:lem:023to03}
In an avoiding equilibrium, a date with support $\{0,2,3\}$ is not followed by a date with support $\{0,3\}$.
\end{lemma}

The equilibrium is assumed to be avoiding because the proof ends with Lemma~\ref{f2:lem:cone}; up to that point it uses the conditions of the two dates only.

\begin{proof}
Let $t$ have support $\{0,2,3\}$ and odds $(a,b,c)$, and suppose that it is followed by a date $u$ with support $\{0,3\}$, quit probabilities $(p_0',p_3')$ and odds $(d,e)$; $d\le\frac15$. Put
\[
E=7c-3b,\qquad G=(7+2c)\,a-3c,\qquad W=5a-(4-2a)\,b .
\]
By Lemma~\ref{f2:al:lem:formulas}(ii) at $t$ and Lemma~\ref{f2:o:lem:formulas}(ii) at $u$,
\[
-E=Y_0(u)=-4p_3',\qquad W=Y_3(u)=4p_0',\qquad -G=Y_2(u)\ge-p_0'\,(4-p_3') .
\]
So $E>0$, $W>0$ and $G\le W\,(1-\frac1{16}E)$. Since
\[
7\,\Bigl[W\,\bigl(1-\tfrac1{16}E\bigr)-G\Bigr]=\bigl(3-2a-\tfrac7{16}W\bigr)\,E-14a-(19-8a)\,b ,
\]
we obtain $\bigl(3-2a-\frac7{16}W\bigr)\,E\ge14a+(19-8a)\,b\ge14a>0$. Hence $3-2a-\frac7{16}W>0$ and $E\ge14a/(3-2a-\frac7{16}W)$. The right side increases with $a$, and $a\ge\frac15W$ because $W\le5a$. Therefore
\[
E\ \ge\ \frac{\frac{14}5\,W}{3-\frac25W-\frac7{16}W}=\frac{224\,W}{240-67\,W},\qquad\text{that is}\qquad p_3'\ge\frac{56\,p_0'}{60-67\,p_0'} ,
\]
where the denominators are positive because $3-\frac25W-\frac7{16}W\ge3-2a-\frac7{16}W$. In terms of the odds, since $x/(1-x)$ increases with $x$,
\begin{equation}\label{f2:o:eq:ed}
e\ \ge\ \frac{56\,p_0'}{60-123\,p_0'}=\frac{56\,d}{60-63\,d}\ \ge\ \frac{14}{15}\,d .
\end{equation}
Now consider the next value $X'=Y(u+1)$ of the date $u$. By Lemma~\ref{f2:o:lem:formulas}(ii), $X_0'=-7e<0$, $X_3'=5d>0$, and $X_3'=5d<\frac{28}5\cdot\frac{14}{15}\,d\le\frac{28}5e=-\frac45X_0'$ by~\eqref{f2:o:eq:ed}. Moreover $(1+d)(1+e)\,p_0'\,(4-p_3')=d\,(4+3e)$, so that
\[
-X_2'=(1+d)(1+e)\,G+3d-3e-de\ \le\ d\,(4+3e)+3d-3e-de=7d-(3-2d)\,e ,
\]
and by~\eqref{f2:o:eq:ed}
\[
(3-2d)\,e-\tfrac{19}7\,d\ \ge\ \frac{56\,(3-2d)\,d}{60-63\,d}-\frac{19}7\,d=\frac{(36+413\,d)\,d}{7\,(60-63\,d)}>0 .
\]
Hence $-X_2'<7d-\frac{19}7d=\frac{30}7d=\frac67X_3'$. So $Y(u+1)\in\mathcal C$, which contradicts Lemma~\ref{f2:lem:cone}.
\end{proof}

\paragraph{The ratio at a date with support $\{0,2,3\}$ before $\{1,3\}$ or $\{0,1,3\}$.} The next lemma is the source of all information on the last date of a run of dates with support $\{0,2,3\}$. Its parts (i) and (ii) are not consequences of the conditions at the date in question: they hold because the opposite inequalities would send the next value into the cone $\mathcal C$, and Lemma~\ref{f2:lem:cone} concerns the whole future of an avoiding equilibrium.

\begin{lemma}\label{f2:lem:excess}
In an avoiding equilibrium:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item at every date with support $\{1,3\}$, $Y_0>-Y_3$;
\item at every date with support $\{0,1,3\}$, $Y_0>-\frac{21}{20}\,Y_3$;
\item let a date with support $\{0,2,3\}$ and odds $(a,b,c)$ be followed by a date $u$. If $u$ has support $\{1,3\}$, then $a<\frac12$ and $c<\frac57\,a$. If $u$ has support $\{0,1,3\}$, then $a<\frac47$ and $c<\frac34\,a$. In both cases $-X_2>\frac{19}4\,a$; if $u$ has support $\{1,3\}$, then $-X_2>\frac{34}7\,a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Consider a date with support $\{1,3\}$ and odds $(s,c)$, $s\le\frac13$, and suppose that $Y_0\le-Y_3$. We show that $X\in\mathcal C$, which contradicts Lemma~\ref{f2:lem:cone} for the date after it. By Lemma~\ref{f2:o:lem:formulas}(iii), $Y_3=s/(1+s)$, so that $(1+s)(1+c)\,Y_0\le-s\,(1+c)$, and
\[
4\,(s-c+sc)\le(1+s)(1+c)\,Y_0\le-s\,(1+c),\qquad\text{that is}\qquad c\,(4-5s)\ge5s .
\]
Hence $c\ge5s/(4-5s)\ge\frac54s$. Next,
\[
\begin{aligned}
X_0&=(1+s)(1+c)\,Y_0+s-3c+2sc\ \le\ -s\,(1+c)+s-3c+2sc=-(3-s)\,c<0,\\
-X_2&=(1+s)(1+c)\,(-Y_2)+3s-3c+2sc\ \le\ (3s-4sc)+3s-3c+2sc=6s-(3+2s)\,c ,
\end{aligned}
\]
and $X_3=3s>0$. Now $-\frac45X_0\ge\frac45(3-s)\,c\ge4s\,(3-s)/(4-5s)\ge3s=X_3$, because $4\,(3-s)-3\,(4-5s)=11s\ge0$; and $-X_2\le6s-3c\le6s-\frac{15}4s<\frac{18}7s=\frac67X_3$, because $\frac{15}4>\frac{24}7$. So $X\in\mathcal C$.

(ii) Consider a date with support $\{0,1,3\}$ and odds $(a,s,c)$, $a\le\frac15$, $s\le\frac13$, and suppose that $Y_0\le-\frac{21}{20}Y_3$. Again we show that $X\in\mathcal C$. Put
\[
\begin{gathered}
L_0=4a+s-4as,\qquad L=4s\,(1+a)+\tfrac{21}{20}\,L_0,\qquad M=4\,(1-s)(1+a)-\tfrac{21}{20}\,L_0,\\
w=5a+(3-4a)\,s,\qquad r=3-2a+(2-a)\,s .
\end{gathered}
\]
By Lemma~\ref{f2:o:lem:formulas}(iv), the hypothesis reads $4\,(s-c+sc)(1+a)+\frac{21}{20}L_0\,(1+c)\le0$, that is $L\le c\,M$. Since $L>0$, this gives $M>0$ and $c\ge L/M$. The next value has $X_3=w>0$, $X_0=5s-(7-6s)\,c$ and $-X_2\le7a+6s-as-r\,c$. Therefore, since $7-6s>0$ and $r>0$,
\[
\begin{aligned}
5M\,\bigl(-\tfrac45X_0-X_3\bigr)&=4\,(7-6s)\,c\,M-(20s+5w)\,M\ \ge\ 4\,(7-6s)\,L-(20s+5w)\,M,\\
7M\,\bigl(\tfrac67X_3+X_2\bigr)&\ge7r\,c\,M-(19a+24s+17as)\,M\ \ge\ 7r\,L-(19a+24s+17as)\,M,
\end{aligned}
\]
where $49a+42s-7as-6w=19a+24s+17as$ was used. Expanding,
\[
\begin{aligned}
4\,(7-6s)\,L-(20s+5w)\,M={}&4a^2s^2-9a^2s+5a^2-\tfrac{516}5\,as^2+\tfrac{2137}{20}\,as+\tfrac{88}5\,a+\tfrac{1111}{20}\,s^2+\tfrac75\,s,\\
7r\,L-(19a+24s+17as)\,M={}&-2a^2s^2-27a^2s-55a^2+\tfrac{429}{10}\,as^2+\tfrac{333}{20}\,as+\tfrac{61}5\,a\\
&+\tfrac{1919}{10}\,s^2+\tfrac{201}{20}\,s .
\end{aligned}
\]
In the first polynomial $9a^2s\le3a^2<5a^2$ and $\frac{516}5as^2\le\frac{172}5as<\frac{2137}{20}as$, because $s\le\frac13$. In the second, $55a^2\le11a<\frac{61}5a$, $27a^2s\le\frac{27}5as<\frac{333}{20}as$ and $2a^2s^2\le\frac25as^2<\frac{429}{10}as^2$, because $a\le\frac15$. Since $s>0$, both polynomials are positive. Hence $X_3<-\frac45X_0$, so that $X_0<0$, and $-X_2<\frac67X_3$: $X\in\mathcal C$.

(iii) Let $t$ be the date with support $\{0,2,3\}$ and put $U=(7+2c)\,a-3c$. By Lemma~\ref{f2:al:lem:formulas}(ii), $Y_0(u)=3b-7c$, $Y_2(u)=-U=X_2(t)$ and $Y_3(u)=5a-(4-2a)\,b$. Since $Y_0(u)\ge-\frac65$ (Lemma~\ref{f2:lem:box}) and $b\le\frac43$, we have $c\le\frac1{35}(15b+6)\le\frac{26}{35}$. Also $U=7a-(3-2a)\,c\ge7a-3c$.

Let $u$ have support $\{1,3\}$ and quit probabilities $(q_1,q_3)$. By Lemma~\ref{f2:o:lem:formulas}(iii), $q_1=Y_3(u)$ and $-U=Y_2(u)\ge-q_1\,(3-7q_3)\ge-3q_1$, and $q_1\le\frac14$. So $7a-3c\le U\le\frac34$ and
\[
a\le\tfrac17\,\bigl(\tfrac34+3\cdot\tfrac{26}{35}\bigr)=\tfrac{417}{980}<\tfrac12 .
\]
By (i) at $u$, $0<Y_0(u)+Y_3(u)=5a-(1-2a)\,b-7c\le5a-7c$. Hence $c<\frac57a$ and $U\ge7a-3c>\frac{34}7a>\frac{19}4a$.

Let $u$ have support $\{0,1,3\}$. Since $Y_2(u)\ge-\frac73$ (Lemma~\ref{f2:lem:box}), $(7+2c)\,a\le\frac73+3c$. The quotient $(\frac73+3c)/(7+2c)$ increases with $c$, its derivative being $\frac{49}3/(7+2c)^2$, and $c\le\frac{26}{35}$; so
\[
a\le\frac{\frac73+3\cdot\frac{26}{35}}{7+2\cdot\frac{26}{35}}=\frac{479}{891}<\frac47 .
\]
By (ii) at $u$, $0<Y_0(u)+\frac{21}{20}Y_3(u)=\frac{21}4a-\bigl(\frac65-\frac{21}{10}a\bigr)\,b-7c\le\frac{21}4a-7c$, because $\frac65-\frac{21}{10}a>0$ for $a<\frac47$. Hence $c<\frac34a$ and $U\ge7a-3c>\frac{19}4a$.
\end{proof}

\paragraph{Runs of dates with support $\{0,2,3\}$ are finite.} For $v\in\R^4$ let
\[
\Psi(v)=-v_0-\tfrac65\,v_2-\tfrac{13}6\,v_3 .
\]

\begin{lemma}\label{f2:lem:clock023}
In an equilibrium, let a date have support $\{0,2,3\}$ and odds $(a,b,c)$, and let its next value satisfy $X_2\le0$; this is the case if the date is followed by a date with support $\{0,2,3\}$. Then
\[
\Psi(X)-\Psi(Y)\ \ge\ \frac{a+b+c}{2700} .
\]
Consequently, in an equilibrium every run of dates with support $\{0,2,3\}$ is finite.
\end{lemma}

The proof uses $0<a\le1$, $0<b,c\le\frac43$ (Lemma~\ref{lem:caps}(i)), $-\frac73\le X_2$ (Lemma~\ref{f2:lem:box}), the hypothesis $X_2\le0$ and the equalities of the three active players; the condition of player $1$ is not used.

\begin{proof}
If the date is followed by a date $u$ with support $\{0,2,3\}$, then $X_2=Y_2(u)<0$ by Lemma~\ref{f2:al:lem:signs}(iii). Let $\Delta=(1+a)(1+b)(1+c)$. Inserting $X_0=3b-7c$, $X_2=-(7+2c)\,a+3c$, $X_3=5a-(4-2a)\,b$ (Lemma~\ref{f2:al:lem:formulas}(ii)) and~\eqref{f2:o:eq:odds023} and clearing denominators, we find
\begin{equation}\label{f2:o:eq:clock}
30\,\Delta\,\bigl[\Psi(X)-\Psi(Y)\bigr]=C_0+C_1\,b+C_2\,b^2,
\end{equation}
where
\[
\begin{aligned}
C_0&=a\,(43-73a)+c\,(-18+133a-a^2)+c^2\,(102+174a+72a^2),\\
C_1&=5-17a-203a^2+c\,(197+283a-131a^2)+c^2\,(102+174a+72a^2),\\
C_2&=(1+c)\,(170+40a-130a^2).
\end{aligned}
\]
The hypotheses on $X_2$ read $0\le(7+2c)\,a-3c\le\frac73$, that is
\begin{equation}\label{f2:o:eq:crange}
c\le\frac{7a}{3-2a}\le7a,\qquad\text{and}\qquad c\ge\frac{7\,(a-\frac13)}{3-2a}\ge\frac73\,\bigl(a-\tfrac13\bigr)\quad\text{if }a\ge\tfrac13 .
\end{equation}

\emph{The coefficients of $b^2$ and $b$.} Since $170+40a-130a^2=80+(1-a)(90+130a)$, we have $C_2\ge80$. We claim that $C_1\ge5-\frac{254}3a$. The terms of $C_1$ with $c$ are nonnegative, because $283a-131a^2\ge0$. If $a\le\frac13$, then $-17a-203a^2+\frac{254}3a=\frac{203}3a\,(1-3a)\ge0$. If $a\ge\frac13$, then by~\eqref{f2:o:eq:crange}
\[
197c-17a-203a^2+\tfrac{254}3\,a\ \ge\ 197\cdot\tfrac73\,\bigl(a-\tfrac13\bigr)-\tfrac{203}3\,a\,(3a-1)=\bigl(a-\tfrac13\bigr)\bigl(\tfrac{1379}3-203a\bigr)\ \ge0 .
\]
Hence, completing the square,
\[
C_1\,b+C_2\,b^2\ \ge\ 5b-\tfrac{254}3\,ab+80\,b^2=5b+80\,\bigl(b-\tfrac{127}{240}\,a\bigr)^2-\tfrac{16129}{720}\,a^2\ \ge\ 5b-23\,a^2 .
\]

\emph{The constant coefficient.} Since $133a-a^2\ge132a$ and the term with $c^2$ is nonnegative, $C_0-23a^2\ge a\,(43-96a)+c\,(132a-18)$. We show that this is at least $a$, in three ranges of $a$. If $a\le\frac3{22}$, then $132a-18\le0$, and by~\eqref{f2:o:eq:crange}
\[
a\,(43-96a)+c\,(132a-18)\ \ge\ a\,\frac{(43-96a)(3-2a)-7\,(18-132a)}{3-2a}=a\,\frac{3+550a+192a^2}{3-2a}\ \ge\ a .
\]
If $\frac3{22}\le a\le\frac13$, the term with $c$ is nonnegative and $43-96a\ge11$. If $a\ge\frac13$, then by~\eqref{f2:o:eq:crange}
\[
\begin{aligned}
a\,(43-96a)+c\,(132a-18)-a\ &\ge\ a\,(42-96a)+\tfrac73\,\bigl(a-\tfrac13\bigr)(132a-18)\\
&=\tfrac19\,\bigl[30+(3a-1)\bigl(116+212\,(3a-1)\bigr)\bigr]>0 .
\end{aligned}
\]

\emph{Conclusion.} By~\eqref{f2:o:eq:clock} and the two steps, $30\,\Delta\,[\Psi(X)-\Psi(Y)]\ge a+5b\ge\frac18(a+b+c)$, where the last inequality uses $c\le7a$. Since $\Delta\le2\cdot(\frac73)^2=\frac{98}9$ and $8\cdot30\cdot\frac{98}9=\frac{7840}3<2700$, the inequality of the lemma follows.

\emph{Runs.} Suppose that $t_1<t_2<\cdots$ is an infinite run of dates with support $\{0,2,3\}$. These are all the non-idle dates from $t_1$ on, and $Y(t_{k+1})=Y(t_k+1)$. By the first part, and since the odds of a player are at least its quit probability and $\lambda\ge h$,
\[
\Psi\bigl(Y(t_{k+1})\bigr)-\Psi\bigl(Y(t_k)\bigr)\ \ge\ \frac{\lambda(t_k)}{2700}\ \ge\ \frac{h(t_k)}{2700}\qquad\text{for every }k .
\]
Values are bounded by $4$ in absolute value, so $|\Psi(Y(t))|\le4\,(1+\frac65+\frac{13}6)$ for every $t$. Summing over $k$, we obtain $\sum_{r\ge t_1}h(r)=\sum_kh(t_k)<\infty$, against Lemma~\ref{f2:lem:hazard}.
\end{proof}

\paragraph{Two dates with support $\{0,2,3\}$ before $\{1,3\}$ or $\{0,1,3\}$.} The last exclusion of this subsection is reduced by hand to the statement that two systems of polynomial inequalities have no solution, and that statement is proved by a program. We first state it. For real numbers $a\ge0$ and $\beta,\gamma\ge0$ put
\begin{equation}\label{f2:o:eq:norm}
\begin{gathered}
x_+=3\beta-7\gamma,\qquad U_+=7-(3-2a)\,\gamma,\qquad W_+=5-(4-2a)\,\beta,\\
x=\frac{\beta-4\gamma+4a\beta\gamma}{(1+a\beta)(1+a\gamma)},\qquad U=\frac{4+3a\gamma}{(1+a)(1+a\gamma)},\qquad W=\frac{4-(3-2a)\,\beta}{(1+a)(1+a\beta)},\\
\Gamma=2\,(1-a\beta)+\gamma\,(5+a+6a\beta+8a^2\beta),\qquad \Delta=(1+a)(1+a\beta)(1+a\gamma),\\
T=-2-\beta+3\gamma+a\beta+4a\gamma+2a\beta\gamma+4a^2\beta\gamma,
\end{gathered}
\end{equation}
and for a further real number $\nu\ge0$
\begin{equation}\label{f2:o:eq:pred}
\mu=\frac{W+4\nu}{5+2a\nu},\qquad\kappa=\frac{3\nu-x}7,\qquad\Lambda=2\mu+\kappa\,(5+a\mu+6a\nu+8a^2\mu\nu).
\end{equation}
In the proof of Lemma~\ref{f2:lem:double}, $(a,a\beta,a\gamma)$ will be the odds of the second of the two dates with support $\{0,2,3\}$ and $(a\mu,a\nu,a\kappa)$ those of the first; $a\,(x_+,-U_+,W_+)$ and $a\,(x,-U,W)$ will be the next and the current values of players $0$, $2$, $3$ at the second date. The equation
\begin{equation}\label{f2:o:eq:quad}
6a\,\nu^2+(151-2ax+6aW-14aU)\,\nu=35\,U-(49-2ax)\,W-15\,x
\end{equation}
will express that player $2$ is indifferent at the first date.

\emph{System \textup{(C1)}}, in the unknowns $a,\beta,\gamma,\nu>0$. Let $\zeta=(W_+-\frac14x_+)/(1-aW_+)$.
\begin{enumerate}[label=\textup{(C1.\arabic*)},nosep]
\item $W_+\ge\frac{34}{21}$, $aW_+\le\frac14$ and $x_++W_+>0$;
\item $a\zeta\le\frac27$;
\item $U_+\le(3-7a\zeta)\,W_+$;
\item $\zeta\le\frac12\,\Gamma$;
\item $W>0$;
\item equation~\eqref{f2:o:eq:quad} holds, $\mu>0$ and $\kappa>0$;
\item $(2\zeta-T)/\Delta\le\Lambda$.
\end{enumerate}

\emph{System \textup{(C2)}}, in the unknowns $a,\beta,\gamma,\delta,\nu>0$. Let
\[
e=\frac{W_+-\delta}{4-9a\delta},\qquad j=\frac{\delta-\frac14x_+}{1-a\delta},\qquad \chi=(4-9aj)\,e+2j .
\]
\begin{enumerate}[label=\textup{(C2.\arabic*)},nosep]
\item $W_+\ge\frac{19}{12}$, $aW_+\le\frac{11}{12}$ and $x_++\frac{21}{20}W_+>0$;
\item $a\delta\le\frac14$, $0<ae\le\frac16$ and $0<aj\le\frac27$;
\item $U_+\le(1-aj)(4e+3\delta-5ae\delta)+aj\,(3e-4\delta+3ae\delta)$;
\item $\chi\le\Gamma$;
\item $W>0$;
\item equation~\eqref{f2:o:eq:quad} holds, $\mu>0$ and $\kappa>0$;
\item $(\chi-T)/\Delta\le\Lambda$.
\end{enumerate}

\begin{lemma}[computer-assisted]\label{f2:o:lem:cover}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item System \textup{(C1)} has no solution $(a,\beta,\gamma,\nu)$ with $0<a\le\frac{21}{136}$, $0<\beta\le\frac{71}{77}$, $0<\gamma\le\frac57$ and $\nu>0$.
\item System \textup{(C2)} has no solution $(a,\beta,\gamma,\delta,\nu)$ with $0<a\le\frac{17}{57}$, $0<\beta\le\frac{205}{204}$, $0<\gamma\le\frac34$, $0<\delta\le5$ and $\nu>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof is a computation in interval arithmetic, listed in Section~\ref{f2:sec:computer}, on a finite cover of the closed boxes
\[
\mathcal B_1=\bigl[0,\tfrac{21}{136}\bigr]\times\bigl[0,\tfrac{71}{77}\bigr]\times\bigl[0,\tfrac57\bigr],\qquad
\mathcal B_2=\bigl[0,\tfrac{17}{57}\bigr]\times\bigl[0,\tfrac{205}{204}\bigr]\times\bigl[0,\tfrac34\bigr]\times[0,5]
\]
of the parameters $(a,\beta,\gamma)$ and $(a,\beta,\gamma,\delta)$. The unknown $\nu$ is not a parameter of the cover: it is eliminated on each box. We describe what the program does.

\emph{Arithmetic.} The program works with closed intervals whose endpoints are rational numbers, stored as fractions of integers of unlimited size; all operations on endpoints and all comparisons are exact, and no floating-point number is used. The sum, the difference and the product of two intervals are the smallest intervals that contain all sums, differences and products of their elements. A quotient is formed only when the divisor is an interval that does not contain zero, and is then the product with the interval of the reciprocals; the program stops with an error if it meets a divisor that contains zero, which does not happen. Consequently, when an expression is evaluated on intervals that contain the values of its arguments, the resulting interval contains the value of the expression. Below, ``the interval for'' a quantity is the interval obtained in this way from the box, and a quantity is \emph{intersected with} a set when it is known that at every solution the quantity lies in that set.

\emph{What is done on a box of $\mathcal B_1$.} A box is a product of three closed intervals with rational endpoints. In the formulas~\eqref{f2:o:eq:norm} the divisors $1+a$, $1+a\beta$, $1+a\gamma$ are at least $1$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The program forms the intervals for $x_+$, $W_+$ and $U_+$. If the upper endpoint for $W_+$ is below $\frac{34}{21}$, or the lower endpoint for $aW_+$ exceeds $\frac14$, or the upper endpoint for $x_++W_+$ is not positive, then \textup{(C1.1)} fails at every point of the box, and the box is \emph{discarded}. Otherwise $W_+$ is intersected with $[\frac{34}{21},\infty)$ and $aW_+$ with $[0,\frac14]$.
\item It forms the interval for $\zeta$; the divisor $1-aW_+$ is at least $\frac34$. The box is discarded if the lower endpoint for $a\zeta$ exceeds $\frac27$, or the lower endpoint for $U_+-(3-7a\zeta)\,W_+$ is positive, or the lower endpoint for $\zeta-\frac12\Gamma$ is positive: then \textup{(C1.2)}, \textup{(C1.3)} or \textup{(C1.4)} fails at every point of the box at which \textup{(C1.1)} holds.
\item It forms the intervals for $x$, $U$ and $W$. The box is discarded if the upper endpoint for $W$ is not positive, by \textup{(C1.5)}. Otherwise $W$ is intersected with $[0,\infty)$.
\item It forms the intervals for the two sides of~\eqref{f2:o:eq:quad}, namely for $\theta=151-2ax+6aW-14aU$ and for $\eta=35\,U-(49-2ax)\,W-15\,x$. If the lower endpoint for $\theta$ is not positive, the box is \emph{cut}. Otherwise $\theta>0$ on the box, and a solution has $\theta\,\nu\le\theta\,\nu+6a\nu^2=\eta$. If the upper endpoint for $\eta$ is not positive, the box is discarded: by \textup{(C1.6)} it contains no solution with $\nu>0$. Otherwise every solution in the box has $0<\nu\le\bar\nu$, where $\bar\nu$ is the upper endpoint for $\eta/\theta$, and the program forms the intervals for $\mu$, $\kappa$, $a\mu$, $a\nu$ and $a^2\mu\nu$ of~\eqref{f2:o:eq:pred} with $\nu$ in $[0,\bar\nu]$; the divisor $5+2a\nu$ is at least $5$. If the upper endpoint for $\mu$ or for $\kappa$ is not positive, the box is discarded, by \textup{(C1.6)}. Otherwise let $\bar\Lambda$ be the number obtained from the formula for $\Lambda$ in~\eqref{f2:o:eq:pred} by replacing $\mu$, $\kappa$, $a\mu$, $a\nu$ and $a^2\mu\nu$ by the upper endpoints of their intervals. At a solution all these quantities are positive, so $\Lambda\le\bar\Lambda$.
\item It forms the interval for $(2\zeta-T)/\Delta$. If its lower endpoint exceeds $\bar\Lambda$, then \textup{(C1.7)} fails at every solution in the box, and the box is discarded.
\item A box that has not been discarded is cut.
\end{enumerate}

\emph{What is done on a box of $\mathcal B_2$.} The steps are the same, with the following changes. In step (a) the three tests are those of \textup{(C2.1)}: the upper endpoint for $W_+$ is below $\frac{19}{12}$, the lower endpoint for $aW_+$ exceeds $\frac{11}{12}$, or the upper endpoint for $x_++\frac{21}{20}W_+$ is not positive; then $W_+$ is intersected with $[\frac{19}{12},\infty)$. In step (b) the program intersects $a\delta$ with $[0,\frac14]$ and discards the box if the intersection is empty; it forms the intervals for $e$ and $j$, whose divisors $4-9a\delta$ and $1-a\delta$ are at least $\frac74$ and $\frac34$; it discards the box if the upper endpoint for $e$ or for $j$ is not positive, or the lower endpoint for $ae$ exceeds $\frac16$, or the lower endpoint for $aj$ exceeds $\frac27$, by \textup{(C2.2)}; it intersects $e$ and $j$ with $[0,\infty)$, $ae$ with $[0,\frac16]$ and $aj$ with $[0,\frac27]$; and it discards the box if the lower endpoint for the difference of the two sides of \textup{(C2.3)} is positive, or the lower endpoint for $\chi-\Gamma$ is positive. Steps (c) and (d) are unchanged. In step (e), $2\zeta$ is replaced by $\chi$.

\emph{The covers.} The program starts with the box $\mathcal B_1$, respectively $\mathcal B_2$. A box that is cut is replaced by its two closed halves with respect to one coordinate, the coordinates being taken in turn in the order $a,\beta,\gamma$, respectively $a,\beta,\gamma,\delta$, according to the number of cuts from which the box results; the two halves cover the box. The program stops when no box is left. For $\mathcal B_1$ it examines $117$ boxes: $58$ are cut and $59$ are discarded, namely $9$ in step (a), $25$ in step (b) ($1$ by \textup{(C1.2)}, $20$ by \textup{(C1.3)}, $4$ by \textup{(C1.4)}) and $25$ in step (e); no box results from more than $12$ cuts. For $\mathcal B_2$ it examines $20{,}535$ boxes: $10{,}267$ are cut and $10{,}268$ are discarded, namely $626$ in step (a), $6{,}906$ in step (b) ($1{,}526$ by \textup{(C2.2)}, $5{,}342$ by \textup{(C2.3)}, $38$ by \textup{(C2.4)}), $78$ in step (d) and $2{,}658$ in step (e); no box results from more than $24$ cuts. In both cases no box is left undecided, and the discarded boxes cover $\mathcal B_1$, respectively $\mathcal B_2$.

\emph{Conclusion.} A solution of \textup{(C1)} as in (a) has $(a,\beta,\gamma)$ in some discarded box. But a box is discarded only when one of the conditions \textup{(C1.1)} to \textup{(C1.7)} fails at every solution whose parameters lie in the box, as explained at each step. So there is no solution. The same holds for \textup{(C2)}. The faces of the boxes on which a parameter vanishes cause no difficulty: no divisor vanishes there, and the formulas are evaluated on them like on any other part of a box.
\end{proof}

\begin{lemma}\label{f2:lem:double}
In an avoiding equilibrium, let two dates with support $\{0,2,3\}$ be such that the first is followed by the second. Then the second is not followed by a date with support $\{1,3\}$ or $\{0,1,3\}$.
\end{lemma}

\begin{proof}
Let $t_1<t_2<u$ be non-idle dates, each followed by the next, such that $t_1$ and $t_2$ have support $\{0,2,3\}$ and $u$ has support $\{1,3\}$ or $\{0,1,3\}$. Let $(a,b,c)$ be the odds of $t_2$, put $\beta=b/a$ and $\gamma=c/a$, and define the quantities~\eqref{f2:o:eq:norm}. We show that the conditions of the three dates and Lemma~\ref{f2:lem:excess} produce a solution of \textup{(C1)} or of \textup{(C2)} in the range of Lemma~\ref{f2:o:lem:cover}, which is impossible.

\emph{The date $t_2$.} By Lemma~\ref{f2:al:lem:formulas}(ii) and~\eqref{f2:o:eq:odds023},
\begin{equation}\label{f2:o:eq:t2}
\begin{gathered}
\bigl(Y_0(u),\,Y_2(u),\,Y_3(u)\bigr)=a\,(x_+,\,-U_+,\,W_+),\qquad \bigl(Y_0(t_2),\,Y_2(t_2),\,Y_3(t_2)\bigr)=a\,(x,\,-U,\,W),\\
\Delta\,Y_1(t_2)=a\,T+Y_1(u),\qquad Y_1(u)\ge-a\,\Gamma ,
\end{gathered}
\end{equation}
since $Y(u)$ is the next value of $t_2$. At $u$ player $3$ is active and player $2$ is not, so $Y_3(u)>0$ by Lemma~\ref{f2:al:lem:signs}(iv). This implies $W>0$: if $Y_3(t_2)\le0$, then $(3-2a)\,b\ge4a$ by~\eqref{f2:o:eq:odds023}, and
\[
(3-2a)\,Y_3(u)=(3-2a)\bigl(5a-(4-2a)\,b\bigr)\le(3-2a)\,5a-(4-2a)\,4a=-a\,(1+2a)<0 .
\]

\emph{The date $t_1$.} Let $(a\mu',a\nu,a\kappa')$ be the odds of $t_1$; all three are positive. Since $Y(t_2)$ is the next value of $t_1$, Lemma~\ref{f2:al:lem:formulas}(ii) at $t_1$ and~\eqref{f2:o:eq:t2} give, after division by $a$,
\[
3\nu-7\kappa'=x,\qquad 5\mu'-(4-2a\mu')\,\nu=W,\qquad (7+2a\kappa')\,\mu'-3\kappa'=U .
\]
The first two equations say that $\kappa'=\kappa$ and $\mu'=\mu$ in the notation~\eqref{f2:o:eq:pred}; so $\mu>0$ and $\kappa>0$. Inserting them into the third and multiplying by $7\,(5+2a\nu)$, we get
\[
(49+6a\nu-2ax)(W+4\nu)-3\,(3\nu-x)(5+2a\nu)-7\,U\,(5+2a\nu)=0,
\]
and the expansion of the left side is the difference of the two sides of~\eqref{f2:o:eq:quad}. Player $1$ is not active at $t_1$; by the last line of~\eqref{f2:o:eq:odds023} at $t_1$,
\[
-Y_1(t_2)\ \le\ 2a\mu-2a^2\mu\nu+a\kappa\,(5+a\mu+6a\nu+8a^2\mu\nu)\ \le\ a\,\Lambda .
\]
With~\eqref{f2:o:eq:t2} this gives
\begin{equation}\label{f2:o:eq:link}
\frac{-Y_1(u)/a-T}{\Delta}\ \le\ \Lambda .
\end{equation}
So far we have \textup{(C1.5)} and \textup{(C1.6)}, which are also \textup{(C2.5)} and \textup{(C2.6)}.

\emph{The date $u$, support $\{1,3\}$.} Let $(q_1,q_3)$ be the quit probabilities of $u$; $q_1\le\frac14$ and $q_3\le\frac27$. By Lemma~\ref{f2:lem:excess}(iii), $\gamma<\frac57$ and $U_+>\frac{34}7$. By Lemma~\ref{f2:o:lem:formulas}(iii) and~\eqref{f2:o:eq:t2},
\begin{equation}\label{f2:o:eq:u13}
q_1=a\,W_+,\qquad a\,U_+\le q_1\,(3-7q_3),\qquad a\,x_+\ge4\,(q_1-q_3+q_1q_3),\qquad Y_1(u)=-2q_3 .
\end{equation}
The first two relations give $aU_+\le3q_1\le\frac34$, hence $a<\frac34\cdot\frac7{34}=\frac{21}{136}<\frac16$, and $U_+\le3W_+$, hence $W_+>\frac{34}{21}$. Moreover $U_+\le3W_+$ reads $(12-6a)\,\beta\le8+(3-2a)\,\gamma$, so that $\beta<(8+\frac{15}7)/11=\frac{71}{77}$. By Lemma~\ref{f2:lem:excess}(i), $x_++W_+>0$. This is \textup{(C1.1)}, and $(a,\beta,\gamma)$ is in the range of Lemma~\ref{f2:o:lem:cover}(a). The third relation of~\eqref{f2:o:eq:u13} reads $q_3\,(1-aW_+)\ge a\,(W_+-\frac14x_+)$, that is
\[
q_3\ge a\,\zeta .
\]
Hence $a\zeta\le\frac27$, which is \textup{(C1.2)}; the second relation of~\eqref{f2:o:eq:u13} gives $U_+\le W_+\,(3-7q_3)\le(3-7a\zeta)\,W_+$, which is \textup{(C1.3)}; and the last relations of~\eqref{f2:o:eq:u13} and~\eqref{f2:o:eq:t2} give $2a\zeta\le2q_3\le a\Gamma$, which is \textup{(C1.4)}. Finally $-Y_1(u)/a=2q_3/a\ge2\zeta$, and~\eqref{f2:o:eq:link} gives \textup{(C1.7)}. So $(a,\beta,\gamma,\nu)$ solves \textup{(C1)}, against Lemma~\ref{f2:o:lem:cover}(a).

\emph{The date $u$, support $\{0,1,3\}$.} Let $(q_0,q_1,q_3)$ be the quit probabilities of $u$; $q_0\le\frac16$, $q_1\le\frac14$ and $q_3\le\frac27$. Put $\delta=q_1/a$. By Lemma~\ref{f2:o:lem:formulas}(iv) and~\eqref{f2:o:eq:t2},
\[
4\,(q_1-q_3+q_1q_3)=a\,x_+,\qquad 4q_0+q_1-9q_0q_1=a\,W_+,\qquad -Y_1(u)=4q_0+2q_3-9q_0q_3 ,
\]
that is, in the notation of \textup{(C2)},
\[
q_3=a\,j,\qquad q_0=a\,e,\qquad -Y_1(u)=a\,\chi .
\]
This gives \textup{(C2.2)}. The condition of the inactive player $2$ at $u$ is
\[
a\,U_+\le(1-q_3)(4q_0+3q_1-5q_0q_1)+q_3\,(3q_0-4q_1+3q_0q_1),
\]
which is \textup{(C2.3)} after division by $a$. The right side is at most $4q_0+3q_1$, because $3q_0-4q_1+3q_0q_1\le4q_0+3q_1$; and $4q_0+3q_1\le\frac{17}{12}$. By Lemma~\ref{f2:lem:excess}(iii), $\gamma<\frac34$ and $U_+>\frac{19}4$; hence $a<\frac{17}{12}\cdot\frac4{19}=\frac{17}{57}<\frac3{10}$. Moreover $3aW_+-(4q_0+3q_1)=q_0\,(8-27q_1)\ge0$, so that $U_+\le3W_+$; hence $W_+>\frac{19}{12}$, and $(12-6a)\,\beta\le8+(3-2a)\,\gamma$ gives $\beta<(8+\frac94)/(12-\frac95)=\frac{205}{204}$. Also $aW_+\le4q_0+q_1\le\frac{11}{12}$, and $x_++\frac{21}{20}W_+>0$ by Lemma~\ref{f2:lem:excess}(ii). This is \textup{(C2.1)}. Since $q_0\,(4-9q_1)\ge0$, we have $q_1\le aW_+$, so $\delta\le W_+\le5$, and $(a,\beta,\gamma,\delta)$ is in the range of Lemma~\ref{f2:o:lem:cover}(b). The last relation of~\eqref{f2:o:eq:t2} gives $\chi\le\Gamma$, which is \textup{(C2.4)}, and~\eqref{f2:o:eq:link} is \textup{(C2.7)}. So $(a,\beta,\gamma,\delta,\nu)$ solves \textup{(C2)}, against Lemma~\ref{f2:o:lem:cover}(b).
\end{proof}

\begin{remark}\label{f2:o:rem:scope}
Lemma~\ref{f2:lem:double} is a statement about avoiding equilibria, not about three stages. Its proof uses the equilibrium beyond the three dates through Lemma~\ref{f2:lem:excess} only, which supplies the bounds $\gamma<\frac57$ and $x_++W_+>0$, respectively $\gamma<\frac34$ and $x_++\frac{21}{20}W_+>0$; these rest on Lemma~\ref{f2:lem:cone}. We do not claim that the conditions of three consecutive stages with these supports, together with the bounds of Lemmas~\ref{f2:lem:box} and~\ref{lem:caps}, are contradictory by themselves.
\end{remark}

\paragraph{What follows a date with support $\{0,2,3\}$.}

\begin{proposition}\label{f2:prop:order}
In an avoiding equilibrium, every date with support $\{0,2,3\}$ is followed by a date with support $\{1,3\}$ or $\{0,1,3\}$, and it is not preceded by a date with support $\{0,2,3\}$.
\end{proposition}

\begin{proof}
Let $t$ be a date with support $\{0,2,3\}$ and $u$ the date that follows it. The support of $u$ is one of the six supports of an avoiding equilibrium. It is not $\{0,1\}$ by Lemma~\ref{f2:o:lem:023to01}, not $\{0,3\}$ by Lemma~\ref{f2:o:lem:023to03}, and not $\{0,2\}$ by Lemma~\ref{f2:lem:run02}. So every date with support $\{0,2,3\}$ is followed by a date with support $\{0,2,3\}$, $\{1,3\}$ or $\{0,1,3\}$.

Suppose that $u$ has support $\{0,2,3\}$. By Lemma~\ref{f2:lem:clock023}, the run of dates with support $\{0,2,3\}$ that starts at $t$ and continues as long as the support remains $\{0,2,3\}$ is finite; it has at least two dates. Let $t_2$ be its last date and $t_1$ the date that precedes $t_2$. Then $t_1$ and $t_2$ have support $\{0,2,3\}$, and $t_2$ is followed by a date whose support is not $\{0,2,3\}$, hence is $\{1,3\}$ or $\{0,1,3\}$ by the first part of the proof. This contradicts Lemma~\ref{f2:lem:double}. So $u$ has support $\{1,3\}$ or $\{0,1,3\}$.

If $t$ were preceded by a date $t'$ with support $\{0,2,3\}$, then $t'$ would be followed by the date $t$ with support $\{0,2,3\}$, against what was just proved.
\end{proof}

\subsection{Avoiding equilibria: runs of dates with support \texorpdfstring{$\{0,2\}$}{\{0,2\}}}\label{f2:sec:runs}

This subsection describes what can follow a date with support $\{0,2\}$. Its two main statements for arbitrary equilibria are Lemma~\ref{f2:lem:run02}, on the dates with support $\{0,2\}$ that come after a date with support $\{0,2,3\}$, and Lemma~\ref{f2:lem:02to013}, on a date with support $\{0,2\}$ followed by a date with support $\{0,1,3\}$. Its two statements for avoiding equilibria (Definition~\ref{f2:def:avoiding}) are Lemma~\ref{f2:lem:ratio01}, a lower bound for the ratio of the odds of players $0$ and $1$ at the dates with support $\{0,1\}$, and Lemma~\ref{f2:lem:order02}, which lists the supports that can come after a run of dates with support $\{0,2\}$.

\paragraph{Conventions.} Throughout, an equilibrium is fixed. As in Section~\ref{f2:sec:alphabet}, every date $t$ gives the stage $\bigl(p(t),Y(t+1),Y(t)\bigr)$ (Lemma~\ref{f2:lem:nocert}), and there is a next non-idle date $u>t$ (Lemma~\ref{f2:lem:hazard}); since an idle date has $Y(t)=Y(t+1)$, the current value of $u$ is the next value of $t$: $Y(u)=Y(t+1)$. We say that $t$ is \emph{followed by} $u$. For a set $M$ of players, the \emph{run with support $M$ that starts at} a date $t_1$ with support $M$ is the sequence $t_1<t_2<\cdots$ in which each date is followed by the next and which is continued as long as the support is $M$. It is \emph{finite} if some $t_k$ is followed by a date whose support is not $M$; then $t_k$ is its last date, and we say that the run is followed by the date that follows $t_k$. A run is \emph{maximal} if in addition $t_1$ is not itself the date that follows a date with support $M$.

When a date $t$ and the date $u$ that follows it are considered together, the letters without a prime belong to $t$: its odds are $(a,s,b,c)$, its current value is $Y$ and its next value is $X=Y(t+1)=Y(u)$. The odds of $u$ carry a prime, $(a',s',b',c')$, and we write
\[
q_i=p_i(u)
\]
for the quit probabilities of $u$; the odds and probabilities of the players who are not active are omitted. Let $Q_i(u)$ be the payoff of player $i$ from quitting at $u$, read off~\eqref{f2:eq:Q} at the probabilities $q$. By~\eqref{f2:eq:rows} at the date $u$, and since $Y(u)=X$,
\begin{equation}\label{f2:d:eq:match}
X_i=Q_i(u)\ \text{ if player $i$ is active at $u$},\qquad X_i\ge Q_i(u)\ \text{ if it is not.}
\end{equation}
All current and next values lie in the box of Lemma~\ref{f2:lem:box}, and the bounds $a,s\le1$ and $b,c\le\frac43$ of Lemma~\ref{lem:caps}(i) are used without further mention.

\paragraph{Order of the statements.} Lemma~\ref{f2:d:lem:date} collects the relations at one date with support $\{0,2\}$ and at two consecutive ones, and shows that runs with support $\{0,2\}$ are finite. Lemmas~\ref{f2:d:lem:to023}, \ref{f2:lem:02to013} and~\ref{f2:d:lem:tolow} treat a date with support $\{0,2\}$ followed by a date with support $\{0,2,3\}$, $\{0,1,3\}$, $\{1,3\}$ or $\{0,1\}$; each of them uses Lemma~\ref{f2:d:lem:date} and the results of Sections~\ref{f2:sec:found} and~\ref{f2:sec:alphabet} only. Lemma~\ref{f2:d:lem:kept} gives an inequality that holds at every date of a run with support $\{0,2\}$ that comes after a date with support $\{0,2,3\}$. Lemma~\ref{f2:lem:run02} combines these lemmas with Lemma~\ref{f2:al:lem:transfer}. All of these hold in every equilibrium. For avoiding equilibria, Lemma~\ref{f2:d:lem:top} bounds the value of player $0$; Lemma~\ref{f2:lem:ratio01} uses Lemmas~\ref{f2:d:lem:date}, \ref{f2:d:lem:to023}, \ref{f2:d:lem:top} and~\ref{f2:d:lem:date01}, Lemma~\ref{f2:al:lem:trap}, and Lemma~\ref{f2:lem:after01}; and Lemma~\ref{f2:lem:order02} uses Lemmas~\ref{f2:d:lem:date}, \ref{f2:d:lem:tolow} and~\ref{f2:lem:ratio01}. Of Section~\ref{f2:sec:avoid} only Definition~\ref{f2:def:avoiding} and Lemma~\ref{f2:lem:after01} are used.

\paragraph{One date with support $\{0,2\}$.}

\begin{lemma}\label{f2:d:lem:date}
In an equilibrium, let $t$ be a date with support $\{0,2\}$ and odds $(a,b)$, followed by the date $u$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $Y_0=p_2$, $Y_2=-4p_0$, and
\[
\begin{gathered}
X_0=3b,\qquad X_2=-7a,\qquad X_1=(1+a)(1+b)\,Y_1+2a+b-ab\ \ge\ -2a\,(1-b),\\
X_3=(1+a)(1+b)\,Y_3+a-b\ \ge\ 5a-4b+2ab .
\end{gathered}
\]
Moreover $a\le\frac13$, that is $p_0\le\frac14$.
\item The support of $u$ is not $\{0,3\}$. If it is $\{0,2\}$ or $\{0,2,3\}$, then $3b\le q_2$, $7a\le4q_0$ and $b\le\frac4{21}$.
\item If $u$ has support $\{0,2\}$, with odds $(a',b')$, then $q_2=3b$ and $4q_0=7a$, that is
\[
b'=\frac{3b}{1-3b}>3b,\qquad a'=\frac{7a}{4-7a}>\frac74\,a,\qquad \frac{b'}{a'}=\frac ba\cdot\frac{12-21a}{7-21b} ,
\]
and $b'/a'\ge b/a$ whenever $b\ge\frac{24}{47}\,a$.
\item The run with support $\{0,2\}$ that starts at $t$ is finite: if the odds of player $2$ at $t$ are $b$, the run has at most $1+\log_3\bigl(4/(3b)\bigr)$ dates.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) All relations except the two for the inactive players $1$ and $3$ that involve $-2a\,(1-b)$ and $Y_3$ are in Lemma~\ref{f2:al:lem:formulas}(i). By~\eqref{f2:eq:thresholds} and~\eqref{f2:eq:H} with $s=c=0$, $X_1\ge H_1=-2a\,(1-b)$. By~\eqref{f2:eq:thresholds} and~\eqref{f2:eq:B} with $s=c=0$, $(1+a)(1+b)\,Y_3=D_3Y_3=B_3+X_3=-a+b+X_3$.

(ii) The current value of $u$ has $Y_0(u)=X_0=3b>0$, whereas $Y_0<0$ at a date with support $\{0,3\}$ (Lemma~\ref{f2:al:lem:signs}(ii)). If $u$ has support $\{0,2\}$, then $Y_0(u)=q_2$ and $-Y_2(u)=4q_0$ by (i). If it has support $\{0,2,3\}$, then $Y_0(u)\le q_2$ and $-Y_2(u)=q_0\,(4-q_3)\le4q_0$ by Lemma~\ref{f2:al:lem:formulas}(ii). In both cases $3b=Y_0(u)\le q_2\le\frac47$ and $7a=-Y_2(u)\le4q_0$.

(iii) By (i) at the date $u$, $q_2=Y_0(u)=3b$ and $4q_0=-Y_2(u)=7a$. Since $q_2<1$ and $q_0<1$, the odds are $b'=3b/(1-3b)>3b$ and $a'=\frac74a/(1-\frac74a)>\frac74a$, and the quotient is as stated, with $7-21b>0$. If $b\ge\frac{24}{47}a$, then $a-b\le\frac{23}{47}a\le\frac{23}{141}<\frac5{21}$, so $12-21a\ge7-21b$ and $b'/a'\ge b/a$.

(iv) Let $t=t_1<t_2<\cdots$ be the run and $b_k$ the odds of player $2$ at $t_k$. By (iii), $b_{k+1}>3b_k$, hence $b_k\ge3^{k-1}b_1$. Since $b_k\le\frac43$, the number of dates of the run is at most $1+\log_3(4/(3b_1))$.
\end{proof}

\paragraph{A date with support $\{0,2\}$ and the date that follows it.} By Lemma~\ref{lem:alphabet} and Lemma~\ref{f2:d:lem:date}(ii), a date with support $\{0,2\}$ is followed by a date with one of the supports $\{0,2\}$, $\{0,2,3\}$, $\{0,1,3\}$, $\{1,3\}$, $\{0,1\}$, or by a date at which players $1$ and $2$ are both active. The next three lemmas give what each of the four supports in the middle of this list requires of the odds $(a,b)$.

\begin{lemma}\label{f2:d:lem:to023}
In an equilibrium, let a date $t$ with support $\{0,2\}$ and odds $(a,b)$ be followed by a date $u$ with support $\{0,2,3\}$. Then $a\le\frac{19}{98}$, $b\le\frac4{21}$ and
\[
b\,\Bigl(5-\frac{13}4\,a\Bigr)<2a ;\qquad\text{in particular}\quad \frac ba<\frac{24}{47}.
\]
\end{lemma}

\begin{proof}
The current values of the three active players of $u$ are $Y_0(u)=V$, $Y_2(u)=-U$ and $Y_3(u)=W$ with $V=3b$, $U=7a$ and $W=X_3\ge5a-4b+2ab$ (Lemma~\ref{f2:d:lem:date}(i)). By Lemma~\ref{f2:al:lem:formulas}(ii) at the date $u$, $U\le\frac{19}{14}$, so $a\le\frac{19}{98}$; and $b\le\frac4{21}$ by Lemma~\ref{f2:d:lem:date}(ii). By Lemma~\ref{f2:al:lem:formulas}(iii), $x=q_3\in(0,\frac47]$ is a zero of the polynomial $P$ of~\eqref{f2:al:eq:quad}; this polynomial is convex because $e_2\ge4$, and $P(x)=(4-x)(1+7x)\bigl(\Phi(x)-W\bigr)$ gives $P(0)=4\,\bigl(\Phi(0)-W\bigr)$ and $P(\frac47)=\frac{120}7\bigl(\Phi(\frac47)-W\bigr)$. With $U=7a$ and $V=3b$,
\[
\Phi(0)=7a-9b+\frac{21}4\,ab,\qquad \Phi\bigl(\tfrac47\bigr)=\frac{91}{10}\,a-\frac95\,b-\frac{48}{35}+\frac{49}{40}\,ab ,
\]
and therefore
\[
\begin{aligned}
W-\Phi(0)&\ge5a-4b+2ab-\Phi(0)=b\,\Bigl(5-\frac{13}4\,a\Bigr)-2a,\\
W-\Phi\bigl(\tfrac47\bigr)&\ge5a-4b+2ab-\Phi\bigl(\tfrac47\bigr)=\frac{48}{35}-\frac{41}{10}\,a-\frac{11}5\,b+\frac{31}{40}\,ab\\
&\ge\frac{48}{35}-\frac{41}{10}\cdot\frac{19}{98}-\frac{11}5\cdot\frac4{21}=\frac{463}{2940}>0 .
\end{aligned}
\]
Suppose that $b\,(5-\frac{13}4a)\ge2a$. Then $P(0)\le0$ and $P(\frac47)<0$, and by convexity $P(x)\le(1-\frac74x)\,P(0)+\frac74x\,P(\frac47)<0$ for $0<x\le\frac47$. So $P$ has no zero in $(0,\frac47]$, a contradiction. Finally $a\le\frac13$ gives $5-\frac{13}4a\ge\frac{47}{12}$, hence $\frac{47}{12}\,b<2a$.
\end{proof}

The proof does not use the sign of $Y_1$ or of $X_1$ at the date $t$. It does use, for the date $u$, the lower bound $-\frac73$ of Lemma~\ref{f2:lem:box} for the next value of player $2$: this is the source of the bound $-Y_2(u)\le\frac{19}{14}$ of Lemma~\ref{f2:al:lem:formulas}(ii), and hence of $a\le\frac{19}{98}$, without which the estimate of $W-\Phi(\frac47)$ is not available. In an equilibrium this bound holds at every date.

\begin{lemma}\label{f2:lem:02to013}
In an equilibrium, let a date $t$ with support $\{0,2\}$ and odds $(a,b)$ be followed by a date $u$ with support $\{0,1,3\}$. Then
\[
\frac ba\ \ge\ \frac{16}{9-12a}\ \ge\ \frac{16}9 ,
\]
and the quit probabilities of the date $u$ satisfy $p_1(u)\le\frac14$ and $p_3(u)\le\frac27$. Moreover $b<\frac13$ and $X_3>2a$.
\end{lemma}

\begin{proof}
Let $(q_0,q_1,q_3)$ be the quit probabilities of $u$. By Lemma~\ref{lem:caps}(ii) and~(iii), $q_1\le\frac14$ and $q_3\le\frac27$; also $q_0\le\frac12$. By~\eqref{f2:eq:Q} with $p_2=0$,
\[
\begin{gathered}
Q_0(u)=4\,(q_1-q_3+q_1q_3),\qquad Q_3(u)=4q_0+q_1-9q_0q_1,\\
Q_1(u)=-m\quad\text{with}\quad m=4q_0+2q_3-9q_0q_3,\\
Q_2(u)=-4q_0-3q_1+5q_0q_1+q_3\,(q_0+7q_1-8q_0q_1).
\end{gathered}
\]
Players $0$, $1$, $3$ are active at $u$ and player $2$ is not. By~\eqref{f2:d:eq:match} and Lemma~\ref{f2:d:lem:date}(i),
\begin{equation}\label{f2:d:eq:m013}
3b=4\,(q_1-q_3+q_1q_3),\qquad -m=X_1\ge-2a\,(1-b),\qquad -7a=X_2\ge Q_2(u),\qquad X_3=Q_3(u).
\end{equation}
Put $\beta=\frac34b$. The first relation of~\eqref{f2:d:eq:m013} reads $q_1=(\beta+q_3)/(1+q_3)$. Now $-Q_2(u)=4q_0-q_0q_3+q_1K$ with $K=3-5q_0-7q_3+8q_0q_3$, and $m$ does not contain $q_1$. Inserting $q_1$ and expanding, we find
\[
(1+q_3)\bigl(-Q_2(u)-\tfrac32\,m\bigr)=E+\beta K,\qquad E=q_0\Bigl(-2+\frac{11}2\,q_3+\frac{41}2\,q_3^2\Bigr)-10\,q_3^2 .
\]
We claim that $E\le0$. This is clear if the coefficient of $q_0$ in $E$ is not positive. If it is positive, then $q_0\le\frac12$ gives
\[
E\le-1+\frac{11}4\,q_3+\frac14\,q_3^2\le-1+\frac{11}4\cdot\frac27+\frac14\cdot\frac4{49}=-\frac{19}{98} .
\]
Next, $3\,(1+q_3)-K=5q_0\,(1-q_3)+q_3\,(10-3q_0)\ge0$, so $\beta K\le3\beta\,(1+q_3)$. Hence $-Q_2(u)\le\frac32m+3\beta=\frac32m+\frac94b$, and the second and third relations of~\eqref{f2:d:eq:m013} give
\[
7a\le-Q_2(u)\le3a\,(1-b)+\frac94\,b,\qquad\text{that is}\qquad b\,(9-12a)\ge16a .
\]
Since $a\le\frac13$, we have $9\ge9-12a\ge5>0$, which proves the two inequalities for $b/a$.

For the last statement, the first relation of~\eqref{f2:d:eq:m013} gives $3b=4q_1-4q_3\,(1-q_1)<4q_1\le1$. Let $L=4q_0+3q_1-5q_0q_1$. Then $L+Q_2(u)=q_3\bigl(q_0\,(1-q_1)+7q_1\,(1-q_0)\bigr)\ge0$, so $L\ge-Q_2(u)\ge7a$, and
\[
X_3-\frac27\,L=Q_3(u)-\frac27\,L=\frac{q_1+q_0\,(20-53q_1)}7>0
\]
because $0<q_1\le\frac14$. Hence $X_3>\frac27L\ge2a$.
\end{proof}

The inequality $b/a\ge16/(9-12a)$ is a statement about the two dates $t$ and $u$ alone: nothing is assumed about the dates before $t$ or after $u$ beyond the bounds of Lemmas~\ref{f2:lem:box} and~\ref{lem:caps}.

\begin{lemma}\label{f2:d:lem:tolow}
In an equilibrium, let a date $t$ with support $\{0,2\}$ and odds $(a,b)$ be followed by a date $u$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $u$ has support $\{1,3\}$, with quit probabilities $(q_1,q_3)$, then
\[
q_3\le a\,(1-b),\qquad X_3=q_1\ge\frac73\,a,\qquad b\ge\frac{16}9\,a,\qquad a\le\frac3{28} .
\]
\item If $u$ has support $\{0,1\}$, with quit probabilities $(q_0,q_1)$, then
\[
q_1=\frac34\,b,\qquad 2q_0\le a\,(1-b),\qquad b\le\frac13,\qquad \frac ba\ge\frac{20}{9-8a}\ge\frac{20}9,\qquad X_3\ge\frac73\,a .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By~\eqref{f2:eq:Q} with $p_0=p_2=0$,
\[
Q_0(u)=4\,(1+q_3)\,q_1-4q_3,\qquad Q_1(u)=-2q_3,\qquad Q_2(u)=-(3-7q_3)\,q_1,\qquad Q_3(u)=q_1 .
\]
Players $1$ and $3$ are active at $u$. By~\eqref{f2:d:eq:match} and Lemma~\ref{f2:d:lem:date}(i): $-2q_3=X_1\ge-2a\,(1-b)$, so $q_3\le a\,(1-b)\le a$; $X_3=q_1$; and $-7a=X_2\ge-(3-7q_3)\,q_1\ge-3q_1$, so $q_1\ge\frac73a$. Since $q_1\le\frac14$ by Lemma~\ref{lem:caps}(ii), $a\le\frac3{28}$. Finally, $4-\frac{28}3a>0$ and
\[
3b=X_0\ge Q_0(u)\ge\frac{28}3\,a\,(1+q_3)-4q_3=\frac{28}3\,a-q_3\Bigl(4-\frac{28}3\,a\Bigr)\ge\frac{28}3\,a-a\,\Bigl(4-\frac{28}3\,a\Bigr)\ge\frac{16}3\,a .
\]

(ii) By~\eqref{f2:eq:Q} with $p_2=p_3=0$,
\[
Q_0(u)=4q_1,\qquad Q_1(u)=-4q_0,\qquad Q_2(u)=-(4q_0+3q_1-5q_0q_1),\qquad Q_3(u)=4q_0+q_1-9q_0q_1 .
\]
Players $0$ and $1$ are active at $u$. By~\eqref{f2:d:eq:match} and Lemma~\ref{f2:d:lem:date}(i): $3b=X_0=4q_1$; $-4q_0=X_1\ge-2a\,(1-b)$; $-7a=X_2\ge Q_2(u)$; and $X_3\ge Q_3(u)$. By Lemma~\ref{lem:caps}(ii), $q_1\le\frac14$, so $b\le\frac13$. Next,
\[
7a\le4q_0+3q_1-5q_0q_1\le4q_0+3q_1\le2a\,(1-b)+\frac94\,b,\qquad\text{that is}\qquad b\,(9-8a)\ge20a ,
\]
and $9\ge9-8a>0$. Finally
\[
Q_3(u)-\frac13\,(4q_0+3q_1-5q_0q_1)=\frac{q_0}3\,(8-22q_1)>0
\]
because $q_1\le\frac14$, so $X_3\ge Q_3(u)\ge\frac13\,(4q_0+3q_1-5q_0q_1)\ge\frac73a$.
\end{proof}

\paragraph{Runs that come after a date with support $\{0,2,3\}$.} For a date with support $\{0,2\}$ we consider the inequality
\begin{equation}\label{f2:d:eq:in}
Y_3\le\frac{20}7\,p_0-\frac12\,p_2 ,\qquad\text{that is}\qquad Y_3\le\frac57\,(-Y_2)-\frac12\,Y_0 .
\end{equation}

\begin{lemma}\label{f2:d:lem:kept}
In an equilibrium:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item if a date $t$ with support $\{0,2\}$ and odds $(a,b)$ satisfies~\eqref{f2:d:eq:in}, then
\begin{equation}\label{f2:d:eq:out}
X_3\le\frac{27}7\,a-\frac32\,b+\frac{33}{14}\,ab ,
\end{equation}
and if moreover $t$ is followed by a date $u$ with support $\{0,2\}$, then $u$ satisfies~\eqref{f2:d:eq:in};
\item a date with support $\{0,2\}$ that follows a date with support $\{0,2,3\}$ satisfies~\eqref{f2:d:eq:in}.
\end{enumerate}
Consequently, if a date with support $\{0,2,3\}$ is followed by a date $u_1$ with support $\{0,2\}$, then every date of the run with support $\{0,2\}$ that starts at $u_1$ satisfies~\eqref{f2:d:eq:in} and~\eqref{f2:d:eq:out}.
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{f2:d:lem:date}(i), $X_3=(1+a)(1+b)\,Y_3+a-b$. Since $(1+a)\,p_0=a$ and $(1+b)\,p_2=b$, the inequality~\eqref{f2:d:eq:in} gives
\[
X_3\le\frac{20}7\,a\,(1+b)-\frac12\,b\,(1+a)+a-b=\frac{27}7\,a-\frac32\,b+\frac{33}{14}\,ab .
\]
Let $t$ be followed by a date $u$ with support $\{0,2\}$. By Lemma~\ref{f2:d:lem:date}(ii) and~(iii), $b\le\frac4{21}$, $q_0=\frac74a$ and $q_2=3b$, so the right side of~\eqref{f2:d:eq:in} at the date $u$ is $5a-\frac32b$. Since $Y_3(u)=X_3$, \eqref{f2:d:eq:out} gives
\[
Y_3(u)-\Bigl(5a-\frac32\,b\Bigr)\le a\,\Bigl(-\frac87+\frac{33}{14}\,b\Bigr)\le-\frac{34}{49}\,a<0 .
\]

(ii) Let $t$ be a date with support $\{0,2,3\}$ and odds $(a,b,c)$, followed by a date $u$ with support $\{0,2\}$. Put $V=Y_0(u)$, $U=-Y_2(u)$ and $W=Y_3(u)$. By Lemma~\ref{f2:d:lem:date}(i) at the date $u$, $V=q_2>0$ and $U=4q_0\le1$. By Lemma~\ref{f2:al:lem:formulas}(ii) at the date $t$, whose next value is $Y(u)$,
\[
V=3b-7c,\qquad U=(7+2c)\,a-3c,\qquad W=5a-(4-2a)\,b ,
\]
and a direct expansion gives the identity
\[
W-\frac57\,U+\frac65\,V=\Bigl(2a-\frac25\Bigr)\,b-c\,\Bigl(\frac{10}7\,a+\frac{219}{35}\Bigr).
\]
From $U\le1$ we get $a\le(1+3c)/(7+2c)\le(1+3c)/7$, hence $2a-\frac25\le\frac67c-\frac4{35}<\frac67c$. Since $0<b\le\frac43$, it follows that $(2a-\frac25)\,b\le\frac87c$, and the right side of the identity is at most $-c\,(\frac{179}{35}+\frac{10}7a)<0$. Because $V>0$, we obtain $W<\frac57U-\frac65V<\frac57U-\frac12V$, which is~\eqref{f2:d:eq:in} at the date $u$.

The last statement follows from (ii) for $u_1$ and from (i) by induction along the run.
\end{proof}

\begin{lemma}\label{f2:lem:run02}
In an equilibrium, let a date with support $\{0,2,3\}$ be followed by a date $u_1$ with support $\{0,2\}$. Then the run with support $\{0,2\}$ that starts at $u_1$ is finite, and it is followed by a date with support $\{0,1,2\}$, $\{1,2,3\}$ or $\{0,1,2,3\}$. In particular, in an avoiding equilibrium no date with support $\{0,2,3\}$ is followed by a date with support $\{0,2\}$.
\end{lemma}

\begin{proof}
Let $t_0$ be the date with support $\{0,2,3\}$. The run is finite by Lemma~\ref{f2:d:lem:date}(iv). Let $t$ be its last date, $(a,b)$ the odds of $t$, and $v$ the date that follows $t$; the support of $v$ is not $\{0,2\}$. By Lemma~\ref{f2:d:lem:kept}, the date $t$ satisfies~\eqref{f2:d:eq:out}. By Lemma~\ref{lem:alphabet} it suffices to show that the support of $v$ is none of $\{0,3\}$, $\{0,2,3\}$, $\{0,1,3\}$, $\{1,3\}$, $\{0,1\}$.

\emph{Support $\{0,3\}$.} This is excluded by Lemma~\ref{f2:d:lem:date}(ii).

\emph{Support $\{0,2,3\}$.} The next value of $t_0$ is the current value of $u_1$, so $X_0(t_0)=p_2(u_1)>0$ and $X_2(t_0)=-4p_0(u_1)<0$ by Lemma~\ref{f2:d:lem:date}(i). By Lemma~\ref{f2:al:lem:transfer}, the odds $(a_1,b_1)$ of $u_1$ satisfy $b_1\ge\frac{18}{31}a_1$. Since $\frac{18}{31}>\frac{24}{47}$, Lemma~\ref{f2:d:lem:date}(iii) shows that the ratio of the odds of player $2$ to the odds of player $0$ does not decrease from one date of the run to the next. Hence $b\ge\frac{18}{31}a>\frac{24}{47}a$ at the last date $t$. If $v$ had support $\{0,2,3\}$, Lemma~\ref{f2:d:lem:to023} would give $b<\frac{24}{47}a$.

\emph{Support $\{0,1,3\}$.} By Lemma~\ref{f2:lem:02to013}, $b\ge\frac{16}9a$, $b<\frac13$ and $X_3>2a$. But~\eqref{f2:d:eq:out} gives
\[
X_3\le\frac{27}7\,a-\frac32\cdot\frac{16}9\,a+\frac{33}{14}\cdot\frac13\,a=\frac{83}{42}\,a<2a .
\]

\emph{Support $\{1,3\}$.} By Lemma~\ref{f2:d:lem:tolow}(i), $X_3\ge\frac73a$, $b\ge\frac{16}9a$ and $a\le\frac3{28}<\frac3{14}$, so that $\frac32-\frac{33}{14}a\ge\frac{195}{196}$. But~\eqref{f2:d:eq:out} gives
\[
X_3\le\frac{27}7\,a-b\,\Bigl(\frac32-\frac{33}{14}\,a\Bigr)\le\Bigl(\frac{27}7-\frac{195}{196}\cdot\frac{16}9\Bigr)\,a=\frac{307}{147}\,a<\frac{343}{147}\,a=\frac73\,a .
\]

\emph{Support $\{0,1\}$.} By Lemma~\ref{f2:d:lem:tolow}(ii), $X_3\ge\frac73a$, $b\ge\frac{20}9a$ and $b\le\frac13$. But~\eqref{f2:d:eq:out} gives
\[
X_3\le\frac{27}7\,a-\frac32\cdot\frac{20}9\,a+\frac{33}{14}\cdot\frac13\,a=\frac{55}{42}\,a<\frac73\,a .
\]

So the support of $v$ is $\{0,1,2\}$, $\{1,2,3\}$ or $\{0,1,2,3\}$. Players $1$ and $2$ are both active at such a date, which does not happen in an avoiding equilibrium.
\end{proof}

\paragraph{Dates with support $\{0,1\}$ in an avoiding equilibrium.}

\begin{lemma}\label{f2:d:lem:top}
In an avoiding equilibrium $Y_0(t)\le3$ at every date $t$. Consequently $b\le1$ at every date with support $\{0,2\}$ and odds $(a,b)$.
\end{lemma}

\begin{proof}
Suppose that $Y_0(t)>3$ for some date $t$. The date $u$ that follows $t$ has $Y(u)=Y(t+1)$, and $Y(t+1)=Y(t)$ if $t$ is idle; so we may assume that $t$ is not idle. If player $0$ were active at $t$, then $Y_0(t)=Q_0(t)\le2$ by Lemma~\ref{f2:b:lem:q0}. So player $0$ is not active, and by Definition~\ref{f2:def:avoiding} the support of $t$ is $\{1,3\}$. The rewards of player $0$ for the quitting sets $\{1\}$, $\{3\}$ and $\{1,3\}$ are $-1$, $3$ and $-2$ (Table~\ref{tab:game}), so the expected reward of Lemma~\ref{f2:lem:onedate}(i) satisfies $F_0\le3h$, and $Y_0=F_0+(1-h)\,X_0$ gives $(1-h)\,X_0>3\,(1-h)$, that is $Y_0(t+1)>3$. Thus the date that follows $t$ again has $Y_0>3$. By induction, every non-idle date from $t$ on has support $\{1,3\}$. By Lemma~\ref{f2:lem:hazard} the game, once date $t$ is reached, ends with probability one, and it ends with one of the quitting sets $\{1\}$, $\{3\}$, $\{1,3\}$. Hence $Y_0(t)\le3$, a contradiction. At a date with support $\{0,2\}$, $3b=X_0$ is the value $Y_0$ of the next date (Lemma~\ref{f2:d:lem:date}(i)).
\end{proof}

\begin{lemma}\label{f2:d:lem:date01}
In an equilibrium, let $t$ be a date with support $\{0,1\}$ and odds $(a,s)$, followed by the date $u$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $Y_0=4p_1$, $Y_1=-4p_0$, and
\[
X_0=5s,\qquad X_1=-2a,\qquad X_2\ge-7a-6s+as,\qquad X_3\ge5a+3s-4as .
\]
\item If $u$ has support $\{0,1\}$, with odds $(a',s')$, then
\[
s'=\frac{5s}{4-5s}>\frac54\,s,\qquad a'=\frac a{2-a},\qquad \frac{a'}{s'}=\frac as\cdot\frac{4-5s}{10-5a}<\frac as .
\]
\item The run with support $\{0,1\}$ that starts at $t$ is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The current values are read off~\eqref{f2:eq:Q} with $p_2=p_3=0$, the next values and the two inequalities off~\eqref{f2:eq:H} with $b=c=0$, by~\eqref{f2:eq:thresholds}. (ii) By (i) at the date $u$ and~\eqref{f2:d:eq:match}, $4q_1=X_0=5s$ and $-4q_0=X_1=-2a$, that is $q_1=\frac54s$ and $q_0=\frac12a$; the odds follow. Since $a\le1$, $10-5a\ge5>4-5s>0$. (iii) By (ii) the odds of player $1$ grow at least by the factor $\frac54$ from each date of the run to the next, and they are at most $1$.
\end{proof}

\begin{lemma}\label{f2:lem:ratio01}
In an avoiding equilibrium, every date with support $\{0,1\}$ and odds $(a,s)$ has
\[
\frac as>\frac{385}{246} .
\]
More precisely, let such a date be followed by the date $u$. If $u$ has support $\{0,2\}$, then $a/s>\frac52$; if $u$ has support $\{0,2,3\}$, then $s\le\frac4{35}$ and $a/s>11/(6+9s)$; and the support of $u$ is $\{0,1\}$, $\{0,2\}$ or $\{0,2,3\}$.
\end{lemma}

\begin{proof}
Let $t$ be a date with support $\{0,1\}$ and odds $(a,s)$, followed by $u$. By Definition~\ref{f2:def:avoiding}, the support of $u$ is one of $\{0,1\}$, $\{0,2\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, $\{0,2,3\}$, and by Lemma~\ref{f2:lem:after01} it is not $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$. We use the relations of Lemma~\ref{f2:d:lem:date01}(i).

\emph{The date $u$ has support $\{0,2,3\}$.} Then $5s=X_0=Y_0(u)\le q_2\le\frac47$ by Lemma~\ref{f2:al:lem:formulas}(ii), so $s\le\frac4{35}$. Consider the linear function $\ell(v)=v_3+\frac43v_0+v_2$ on $\R^4$. By Lemma~\ref{f2:d:lem:date01}(i),
\[
\ell(X)\ge(5a+3s-4as)+\frac43\cdot5s+(-7a-6s+as)=-2a+\frac{11}3\,s-3as .
\]
On the other hand, the current values of the three active players of $u$ are $Y_i(u)=A_i/D_i$, and by~\eqref{f2:eq:A} with $s=0$ and the odds $(a',b',c')$ of $u$,
\[
\begin{aligned}
3\,(1+a')(1+b')(1+c')\,\ell\bigl(Y(u)\bigr)&=3\,(1+c')A_3+4\,(1+a')A_0+3\,(1+b')A_2\\
&=(-5b'-16c'+7b'c')+a'\,(-2b'-13c'+13b'c') .
\end{aligned}
\]
This is affine in $a'\in[0,1]$. At $a'=0$ it is at most $-5b'-\frac{20}3c'<0$, and at $a'=1$ it equals $-7b'-29c'+20b'c'\le-7b'-\frac73c'<0$; both bounds use $b'\le\frac43$. So $\ell(Y(u))<0$. Since $Y(u)=X$, we obtain $-2a+\frac{11}3s-3as<0$, that is
\[
\frac as>\frac{11}{6+9s}\ge\frac{11}{6+\frac{36}{35}}=\frac{385}{246} .
\]

\emph{The date $u$ has support $\{0,2\}$.} We show that $a>\frac52s$; this is more than claimed, because $\frac52>\frac{385}{246}$. Suppose that $a\le\frac52s$, and let $(a',b')$ be the odds of $u$. By Lemma~\ref{f2:d:lem:date}(i) at the date $u$ and by Lemma~\ref{f2:d:lem:date01}(i) at the date $t$,
\[
q_2=Y_0(u)=5s,\qquad 4q_0=-Y_2(u)\le7a+6s-as\le7a+6s\le\frac{47}2\,s,\qquad Y_1(u)=-2a\ge-5s=-q_2 .
\]
Since $q_0\le\frac14$ (Lemma~\ref{f2:d:lem:date}(i)) and $q_0\le\frac{47}8s$,
\[
\frac{b'}{a'}=\frac{q_2}{1-q_2}\cdot\frac{1-q_0}{q_0}\ \ge\ \frac{q_2\,(1-q_0)}{q_0}\ \ge\ 5s\cdot\frac34\cdot\frac8{47s}=\frac{30}{47} .
\]
By Lemma~\ref{f2:d:lem:top}, $b'\le1$. With $(1+b')\,q_2=b'$, the formula for the next value of player $1$ in Lemma~\ref{f2:d:lem:date}(i), applied to the date $u$, gives
\[
X_1(u)=(1+a')(1+b')\,Y_1(u)+2a'+b'-a'b'\ \ge\ -(1+a')\,b'+2a'+b'-a'b'=2a'\,(1-b')\ \ge0 .
\]
Let $v$ be the date that follows $u$. Its current value has $Y_1(v)=X_1(u)\ge0$, so player $1$ is not active at $v$ (Lemma~\ref{f2:al:lem:signs}(i); the support $\{1\}$ does not occur). By Lemma~\ref{lem:alphabet} the support of $v$ is $\{0,2\}$, $\{0,3\}$ or $\{0,2,3\}$. It is not $\{0,3\}$ by Lemma~\ref{f2:d:lem:date}(ii), and it is not $\{0,2,3\}$ by Lemma~\ref{f2:d:lem:to023}, because $\frac{30}{47}>\frac{24}{47}$. So $v$ has support $\{0,2\}$, and by Lemma~\ref{f2:d:lem:date}(iii) its odds $(a'',b'')$ satisfy $b''/a''\ge b'/a'\ge\frac{30}{47}$. Thus $v$ is a date with support $\{0,2\}$ at which $Y_1\ge0$ and $b''\ge\frac{24}{47}a''$. By Lemma~\ref{f2:al:lem:trap} there is no such date. This contradiction proves $a>\frac52s$.

\emph{The date $u$ has support $\{0,1\}$.} By Lemma~\ref{f2:d:lem:date01}(iii) the run with support $\{0,1\}$ that starts at $t$ is finite; let $t=t_1<\cdots<t_k$ be its dates. The date that follows $t_k$ has support $\{0,2\}$ or $\{0,2,3\}$, so the ratio of the odds of player $0$ to the odds of player $1$ at $t_k$ exceeds $\frac{385}{246}$ by the two cases already treated. By Lemma~\ref{f2:d:lem:date01}(ii) this ratio at $t_j$ is larger than at $t_{j+1}$, for $j<k$. Hence $a/s>\frac{385}{246}$ at $t=t_1$.
\end{proof}

\paragraph{What follows a run with support $\{0,2\}$ in an avoiding equilibrium.}

\begin{lemma}\label{f2:lem:order02}
In an avoiding equilibrium, every run with support $\{0,2\}$ is finite, and it is followed by a date with support $\{1,3\}$, $\{0,1,3\}$ or $\{0,2,3\}$. In particular, a maximal run with support $\{0,2\}$ is never followed by a date with support $\{0,1\}$ or $\{0,3\}$.
\end{lemma}

\begin{proof}
The run is finite by Lemma~\ref{f2:d:lem:date}(iv). Let $t$ be its last date, $(a,b)$ the odds of $t$, and $u$ the date that follows $t$. By Definition~\ref{f2:def:avoiding} the support of $u$ is one of $\{0,1\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, $\{0,2,3\}$. It is not $\{0,3\}$ by Lemma~\ref{f2:d:lem:date}(ii). Suppose that it is $\{0,1\}$, with quit probabilities $(q_0,q_1)$. By Lemma~\ref{f2:lem:ratio01} the odds of player $0$ at $u$ exceed the odds of player $1$, hence $q_0>q_1$. By Lemma~\ref{f2:d:lem:tolow}(ii), $q_1=\frac34b$ and $2q_0\le a\,(1-b)$; so $b<1$ and
\[
\frac34\,b=q_1<q_0\le\frac12\,a\,(1-b)<\frac12\,a,\qquad\text{that is}\qquad \frac ba<\frac23 .
\]
But Lemma~\ref{f2:d:lem:tolow}(ii) also gives $b/a\ge\frac{20}9$. This is a contradiction.
\end{proof}

\begin{remark}\label{f2:d:rem:ends}
For the last date $t$ of a run with support $\{0,2\}$ in an avoiding equilibrium, with odds $(a,b)$, the lemmas of this subsection give the following, according to the support of the date $u$ that follows $t$. If it is $\{1,3\}$: $p_3(u)\le a\,(1-b)$, $p_1(u)\ge\frac73a$ and $b\ge\frac{16}9a$ (Lemma~\ref{f2:d:lem:tolow}(i)). If it is $\{0,1,3\}$: $b\ge16a/(9-12a)$, $b<\frac13$ and $Y_3(u)>2a$ (Lemma~\ref{f2:lem:02to013}). If it is $\{0,2,3\}$: $b<\frac{24}{47}a$, $p_2(u)\ge3b$ and $p_0(u)\ge\frac74a$ (Lemmas~\ref{f2:d:lem:to023} and~\ref{f2:d:lem:date}(ii)). None of these three cases is excluded by the present subsection. By Lemma~\ref{f2:lem:run02}, the first date of a run with support $\{0,2\}$ in an avoiding equilibrium never follows a date with support $\{0,2,3\}$.
\end{remark}

\subsection{Avoiding equilibria: players 0, 2 and 3 quit together}\label{f2:sec:floors}

This section proves two bounds for finite intervals of dates on which players $1$ and $2$ are never active together, and a lemma about avoiding equilibria. By the first bound (Proposition~\ref{f2:prop:pair}), on such an interval of large hazard the game ends with players $0$ and $2$ among those who quit with a probability that is bounded from below; by the second (Proposition~\ref{f2:prop:triple}) the same holds for the three players $0$, $2$ and $3$. In both statements only the dates of the interval are restricted: what the equilibrium does after the interval is arbitrary. The lemma (Lemma~\ref{f2:lem:veto}) follows an avoiding equilibrium from a date with support $\{0,2\}$ to the next date at which player $2$ is active, and shows that the quit probabilities of players $0$ and $2$ are larger there. The proof of Proposition~\ref{f2:prop:noavoid} uses this section through Corollary~\ref{f2:cor:recur}: in an avoiding equilibrium the support $\{0,2,3\}$ occurs at infinitely many dates.

As in Section~\ref{f2:sec:avoid}, a non-idle date is said to be \emph{followed} by the next non-idle date. That date exists by Lemma~\ref{f2:lem:hazard}, and its current value is the next value of the date that it follows, because an idle date has $Y(t)=Y(t+1)$. All values lie in the box of Lemma~\ref{f2:lem:box}, and the bounds of Lemma~\ref{lem:caps} for the dates of an equilibrium are used throughout: $p_0,p_1\le\frac12$ and $p_2,p_3\le\frac47$ at every date; $p_0\le\frac16$ at a date with support $\{0,1\}$ or $\{0,1,3\}$; $p_1\le\frac14$ at a date with support $\{0,1\}$, $\{1,3\}$ or $\{0,1,3\}$; and $p_3\le\frac27$ at a date at which player $1$ is active.

\paragraph{Players $0$ and $2$.}

\begin{proposition}\label{f2:prop:pair}
There are constants $C_{02}<\infty$ and $d_{02}>0$ such that
\[
M_{\{0,2\}}(I)\ \ge\ d_{02}
\]
for every equilibrium and every finite interval $I$ of its dates with $p_1(t)\,p_2(t)=0$ for all $t\in I$ and $\sum_{t\in I}h(t)\ge C_{02}$.
\end{proposition}

\begin{proof}
Suppose that there are no such constants. Let $\varphi_1(p)=p_1p_2$ and $\varphi_2(p)=p_0p_2$. For every $n\ge1$, the choice $C=T_K+1+n$ and $d=e^{-(T_K+1)/\varrho}/n$ gives an equilibrium and a finite interval $I$ of its dates with $\varphi_1(p(t))=0$ for all $t\in I$, with $\sum_{t\in I}h(t)\ge T_K+1+n$ and with $\sum_{t\in I}S_I(t)\,\varphi_2(p(t))=M_{\{0,2\}}(I)<d$. These are the hypotheses of Theorem~\ref{f2:thm:transfer}. So there is an equilibrium with $p_1(t)\,p_2(t)=0$ and $p_0(t)\,p_2(t)=0$ at every date $t$. Each of the sets of Lemma~\ref{lem:alphabet} that contains player $2$ also contains player $0$ or player $1$; hence player $2$ is not active at any date of this equilibrium. By Lemma~\ref{f2:lem:R1}, applied to the intervals $\{1,\dots,v\}$, and by $h\le\lambda$, we get $\sum_{t\le v}h(t)\le\frac{107}9$ for every $v$. This contradicts Lemma~\ref{f2:lem:hazard}.
\end{proof}

\paragraph{Dates at which player $2$ is not active.} For a date of an equilibrium, with current value $Y$ and next value $X$, we write
\begin{equation}\label{f2:v:eq:names}
\xi=Y_0,\quad\theta=-Y_1,\quad\gamma=-Y_2,\quad w=Y_3,\qquad\xi'=X_0,\quad\theta'=-X_1,\quad\gamma'=-X_2,\quad w'=X_3 .
\end{equation}
So the numbers $\xi',\theta',\gamma',w'$ of a non-idle date are the numbers $\xi,\theta,\gamma,w$ of the date that follows it. Let $F$ be the expected reward vector of the date (Section~\ref{f2:sec:setup}).

\begin{lemma}\label{f2:v:lem:dates}
In an equilibrium, let $t$ be a non-idle date at which player $2$ is not active, with probabilities $p_0,p_1,p_3$, odds $a,s,c$ and hazard $h$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\xi'=(\xi-F_0)/(1-h)$ and $\gamma'=(\gamma+F_2)/(1-h)$, where
\begin{equation}\label{f2:v:eq:F2}
F_2=3p_0+3p_1-3p_3-9p_0p_1-p_0p_3+2p_1p_3+4p_0p_1p_3 .
\end{equation}
\item If the support is $\{0,1\}$, then $\xi=4p_1>0$, $\xi'=5s\ge\frac54\,\xi$ and $F_2\ge0$.
\item If the support is $\{0,3\}$, then $\xi=-4p_3<0$.
\item If the support is $\{1,3\}$, then
\[
\theta=2p_3,\quad w=p_1,\quad\theta'=5c,\quad w'=3s,\qquad F_0=3p_3-p_1-4p_1p_3,\quad F_2=3(p_1-p_3)+2p_1p_3,
\]
and $\xi\ge4(p_1-p_3+p_1p_3)$, $\gamma\le p_1(3-7p_3)$. If moreover $p_1\ge\rho\,p_3$ for a number $\rho\ge1$, then $F_2\ge0$, $F_0\le(3-\rho)\,p_3$ and $w'\ge\frac{3\rho}5\,\theta'$.
\item If the support is $\{0,1,3\}$, then
\begin{align}
\xi&=4(p_1-p_3+p_1p_3), & \theta&=4p_0+2p_3-9p_0p_3, & w&=4p_0+p_1-9p_0p_1,\label{f2:v:eq:in}\\
\xi'&=5s-7c+6sc, & \theta'&=2a+(5+a)\,c, & w'&=5a+3s-4as,\label{f2:v:eq:out}
\end{align}
and $\gamma\le-Q_2=4p_0+3p_1-5p_0p_1-p_3\,(p_0+7p_1-8p_0p_1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{f2:lem:onedate}(i), $Y=F+(1-h)X$; the coordinates $0$ and $2$ of this equation are the two formulas. With $p_2=0$, the quitting set is a nonempty subset of $\{0,1,3\}$, and by Table~\ref{tab:game} the rewards of player $2$ for the sets $\{0\}$, $\{1\}$, $\{0,1\}$, $\{3\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$ are $3,3,-3,-3,-1,2,-1$. Hence
\begin{multline*}
F_2=3p_0(1-p_1)(1-p_3)+3p_1(1-p_0)(1-p_3)-3p_0p_1(1-p_3)\\
-3p_3(1-p_0)(1-p_1)-p_0p_3(1-p_1)+2p_1p_3(1-p_0)-p_0p_1p_3,
\end{multline*}
which is~\eqref{f2:v:eq:F2} after expansion.

(ii)--(v) For an active player $i$ we have $Y_i=Q_i$ and $X_i=H_i$, and for every player $Y_i\ge Q_i$; the formulas for $\xi,\theta,w$ and for $\xi',\theta',w'$ are read off~\eqref{f2:eq:Q} and~\eqref{f2:eq:H} by putting the probabilities and the odds of the players who are not active equal to zero, and the bounds for $\xi$ in (iv) and for $\gamma$ in (iv) and (v) are $Y_0\ge Q_0$ and $Y_2\ge Q_2$. In (ii), $s\ge p_1$ gives $5s\ge\frac54\cdot4p_1$, and $F_2=3p_0(1-3p_1)+3p_1\ge0$ by~\eqref{f2:v:eq:F2}, because $p_1\le\frac14$. In (iv), the rewards of player $0$ for the sets $\{1\}$, $\{3\}$, $\{1,3\}$ are $-1,3,-2$, so that $F_0=-p_1(1-p_3)+3p_3(1-p_1)-2p_1p_3$, and $F_2$ is~\eqref{f2:v:eq:F2} with $p_0=0$. Let $p_1\ge\rho\,p_3$ with $\rho\ge1$. Then $F_2\ge0$ and $F_0\le3p_3-p_1\le(3-\rho)\,p_3$. Moreover $p_1\ge p_3$ gives
\[
\frac sc=\frac{p_1}{p_3}\cdot\frac{1-p_3}{1-p_1}\ \ge\ \frac{p_1}{p_3}\ \ge\ \rho,
\]
so that $w'=3s\ge3\rho\,c=\frac{3\rho}5\,\theta'$.
\end{proof}

The next lemma is the computation at a date with support $\{0,1,3\}$. Its hypothesis compares the current values of players $3$ and $1$; its conclusion says that the comparison improves by the factor $\frac65$, that player $2$ does not gain, and that player $0$ loses at most a quarter of its value.

\begin{lemma}\label{f2:v:lem:013}
In an equilibrium, let $t$ be a date with support $\{0,1,3\}$, and suppose that $w\ge r\,\theta$ for a number $r$ with $\frac76\le r\le\frac32$. Then, with the notation of~\eqref{f2:v:eq:names} and of Lemma~\ref{f2:v:lem:dates}:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $p_0\le\frac3{31}$, $p_1\ge r\,(2+9p_0)\,p_3>2p_3$ and $\xi>4p_3>0$;
\item $w'\ge\frac{6r}5\,\theta'$ and $\theta'>0$;
\item $F_2\ge0$;
\item $\xi'>\frac34\,\xi$, and $\xi'>\xi$ if $r=\frac32$;
\item $\theta'\le\frac72\,\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $0<p_0\le\frac16$, $0<p_1\le\frac14$ and $0<p_3\le\frac27$. By~\eqref{f2:v:eq:in}, $\theta=4p_0+p_3\,(2-9p_0)>0$, and
\begin{equation}\label{f2:v:eq:diff}
\theta-w=p_3+(1-9p_0)(p_3-p_1),\qquad
w-r\,\theta=(1-9p_0)(p_1-2r\,p_3)-4(r-1)\,p_0-9r\,p_0p_3 .
\end{equation}

(a) Suppose that $p_1<p_3$. Since $1-9p_0\ge-\frac12$ and $0<p_3-p_1<p_3$, the first identity gives $\theta-w>p_3-\frac12p_3>0$, against $w\ge r\,\theta\ge\theta$. So $p_1\ge p_3$. Now $w\ge\theta$ and the first identity give $(1-9p_0)(p_1-p_3)\ge p_3>0$; hence $0<1-9p_0<1$. By the second identity and $w\ge r\,\theta$,
\begin{equation}\label{f2:v:eq:key}
(1-9p_0)(p_1-2r\,p_3)\ \ge\ 4(r-1)\,p_0+9r\,p_0p_3\ >\ 0 ,
\end{equation}
so that $p_1-2r\,p_3>0$ and, because $1-9p_0<1$,
\begin{equation}\label{f2:v:eq:p1}
p_1\ \ge\ 2r\,p_3+9r\,p_0p_3=r\,(2+9p_0)\,p_3\ >\ 2p_3 .
\end{equation}
Then $\xi=4(p_1-p_3+p_1p_3)>4p_3$. Also, \eqref{f2:v:eq:key} gives $(1-9p_0)\,p_1\ge4(r-1)\,p_0\ge\frac23p_0$, since $r\ge\frac76$; with $p_1\le\frac12$ this implies $\frac12(1-9p_0)\ge\frac23p_0$, that is, $p_0\le\frac3{31}$.

(b) By (a), $a=p_0/(1-p_0)\le\frac3{28}$, and therefore $p_0=a/(1+a)\ge\frac{28}{31}\,a$. Since $p_1\ge p_3$, \eqref{f2:v:eq:p1} gives
\[
s=\frac{p_1}{1-p_1}\ \ge\ \frac{p_1}{1-p_3}\ \ge\ r\,(2+9p_0)\,c\ \ge\ 2r\,c+\tfrac{252}{31}\,r\,ac .
\]
Let $\delta=s-2r\,c-\frac{252}{31}\,r\,ac\ge0$. Substituting $s=2r\,c+\frac{252}{31}\,r\,ac+\delta$ into~\eqref{f2:v:eq:out} gives the identity
\[
w'-\tfrac{6r}5\,\theta'=a\Bigl[5-\tfrac{12r}5-\tfrac{6r}5\,c\Bigr]+(3-4a)\,\delta+r\,ac\Bigl[\tfrac{400}{31}+\tfrac{1008}{31}\bigl(\tfrac3{28}-a\bigr)\Bigr].
\]
Here $c\le\frac25$ and $r\le\frac32$, so the first bracket is at least $5-\frac{72}{25}\,r\ge\frac{17}{25}$; and $a\le\frac3{28}$, so $3-4a>0$ and the last bracket is positive. Hence $w'\ge\frac{6r}5\,\theta'$. Finally $\theta'=2a+(5+a)\,c>0$.

(c) By~\eqref{f2:v:eq:F2},
\[
F_2=3(p_1-p_3)+2p_1p_3+p_0\bigl[(3-9p_1)-p_3\,(1-4p_1)\bigr],
\]
and the bracket is at least $\frac34-\frac27>0$, because $p_1\le\frac14$ and $p_3\le\frac27$. Since $p_1\ge p_3$, $F_2\ge0$.

(d) By~\eqref{f2:v:eq:in}, $\frac14\xi=p_1(1+p_3)-p_3$, so that $p_1=(\frac14\xi+p_3)/(1+p_3)$, $1-\frac14\xi=(1-p_1)(1+p_3)>0$ and $s=(\frac14\xi+p_3)/(1-\frac14\xi)$. With $c=p_3/(1-p_3)$, \eqref{f2:v:eq:out} becomes
\[
\xi'=\frac{\frac14(5+8p_3)\,\xi-2p_3+p_3^2}{\bigl(1-\frac14\xi\bigr)(1-p_3)} .
\]
The denominator lies in $(0,1)$, because $\xi>0$. Let $n_0$ be the numerator. Then $n_0-\frac14(3+8p_3)\,\xi=\frac12(\xi-4p_3)+p_3^2>0$ by (a); so $n_0>\frac34\,\xi>0$ and $\xi'>n_0>\frac34\,\xi$. If $r=\frac32$, then $p_1\ge3p_3$ by~\eqref{f2:v:eq:p1}, hence $\frac14\xi-2p_3=(p_1-3p_3)+p_1p_3>0$, and $n_0-\xi=2p_3\,\xi+\frac14(\xi-8p_3)+p_3^2>0$; so $\xi'>n_0>\xi$.

(e) Since $p_0\le\frac3{31}$ and $p_3\le\frac27$, we have $a\le\frac{31}{28}\,p_0$ and $c\le\frac75\,p_3\le\frac25$. Hence
\[
\theta'=2a+5c+ac\ \le\ \tfrac{12}5\,a+5c\ \le\ \tfrac{93}{35}\,p_0+7p_3\ \le\ 5p_0+7p_3\ \le\ \tfrac72\,\theta,
\]
the last step because $\theta=4p_0+2p_3-9p_0p_3\ge\frac{10}7\,p_0+2p_3$.
\end{proof}

\begin{lemma}\label{f2:v:lem:regime}
In an avoiding equilibrium, let $v$ be a non-idle date with $Y_0(v)>0$ and $Y_2(v)<0$, and suppose that the support of $v$ is $\{0,1\}$, $\{0,2\}$ or $\{0,2,3\}$, or that $Y_3(v)\ge-\frac32\,Y_1(v)$. Then player $2$ is active at some date $t'\ge v$, and if $t'$ is the earliest such date, then its support is $\{0,2\}$ or $\{0,2,3\}$, and
\[
Y_0(t')\ \ge\ Y_0(v),\qquad -Y_2(t')\ \ge\ -Y_2(v).
\]
\end{lemma}

\begin{proof}
Let $v=v_0<v_1<v_2<\cdots$ be the non-idle dates from $v$ on, so that $v_{i+1}$ follows $v_i$, and write $\xi_i,\theta_i,\gamma_i,w_i$ for the numbers~\eqref{f2:v:eq:names} of $v_i$ and $h_i=h(v_i)$. We say that $v_i$ is \emph{good} if $\xi_i\ge\xi_0$, $\gamma_i>0$, and either the support of $v_i$ is one of $\{0,1\}$, $\{0,2\}$, $\{0,2,3\}$ or $w_i\ge\frac32\,\theta_i$. The date $v_0$ is good. We claim: \emph{if $v_i$ is good and player $2$ is not active at $v_i$, then $v_{i+1}$ is good and $\gamma_{i+1}\ge\gamma_i/(1-h_i)$.} Since the equilibrium is avoiding, the support of $v_i$ is then $\{0,1\}$, $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$, and we use Lemma~\ref{f2:v:lem:dates}. The support $\{0,3\}$ is impossible, because $\xi_i>0$. If the support is $\{0,1\}$, then $\xi_{i+1}\ge\frac54\,\xi_i$ and $F_2\ge0$, so that $\gamma_{i+1}\ge\gamma_i/(1-h_i)$; and by Lemma~\ref{f2:lem:after01} the support of $v_{i+1}$ is not $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$, so it is $\{0,1\}$, $\{0,2\}$ or $\{0,2,3\}$. If the support is $\{1,3\}$, then $w_i\ge\frac32\,\theta_i$, because $v_i$ is good and its support is not one of the three sets; that is, $p_1\ge3p_3$, and by Lemma~\ref{f2:v:lem:dates}(iv) with $\rho=3$ we have $F_0\le0$, $F_2\ge0$ and $w_{i+1}\ge\frac95\,\theta_{i+1}$, where $\theta_{i+1}=5c>0$; hence $\xi_{i+1}\ge\xi_i/(1-h_i)\ge\xi_i$ and $\gamma_{i+1}\ge\gamma_i/(1-h_i)$. If the support is $\{0,1,3\}$, then again $w_i\ge\frac32\,\theta_i$, and Lemma~\ref{f2:v:lem:013} with $r=\frac32$ gives $w_{i+1}\ge\frac95\,\theta_{i+1}$ with $\theta_{i+1}>0$, $\xi_{i+1}>\xi_i$ and $F_2\ge0$, hence $\gamma_{i+1}\ge\gamma_i/(1-h_i)$. This proves the claim.

Suppose that player $2$ is not active at any of the dates $v_i$. By the claim, all of them are good and
\[
\gamma_i\ \ge\ \gamma_0\prod_{l<i}(1-h_l)^{-1}\qquad\text{for every }i .
\]
By Lemma~\ref{f2:lem:hazard}, $\sum_lh_l=\infty$, so that $\prod_{l<i}(1-h_l)\le\exp\bigl(-\sum_{l<i}h_l\bigr)\to0$ and $\gamma_i\to\infty$. This contradicts $\gamma_i=-Y_2(v_i)\le\frac73$ (Lemma~\ref{f2:lem:box}). So there is a smallest $i$ such that player $2$ is active at $v_i$; put $t'=v_i$. By the claim $v_i$ is good, so $Y_0(t')\ge\xi_0$, and $-Y_2(t')=\gamma_i\ge\gamma_0$. Since the equilibrium is avoiding, the support of $t'$ is $\{0,2\}$ or $\{0,2,3\}$.
\end{proof}

\begin{lemma}\label{f2:lem:veto}
In an avoiding equilibrium, let $t$ be a date with support $\{0,2\}$, and let $\alpha=\omega_0(t)$ and $\beta=\omega_2(t)$ be the odds of players $0$ and $2$ at $t$. Then player $2$ is active at some date after $t$. Let $t'$ be the earliest such date. Its support is $\{0,2\}$ or $\{0,2,3\}$, and
\begin{equation}\label{f2:v:eq:veto}
Y_0(t')\ >\ \beta,\qquad -Y_2(t')\ \ge\ 7\alpha .
\end{equation}
Consequently
\[
p_2(t')\ >\ \omega_2(t)\ >\ p_2(t),\qquad p_0(t')\ \ge\ \tfrac74\,\omega_0(t)\ >\ p_0(t),\qquad p_0(t')\,p_2(t')\ >\ p_0(t)\,p_2(t).
\]
\end{lemma}

In words: in an avoiding equilibrium, a date with support $\{0,2\}$ does not maximize the product $p_0p_2$ over the dates from it on.

\begin{proof}
\emph{From~\eqref{f2:v:eq:veto} to the three inequalities.} At a date with support $\{0,2\}$ or $\{0,2,3\}$, players $0$ and $2$ are active and $p_1=0$, so by~\eqref{f2:eq:Q}
\[
Y_0=Q_0=p_2-p_3\,(4-7p_2)\ \le\ p_2,\qquad -Y_2=-Q_2=p_0\,(4-p_3)\ \le\ 4p_0,
\]
because $p_2\le\frac47$. Hence~\eqref{f2:v:eq:veto} gives $p_2(t')>\beta$ and $p_0(t')\ge\frac74\,\alpha$, and the odds of a player are larger than its probability when both are positive.

\emph{The values after $t$.} At the date $t$ the odds are $(\alpha,0,\beta,0)$ with $\alpha,\beta>0$. By~\eqref{f2:eq:thresholds} and~\eqref{f2:eq:H}, the next value $X$ of $t$ satisfies
\begin{equation}\label{f2:v:eq:start}
X_0=3\beta,\qquad X_2=-7\alpha,\qquad X_1\ \ge\ H_1=-2\alpha\,(1-\beta),
\end{equation}
and $\alpha\le\frac13$, because $X_2\ge-\frac73$. Let $v_1<v_2<\cdots$ be the non-idle dates after $t$, and write $\xi_i,\theta_i,\gamma_i,w_i$ for the numbers~\eqref{f2:v:eq:names} of $v_i$. By~\eqref{f2:v:eq:start},
\[
\xi_1=3\beta>0,\qquad\gamma_1=7\alpha>0,\qquad\theta_1\ \le\ 2\alpha\,(1-\beta).
\]
We distinguish the supports of $v_1$: they are $\{0,1\}$, $\{0,2\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$ and $\{0,2,3\}$. The support $\{0,3\}$ is impossible by Lemma~\ref{f2:v:lem:dates}(iii), because $\xi_1>0$.

\emph{Case 1: the support of $v_1$ is $\{0,1\}$, $\{0,2\}$ or $\{0,2,3\}$.} Lemma~\ref{f2:v:lem:regime}, applied to $v=v_1$, gives the date $t'$, with $Y_0(t')\ge3\beta>\beta$ and $-Y_2(t')\ge7\alpha$.

\emph{Case 2: the support of $v_1$ is $\{1,3\}$.} Let $v_1,\dots,v_k$ be the longest run of consecutive non-idle dates with support $\{1,3\}$ that starts at $v_1$, and write $q_j=p_1(v_j)$ and $z_j=p_3(v_j)$ for $j\le k$. By Lemma~\ref{f2:v:lem:dates}(iv), $q_{j+1}=w_{j+1}=3\,\omega_1(v_j)\ge3q_j$ for $j<k$, and $q_j\le\frac14$; so the run is finite, and $v_{k+1}$ is the non-idle date that follows it.

At $v_1$, Lemma~\ref{f2:v:lem:dates}(iv) gives $2z_1=\theta_1\le2\alpha(1-\beta)$ and $7\alpha=\gamma_1\le q_1(3-7z_1)\le3q_1$, hence
\[
z_1\ \le\ \alpha\,(1-\beta)\ <\ \alpha,\qquad q_1\ \ge\ \tfrac73\,\alpha\ >\ \tfrac73\,z_1 ,
\]
and then $3\beta=\xi_1\ge4(q_1-z_1+q_1z_1)\ge4(q_1-z_1)\ge\frac{16}3\,\alpha$, that is,
\begin{equation}\label{f2:v:eq:ratio}
\beta\ \ge\ \tfrac{16}9\,\alpha .
\end{equation}
Let $\rho_1=\frac73$, $\rho_2=\frac{14}5$ and $\rho_j=3$ for $j\ge3$. Then $q_j\ge\rho_j\,z_j$ for every $j\le k$. Indeed, this holds for $j=1$; and if it holds for some $j<k$, then by Lemma~\ref{f2:v:lem:dates}(iv) at $v_j$ and at $v_{j+1}$,
\[
q_{j+1}=w_{j+1}\ \ge\ \tfrac{3\rho_j}5\,\theta_{j+1}=\tfrac{6\rho_j}5\,z_{j+1},
\]
and $\frac65\cdot\frac73=\frac{14}5$, $\frac65\cdot\frac{14}5=\frac{84}{25}>3$, $\frac65\cdot3>3$. By the same lemma, $F_2(v_j)\ge0$ for every $j\le k$, and the rewards $F_0(v_j)$ of player $0$ satisfy
\[
F_0(v_1)\ \le\ 3z_1-q_1\ \le\ 3\alpha-\tfrac73\,\alpha=\tfrac23\,\alpha,\qquad
F_0(v_2)\ \le\ \tfrac15\,z_2,\qquad F_0(v_j)\ \le\ 0\quad(j\ge3).
\]
If $k\ge2$, then $z_2=\frac12\theta_2=\frac52\,\omega_3(v_1)$ and $\omega_3(v_1)=z_1/(1-z_1)\le\alpha/(1-\alpha)\le\frac32\,\alpha$, because $z_1\le\alpha\le\frac13$; so $F_0(v_2)\le\frac12\,\omega_3(v_1)\le\frac34\,\alpha$. Now $\xi_{j+1}=(\xi_j-F_0(v_j))/(1-h(v_j))$ by Lemma~\ref{f2:v:lem:dates}(i), $\xi_1=3\beta$, and by~\eqref{f2:v:eq:ratio}
\[
3\beta-\tfrac23\,\alpha-\tfrac34\,\alpha=3\beta-\tfrac{17}{12}\,\alpha\ \ge\ \bigl(3-\tfrac{17}{12}\cdot\tfrac9{16}\bigr)\beta=\tfrac{141}{64}\,\beta\ >\ 0 .
\]
A positive number does not decrease when it is divided by $1-h$. By induction on $j$ we obtain $\xi_2\ge3\beta-\frac23\alpha$, $\xi_3\ge3\beta-\frac{17}{12}\alpha$ and $\xi_{j+1}\ge\xi_j$ for $j\ge3$, as far as these dates belong to $v_2,\dots,v_{k+1}$; in the same way $\gamma_{j+1}=(\gamma_j+F_2(v_j))/(1-h(v_j))\ge\gamma_j$. Together with Lemma~\ref{f2:v:lem:dates}(iv) at $v_k$, where $\rho_k\ge\frac73$, this gives at the date $v_{k+1}$:
\begin{equation}\label{f2:v:eq:exit}
\xi_{k+1}\ \ge\ \tfrac{141}{64}\,\beta,\qquad\gamma_{k+1}\ \ge\ 7\alpha,\qquad w_{k+1}\ \ge\ \tfrac75\,\theta_{k+1} .
\end{equation}
The support of $v_{k+1}$ is not $\{1,3\}$, and it is not $\{0,3\}$, because $\xi_{k+1}>0$. If it is $\{0,1\}$, $\{0,2\}$ or $\{0,2,3\}$, then Lemma~\ref{f2:v:lem:regime} with $v=v_{k+1}$ gives $t'$ with $Y_0(t')\ge\frac{141}{64}\beta>\beta$ and $-Y_2(t')\ge7\alpha$. If it is $\{0,1,3\}$, then by~\eqref{f2:v:eq:exit} Lemma~\ref{f2:v:lem:013} applies at $v_{k+1}$ with $r=\frac75$, and gives
\[
w_{k+2}\ \ge\ \tfrac{42}{25}\,\theta_{k+2}\ \ge\ \tfrac32\,\theta_{k+2},\qquad
\xi_{k+2}\ >\ \tfrac34\cdot\tfrac{141}{64}\,\beta=\tfrac{423}{256}\,\beta\ >\ \beta,\qquad\gamma_{k+2}\ \ge\ \gamma_{k+1}\ \ge\ 7\alpha .
\]
Player $2$ is not active at $v_1,\dots,v_{k+1}$, and Lemma~\ref{f2:v:lem:regime} with $v=v_{k+2}$ gives $t'$ with $Y_0(t')>\beta$ and $-Y_2(t')\ge7\alpha$.

\emph{Case 3: the support of $v_1$ is $\{0,1,3\}$.} By Lemma~\ref{f2:lem:02to013}, the inequality~\eqref{f2:v:eq:ratio} holds in this case as well. Let $p_0,p_1,p_3$ be the probabilities at $v_1$. We show that
\begin{equation}\label{f2:v:eq:seven}
w_1\ \ge\ \tfrac76\,\theta_1 .
\end{equation}
By~\eqref{f2:v:eq:in}, $3\beta=\xi_1=4(p_1-p_3+p_1p_3)\le4p_1\le1$, so that
\[
0\ <\ 1-\beta=1-\tfrac43\,p_1+\tfrac43\,(1-p_1)\,p_3\ <\ 1 .
\]
By Lemma~\ref{f2:v:lem:dates}(v), $7\alpha=\gamma_1\le-Q_2$, and $\theta_1\le2\alpha(1-\beta)$. Hence $\theta_1\le\frac27\,(1-\beta)(-Q_2)$, and~\eqref{f2:v:eq:seven} follows from
\begin{equation}\label{f2:v:eq:Phi}
\Phi:=3w_1-(1-\beta)(-Q_2)\ \ge\ 0 .
\end{equation}
To prove~\eqref{f2:v:eq:Phi}, regard $\Phi$ as a polynomial in $p_0$, $p_1$, $p_3$, through~\eqref{f2:v:eq:in}, the formula for $-Q_2$ in Lemma~\ref{f2:v:lem:dates}(v), and the expression of $1-\beta$ above, which does not contain $p_0$. For fixed $p_1$ and $p_3$ it is affine in $p_0$, and $0<p_0\le\frac12$. So it suffices to show that, for the given $p_1$ and $p_3$, the polynomial is nonnegative at $p_0=0$ and at $p_0=\frac12$; we use $0<p_1\le\frac14$, $0<p_3\le\frac27$ and $0<1-\beta<1$. At $p_0=0$,
\[
\Phi=3p_1-(1-\beta)\,p_1\,(3-7p_3)\ \ge\ 3p_1-3p_1=0 .
\]
At $p_0=\frac12$ we have $3w_1=6-\frac{21}2\,p_1$ and $-Q_2=2+\frac12p_1-\bigl(\frac12+3p_1\bigr)p_3$, and
\begin{gather*}
(1-\beta)(-Q_2)=c_0+c_1\,p_3+c_2\,p_3^2,\qquad
c_0=2-\tfrac{13}6\,p_1-\tfrac23\,p_1^2,\\
c_1=\tfrac{13}6-\tfrac{13}3\,p_1+\tfrac{10}3\,p_1^2=\tfrac{10}3\bigl(p_1-\tfrac{13}{20}\bigr)^2+\tfrac{91}{120}>0,\qquad
c_2=-\tfrac43\,(1-p_1)\bigl(\tfrac12+3p_1\bigr)\le0 .
\end{gather*}
Since $0\le p_3\le\frac27$, this is at most $c_0+\frac27\,c_1$, and therefore
\[
\Phi\ \ge\ 6-\tfrac{21}2\,p_1-c_0-\tfrac27\,c_1=\frac{71-149\,p_1-6\,p_1^2}{21}\ \ge\ \frac{89}{56}\ >\ 0\qquad\bigl(0\le p_1\le\tfrac14\bigr).
\]
This proves~\eqref{f2:v:eq:Phi} and~\eqref{f2:v:eq:seven}.

By~\eqref{f2:v:eq:seven}, Lemma~\ref{f2:v:lem:013} applies at $v_1$ with $r=\frac76$. It gives, at the date $v_2$,
\begin{equation}\label{f2:v:eq:second}
w_2\ \ge\ \tfrac75\,\theta_2,\qquad\xi_2\ >\ \tfrac94\,\beta,\qquad\gamma_2\ \ge\ 7\alpha,\qquad0<\theta_2\ \le\ \tfrac72\,\theta_1\ \le\ 7\alpha .
\end{equation}
The support of $v_2$ is not $\{0,3\}$. If it is $\{0,1\}$, $\{0,2\}$ or $\{0,2,3\}$, Lemma~\ref{f2:v:lem:regime} with $v=v_2$ gives $t'$ with $Y_0(t')>\frac94\beta$ and $-Y_2(t')\ge7\alpha$. If it is $\{0,1,3\}$, Lemma~\ref{f2:v:lem:013} with $r=\frac75$ gives $w_3\ge\frac{42}{25}\,\theta_3\ge\frac32\,\theta_3$, $\xi_3>\frac34\cdot\frac94\,\beta=\frac{27}{16}\,\beta$ and $\gamma_3\ge7\alpha$. If it is $\{1,3\}$, then by Lemma~\ref{f2:v:lem:dates}(iv) the probabilities at $v_2$ are $p_1=w_2$ and $p_3=\frac12\theta_2\le\frac72\,\alpha$, and $p_1\ge\frac{14}5\,p_3$ by~\eqref{f2:v:eq:second}; so $F_2\ge0$, $w_3\ge\frac{42}{25}\,\theta_3\ge\frac32\,\theta_3$, and, by~\eqref{f2:v:eq:ratio},
\[
F_0\ \le\ \tfrac15\,p_3\ \le\ \tfrac7{10}\,\alpha\ \le\ \tfrac{63}{160}\,\beta,\qquad
\xi_3\ \ge\ \xi_2-F_0\ >\ \bigl(\tfrac94-\tfrac{63}{160}\bigr)\beta=\tfrac{297}{160}\,\beta,\qquad\gamma_3\ \ge\ 7\alpha .
\]
In the last two cases $\xi_3>\beta$, $\gamma_3\ge7\alpha$ and $w_3\ge\frac32\,\theta_3$, player $2$ is not active at $v_1$ and $v_2$, and Lemma~\ref{f2:v:lem:regime} with $v=v_3$ gives $t'$ with $Y_0(t')>\beta$ and $-Y_2(t')\ge7\alpha$.
\end{proof}

\paragraph{Players $0$, $2$ and $3$.}

\begin{proposition}\label{f2:prop:triple}
There are constants $C_*<\infty$ and $d_*>0$ such that
\[
M_{\{0,2,3\}}(I)\ \ge\ d_*
\]
for every equilibrium and every finite interval $I$ of its dates with $p_1(t)\,p_2(t)=0$ for all $t\in I$ and $\sum_{t\in I}h(t)\ge C_*$.
\end{proposition}

The proof is by contradiction and occupies the rest of this paragraph. If the proposition fails, there are intervals of large hazard on which players $0$, $2$ and $3$ almost never quit together, while, by Proposition~\ref{f2:prop:pair}, players $0$ and $2$ do. We collect the probability vectors of the dates deep inside such intervals, pass to the limit, and choose a limit vector that maximizes $p_0p_2$. A clock limit whose blocks start shortly before dates that approach this vector gives, by Proposition~\ref{f2:prop:real}, an avoiding equilibrium that starts with the maximizing vector at a date with support $\{0,2\}$ and whose later probability vectors belong to the same set of limits. This contradicts Lemma~\ref{f2:lem:veto}. We fix constants $C_{02}\ge1$ and $d_{02}>0$ as in Proposition~\ref{f2:prop:pair} (the constant $C_{02}$ of that proposition may be enlarged) and write
\[
\varphi_1(p)=p_1p_2,\qquad\varphi_2(p)=p_0p_2p_3,\qquad\psi(p)=p_0p_2\qquad(p\in[0,1]^4).
\]

\begin{definition}\label{f2:v:def:pointed}
Let $n\ge1$. A \emph{pointed date of level $n$} consists of an equilibrium, a finite interval $I=\{u,\dots,v\}$ of its dates and a date $t\in I$ such that
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=*,nosep]
\item\label{f2:v:P1} $p_1(r)\,p_2(r)=0$ for every $r\in I$, and $Y(u)\notin K^*$;
\item\label{f2:v:P2} $\sum_{u\le r<t}h(r)\ge n$ and $\sum_{t<r\le v}h(r)\ge n$;
\item\label{f2:v:P3} $M_{\{0,2,3\}}(I)\le S_I(t)/n$.
\end{enumerate}
Let $\mathcal D_n\subseteq[0,1]^4$ be the set of the probability vectors $p(t)$ of all pointed dates of level $n$, and let
\[
\mathcal P=\bigcap_{n\ge1}\overline{\mathcal D_n},
\]
where the bar denotes the closure in $[0,1]^4$.
\end{definition}

By Lemma~\ref{lem:corridor}, the condition $Y(u)\notin K^*$ implies that $Y(r)\notin K^*$ for every date $r\ge u$. Condition~\ref{f2:v:P3} says that the probability, given that date $u$ is reached, that the game ends at a date of $I$ with players $0$, $2$, $3$ among those who quit is at most $\frac1n$ times the probability that date $t$ is reached. It bounds the single terms and the tails of the sum $M_{\{0,2,3\}}(I)=\sum_{r\in I}S_I(r)\,\varphi_2(p(r))$: for every date $r\in I$ with $r\le t$ we have $S_I(r)\ge S_I(t)$, hence
\begin{equation}\label{f2:v:eq:tail}
\varphi_2\bigl(p(r)\bigr)\ \le\ \frac{M_{\{0,2,3\}}(I)}{S_I(r)}\ \le\ \frac1n
\qquad\text{and}\qquad
M_{\{0,2,3\}}\bigl(\{r,\dots,v\}\bigr)=\frac1{S_I(r)}\sum_{r'=r}^{v}S_I(r')\,\varphi_2\bigl(p(r')\bigr)\ \le\ \frac1n .
\end{equation}
A pointed date of level $n+1$ is one of level $n$, so $\mathcal D_{n+1}\subseteq\mathcal D_n$. Every $p\in\mathcal D_n$ has $\varphi_1(p)=0$ by~\ref{f2:v:P1} and $\varphi_2(p)\le\frac1n$ by~\eqref{f2:v:eq:tail}; these are closed conditions, so
\begin{equation}\label{f2:v:eq:Pzero}
p_1p_2=0\qquad\text{and}\qquad p_0p_2p_3=0\qquad\text{for every }p\in\mathcal P .
\end{equation}

\begin{lemma}\label{f2:v:lem:pointed}
Suppose that Proposition~\ref{f2:prop:triple} fails. Then for every $n\ge1$ there is a vector $p\in\mathcal D_n$ with $p_0\ge d_{02}$ and $p_2\ge d_{02}$. Consequently $\mathcal P$ is a nonempty compact set, and the maximum of $\psi$ over $\mathcal P$ is attained at a vector $p^*$ with
\[
p^*_0>0,\qquad p^*_2>0,\qquad p^*_1=p^*_3=0 .
\]
\end{lemma}

\begin{proof}
Fix $n$, and let $C=T_K+2n+C_{02}+2$ and $d=e^{-(T_K+n+C_{02}+2)/\varrho}/n$. Since the proposition fails, there are an equilibrium and a finite interval $I_0=\{u_0,\dots,v\}$ of its dates with $p_1p_2=0$ on $I_0$, with $\sum_{r\in I_0}h(r)\ge C$ and with $M_{\{0,2,3\}}(I_0)<d$. We use repeatedly that, as in the proof of Lemma~\ref{f2:lem:trim},
\begin{equation}\label{f2:v:eq:surv}
\exp\Bigl(-\frac1\varrho\sum_{r\in A}h(r)\Bigr)\ \le\ \prod_{r\in A}\bigl(1-h(r)\bigr)\ \le\ \exp\Bigl(-\sum_{r\in A}h(r)\Bigr)
\end{equation}
for every finite set $A$ of dates of an equilibrium, because $-\log(1-h)\le h/(1-h)\le h/\varrho$ and $1-h\le e^{-h}$.

\emph{Removal of the dates with values in $K^*$.} Let $t^*$ be as in Lemma~\ref{lem:corridor}, and $u=\max(u_0,t^*)$. The dates of $I_0$ before $u$ are dates before $t^*$, so their total hazard is at most $T_K$, and $I=\{u,\dots,v\}$ is a nonempty interval with
\[
\sum_{r\in I}h(r)\ \ge\ 2n+C_{02}+2,\qquad Y(u)\notin K^*,\qquad S_{I_0}(u)\ \ge\ e^{-T_K/\varrho}
\]
by~\eqref{f2:v:eq:surv}. For $r\in I$ we have $S_{I_0}(r)=S_{I_0}(u)\,S_I(r)$, and all terms are nonnegative, so
\begin{equation}\label{f2:v:eq:massI}
M_{\{0,2,3\}}(I)\ \le\ \frac{M_{\{0,2,3\}}(I_0)}{S_{I_0}(u)}\ <\ d\,e^{T_K/\varrho}=\frac{e^{-(n+C_{02}+2)/\varrho}}n .
\end{equation}

\emph{A date with large $p_0$ and $p_2$.} Let $w_1$ be the earliest date of $I$ with $\sum_{u\le r\le w_1}h(r)\ge n$. Every hazard is smaller than $1$, so this sum is smaller than $n+1$, and $\sum_{w_1<r\le v}h(r)>n+C_{02}+1$. Let $w_2$ be the earliest date after $w_1$ with $\sum_{w_1<r\le w_2}h(r)\ge C_{02}$; it belongs to $I$, the sum is smaller than $C_{02}+1$, and
\begin{equation}\label{f2:v:eq:depth}
\sum_{u\le r\le w_2}h(r)\ <\ n+C_{02}+2,\qquad\sum_{w_2<r\le v}h(r)\ >\ n .
\end{equation}
Let $I_c=\{w_1+1,\dots,w_2\}$. By Proposition~\ref{f2:prop:pair}, $M_{\{0,2\}}(I_c)\ge d_{02}$. On the other hand $S_{I_c}(r)\,h(r)=S_{I_c}(r)-S_{I_c}(r+1)$, so that $\sum_{r\in I_c}S_{I_c}(r)\,h(r)\le1$. If we had $p_0(r)\,p_2(r)<d_{02}\,h(r)$ at every non-idle date $r$ of $I_c$, then $M_{\{0,2\}}(I_c)$, which is positive, would be smaller than $d_{02}\sum_{r\in I_c}S_{I_c}(r)\,h(r)\le d_{02}$. So there is a non-idle date $t\in I_c$ with $p_0(t)\,p_2(t)\ge d_{02}\,h(t)>0$. Since $h(t)\ge p_2(t)>0$ and $h(t)\ge p_0(t)>0$, this gives $p_0(t)\ge d_{02}$ and $p_2(t)\ge d_{02}$.

\emph{The date $t$ is pointed.} The equilibrium, the interval $I$ and the date $t$ satisfy~\ref{f2:v:P1}. Since $w_1<t\le w_2$, the choice of $w_1$ and~\eqref{f2:v:eq:depth} give~\ref{f2:v:P2}, and also $\sum_{u\le r<t}h(r)<n+C_{02}+2$; hence $S_I(t)\ge e^{-(n+C_{02}+2)/\varrho}$ by~\eqref{f2:v:eq:surv}, and~\ref{f2:v:P3} follows from~\eqref{f2:v:eq:massI}. So $p(t)\in\mathcal D_n$.

\emph{The maximum.} Let $B=\{p\in[0,1]^4:p_0\ge d_{02},\ p_2\ge d_{02}\}$. The sets $\overline{\mathcal D_n}\cap B$ are compact, nonempty and decreasing in $n$, so their intersection $\mathcal P\cap B$ is nonempty. The set $\mathcal P$ is compact and $\psi$ is continuous; let $p^*\in\mathcal P$ be a vector at which $\psi$ is maximal over $\mathcal P$. Then $p^*_0\,p^*_2\ge d_{02}^2>0$, and~\eqref{f2:v:eq:Pzero} gives $p^*_1=0$ and $p^*_3=0$.
\end{proof}

\begin{lemma}\label{f2:v:lem:later}
Let $p^*\in\mathcal P$ be a vector with $h(p^*)>0$. Then there is an avoiding equilibrium whose probability vector at date $1$ is $p^*$ and whose probability vector at every date belongs to $\mathcal P$.
\end{lemma}

\begin{proof}
\emph{Step 1: blocks that start shortly before dates approaching $p^*$.} Put $\eta=h(p^*)$. For every $n\ge1$ we have $p^*\in\overline{\mathcal D_{n+2}}$, so there is a pointed date of level $n+2$, consisting of an equilibrium, an interval $I_n=\{u_n,\dots,v_n\}$ and a date $t_n$, with $|p(t_n)-p^*|\le\frac1n$; here and below $p$, $h$, $Y$ refer to the equilibrium with the same index $n$. Let $w_n$ be the largest date $w<t_n$ with $\sum_{w\le r<t_n}h(r)\ge1$. By~\ref{f2:v:P2} the date $u_n$ has this property, so $w_n$ exists and $w_n\ge u_n$; by maximality $h(w_n)>0$ and $\sum_{w_n<r<t_n}h(r)<1$, so that
\begin{equation}\label{f2:v:eq:collar}
1\ \le\ \sum_{w_n\le r<t_n}h(r)\ <\ 2 .
\end{equation}
By~\ref{f2:v:P2} again, $\sum_{u_n\le r<w_n}h(r)>n$, so there is a non-idle date among $u_n,\dots,w_n-1$; let $t^n_0$ be the last one. Let $t^n_1<\dots<t^n_{N_n}$ be the non-idle dates of the interval $\{w_n,\dots,v_n\}$; thus $t^n_1=w_n$. These dates, with the date $t^n_0$, form a block $\Gamma_n$ in the sense of Definition~\ref{f2:def:block}: conditions (a) and (b) hold by construction, and (c) holds because $t^n_0\ge u_n$ and $Y(r)\notin K^*$ for every $r\ge u_n$ by~\ref{f2:v:P1}. The hazard of $\Gamma_n$ is at least $\sum_{t_n<r\le v_n}h(r)\ge n$. The block satisfies~\eqref{f2:c:eq:small} for the two functions $\varphi_1$ and $\varphi_2$: the function $\varphi_1$ vanishes at all dates of $I_n$, among them $t^n_0,\dots,t^n_{N_n}$; and, since idle dates contribute nothing, \eqref{f2:v:eq:tail} with $r=w_n$ and with $r=t^n_0$ gives
\[
\sum_{k=1}^{N_n}S^n_k\,\varphi_2\bigl(p(t^n_k)\bigr)=M_{\{0,2,3\}}\bigl(\{w_n,\dots,v_n\}\bigr)\ \le\ \frac1n,\qquad\varphi_2\bigl(p(t^n_0)\bigr)\ \le\ \frac1n .
\]

\emph{Step 2: the cell of $t_n$.} Since $h(t_n)\to\eta$, the date $t_n$ is non-idle for large $n$, and then it is one of the dates of $\Gamma_n$. By Definition~\ref{f2:def:clock} its cell starts at $1-\sigma_n$ and has the width $\sigma_n\,h(t_n)$, where $\sigma_n=\prod_{w_n\le r<t_n}(1-h(r))$; by~\eqref{f2:v:eq:collar} and~\eqref{f2:v:eq:surv},
\begin{equation}\label{f2:v:eq:sigma}
e^{-2/\varrho}\ \le\ \sigma_n\ \le\ e^{-1}.
\end{equation}
Let $\epsilon=\frac12\,e^{-2/\varrho}\,\eta>0$. For large $n$ the width of the cell of $t_n$ is at least $\epsilon$. The widths of the cells of a block add up to less than $1$, so the cell of rank $k$ has width at most $\frac1k$; hence the rank of the cell of $t_n$ is at most $\frac1\epsilon$ for large $n$. So there are a rank $k_0$ and infinitely many $n$ for which the cell of $t_n$ has rank $k_0$ in $\Gamma_n$. We keep only these blocks. The $j$-th of them is a block $\Gamma_n$ with $n\ge j$, so it has hazard at least $j$ and satisfies~\eqref{f2:c:eq:small} with $\frac1j$. By Proposition~\ref{f2:prop:limit}, applied with $\varphi_1$ and $\varphi_2$, a subsequence of these blocks is a clock limit; from now on $n$ runs through the indices of this subsequence. In this clock limit $t^n(k_0)=t_n$ for every $n$, so that
\[
a^n_{k_0}=1-\sigma_n\in\bigl[1-e^{-1},\,1-e^{-2/\varrho}\bigr],\qquad b^n_{k_0}-a^n_{k_0}\ \ge\ \epsilon,\qquad p^n_{k_0}=p(t_n)\to p^* .
\]
In the limit, $0<a_{k_0}<1$ and $b_{k_0}-a_{k_0}\ge\epsilon$. So $k_0$ is a limit cell whose left end lies in $(0,1)$, and $p_{k_0}=p^*$.

\emph{Step 3: the equilibrium.} By Proposition~\ref{f2:prop:real}, applied to the chain that starts at the limit cell $k_0$, there are limit cells $c_0=k_0,c_1,c_2,\dots$, each starting where the preceding one ends, such that the profile in which the players quit at date $j+1$ independently with the probabilities $p_{c_j}$ is an equilibrium of game 201/2. Its probability vector at date $1$ is $p^*$, and it is avoiding, because $p_{c_j,1}\,p_{c_j,2}=0$ for every $j$ by~\ref{f2:c:L5}.

\emph{Step 4: $p_{c_j}\in\mathcal P$ for every $j\ge1$.} For $j=0$ this holds by hypothesis. Fix $j\ge1$ and $m\ge1$, and let $k=c_j$. Then $a_k\ge b_{k_0}>a_{k_0}$, and $a_k<b_k<1$ by~\ref{f2:c:L1}. By~\ref{f2:c:L6}, for large $n$ the date $t^n(k)$ of $\Gamma_n$ has the cell $[a^n_k,b^n_k]$, which converges to $[a_k,b_k]$, and $p(t^n(k))\to p_k$. We show that for all large $n$ the equilibrium of $\Gamma_n$, the interval $I_n$ and the date $t^n(k)$ form a pointed date of level $m$. Then $p(t^n(k))\in\mathcal D_m$ for large $n$, hence $p_k\in\overline{\mathcal D_m}$; since $m$ is arbitrary, $p_k\in\mathcal P$.

The cells of a block lie in $[0,1]$ in the order of their dates, and $t^n(k)\ne t_n$ because $k\ne k_0$. If $t^n(k)<t_n$ for infinitely many $n$, then $b^n_k\le a^n_{k_0}$ for these $n$, and in the limit $b_k\le a_{k_0}<a_k$, which is absurd. So $t^n(k)>t_n$ for large $n$; write $t''=t^n(k)$. It is a date of $I_n$, and~\ref{f2:v:P1} holds for the interval $I_n$. Idle dates have hazard zero, so by Definition~\ref{f2:def:clock}
\[
\prod_{t_n\le r<t''}\bigl(1-h(r)\bigr)=\frac{1-a^n_k}{1-a^n_{k_0}}\ \ge\ 1-a^n_k,\qquad
\prod_{t_n\le r\le t''}\bigl(1-h(r)\bigr)=\frac{1-b^n_k}{1-a^n_{k_0}}\ \ge\ 1-b^n_k .
\]
By the second relation and~\eqref{f2:v:eq:surv}, $\sum_{t_n\le r\le t''}h(r)\le-\log(1-b^n_k)$. Since the pointed date with the date $t_n$ has level $n+2$,
\[
\sum_{u_n\le r<t''}h(r)\ \ge\ n+2,\qquad\sum_{t''<r\le v_n}h(r)\ \ge\ n+2+\log(1-b^n_k),
\]
and, by the first relation, $S_{I_n}(t'')\ge(1-a^n_k)\,S_{I_n}(t_n)$, so that
\[
M_{\{0,2,3\}}(I_n)\ \le\ \frac{S_{I_n}(t_n)}{n+2}\ \le\ \frac{S_{I_n}(t'')}{(n+2)(1-a^n_k)} .
\]
As $n\to\infty$ we have $1-a^n_k\to1-a_k>0$ and $1-b^n_k\to1-b_k>0$. Hence $n+2+\log(1-b^n_k)\ge m$ and $(n+2)(1-a^n_k)\ge m$ for all large $n$, and then~\ref{f2:v:P2} and~\ref{f2:v:P3} hold with $m$ for the date $t''$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{f2:prop:triple}]
Suppose that the proposition fails, and let $p^*$ be the vector of Lemma~\ref{f2:v:lem:pointed}; then $h(p^*)>0$. By Lemma~\ref{f2:v:lem:later} there is an avoiding equilibrium with $p(1)=p^*$ and $p(t)\in\mathcal P$ for every date $t$. Its date $1$ has support $\{0,2\}$. By Lemma~\ref{f2:lem:veto} there is a date $t'>1$ with $\psi(p(t'))>\psi(p(1))=\psi(p^*)$. This contradicts the choice of $p^*$, because $p(t')\in\mathcal P$.
\end{proof}

Three points of this proof deserve a comment. The blocks of Lemma~\ref{f2:v:lem:later} start one unit of hazard before the dates $t_n$, so that the limit cell $k_0$ starts at a point of $(0,1)$ and Proposition~\ref{f2:prop:real} can be applied to the chain that starts at $k_0$; and they are taken inside intervals from which the dates with values in $K^*$ have been removed, with at least one earlier non-idle date of the interval before the block, as Definition~\ref{f2:def:block} requires. Secondly, Lemma~\ref{f2:lem:veto} is a statement about the dates of an avoiding equilibrium; it is applied to the equilibrium obtained from Proposition~\ref{f2:prop:real}, not to limit cells. Thirdly, the equilibria of Definition~\ref{f2:v:def:pointed} are restricted on the interval $I$ only, in accordance with the statement of the proposition.

\begin{corollary}\label{f2:cor:recur}
In an avoiding equilibrium,
\[
\sum_{t\ge1}p_0(t)\,p_2(t)\,p_3(t)=\infty,
\]
and the support $\{0,2,3\}$ occurs at infinitely many dates.
\end{corollary}

\begin{proof}
Let $C_*$ and $d_*$ be as in Proposition~\ref{f2:prop:triple}. By Lemma~\ref{f2:lem:hazard}, $\sum_th(t)=\infty$, so the dates can be divided into consecutive finite intervals $I_1,I_2,\dots$ with $\sum_{t\in I_j}h(t)\ge C_*$ for every $j$. Since $p_1p_2=0$ at every date, $M_{\{0,2,3\}}(I_j)\ge d_*$, and $S_{I_j}(t)\le1$ gives $\sum_{t\in I_j}p_0(t)\,p_2(t)\,p_3(t)\ge d_*$ for every $j$. So the series diverges, and $p_0p_2p_3>0$ at infinitely many dates. At such a date players $0$, $2$ and $3$ are active, and by Definition~\ref{f2:def:avoiding} its support is $\{0,2,3\}$.
\end{proof}

\begin{remark}\label{f2:v:rem:short}
Proposition~\ref{f2:prop:triple} also follows from Lemma~\ref{f2:lem:veto} and Theorem~\ref{f2:thm:transfer} alone, without Proposition~\ref{f2:prop:pair} and without the set $\mathcal P$. If it fails, Theorem~\ref{f2:thm:transfer} with $\varphi_1=p_1p_2$ and $\varphi_2=p_0p_2p_3$ gives, as in the proof of Proposition~\ref{f2:prop:pair}, an equilibrium with $p_1p_2=0$ and $p_0p_2p_3=0$ at every date; it is avoiding and has no date with support $\{0,2,3\}$, and by Lemmas~\ref{f2:lem:R1} and~\ref{f2:lem:hazard} player $2$ is active at some date, whose support is therefore $\{0,2\}$. By Lemma~\ref{f2:lem:veto}, every date $t$ with support $\{0,2\}$ is followed, later, by a date $t'$ with support $\{0,2\}$ and $p_0(t')\ge\frac74\,p_0(t)$; repeating this gives dates with $p_0\ge(\frac74)^jp_0(t)$ for every $j$, against $p_0\le\frac12$.
\end{remark}

\subsection{No equilibrium avoids the pair}\label{f2:sec:noavoid}

\begin{proposition}\label{f2:prop:noavoid}
Game 201/2 has no avoiding equilibrium: there is no equilibrium with $p_1(t)\,p_2(t)=0$ at every date $t$.
\end{proposition}

The proof occupies this section. It rests on the bounds of Section~\ref{f2:sec:found}, on the list of supports (Lemma~\ref{lem:alphabet}), on the order of the supports in an avoiding equilibrium (Proposition~\ref{f2:prop:order}, Lemmas~\ref{f2:lem:order02}, \ref{f2:lem:after01} and~\ref{f2:lem:excess}) and on Corollary~\ref{f2:cor:recur}. It uses neither Theorem~\ref{thm:exact}, nor Propositions~\ref{prop:f2} and~\ref{f2:prop:uniform}, nor the argument of Section~\ref{sec:exact} that charges blocks of dates with $p_1p_2$: the quantity charged here is $p_0p_2p_3$, along one avoiding equilibrium, and the argument is a different one, complete in this appendix.

The idea is the following. Put $\Phi(v)=-v_1-v_2-v_3$ for $v\in\R^4$. Along an equilibrium $\Phi(Y(t))$ is bounded. In an avoiding equilibrium the sum of $p_0(t)p_2(t)p_3(t)$ over all dates is infinite (Corollary~\ref{f2:cor:recur}). We cut the dates that follow a date with support $\{0,2,3\}$ into finite blocks of three kinds and show that $\Phi$ does not fall over any block, and that it rises by at least $\frac8{27}\,p_0p_2p_3$ over a block that contains a date with support $\{0,2,3\}$. This is impossible.

\paragraph{Conventions.} Throughout this section we suppose that an avoiding equilibrium exists (Definition~\ref{f2:def:avoiding}) and fix one; all dates, and all lemmas of this section, refer to it. Every date is reached and gives a stage (Lemma~\ref{f2:lem:nocert}), the values lie in the box of Lemma~\ref{f2:lem:box}, and the non-idle dates have the supports $\{0,1\}$, $\{0,2\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, $\{0,2,3\}$. For a non-idle date $t$, \emph{the date after $t$} and \emph{the date before $t$} are the next and the last non-idle date; dates $t_1<\dots<t_m$ are \emph{consecutive} if each $t_{j+1}$ is the date after $t_j$, and a \emph{run} is a set of consecutive non-idle dates. An idle date $u$ has $Y(u)=Y(u+1)$; hence, if $t'$ is the date after $t$, then
\[
Y(t')=Y(t+1)=X(t),
\]
the next value of date $t$. A \emph{date without player $2$} is a non-idle date with $p_2=0$; its support is $\{0,1\}$, $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$. At a fixed date, $(a,s,b,c)$ are the odds, $p$ the probabilities, $Y$ and $X$ the current and the next value, and
\[
D=(1+a)(1+s)(1+b)(1+c)=\frac1{1-h} .
\]
When two dates occur together, we write $\omega_i(t)$, $Y(t)$, $X(t)$, or we put a bar on the quantities of the date before. We use the following bounds of Lemma~\ref{lem:caps} without further mention: at every date $a\le1$ and $b,c\le\frac43$; at a date without player~$2$, $a\le\frac15$ and $s\le\frac13$, that is $p_0\le\frac16$ and $p_1\le\frac14$; and $c\le\frac25$, that is $p_3\le\frac27$, at every date at which player~$1$ is active. By Lemma~\ref{f2:lem:box},
\begin{equation}\label{f2:p:eq:bounded}
-8\le\Phi\bigl(Y(t)\bigr)\le2+\tfrac73+\tfrac87=\tfrac{115}{21}\qquad\text{at every date }t .
\end{equation}
For a date $t$ we put $\theta(t)=p_0(t)\,p_2(t)\,p_3(t)$; it is positive exactly at the dates with support $\{0,2,3\}$.

\begin{lemma}\label{f2:p:lem:phi}
At a date with odds $(a,s,b,c)$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item if the support is $\{0,2,3\}$, then $D\,\Phi(Y)=\Phi(X)+3ab-7ac+bc-3abc$;
\item if the support is $\{0,2\}$, then $D\,\Phi(Y)=\Phi(X)+3ab$;
\item if the date is without player $2$, then $\Phi(X)=D\,\Phi(Y)+T$, where
\begin{equation}\label{f2:p:eq:T}
T=s\,(1-7a)+c\,\bigl[7a+s\,(1-2a)\bigr] .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{f2:lem:onedate}(i), $Y=F+(1-h)X$. The probability that exactly the set $S$ quits is $\prod_{j\in S}p_j\prod_{j\notin S}(1-p_j)=D^{-1}\prod_{j\in S}\omega_j$, and $1-h=D^{-1}$. Hence $D\,Y_i=\sum_{S\ne\emptyset}r_i(S)\prod_{j\in S}\omega_j+X_i$ for every player $i$, and
\[
D\,\Phi(Y)=\Phi(X)-\sum_{S\ne\emptyset}\rho(S)\prod_{j\in S}\omega_j,\qquad \rho(S)=r_1(S)+r_2(S)+r_3(S).
\]
Only the sets $S$ contained in the support contribute. From Table~\ref{tab:game}, $\rho(\{0\})=\rho(\{2\})=\rho(\{3\})=0$, $\rho(\{1\})=1$, and
\begin{gather*}
\rho(\{0,1\})=-7,\qquad \rho(\{0,2\})=-3,\qquad \rho(\{0,3\})=7,\qquad \rho(\{1,3\})=1,\\
\rho(\{2,3\})=-1,\qquad \rho(\{0,1,3\})=-2,\qquad \rho(\{0,2,3\})=3 .
\end{gather*}
With $s=0$ this gives (a), with $s=c=0$ it gives (b), and with $b=0$ it gives $\Phi(X)=D\,\Phi(Y)+s-7as+7ac+sc-2asc$, which is (c).
\end{proof}

\paragraph{Dates without player $2$.} At such a date $b=0$, $p_2=0$ and $D=(1+a)(1+s)(1+c)$.

\begin{lemma}\label{f2:p:lem:no2}
At a date without player $2$, with odds $(a,s,c)$ and probabilities $p$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $Y_3\ge4p_0+p_1-9p_0p_1>0$ and $X_3\ge5a+3s-4as$, with equality in both if player $3$ is active; moreover $X_3=(1+a)(1+s)\,Y_3+a+2s>Y_3$;
\item if player $1$ is active, then $Y_1=-4p_0-(2-9p_0)\,p_3\le-4p_0$ and $X_1=-2a-(5+a)\,c$; if player $1$ is not active, then $X_1\ge-2a-(5+a)\,c$;
\item $Y_0\ge4p_1-4p_3+4p_1p_3$, with equality if player $0$ is active; and $X_0=5s-7c+6sc$ if player $0$ is active;
\item if players $1$ and $3$ are active, then
\[
\Phi(X)=D\cdot(-Y_2)+as\,(1-c)+2c\,(1+s)\qquad\text{and}\qquad D\,Y_3=(1+c)(4a+s-4as)\ \ge\ \tfrac13X_3 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We put $p_2=0$ in~\eqref{f2:eq:Q} and $b=0$ in~\eqref{f2:eq:A}, \eqref{f2:eq:B} and~\eqref{f2:eq:H}, and use~\eqref{f2:eq:rows} and~\eqref{f2:eq:thresholds}. (i) $Y_3\ge Q_3=4p_0+p_1-9p_0p_1=4p_0(1-p_1)+p_1(1-5p_0)$; this is positive because $p_0\le\frac16$ and because every support without player $2$ contains player $0$ or player $1$. Next, $X_3\ge H_3=5a+3s-4as$. Since $D_3=(1+a)(1+s)$ and $B_3=-a-2s$, the equation $D_3Y_3=B_3+X_3$ is the last formula of (i), and $X_3>Y_3$ because $Y_3>0$ and $a+2s>0$. (ii) and (iii) are $Y_i=Q_i$, $X_i=H_i$ for an active player and $Y_i\ge Q_i$, $X_i\ge H_i$ for the others, with $Q_1=-4p_0-2p_3+9p_0p_3$, $H_1=-2a-5c-ac$, $Q_0=4p_1-4p_3+4p_1p_3$, $H_0=5s-7c+6sc$; and $2-9p_0>0$. (iv) Here $X_1=H_1$ and $X_3=H_3$. For player $2$, $D_2=D$ and $D_2Y_2=B_2+X_2$ with $B_2=3a+3s-3c-3as-ac+2sc-asc$. Hence
\[
\Phi(X)=-H_1-\bigl(D\,Y_2-B_2\bigr)-H_3=-D\,Y_2+as+2c+2sc-asc .
\]
Finally $D\,Y_3=(1+c)\,D_3Q_3=(1+c)\,A_3$ with $A_3=4a+s-4as$, and $3A_3-X_3=a\,(7-8s)\ge0$.
\end{proof}

We call a date without player $2$ \emph{harmful} if $T<0$ in~\eqref{f2:p:eq:T}.

\begin{lemma}\label{f2:p:lem:harm}
Let $t$ be a harmful date, with odds $(a,s,c)$. Then its support is $\{0,1\}$ or $\{0,1,3\}$, $a>\frac17$, that is $p_0>\frac18$, and:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $-T\le(7a-1)\,s\le\frac5{11}\,a^2\le\frac1{55}$, and $s<\frac2{17}$;
\item $Y_1<-\frac12$ and $D-1>\frac17$;
\item if the support is $\{0,1,3\}$, then $\frac{37}{76}<Y_3<\frac23$, $\,Y_3\ge\frac{50}{19}\,a$ and $X_3>\frac57$;
\item if the support is $\{0,1\}$, then $\frac{15}{32}<Y_3<\frac34$ and $Y_0>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $a\le\frac15$, the bracket in~\eqref{f2:p:eq:T} is nonnegative, and $T\ge s\,(1-7a)$. So $T<0$ implies $s>0$ and $a>\frac17$: players $0$ and $1$ are active, and $-T\le(7a-1)\,s$. (i) By Lemma~\ref{f2:p:lem:no2}(i) and Lemma~\ref{f2:lem:box}, $5a+3s-4as\le X_3\le1$, that is $s\le(1-5a)/(3-4a)$. This fraction is decreasing in $a$ and equals $\frac2{17}$ at $a=\frac17$; so $s<\frac2{17}$. Moreover $(7a-1)(1-5a)=a^2-(6a-1)^2\le a^2$ and $3-4a\ge\frac{11}5$, so that
\[
(7a-1)\,s\le\frac{(7a-1)(1-5a)}{3-4a}\le\frac{a^2}{3-4a}\le\frac5{11}\,a^2\le\frac5{11}\cdot\frac1{25}=\frac1{55} .
\]
(ii) $p_0=a/(1+a)>\frac18$, and $Y_1\le-4p_0$ by Lemma~\ref{f2:p:lem:no2}(ii); $D-1\ge a$.

(iii) By Lemma~\ref{f2:p:lem:no2}(i), in odds, $Y_3=g(a,s)$ with $g(a,s)=(4a+s-4as)/\bigl((1+a)(1+s)\bigr)$. The partial derivatives of $g$ are $(4-5s)/\bigl((1+a)^2(1+s)\bigr)>0$ in $a$ and $(1-8a)/\bigl((1+a)(1+s)^2\bigr)<0$ in $s$. Since $\frac17<a\le\frac15$ and $0<s<\frac2{17}$,
\[
\tfrac{37}{76}=g\bigl(\tfrac17,\tfrac2{17}\bigr)<g(a,s)<g(a,0)=\frac{4a}{1+a}\le\frac23,\qquad
g(a,s)\ge\frac{4a\,(1-s)}{(1+a)(1+s)}\ge\frac{4a\cdot\frac{15}{17}}{\frac65\cdot\frac{19}{17}}=\frac{50}{19}\,a .
\]
Also $X_3=5a+(3-4a)\,s>5a>\frac57$.

(iv) Here $p_3=0$, so $Y_0=4p_1>0$ by Lemma~\ref{f2:p:lem:no2}(iii). By Lemma~\ref{f2:p:lem:no2}(i), $Y_3\ge4p_0+p_1(1-9p_0)$; as $1-9p_0<0$ and $p_1\le\frac14$, this is at least $\frac74p_0+\frac14>\frac7{32}+\frac14=\frac{15}{32}$. By Lemma~\ref{f2:p:lem:no2}(i) and Lemma~\ref{f2:lem:box}, $(1+a)(1+s)\,Y_3+a+2s=X_3\le1$, hence $Y_3<(1-a)/(1+a)<\frac34$.
\end{proof}

\begin{lemma}\label{f2:p:lem:fund}
Let $t$ be a harmful date, and suppose that the date before $t$ is a date without player $2$. Let $\bar T$ be the number~\eqref{f2:p:eq:T} of the date before $t$. Then $\bar T>\frac1{55}\ge-T$. In particular the date before a harmful date is not harmful.
\end{lemma}

\begin{proof}
Let $p$ be the probabilities of date $t$, and let $(\bar a,\bar s,\bar c)$ and $\bar X$ be the odds and the next value of the date before $t$, so that $\bar X=Y=Y(t)$. By Lemma~\ref{f2:p:lem:harm}, $-T\le\frac1{55}$, $Y_1<-\frac12$, and the support of $t$ is $\{0,1,3\}$ or $\{0,1\}$. We go through the supports of the date before. By~\eqref{f2:p:eq:T},
\begin{equation}\label{f2:p:eq:Tbar}
\bar T=\bar s\,(1-7\bar a)+7\bar a\bar c+\bar c\bar s\,(1-2\bar a),\qquad\text{so, when }\bar a\le\tfrac17,\quad \bar T\ge7\bar a\bar c\ \text{ and }\ \bar T\ge(1-7\bar a)\,\bar s .
\end{equation}
Whether or not player $1$ is active at the date before, Lemma~\ref{f2:p:lem:no2}(ii) gives $Y_1=\bar X_1\ge-2\bar a-(5+\bar a)\,\bar c$, and therefore
\begin{equation}\label{f2:p:eq:cbar}
(5+\bar a)\,\bar c\ \ge\ -Y_1-2\bar a\ >\ \tfrac12-2\bar a,\qquad\text{that is}\qquad \bar c>\frac{\frac12-2\bar a}{5+\bar a} .
\end{equation}
The last fraction is decreasing in $\bar a$.

\emph{The support of $t$ is $\{0,1,3\}$.} By Lemma~\ref{f2:p:lem:harm}(iii), $\frac{37}{76}<Y_3<\frac23$. The date before does not have support $\{0,1\}$, by Lemma~\ref{f2:lem:after01}. So player $3$ is active at it, and $5\bar a+(3-4\bar a)\,\bar s=\bar X_3=Y_3$ by Lemma~\ref{f2:p:lem:no2}(i).

If the date before has support $\{1,3\}$, then $\bar a=0$, $3\bar s=Y_3$, and $\bar T=\bar s\,(1+\bar c)\ge\bar s>\frac{37}{228}>\frac1{55}$.

Otherwise $\bar a>0$, and $5\bar a\le Y_3<\frac23$ gives $\bar a<\frac2{15}<\frac17$; by~\eqref{f2:p:eq:cbar}, $\bar c>\frac1{22}$, the value of the fraction at $\bar a=\frac2{15}$. If the support is $\{0,3\}$, then $\bar s=0$, $5\bar a=Y_3>\frac{37}{76}$, and $\bar T=7\bar a\bar c>7\cdot\frac{37}{380}\cdot\frac1{22}=\frac{259}{8360}>\frac1{55}$. Let the support be $\{0,1,3\}$. If $\bar a\ge\frac2{35}$, then $\bar T\ge7\bar a\bar c>7\cdot\frac2{35}\cdot\frac1{22}=\frac1{55}$ by~\eqref{f2:p:eq:Tbar}. If $\bar a<\frac2{35}$, then $(3-4\bar a)\,\bar s=Y_3-5\bar a>\frac{37}{76}-\frac27=\frac{107}{532}$, so $\bar s>\frac{107}{1596}$, and by~\eqref{f2:p:eq:Tbar}
\[
\bar T\ge(1-7\bar a)\,\bar s>\tfrac35\cdot\tfrac{107}{1596}=\tfrac{107}{2660}>\tfrac1{55} .
\]

\emph{The support of $t$ is $\{0,1\}$.} By Lemma~\ref{f2:p:lem:harm}(iv) and Lemma~\ref{f2:p:lem:no2}(ii), $\frac{15}{32}<Y_3<\frac34$, $Y_0>0$ and $Y_1=-4p_0<-\frac12$.

The date before does not have support $\{0,1\}$: then $\bar X_1=-2\bar a$ by Lemma~\ref{f2:p:lem:no2}(ii), and $\bar X_1=Y_1$ would give $\bar a=2p_0>\frac14$, against $\bar a\le\frac15$. It does not have support $\{0,3\}$: then $\bar X_0=-7\bar c<0$ by Lemma~\ref{f2:p:lem:no2}(iii), against $Y_0>0$. So its support is $\{1,3\}$ or $\{0,1,3\}$, and $5\bar a+(3-4\bar a)\,\bar s=\bar X_3=Y_3$.

If the support is $\{1,3\}$, then $3\bar s=Y_3$ and $\bar T\ge\bar s>\frac5{32}>\frac1{55}$.

Let the support be $\{0,1,3\}$. By Lemma~\ref{f2:p:lem:no2}(iii), $5\bar s-7\bar c+6\bar s\bar c=\bar X_0=Y_0>0$, so $\bar c\,(7-6\bar s)<5\bar s$; since $\bar s\le\frac13$, this gives $\bar c<\bar s$. Suppose $\bar a\ge\frac17$. Then $(3-4\bar a)\,\bar s=Y_3-5\bar a<\frac34-5\bar a$, so $\bar a<\frac3{20}$ and $\bar s<(\frac34-5\bar a)/(3-4\bar a)\le\frac1{68}$, because this fraction is decreasing in $\bar a$ and equals $\frac1{68}$ at $\bar a=\frac17$. Then $\bar c<\frac1{68}$ and
\[
2\bar a+(5+\bar a)\,\bar c<\tfrac3{10}+\tfrac{103}{20}\cdot\tfrac1{68}=\tfrac{511}{1360}<\tfrac12,
\]
against~\eqref{f2:p:eq:cbar}. Hence $\bar a<\frac17$, and $\bar c>\frac1{24}$ by~\eqref{f2:p:eq:cbar}, the value of the fraction at $\bar a=\frac17$. If $\bar a\ge\frac{24}{385}$, then $\bar T\ge7\bar a\bar c>7\cdot\frac{24}{385}\cdot\frac1{24}=\frac1{55}$. If $\bar a<\frac{24}{385}$, then $\bar s=(Y_3-5\bar a)/(3-4\bar a)>\frac13\bigl(\frac{15}{32}-\frac{24}{77}\bigr)$ and
\[
\bar T\ge(1-7\bar a)\,\bar s>\bigl(1-\tfrac{168}{385}\bigr)\cdot\tfrac13\bigl(\tfrac{15}{32}-\tfrac{24}{77}\bigr)=\tfrac{27993}{948640}>\tfrac1{55} .
\]
In all cases $\bar T>\frac1{55}$; in particular $\bar T>0$, and the date before is not harmful.
\end{proof}

\begin{lemma}\label{f2:p:lem:run}
Let $t_1<\dots<t_m$, $m\ge1$, be consecutive dates without player $2$, and let $\Phi_j=\Phi\bigl(Y(t_j+1)\bigr)$, and $D_j$, $T_j$ the quantities $D$ and $T$ of date $t_j$. Suppose that $\Phi_1>0$ and that, if $m\ge2$ and $t_2$ is harmful, $(D_2-1)\,\Phi_1+T_2\ge0$. Then $\Phi_m\ge\Phi_1$.
\end{lemma}

\begin{proof}
For $j\ge2$ we have $Y(t_j)=Y(t_{j-1}+1)$, so $\Phi_j=D_j\Phi_{j-1}+T_j$ by Lemma~\ref{f2:p:lem:phi}(c); and $D_j\ge1$. Let $P$ be the set of the indices $j-1$ such that $3\le j\le m$ and $t_j$ is harmful. By Lemma~\ref{f2:p:lem:fund}, $T_i>\frac1{55}\ge-T_{i+1}$ for $i\in P$; in particular $t_i$ is not harmful for $i\in P$. We show by induction on $j$ that $\Phi_j\ge\Phi_1$ for every index $j\notin P$. Since $m\notin P$, this proves the lemma. For $j=1$ there is nothing to prove, and $1\notin P$. Let $2\le j\le m$ with $j\notin P$.

If $t_j$ is not harmful, then $j-1\notin P$, by the definition of $P$. So $\Phi_{j-1}\ge\Phi_1>0$, and $\Phi_j=D_j\Phi_{j-1}+T_j\ge\Phi_{j-1}$.

If $t_j$ is harmful and $j=2$, then $\Phi_2-\Phi_1=(D_2-1)\,\Phi_1+T_2\ge0$ by hypothesis.

If $t_j$ is harmful and $j\ge3$, then $j-1\in P$, so $t_{j-1}$ is not harmful and therefore $j-2\notin P$. So $\Phi_{j-2}\ge\Phi_1>0$, and
\[
\Phi_j=D_jD_{j-1}\Phi_{j-2}+D_jT_{j-1}+T_j\ \ge\ \Phi_{j-2}+T_{j-1}+T_j\ >\ \Phi_{j-2} .\qedhere
\]
\end{proof}

\paragraph{The dates with support $\{0,2,3\}$.}

\begin{lemma}\label{f2:p:lem:charge}
Let $t$ be a date with support $\{0,2,3\}$, with hazard $h$ and with $\theta=p_0p_2p_3$. Then
\begin{equation}\label{f2:p:eq:charge}
\Phi(X)-\Phi(Y)\ \ge\ 8\,\theta+\tfrac5{244}\,h^2+\tfrac12\,h\,(X_0-2X_1) .
\end{equation}
If $p'$ denotes the probabilities of the date after $t$, then $X_0-2X_1\ge4p'_1+\frac{20}7p'_0>0$. Consequently
\[
\Phi\bigl(Y(t+1)\bigr)-\Phi\bigl(Y(t)\bigr)\ \ge\ 8\,\theta(t)+\tfrac5{244}\,h(t)^2 .
\]
\end{lemma}

\begin{proof}
Let $(a,b,c)$ be the odds of players $0,2,3$; $s=0$ and $D=(1+a)(1+b)(1+c)$. The three players are active, so by~\eqref{f2:eq:thresholds} and~\eqref{f2:eq:H}
\begin{equation}\label{f2:p:eq:X023}
X_0=3b-7c,\qquad X_2=-7a+(3-2a)\,c,\qquad X_3=5a-(4-2a)\,b .
\end{equation}
Put $N=3ab-7ac+bc-3abc$. By Lemma~\ref{f2:p:lem:phi}(a), $D\,\bigl[\Phi(X)-\Phi(Y)\bigr]=(D-1)\,\Phi(X)-N$. We write $2\,\Phi(X)=(X_0-2X_1)+(-X_0-2X_2-2X_3)$, and $-X_0-2X_2-2X_3=4a+5b+c+4ac-4ab$ by~\eqref{f2:p:eq:X023}. Hence
\[
2D\,\bigl[\Phi(X)-\Phi(Y)\bigr]=(D-1)\,(X_0-2X_1)+E,\qquad E=(D-1)(4a+5b+c+4ac-4ab)-2N .
\]
Expanding the polynomial $E$ we find
\begin{align*}
E={}&a^2+b^2+c^2+16abc+b^2\,(4+a-4a^2)+3ab+3a^2\\
&+c\,\bigl[b^2\,(5+a-4a^2)+4b\,(1+a^2)+8a^2+19a\bigr]+c^2\,\bigl[(1+a)(1+b)(1+4a)-1\bigr] .
\end{align*}
Since $0\le a\le1$, we have $4+a-4a^2\ge1$, and every term after the first four is nonnegative. So $E\ge a^2+b^2+c^2+16abc$. By~\eqref{f2:p:eq:X023} and Lemma~\ref{f2:lem:box}, $3b-7c=X_0\ge-\frac65$; with $b\le\frac43$ this gives $c\le\frac{26}{35}$ and $D\le2\cdot\frac73\cdot\frac{61}{35}=\frac{122}{15}$. Further $h\le p_0+p_2+p_3\le a+b+c$ and $(a+b+c)^2\le3\,(a^2+b^2+c^2)$. Therefore
\[
\frac{a^2+b^2+c^2}{2D}\ge\frac{15}{244}\,(a^2+b^2+c^2)\ge\frac5{244}\,h^2,\qquad
\frac{16abc}{2D}=8\,\frac{abc}{D}=8\,\theta,\qquad \frac{D-1}{2D}=\frac h2 ,
\]
and~\eqref{f2:p:eq:charge} follows on dividing by $2D$.

By Proposition~\ref{f2:prop:order}, the date after $t$ has support $\{1,3\}$ or $\{0,1,3\}$; its current value is $X$, player $1$ is active at it, and $p'_3\le\frac27$. By Lemma~\ref{f2:p:lem:no2}(ii) and (iii), applied to that date,
\[
X_0-2X_1\ \ge\ 4p'_1-4p'_3+4p'_1p'_3+8p'_0+2\,(2-9p'_0)\,p'_3=4p'_1\,(1+p'_3)+2p'_0\,(4-9p'_3)\ \ge\ 4p'_1+\tfrac{20}7\,p'_0 ,
\]
which is positive because $p'_1>0$.
\end{proof}

\begin{lemma}\label{f2:p:lem:first}
Let $t_A$ be a date with support $\{0,2,3\}$ and $t_1$ the date after it; let $(a,s,c)$ be the odds of players $0,1,3$ at $t_1$, and $Y$, $X$ the current and the next value of $t_1$. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $-Y_2>\frac{19}4\,\omega_0(t_A)$ and $-Y_2>\frac{19}{20}\,Y_3$;
\item $\Phi(X)>\frac{19}{60}\,X_3+2c\,(1+s)>0$ and $\Phi(X)>\frac{19}4\,\omega_0(t_A)$;
\item $\Phi(X)\ge\Phi(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Proposition~\ref{f2:prop:order}, $t_1$ has support $\{1,3\}$ or $\{0,1,3\}$; so it is a date without player $2$ at which players $1$ and $3$ are active. (i) Write $a_A$, $b_A$, $c_A$ for the odds of players $0,2,3$ at $t_A$. By Lemma~\ref{f2:lem:excess}, $c_A<\frac34\,a_A$. By~\eqref{f2:p:eq:X023} for the date $t_A$, and since $Y=X(t_A)$ and $a_A\le1$,
\[
-Y_2=7a_A-(3-2a_A)\,c_A>7a_A-\tfrac34\,(3-2a_A)\,a_A\ge\tfrac{19}4\,a_A,\qquad Y_3=5a_A-(4-2a_A)\,b_A\le5a_A .
\]
(ii) By Lemma~\ref{f2:p:lem:no2}(iv) and (i), and since $c\le\frac25$ and $D\ge1$,
\[
\Phi(X)\ \ge\ D\cdot(-Y_2)+2c\,(1+s)\ >\ \tfrac{19}{20}\,D\,Y_3+2c\,(1+s)\ \ge\ \tfrac{19}{60}\,X_3+2c\,(1+s),
\]
and $X_3>0$ by Lemma~\ref{f2:p:lem:no2}(i). Also $\Phi(X)\ge D\cdot(-Y_2)\ge-Y_2>\frac{19}4\,a_A$.

(iii) By Lemma~\ref{f2:p:lem:phi}(c), $D\,\bigl[\Phi(X)-\Phi(Y)\bigr]=(D-1)\,\Phi(X)+T$, and $\Phi(X)>0$ by (ii). If $T\ge0$ we are done. Otherwise $t_1$ is harmful with support $\{0,1,3\}$, and by Lemma~\ref{f2:p:lem:harm}, $X_3>\frac57$, $D-1>\frac17$ and $-T\le\frac1{55}$; then by (ii)
\[
(D-1)\,\Phi(X)>\tfrac17\cdot\tfrac{19}{60}\cdot\tfrac57=\tfrac{19}{588}>\tfrac1{55}\ge-T .\qedhere
\]
\end{proof}

\begin{lemma}\label{f2:p:lem:anchor}
Let $t_A$ be a date with support $\{0,2,3\}$, and let $t_1<\dots<t_m$, $m\ge1$, be consecutive dates without player $2$, where $t_1$ is the date after $t_A$. Then
\[
\Phi\bigl(Y(t_m+1)\bigr)-\Phi\bigl(Y(t_A)\bigr)\ \ge\ 8\,\theta(t_A)\qquad\text{and}\qquad \Phi\bigl(Y(t_m+1)\bigr)>\tfrac{19}4\,\omega_0(t_A) .
\]
\end{lemma}

\begin{proof}
Put $\Phi_j=\Phi\bigl(Y(t_j+1)\bigr)$. Since $Y(t_1)=Y(t_A+1)$,
\[
\Phi_m-\Phi\bigl(Y(t_A)\bigr)=\bigl(\Phi_m-\Phi_1\bigr)+\bigl[\Phi_1-\Phi\bigl(Y(t_1)\bigr)\bigr]+\bigl[\Phi\bigl(Y(t_A+1)\bigr)-\Phi\bigl(Y(t_A)\bigr)\bigr] .
\]
The last bracket is at least $8\,\theta(t_A)$ by Lemma~\ref{f2:p:lem:charge}, and the middle one is nonnegative by Lemma~\ref{f2:p:lem:first}(iii). By Lemma~\ref{f2:p:lem:first}(ii), $\Phi_1>\frac{19}4\,\omega_0(t_A)>0$ and $\Phi_1>\frac{19}{60}\,X_3(t_1)$. It remains to show that $\Phi_m\ge\Phi_1$, and by Lemma~\ref{f2:p:lem:run} it suffices to verify its second hypothesis. Let $m\ge2$ and let $t_2$ be harmful, with odds $(a,s,c)$ and quantities $D$, $T$, $Y=Y(t_2)$. Then $Y_3=X_3(t_1)$, so $\Phi_1>\frac{19}{60}\,Y_3$, and we use Lemma~\ref{f2:p:lem:harm}. If the support of $t_2$ is $\{0,1\}$, then $Y_3>\frac{15}{32}$ and $D-1>\frac17$, so
\[
(D-1)\,\Phi_1>\tfrac17\cdot\tfrac{19}{60}\cdot\tfrac{15}{32}=\tfrac{19}{896}>\tfrac1{55}\ge-T .
\]
If the support of $t_2$ is $\{0,1,3\}$, then $Y_3\ge\frac{50}{19}\,a$, so $\Phi_1>\frac56\,a$; with $D-1\ge a$ this gives $(D-1)\,\Phi_1>\frac56\,a^2>\frac5{11}\,a^2\ge-T$.
\end{proof}

\paragraph{Runs of dates with support $\{0,2\}$.}

\begin{lemma}\label{f2:p:lem:tele}
Let $u_1<\dots<u_n$, $n\ge1$, be consecutive dates with support $\{0,2\}$, let $(a_i,b_i)$ be the odds of players $0$ and $2$ at $u_i$, and put $a_*=a_n$ and $\pi=\prod_{i=1}^n\bigl(1-h(u_i)\bigr)$. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $Y_2(u_n+1)=-7a_*$, $\ Y_1(u_n+1)\ge-2a_*$ and $a_*\le\frac13$;
\item $7a_i<4a_{i+1}$ and $3b_i<b_{i+1}$ for $i<n$; $\ \sum_{i=1}^n(a_i+b_i)\le\frac{25}9$; and $\pi>\frac1{27}$;
\item $\Phi\bigl(Y(u_1)\bigr)=\pi\,\Phi\bigl(Y(u_n+1)\bigr)+\beta$ with $0\le\beta\le3a_*\,(1-\pi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
At a date with support $\{0,2\}$ and odds $(a,b)$ we have $s=c=0$ and, by~\eqref{f2:eq:Q}, \eqref{f2:eq:H}, \eqref{f2:eq:rows} and~\eqref{f2:eq:thresholds},
\[
Y_0=p_2,\qquad Y_2=-4p_0,\qquad X_0=3b,\qquad X_2=-7a,\qquad X_1\ge H_1=-2a\,(1-b)\ge-2a .
\]
(i) The first two statements are these formulas at $u_n$, and $-7a_*=Y_2(u_n+1)\ge-\frac73$ by Lemma~\ref{f2:lem:box}. (ii) For $i<n$, $Y(u_{i+1})=X(u_i)$ gives $4p_0(u_{i+1})=7a_i$ and $p_2(u_{i+1})=3b_i$; and $p_0(u_{i+1})<a_{i+1}$, $p_2(u_{i+1})<b_{i+1}$. Hence $a_i\le(\frac47)^{n-i}a_*$ and $b_i\le3^{-(n-i)}\,b_n$, and
\[
\sum_{i=1}^n(a_i+b_i)\le\tfrac73\,a_*+\tfrac32\,b_n\le\tfrac79+2=\tfrac{25}9 ,
\]
by (i) and $b_n\le\frac43$. Since $1-h(u_i)=1/\bigl((1+a_i)(1+b_i)\bigr)\ge e^{-a_i-b_i}$, we get $\pi\ge e^{-25/9}>e^{-3}>\frac1{27}$. (iii) Put $\sigma_i=1-h(u_i)$ and $\pi_i=\sigma_1\cdots\sigma_i$, $\pi_0=1$. By Lemma~\ref{f2:p:lem:phi}(b), $\Phi\bigl(Y(u_i)\bigr)=\sigma_i\,\Phi\bigl(Y(u_i+1)\bigr)+3\sigma_ia_ib_i$, and $Y(u_i+1)=Y(u_{i+1})$ for $i<n$. Iterating,
\[
\Phi\bigl(Y(u_1)\bigr)=\pi\,\Phi\bigl(Y(u_n+1)\bigr)+\beta,\qquad \beta=3\sum_{i=1}^n\pi_i\,a_ib_i\ \ge0 .
\]
Now $\sigma_ib_i\le1-\sigma_i$, because $(1+a_i)(1+b_i)-1-b_i=a_i\,(1+b_i)\ge0$, and $a_i\le a_*$ by (ii). So $\pi_ia_ib_i\le a_*\,\pi_{i-1}(1-\sigma_i)=a_*\,(\pi_{i-1}-\pi_i)$, and $\beta\le3a_*\,(1-\pi)$.
\end{proof}

\begin{lemma}\label{f2:p:lem:direct}
Let $u_1<\dots<u_n$, $n\ge1$, be consecutive dates with support $\{0,2\}$, and let $t_1<\dots<t_m$, $m\ge1$, be consecutive dates without player $2$, where $t_1$ is the date after $u_n$ and has support $\{1,3\}$ or $\{0,1,3\}$. With $a_*$ and $\pi$ as in Lemma~\ref{f2:p:lem:tele},
\[
\Phi\bigl(Y(t_m+1)\bigr)-\Phi\bigl(Y(u_1)\bigr)\ \ge\ 4a_*\,(1-\pi)\ >0 .
\]
\end{lemma}

\begin{proof}
Put $\Phi_j=\Phi\bigl(Y(t_j+1)\bigr)$. Let $(a,s,c)$, $p$, $D$, $T$, $Y$, $X$ belong to the date $t_1$; so $\Phi_1=\Phi(X)$, and $Y=Y(u_n+1)$. By Lemma~\ref{f2:p:lem:tele}(i), $-Y_2=7a_*$ and $-Y_1\le2a_*$. Players $1$ and $3$ are active at $t_1$, so by Lemma~\ref{f2:p:lem:no2}(iv), with $c\le\frac25$,
\begin{equation}\label{f2:p:eq:phi1}
\Phi_1=7a_*D+as\,(1-c)+2c\,(1+s)\ \ge\ 7a_*D\ \ge\ 7a_*>0 .
\end{equation}
By Lemma~\ref{f2:p:lem:phi}(c), $\Phi(Y)=(\Phi_1-T)/D$, and by Lemma~\ref{f2:p:lem:tele}(iii), $\Phi\bigl(Y(u_1)\bigr)=\pi\,\Phi(Y)+\beta$. Therefore, by~\eqref{f2:p:eq:phi1} and $\beta\le3a_*(1-\pi)$,
\begin{align*}
\Phi_1-\Phi\bigl(Y(u_1)\bigr)&=\Bigl(1-\frac\pi D\Bigr)\Phi_1+\frac{\pi\,T}D-\beta
\ \ge\ 7a_*\Bigl(1-\frac\pi D\Bigr)+\frac{\pi\,T}D-3a_*\,(1-\pi)\\
&=4a_*\,(1-\pi)+\frac\pi D\,\bigl[7a_*\,(D-1)+T\bigr] .
\end{align*}
The last bracket is nonnegative. This is clear if $T\ge0$. If $t_1$ is harmful, then by Lemma~\ref{f2:p:lem:harm}, $Y_1<-\frac12$, $D-1>\frac17$ and $-T\le\frac1{55}$; so $2a_*\ge-Y_1>\frac12$, and $7a_*\,(D-1)>7\cdot\frac14\cdot\frac17=\frac14>-T$. Hence
\[
\Phi_1-\Phi\bigl(Y(u_1)\bigr)\ \ge\ 4a_*\,(1-\pi) .
\]

It remains to show that $\Phi_m\ge\Phi_1$. By~\eqref{f2:p:eq:phi1} and Lemma~\ref{f2:p:lem:run} it suffices to verify the second hypothesis of that lemma. We first show that at the date $t_1$
\begin{equation}\label{f2:p:eq:ten}
-X_1\le10\cdot(-Y_1) .
\end{equation}
By Lemma~\ref{f2:p:lem:no2}(ii), $-X_1=2a+(5+a)\,c$ and $-Y_1=4p_0+(2-9p_0)\,p_3$. Since $a\le\frac15$ and $c=p_3/(1-p_3)\le\frac75\,p_3$, we have $(5+a)\,c\le\frac{26}5\cdot\frac75\,p_3\le8p_3$. Since $\frac56\,a\le p_0\le a$ and $p_3\le\frac27$,
\[
10\cdot(-Y_1)-2a-8p_3=40p_0-2a+12p_3-90p_0p_3\ \ge\ \bigl(\tfrac{100}3-2-\tfrac{180}7\bigr)\,a+12p_3=\tfrac{118}{21}\,a+12p_3\ \ge0 .
\]
This proves~\eqref{f2:p:eq:ten}. Now let $m\ge2$ and let $t_2$ be harmful. By Lemma~\ref{f2:p:lem:harm}, $Y_1(t_2)<-\frac12$, $D_2-1>\frac17$ and $-T_2\le\frac1{55}$. Since $Y_1(t_2)=X_1$,~\eqref{f2:p:eq:ten} gives
\[
\tfrac12<-X_1\le10\cdot(-Y_1)\le20a_* ,
\]
so $a_*>\frac1{40}$, and by~\eqref{f2:p:eq:phi1}, $(D_2-1)\,\Phi_1>\frac17\cdot7a_*>\frac1{40}>\frac1{55}\ge-T_2$.
\end{proof}

\begin{lemma}\label{f2:p:lem:through}
Let $u_1<\dots<u_n$, $n\ge1$, be consecutive dates with support $\{0,2\}$, let the date $t_A$ after $u_n$ have support $\{0,2,3\}$, and let $t_1<\dots<t_m$, $m\ge1$, be consecutive dates without player $2$, where $t_1$ is the date after $t_A$. With $a_*$ and $\pi$ as in Lemma~\ref{f2:p:lem:tele},
\[
\Phi\bigl(Y(t_m+1)\bigr)-\Phi\bigl(Y(u_1)\bigr)\ \ge\ 8\pi\,\theta(t_A)+\tfrac{85}{16}\,a_*\,(1-\pi)\ >\ \tfrac8{27}\,\theta(t_A) .
\]
\end{lemma}

\begin{proof}
Put $\Phi_{\mathrm e}=\Phi\bigl(Y(t_m+1)\bigr)$ and $\Phi_A=\Phi\bigl(Y(t_A)\bigr)$. At $t_A$ players $0$ and $2$ are active and $p_1=0$, so by~\eqref{f2:eq:Q}, $Y_2(t_A)=-(4-p_3(t_A))\,p_0(t_A)\ge-4\,\omega_0(t_A)$. On the other hand $Y(t_A)=Y(u_n+1)$, and $Y_2(u_n+1)=-7a_*$ by Lemma~\ref{f2:p:lem:tele}(i). Hence $\omega_0(t_A)\ge\frac74\,a_*$. By Lemma~\ref{f2:p:lem:anchor},
\[
\Phi_{\mathrm e}-\Phi_A\ge8\,\theta(t_A)\qquad\text{and}\qquad \Phi_{\mathrm e}>\tfrac{19}4\,\omega_0(t_A)\ge\tfrac{133}{16}\,a_* .
\]
By Lemma~\ref{f2:p:lem:tele}(iii), $\Phi\bigl(Y(u_1)\bigr)=\pi\,\Phi_A+\beta$ with $\beta\le3a_*(1-\pi)$. Therefore
\[
\Phi_{\mathrm e}-\Phi\bigl(Y(u_1)\bigr)=(1-\pi)\,\Phi_{\mathrm e}+\pi\,\bigl(\Phi_{\mathrm e}-\Phi_A\bigr)-\beta
\ \ge\ \bigl(\tfrac{133}{16}-3\bigr)\,a_*\,(1-\pi)+8\pi\,\theta(t_A),
\]
and $\frac{133}{16}-3=\frac{85}{16}$. The last inequality of the lemma holds because $\pi>\frac1{27}$ by Lemma~\ref{f2:p:lem:tele}(ii) and $\theta(t_A)>0$.
\end{proof}

\paragraph{The blocks.}

\begin{lemma}\label{f2:p:lem:tiling}
Let $t^0$ be a date with support $\{0,2,3\}$. The set of the non-idle dates $t\ge t^0$ is the disjoint union of finite runs $\mathcal B_1,\mathcal B_2,\dots$, where $\mathcal B_1$ starts at $t^0$ and $\mathcal B_{n+1}$ starts at the date after the last date of $\mathcal B_n$, and each $\mathcal B_n$ is of one of three kinds:
\begin{enumerate}[label=\textup{(K\arabic*)},nosep]
\item one date with support $\{0,2,3\}$, followed by a run $t_1<\dots<t_m$ of dates without player $2$;
\item a run of dates with support $\{0,2\}$, followed by a run $t_1<\dots<t_m$ of dates without player $2$;
\item a run of dates with support $\{0,2\}$, followed by one date with support $\{0,2,3\}$, followed by a run $t_1<\dots<t_m$ of dates without player $2$.
\end{enumerate}
In each case $m\ge1$ and the date $t_1$ has support $\{1,3\}$ or $\{0,1,3\}$. Every date $t\ge t^0$ with support $\{0,2,3\}$ lies in exactly one block; this block is of kind \textup{(K1)} or \textup{(K3)}, and $t$ is its only date with support $\{0,2,3\}$.
\end{lemma}

\begin{proof}
By Corollary~\ref{f2:cor:recur}, dates with support $\{0,2,3\}$ occur infinitely often. Hence there are infinitely many non-idle dates, and every run of dates without player $2$ is contained in a finite maximal one; the date after the last date of a maximal run of dates without player $2$ exists, and player $2$ is active at it, so that its support is $\{0,2\}$ or $\{0,2,3\}$. We use two more facts. By Proposition~\ref{f2:prop:order}, the date after a date with support $\{0,2,3\}$ has support $\{1,3\}$ or $\{0,1,3\}$. By Lemma~\ref{f2:lem:order02}, every maximal run of dates with support $\{0,2\}$ is finite, and the date after its last date has support $\{1,3\}$, $\{0,1,3\}$ or $\{0,2,3\}$.

We construct the blocks one after the other. Suppose that $d$ is a non-idle date at which player $2$ is active and such that either $d=t^0$, or the date before $d$ is a date without player $2$; we define the block that starts at $d$.

If $d$ has support $\{0,2,3\}$, the date after $d$ is a date without player $2$, with support $\{1,3\}$ or $\{0,1,3\}$; the block consists of $d$ and of the maximal run of dates without player $2$ that starts at the date after $d$. It is of kind (K1).

If $d$ has support $\{0,2\}$, then $d\ne t^0$, the date before $d$ does not have support $\{0,2\}$, and so $d$ is the first date of a maximal run $R$ of dates with support $\{0,2\}$. Let $e$ be the date after the last date of $R$. If $e$ has support $\{1,3\}$ or $\{0,1,3\}$, the block consists of $R$ and of the maximal run of dates without player $2$ that starts at $e$; it is of kind (K2). If $e$ has support $\{0,2,3\}$, the date after $e$ has support $\{1,3\}$ or $\{0,1,3\}$, and the block consists of $R$, of $e$, and of the maximal run of dates without player $2$ that starts at the date after $e$; it is of kind (K3).

In all cases the block is finite, it ends with a maximal run of dates without player $2$ whose first date has support $\{1,3\}$ or $\{0,1,3\}$, and the date $d'$ after its last date is a date at which player $2$ is active and whose date before is a date without player $2$. So the construction can be repeated at $d'$. Starting at $d=t^0$ we obtain the blocks $\mathcal B_1,\mathcal B_2,\dots$; they are disjoint, each starts at the date after the end of the preceding one, and, each being nonempty, they exhaust the non-idle dates $t\ge t^0$. A date with support $\{0,2,3\}$ does not lie in a run of dates without player $2$ nor in a run of dates with support $\{0,2\}$; so in its block it is the date $d$ of the first case or the date $e$ of the last case.
\end{proof}

The three kinds exhaust what the order of the supports allows: what follows a maximal run of dates without player $2$ is a date with support $\{0,2\}$ or $\{0,2,3\}$; what follows a maximal run of dates with support $\{0,2\}$ is a date with support $\{1,3\}$ or $\{0,1,3\}$, or one date with support $\{0,2,3\}$; and what follows a date with support $\{0,2,3\}$ is a date with support $\{1,3\}$ or $\{0,1,3\}$.

\begin{proof}[Proof of Proposition~\ref{f2:prop:noavoid}]
Suppose that an avoiding equilibrium exists, and fix it as above. By Corollary~\ref{f2:cor:recur}, $\sum_t\theta(t)=\infty$, and there is a date $t^0$ with support $\{0,2,3\}$. Let $\mathcal B_1,\mathcal B_2,\dots$ be the blocks of Lemma~\ref{f2:p:lem:tiling}, let $d_n$ be the first date of $\mathcal B_n$, and put $E_n=\Phi\bigl(Y(d_n)\bigr)$. If $t$ is the last date of $\mathcal B_n$, then $Y(t+1)=Y(d_{n+1})$. Hence $E_{n+1}-E_n$ is the difference estimated in Lemma~\ref{f2:p:lem:anchor} if $\mathcal B_n$ is of kind (K1), in Lemma~\ref{f2:p:lem:direct} if it is of kind (K2), and in Lemma~\ref{f2:p:lem:through} if it is of kind (K3); the hypotheses of these lemmas hold by Lemma~\ref{f2:p:lem:tiling}. So
\[
E_{n+1}-E_n\ge0\ \text{ for every }n,\qquad E_{n+1}-E_n\ge\tfrac8{27}\,\theta(t)\ \text{ if $\mathcal B_n$ contains a date $t$ with support }\{0,2,3\} .
\]
Since every date $t\ge t^0$ with support $\{0,2,3\}$ lies in exactly one block and is the only such date of its block, summation gives, for every $n$,
\[
\frac8{27}\sum\bigl\{\theta(t):\ t\in\mathcal B_1\cup\dots\cup\mathcal B_n\bigr\}\ \le\ E_{n+1}-E_1\ \le\ \frac{115}{21}+8
\]
by~\eqref{f2:p:eq:bounded}; recall that $\theta(t)=0$ unless the support of $t$ is $\{0,2,3\}$. Letting $n\to\infty$ we get $\sum_{t\ge t^0}\theta(t)<\infty$, and so $\sum_t\theta(t)<\infty$, a contradiction.
\end{proof}

\subsection{Proof of Propositions \ref{f2:prop:uniform} and \ref{prop:f2}}\label{f2:sec:end}

\begin{proof}[Proof of Proposition~\ref{f2:prop:uniform}]
Suppose that the proposition fails. Then for all $C<\infty$ and $d>0$ there are an equilibrium and a finite interval $I$ of its dates with $\sum_{t\in I}h(t)\ge C$ and $M_{\{1,2\}}(I)<d$. For an integer $n\ge1$ take
\[
C=T_K+1+n\qquad\text{and}\qquad d=\frac{e^{-(T_K+1)/\varrho}}{n},
\]
with the constant $T_K$ of~\eqref{f2:eq:TK}. Since $M_{\{1,2\}}(I)=\sum_{t\in I}S_I(t)\,p_1(t)\,p_2(t)$, this is the hypothesis of Theorem~\ref{f2:thm:transfer} with $m=1$. The theorem gives an equilibrium with $p_1(t)\,p_2(t)=0$ at every date $t$, that is, an avoiding equilibrium in the sense of Definition~\ref{f2:def:avoiding}. By Proposition~\ref{f2:prop:noavoid} there is no avoiding equilibrium.
\end{proof}

\paragraph{The argument as a whole.} Written out, the proof of Proposition~\ref{f2:prop:uniform} runs as follows. Suppose that the proposition fails. Section~\ref{f2:sec:blocks} then gives blocks of dates of equilibria whose hazard tends to infinity and whose mass tends to zero (Lemma~\ref{f2:lem:trim}); by Lemma~\ref{lem:corridor}, the dates of a block and the last non-idle date before it can be taken with values outside $K^*$. Section~\ref{f2:sec:clock} measures time on every block by the probability that the game has ended and passes to a clock limit (Proposition~\ref{f2:prop:limit}); the stages of its limit cells have $p_1p_2=0$, and the complement of the limit cells in $[0,1)$ is a null set (Proposition~\ref{f2:prop:dust}). Sections~\ref{f2:sec:proj}, \ref{f2:sec:walls} and~\ref{f2:sec:zero} exclude the accumulation of limit cells at every point of $(0,1)$ (Theorem~\ref{f2:thm:noacc}). Section~\ref{f2:sec:real} then yields an equilibrium with $p_1p_2=0$ at every date (Proposition~\ref{f2:prop:real}), and Sections~\ref{f2:sec:avoid} to~\ref{f2:sec:noavoid} show that no such equilibrium exists (Proposition~\ref{f2:prop:noavoid}). Hence there are $C<\infty$ and $d>0$, depending only on the game, that serve for every equilibrium and every finite interval of its dates. The constants are existential: the argument is by contradiction and uses compactness; it gives no numerical values of $C$ and $d$, and none are needed. The bounds on values and on quit probabilities and the list of supports of Sections~\ref{f2:sec:found} and~\ref{f2:sec:alphabet} are used throughout.

\begin{proof}[Proof of Proposition~\ref{prop:f2}]
Fix an equilibrium, and let $C$ and $d$ be constants as in Proposition~\ref{f2:prop:uniform}. We may assume that $C>0$, because the statement of Proposition~\ref{f2:prop:uniform} remains true when $C$ is increased. By Lemma~\ref{f2:lem:hazard}, $\sum_{t\ge u}h(t)=\infty$ for every date $u$. We cut the dates into consecutive intervals, each being the shortest one with hazard at least $C$: let $u_1=1$ and, for $j\ge1$, let $v_j$ be the least date $v\ge u_j$ with $\sum_{t=u_j}^{v}h(t)\ge C$, and $u_{j+1}=v_j+1$. The intervals $I_j=\{u_j,\dots,v_j\}$, $j\ge1$, are pairwise disjoint, and their union is the set of all dates. By the minimality of $v_j$ the dates of $I_j$ before $v_j$ have total hazard less than $C$, and $h(v_j)\le1-\varrho$ by Lemma~\ref{lem:caps}; so
\begin{equation}\label{f2:r:eq:blockhaz}
C\ \le\ \sum_{t\in I_j}h(t)\ <\ C+h(v_j)\ \le\ C+\tfrac{187}{196}\ <\ C+1 .
\end{equation}
By Proposition~\ref{f2:prop:uniform}, $M_{\{1,2\}}(I_j)\ge d$ for every $j$. Since $0<S_{I_j}(t)\le1$,
\[
\sum_{t\in I_j}p_1(t)\,p_2(t)\ \ge\ \sum_{t\in I_j}S_{I_j}(t)\,p_1(t)\,p_2(t)\ =\ M_{\{1,2\}}(I_j)\ \ge\ d .
\]
The intervals are disjoint, so $\sum_{t\le v_k}p_1(t)\,p_2(t)\ge k\,d$ for every $k\ge1$, and the series diverges. Note that it is the sums of $p_1p_2$ over the intervals that are added. The numbers $M_{\{1,2\}}(I_j)$ are conditional probabilities, given that the dates $u_j$ are reached, and they are not added.
\end{proof}

\begin{remark}\label{f2:r:rem:quant}
The proof gives slightly more. Let $C>0$ and $d>0$ be constants as in Proposition~\ref{f2:prop:uniform}. Then in every equilibrium of game 201/2 and for every date $T$,
\begin{equation}\label{f2:r:eq:quant}
\sum_{t\le T}p_1(t)\,p_2(t)\ \ge\ \frac{d}{C+\frac{187}{196}}\Bigl(\sum_{t\le T}h(t)-C\Bigr).
\end{equation}
Indeed, let $k\ge0$ be the number of the intervals $I_j$ of the proof that are contained in $\{1,\dots,T\}$. The dates of $\{1,\dots,T\}$ that lie in none of them are dates of $I_{k+1}$ before $v_{k+1}$, and their total hazard is less than $C$. With~\eqref{f2:r:eq:blockhaz}, $\sum_{t\le T}h(t)<k\,(C+\frac{187}{196})+C$, while $\sum_{t\le T}p_1(t)\,p_2(t)\ge k\,d$. So along an equilibrium the sum of $p_1p_2$ grows at least in proportion to the sum of the hazards.

Proposition~\ref{f2:prop:uniform}, Proposition~\ref{prop:f2} and~\eqref{f2:r:eq:quant} are implications whose hypothesis is that the profile is an equilibrium. The constants come from an argument by contradiction in which the conditions~\eqref{f2:eq:rows} hold at every date without error, and they give no bound for profiles that satisfy these conditions only approximately: no $\varepsilon>0$ is obtained such that the conclusions hold for $\varepsilon$-equilibria. In fact there is no such $\varepsilon$. The profiles of Theorem~\ref{thm:approx} have regret at most $\varepsilon$ at every phase, for every prescribed $\varepsilon>0$; they are periodic with positive hazard in every period, so their hazards have an infinite sum; and players $1$ and $2$ are never active at the same date in them, since the supports listed in part~(a) of that theorem are $\{1,3\}$, $\{0,1,3\}$, $\{0\}$, $\{2\}$ and $\{3\}$. For these profiles $\sum_tp_1(t)\,p_2(t)=0$.
\end{remark}

\paragraph{No circularity.} Proposition~\ref{prop:f2} is an input of the last step of the proof of Theorem~\ref{thm:exact} in Section~\ref{sec:exact}, where the dates of an equilibrium are cut into blocks and every block is charged with its sum of $p_1p_2$. Nothing in this appendix uses Theorem~\ref{thm:exact} or that argument, and no statement of Section~\ref{sec:exact} is cited in it: the statements about the order of the supports that both proofs need are proved here again, so that the appendix can be read without that section. Every statement proved above is a statement about the dates of an equilibrium whose existence is assumed, about stages, or about limits of dates of equilibria. Proposition~\ref{f2:prop:noavoid}, with which the proof of Proposition~\ref{f2:prop:uniform} ends, concerns avoiding equilibria. Its proof in Sections~\ref{f2:sec:avoid} to~\ref{f2:sec:noavoid} also compares the values at the beginnings of consecutive blocks of dates, but the blocks and the comparison are those of Lemma~\ref{f2:p:lem:tiling} and of the proof of Proposition~\ref{f2:prop:noavoid}: the increase is measured against $p_0p_2p_3$ at the dates with support $\{0,2,3\}$, the product $p_1p_2$ vanishes at every date of the equilibrium considered, and Proposition~\ref{prop:f2} is not used.

\subsection{The computer-assisted steps of this appendix}\label{f2:sec:computer}

Two statements of this appendix are proved with the help of a program. Each is a finite computation in exact arithmetic on a cover of a set of parameters by boxes, and each is named as computer-assisted where it is stated. All other proofs of the appendix are given in the text; the polynomial identities and the comparisons of rational numbers that they display can be checked by hand; they are also verified in exact arithmetic by a program (Appendix~\ref{app:code}).

\begin{enumerate}[label=\textup{(\arabic*)},itemsep=3pt,topsep=4pt]
\item Lemma~\ref{f2:al:lem:cover}, used only in the exclusion of the support $\{0\}$ in the proof of Lemma~\ref{lem:alphabet}. The text reduces the exclusion to a statement about the finite sequences of odds defined before that lemma, which start from a pair $(\rho,g)$ of parameters of the date with support $\{0,2,3\}$ that follows a date with support $\{0\}$. The program examines $14{,}995$ boxes, of which $7{,}497$ are cut in two and $7{,}498$ are rejected; the rejected boxes cover the rectangle $[0,\frac{57}{280}]\times[0,\frac19]$ of the pairs $(\rho,g)$. For a rejected box it shows that no such sequence that starts from a point of the box has more than six terms, because one of the defining conditions fails on the whole box at the next term, and that the three quantities named in the lemma are positive from the third term on. It computes with intervals whose endpoints are integer multiples of $2^{-40}$, stored as integers of unlimited size and rounded outward; no floating-point number is used.
\item Lemma~\ref{f2:o:lem:cover}, used only in Lemma~\ref{f2:lem:double}: in an avoiding equilibrium two consecutive dates with support $\{0,2,3\}$ are not followed by a date with support $\{1,3\}$ or $\{0,1,3\}$. The text reduces each of the two cases to a system of polynomial equations and inequalities in the odds of the dates, which uses the bound on the ratio of the odds of players $3$ and $0$ of Lemma~\ref{f2:lem:excess}. The program shows that neither system has a solution: for the first it examines $117$ boxes in three parameters, of which $58$ are cut and $59$ are discarded, and for the second $20{,}535$ boxes in four parameters, of which $10{,}267$ are cut and $10{,}268$ are discarded; the discarded boxes form the final cover. A box is discarded only if one condition of the system fails at every solution whose parameters lie in the box; one of the unknowns is not a parameter of the cover and is eliminated on each box. The program computes with closed intervals whose endpoints are rational numbers, without rounding.
\end{enumerate}

Through Lemma~\ref{lem:alphabet}, the first computation enters every later section of the appendix: the statement that at least two players are active at every non-idle date is used for the limit of Section~\ref{f2:sec:clock} and in all that follows. The second enters only the proof that no equilibrium avoids the pair (Sections~\ref{f2:sec:avoid} to~\ref{f2:sec:noavoid}). The constants $C$ and $d$ of Proposition~\ref{f2:prop:uniform} are not computed by any program; they are obtained by contradiction.

\section{Computer-assisted steps and programs}\label{app:code}

The programs are in the folder \texttt{code} of the repository named in Section~\ref{sec:how}. The file \texttt{code/README.md} gives the command of each program, and the saved output of each program is in the folder \texttt{code/outputs}, as \texttt{<program>.txt}, where \texttt{<program>} is the name of the program without its extension, or as \texttt{<program>\_<argument>.txt} for the two programs that are run twice, with different arguments. They use exact rational arithmetic, or interval arithmetic in which the endpoints are rational numbers and every rounding is outward; none uses floating-point numbers for a step of a proof. A \emph{cover by boxes} is a finite family of products of intervals whose union contains a stated set of quit probabilities or odds; on each box the program verifies, by interval arithmetic, an inequality that contradicts the equilibrium conditions of the dates in question. The \emph{Bernstein test} shows that a polynomial is nonnegative on a box by checking that all its coefficients in the Bernstein basis of the box, computed in rational arithmetic, are nonnegative; a box on which the test fails is bisected. Where the polynomial vanishes at the origin, the box is first divided into \emph{charts} according to which variable is largest, and the polynomial is divided by a power of that variable. The programs obtain their covers by repeated bisection of one box. For each step the tables say what a number of boxes counts: the \emph{boxes examined}, that is all boxes that the program tests, the subdivided ones included, or the \emph{boxes of the final cover}, those that are not subdivided. The reduction of each step to such a computation is done by hand in the statement named in the first column.

Tables~\ref{fr:tabB1} and~\ref{fr:tabB1x} list the steps on which a proof depends and which cannot reasonably be done by hand, for Theorem~\ref{thm:exact} and for Theorems~\ref{thm:approx} and~\ref{thm:threshold}. Tables~\ref{fr:tabB2} and~\ref{fr:tabB3} list finite computations that are stated in the text and can be checked by hand, and computations on which no proof depends. The last column of each table gives the names of the programs, all in the folder \texttt{code}; where a program is run with an argument, the arguments follow its name.

\begin{table}[ht]
\centering
\caption{Computer-assisted steps of the proof of Theorem~\ref{thm:exact}.}\label{fr:tabB1}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\toprule
Step and statement & Used in & What is covered; boxes; arithmetic & Programs\\
\midrule
No date has support $\{0\}$: Lemma~\ref{f2:al:lem:cover} & Lemma~\ref{lem:alphabet}; Section~\ref{sec:exact} through Lemma~\ref{ex:in:alphabet} & The rectangle $[0,\frac{57}{280}]\times[0,\frac19]$ of the two parameters of the date with support $\{0,2,3\}$ that would follow a date with support $\{0\}$: $14{,}995$ boxes examined, of which $7{,}497$ are cut in two; the other $7{,}498$ are rejected and form the final cover. Intervals with endpoints in $2^{-40}\mathbb Z$, rounded outward. & \texttt{cover\_\allowbreak{}support0.py} (arguments 40 and 64); \texttt{cover\_\allowbreak{}support0\_\allowbreak{}alt.js}\\
No two dates with support $\{0,2,3\}$ followed by support $\{1,3\}$: Lemma~\ref{ex:EEC}, and Lemma~\ref{f2:o:lem:cover}(a) & Section~\ref{sec:exact}; App.~\ref{app:f2} (Lemma~\ref{f2:lem:double}) & The box $[0,\frac{21}{136}]\times[0,\frac{71}{77}]\times[0,\frac57]$ in three variables: $117$ boxes examined; final cover of $59$ boxes. Interval arithmetic with rational endpoints. & \texttt{cover\_\allowbreak{}two\_\allowbreak{}023\_\allowbreak{}dates.py} (argument 13); \texttt{cover\_\allowbreak{}two\_\allowbreak{}023\_\allowbreak{}dates\_\allowbreak{}13\_\allowbreak{}alt.py}\\
No two dates with support $\{0,2,3\}$ followed by support $\{0,1,3\}$: Lemma~\ref{ex:EEC}, and Lemma~\ref{f2:o:lem:cover}(b) & Section~\ref{sec:exact}; App.~\ref{app:f2} (Lemma~\ref{f2:lem:double}) & The box $[0,\frac{17}{57}]\times[0,\frac{205}{204}]\times[0,\frac34]\times[0,5]$ in four variables: $20{,}535$ boxes examined; final cover of $10{,}268$ boxes. Interval arithmetic with rational endpoints. & \texttt{cover\_\allowbreak{}two\_\allowbreak{}023\_\allowbreak{}dates.py} (argument 013); \texttt{cover\_\allowbreak{}two\_\allowbreak{}023\_\allowbreak{}dates\_\allowbreak{}013\_\allowbreak{}alt.py}\\
Bound at the end of a run of dates with support $\{0,2,3\}$ that follows dates with supports $\{0,1\}$, $\{0,2\}$, $\{0,1,2\}$: Proposition~\ref{ex:propB} & Section~\ref{sec:exact} & The box $[0,\frac15]\times[0,\frac76]\times[0,\frac25]$ of scaled odds, one cover for each length $m=1,\dots,5$ of the run, the last for five or more dates: $1$, $75$, $491$, $1{,}223$ and $3{,}843$ boxes examined. Integer intervals in units of $2^{-96}$, rounded outward. A second program, with units of $2^{-80}$, treats $m=4$ and $m=5$, with $1{,}345$ and $4{,}121$ boxes examined. & \texttt{cover\_\allowbreak{}run\_\allowbreak{}023\_\allowbreak{}mesh96.py}, \texttt{cover\_\allowbreak{}run\_\allowbreak{}023\_\allowbreak{}mesh80.py}\\
Norm and budget at a date with support $\{0,2,3\}$: Proposition~\ref{ex:propC}(a) & Section~\ref{sec:exact} & Two polynomial inequalities on the box of the odds of players $0$, $2$, $3$ given by the caps $1$, $\frac43$, $\frac{26}{35}$; Bernstein test in three charts each: $1$, $7$, $1$ and $21$, $39$, $21$ boxes examined. & \texttt{check\_\allowbreak{}section4\_\allowbreak{}bernstein.py}\\
Clock on a run of dates with support $\{0,2,3\}$: Proposition~\ref{ex:propC}(c) & Section~\ref{sec:exact} & One polynomial inequality on the odds of a date with support $\{0,2,3\}$, with side constraints; Bernstein test in two charts: $73$ and $39$ boxes examined; final covers of $37$ and $20$ boxes. & \texttt{check\_\allowbreak{}section4\_\allowbreak{}clock.py}\\
Exit from a run of dates with support $\{0,2,3\}$ into support $\{1,2,3\}$ or $\{0,1,2,3\}$: Proposition~\ref{ex:propC}(e) & Section~\ref{sec:exact} & Two polynomial inequalities on the box $[0,\frac{53}{117}]\times[0,1]\times[0,\frac43]\times[0,\frac25]$ of odds; Bernstein test in charts: for $\{1,2,3\}$ three charts with $5$, $1$, $1$ boxes examined for each of two ends of an interval, for $\{0,1,2,3\}$ four charts with $1$, $7$, $1$, $1$ boxes examined. & \texttt{check\_\allowbreak{}section4\_\allowbreak{}bernstein.py}\\
Gain of $\Phi$ at a date with support $\{1,2,3\}$ or $\{0,1,2,3\}$: Proposition~\ref{ex:propD} & Section~\ref{sec:exact} & One polynomial inequality on the box $[0,\frac{53}{117}]\times[0,1]\times[0,\frac43]\times[0,\frac25]$ of odds; Bernstein test on the whole box, without subdivision. & \texttt{check\_\allowbreak{}section4\_\allowbreak{}bernstein.py}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Computer-assisted steps of the proofs of Theorems~\ref{thm:approx} and~\ref{thm:threshold}.}\label{fr:tabB1x}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\toprule
Step and statement & Used in & What is covered; boxes; arithmetic & Programs\\
\midrule
Increase of $\Phi$ at a date with support $\{0,1,2,3\}$, at $\kappa=9$: Lemma~\ref{th:recv}(i) & Thm.~\ref{thm:threshold}(b); Section~\ref{sec:threshold} & One polynomial on the box $[0,1]\times[0,1]\times[0,\frac43]\times[0,\frac25]$ of odds, divided into four pieces; Bernstein test with one box per piece, all $162$ coefficients of each piece positive. Rational arithmetic. & \texttt{check\_\allowbreak{}threshold\_\allowbreak{}boxes.py}\\
Comparison of $\Phi$ with the norm $u$ at a date with support $\{0,1,2,3\}$, at $\kappa=9$: Lemma~\ref{th:recv}(iv) & Thm.~\ref{thm:threshold}(b); Section~\ref{sec:threshold} & The same box and pieces: $\Phi\ge0$ with one box per piece; the second inequality on final covers of $1$, $4$, $1$ and $11$ boxes ($1$, $7$, $1$ and $21$ boxes examined), of which $0$, $1$, $0$ and $3$ are closed by the hypotheses. Bernstein test, rational arithmetic. & \texttt{check\_\allowbreak{}threshold\_\allowbreak{}boxes.py}\\
The root $d_*$: Lemma~\ref{po:num}(c),(d) & Thm.~\ref{thm:approx}; Section~\ref{sec:positive} & Signs of the rational function $\rho$ at the two ends of an interval with rational endpoints of length less than $10^{-28}$, by exact evaluation; factorization of its numerator, irreducibility of the factor $P$ of degree $13$, and Sturm counts: one zero of $P$ in $(0,\frac1{100})$, no zero of the denominator in $[0,\frac1{100}]$. Exact rational arithmetic. & \texttt{check\_\allowbreak{}seed\_\allowbreak{}interval.py} (signs of $\rho$ at the two ends); \texttt{check\_\allowbreak{}seed\_\allowbreak{}polynomial.py}; \texttt{example\_\allowbreak{}worked\_\allowbreak{}instance.py} (zeros of the denominator)\\
Inequalities of the construction: Lemma~\ref{po:num}(a),(b),(c) & Thm.~\ref{thm:approx}; Section~\ref{sec:positive} & Interval arithmetic with rational endpoints on the same interval: the denominators are positive; the strict inequalities of (a), among them $\sum_jz_j/(1-z_j)<\frac1{11}$; the bound $\frac1{300}$ of (b) on the probability that the opponents of a player quit at the date with support $\{0,1,3\}$; and $|\rho|<10^{-24}$. & \texttt{check\_\allowbreak{}seed\_\allowbreak{}interval.py}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Finite computations that can be checked by hand, and computations on which no proof depends.}\label{fr:tabB2}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}@{}}
\toprule
Computation & Used in & What the programs do & Programs\\
\midrule
Table~\ref{tab:game} & Section~\ref{sec:game} & Compares the table with the record of the game in the collection, entry by entry. & \texttt{check\_\allowbreak{}payoff\_\allowbreak{}table.py}\\
Patterns with a player who quits with probability one: Lemma~\ref{f2:lem:nocert}, proved by hand & Thm.~\ref{thm:exact}; App.~\ref{app:f2}; Section~\ref{sec:exact} through Lemma~\ref{ex:in:caps} & Enumerates the $65$ patterns; $61$ are contradictory by the sign of one difference of payoffs, and the four others need a short computation. A check of the proof by hand; no proof depends on it. & \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A2\_\allowbreak{}nocert.py}\\
The same patterns with $\kappa$ as a parameter: Lemma~\ref{th:nocert}, proved by hand & Thm.~\ref{thm:threshold}(b); Section~\ref{sec:threshold} & For $0\le\kappa\le9$, $60$ of the $65$ patterns are contradictory by a sign; the five others are treated by hand, and one of them gives the condition $\kappa\ge9$. A check of the proof by hand. & \texttt{check\_\allowbreak{}threshold\_\allowbreak{}identities.py}\\
Payoffs that a player can guarantee: Lemma~\ref{f2:lem:box} & App.~\ref{app:f2}; Section~\ref{sec:exact} through Lemma~\ref{ex:in:caps} & Seven averages for each player. & \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A2\_\allowbreak{}box.py}\\
Constant $176100$: Proposition~\ref{ex:block} & Section~\ref{sec:exact} & The arithmetic of the bound on the sum of the odds in a block. & \texttt{check\_\allowbreak{}section4\_\allowbreak{}propD\_\allowbreak{}constants.py}\\
Examples for Theorem~\ref{thm:approx} & none & The exact regret at every phase of profiles $\sigma_{N,h}$ in which $d_*$ is replaced by a rational number of the interval, by the recursion of Proposition~1 of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}) (Section~\ref{sec:positive}). & \texttt{example\_\allowbreak{}worked\_\allowbreak{}instance.py}, \texttt{example\_\allowbreak{}table.py}, \texttt{example\_\allowbreak{}long\_\allowbreak{}instance.py}\\
Escape game & Section~\ref{sec:lit}; no proof & The $80$ systems described in Section~\ref{sec:lit}, each reported to have no solution by the solver Z3. & \texttt{check\_\allowbreak{}escape\_\allowbreak{}game.py}\\
Condition~(ii) of Proposition~2.2 of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) & Section~\ref{sec:lit}; no proof depends on it & Proves the statement of Section~\ref{sec:lit}: covers of the quit probabilities by boxes, for each of the $80$ ways of quitting described there; $1{,}171$ boxes examined, $746$ in the final covers. Exact rational arithmetic. & \texttt{check\_\allowbreak{}sv\_\allowbreak{}condition.py}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Polynomial identities of the text, verified symbolically.}\label{fr:tabB3}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}@{}}
\toprule
Computation & Used in & What the programs do & Programs\\
\midrule
Polynomial identities of Section~\ref{sec:exact} & Section~\ref{sec:exact} & Derives from Table~\ref{tab:game} the polynomials in the odds that the section displays, and verifies the displayed identities symbolically, and the inequalities between constants of Proposition~\ref{ex:propC}(d),(e). & \texttt{check\_\allowbreak{}section4\_\allowbreak{}rows\_\allowbreak{}cone.py}, \texttt{check\_\allowbreak{}section4\_\allowbreak{}cone\_\allowbreak{}positivity.py}, \texttt{check\_\allowbreak{}section4\_\allowbreak{}cone\_\allowbreak{}successions.py}, \texttt{check\_\allowbreak{}section4\_\allowbreak{}run02.py}, \texttt{check\_\allowbreak{}section4\_\allowbreak{}propA\_\allowbreak{}propB.py}, \texttt{check\_\allowbreak{}section4\_\allowbreak{}propC\_\allowbreak{}constants.py}\\
Polynomial identities of Section~\ref{sec:threshold} & Section~\ref{sec:threshold} & The same for that section. & \texttt{check\_\allowbreak{}threshold\_\allowbreak{}text.py}, \texttt{check\_\allowbreak{}threshold\_\allowbreak{}identities.py}\\
Polynomial identities of Section~\ref{sec:positive} & Section~\ref{sec:positive} & The same for that section, from the cycle of values as rational functions of $d$. & \texttt{check\_\allowbreak{}seed\_\allowbreak{}identities.py}\\
Polynomial identities of Appendix~\ref{app:f2} & App.~\ref{app:f2} & The same for Sections A.2 to A.14 of the appendix. & \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A2\_\allowbreak{}caps.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A3\_\allowbreak{}supports.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A4\_\allowbreak{}compact.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A5\_\allowbreak{}A7\_\allowbreak{}clock.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A8\_\allowbreak{}nonzero.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A9\_\allowbreak{}zero.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A10\_\allowbreak{}limit.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A11\_\allowbreak{}successions.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A12\_\allowbreak{}runs.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A13\_\allowbreak{}support023.py}, \texttt{check\_\allowbreak{}appendixA\_\allowbreak{}A14\_\allowbreak{}pair.py}\\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{99}
\providecommand{\doi}[1]{doi: \href{https://doi.org/#1}{\nolinkurl{#1}}}

\bibitem{akrs2024}
G. Ashkenazi-Golan, I. Krasikov, C. Rainer, and E. Solan.
\newblock Absorption paths and equilibria in quitting games.
\newblock \emph{Mathematical Programming}, 203\penalty0 (1--2):\penalty0
  735--762, 2024.
\newblock \doi{10.1007/s10107-022-01807-6}.

\bibitem{akrs2026}
G. Ashkenazi-Golan, I. Krasikov, C. Rainer, and E. Solan.
\newblock The {APS} approach for undiscounted quitting games.
\newblock \emph{International Journal of Game Theory}, 55\penalty0 (1), article
  19, 2026.
\newblock \doi{10.1007/s00182-026-00982-6}.

\bibitem{atashbar2026a}
T. Atashbar.
\newblock A finite certificate for exact-equilibrium nonexistence in cyclic
  quitting games.
\newblock Version v1.0, 10 December 2026a.
\newblock \url{https://github.com/tatashbar/quitting-games-nonexistence-certificate}.
\newblock \doi{10.5281/zenodo.25037247}.

\bibitem{atashbar2026b}
T. Atashbar.
\newblock Logarithmic-period approximation in tournament quitting games.
\newblock Version v1.0, 10 December 2026b.
\newblock \url{https://github.com/tatashbar/tournament-quitting-games-logarithmic-period}.
\newblock \doi{10.5281/zenodo.25039624}.

\bibitem{bit2024}
S. Bose, R. Ibsen-Jensen, and P. Totzke.
\newblock Bounded-memory strategies in partial-information games.
\newblock arXiv:2405.09406, version 1, 15 May 2024.
\newblock \url{https://arxiv.org/abs/2405.09406v1}.

\bibitem{cowgill2026}
B. Cowgill.
\newblock Uniform {Nash} payoff in quitting games with planar singleton rewards.
\newblock Manuscript with Lean formalization, GitHub repository
  bocowgill/planar-quitting-games, file PROOF.md at commit 08c9bed, 27 November
  2026.
\newblock \url{https://github.com/bocowgill/planar-quitting-games}.

\bibitem{ftv1997}
J. Flesch, F. Thuijsman, and O.~J. Vrieze.
\newblock Cyclic {Markov} equilibria in stochastic games.
\newblock \emph{International Journal of Game Theory}, 26\penalty0
  (3):\penalty0 303--314, 1997.
\newblock \doi{10.1007/BF01263273}.

\bibitem{gershuni2026}
E. Gershuni.
\newblock {UniformEquilibrium}: a {Lean} development on uniform equilibrium in
  stochastic games.
\newblock GitHub repository elazarg/UniformEquilibrium, file
  UniformEquilibrium/Quitting/Cycles/PerturbedCyclicWeightNoExactCycle.lean at
  commit e96de52, 29 November 2026a.
\newblock \url{https://github.com/elazarg/UniformEquilibrium}.

\bibitem{gershuni2026notes}
E. Gershuni.
\newblock All four first quitters, interior payoffs and the minimum period for a uniform target.
\newblock Note in the GitHub repository elazarg/UniformEquilibrium, file
  math/exports/ALL\_FOUR\_FIRST\_QUITTERS\_AND\_UNBOUNDED\_JOINT\_DATES.md at commit cead5ed, 18 November 2026b;
  further notes in the same folder at commits de17988 (17 November 2026), 12fda96, b414fa1 and 9437db5 (18 November 2026).
\newblock \url{https://github.com/elazarg/UniformEquilibrium}.

\bibitem{schiffner2026lean}
Y.~O. Schiffner.
\newblock Lean 4 formalization for ``{Uniform} equilibrium in finite stochastic
  games''.
\newblock Zenodo, software, version~1, 12 December 2026a.
\newblock \url{https://github.com/yannikoleschiffner-afk/uniform-equilibrium-lean}.
\newblock \doi{10.5281/zenodo.25130585}.

\bibitem{schiffner2026paper}
Y.~O. Schiffner.
\newblock Uniform equilibrium in finite stochastic games.
\newblock SSRN preprint 7816902, 2026b.

\bibitem{schiffner2026quit}
Y.~O. Schiffner.
\newblock Existence of $\varepsilon$-equilibria in quitting games with any number of
  players.
\newblock SSRN preprint 7807698, 2026c.

\bibitem{simon2007}
R.~S. Simon.
\newblock The structure of non-zero-sum stochastic games.
\newblock \emph{Advances in Applied Mathematics}, 38\penalty0 (1):\penalty0
  1--26, 2007.
\newblock \doi{10.1016/j.aam.2006.07.002}.

\bibitem{simon2012}
R.~S. Simon.
\newblock A topological approach to quitting games.
\newblock \emph{Mathematics of Operations Research}, 37\penalty0 (1):\penalty0
  180--195, 2012.
\newblock \doi{10.1287/moor.1110.0524}.

\bibitem{solan1999}
E. Solan.
\newblock Three-player absorbing games.
\newblock \emph{Mathematics of Operations Research}, 24\penalty0 (3):\penalty0
  669--698, 1999.
\newblock \doi{10.1287/moor.24.3.669}.

\bibitem{solan2001}
E. Solan.
\newblock The dynamics of the {Nash} correspondence and $n$-player stochastic
  games.
\newblock \emph{International Game Theory Review}, 3\penalty0 (4):\penalty0
  291--299, 2001.
\newblock \doi{10.1142/S0219198901000488}.

\bibitem{ss2020}
E. Solan and O.~N. Solan.
\newblock Quitting games and linear complementarity problems.
\newblock \emph{Mathematics of Operations Research}, 45\penalty0 (2):\penalty0
  434--454, 2020.
\newblock \doi{10.1287/moor.2019.0996}.

\bibitem{sv2001}
E. Solan and N. Vieille.
\newblock Quitting games.
\newblock \emph{Mathematics of Operations Research}, 26\penalty0 (2):\penalty0
  265--285, 2001.
\newblock \doi{10.1287/moor.26.2.265.10549}.

\bibitem{sv2003}
E. Solan and N. Vieille.
\newblock Quitting games -- {An} example.
\newblock \emph{International Journal of Game Theory}, 31\penalty0
  (3):\penalty0 365--381, 2003.
\newblock \doi{10.1007/s001820200125}.

\end{thebibliography}
\end{document}